\documentclass[11pt,oneside]{amsart}
\usepackage{amssymb,amsmath,amsthm,array}
\usepackage[textwidth=6in,textheight=8.7in,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cY}{\mathcal{Y}}

\newcommand{\bH}{\mathbf{H}}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\Pad}{P_{\mathrm{ad}}}
\newcommand{\Lw}{\textstyle\bigwedge}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\DR}{DR}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\cc}{cc}
\DeclareMathOperator{\hwd}{wd}
\DeclareMathOperator{\IC}{IC}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Alb}{Alb}
\DeclareMathOperator{\divv}{div}
\DeclareMathOperator{\gon}{gon}

\hypersetup{pdfauthor={Ryo Nishimura},
pdftitle={Gauss maps, the Tannakian Schottky conjecture, a Johnson graph criterion and the infinitesimal Gamma\_00 conjecture},
pdfsubject={Characterizations of Jacobians among principally polarized abelian varieties: Tannakian Schottky conjecture (Kraemer-Weissauer), Johnson graph criterion on Gauss fibres, smooth wedge powers, the infinitesimal Gamma\_00 conjecture},
pdfkeywords={Schottky problem, Jacobian, theta divisor, Gauss map, Tannakian Schottky conjecture, difference graph, Johnson graph, wedge power, second-order theta functions, Gamma\_00 conjecture, KP equation, Hodge ideals}}
\begin{document}

\title[Gauss maps and the Schottky problem]{Gauss maps, the Tannakian Schottky conjecture,\\
a Johnson graph and the infinitesimal $\Gamma_{00}$ conjecture}

\author{Ryo Nishimura}
\email{rrnishimura@gmail.com}

\date{24 December 2026}


\begin{abstract}
We prove four results on Gauss maps in abelian varieties; three of them
characterize Jacobians or nonhyperelliptic Jacobians among
indecomposable principally polarized abelian varieties. (1) We prove the Tannakian Schottky conjecture of
Kr\"amer and Weissauer for $g\ge 5$, hence, with Podelski's theorem for
$g\le 5$, in all dimensions: if the theta divisor has the Tannaka group
and representation of a Jacobian, the variety is a Jacobian. (2) For
$g\ge 4$, the variety is the Jacobian of a nonhyperelliptic curve if and
only if the graph of equal differences on a general fibre of the Gauss
map of its theta divisor is the Johnson graph $J(2g-2,g-1)$. (3) A
smooth nondivisible subvariety with ample normal bundle which is a wedge
power in the sense of Javanpeykar, Kr\"amer, Lehn and Maculan is a
symmetric power of a curve in every codimension at least two, without
their assumption $d<(g-1)/2$. (4) For $g\ge 4$, the variety is
a Jacobian if and only if the quartic terms at the origin of the
second-order theta functions vanishing to order four there have a
common zero in the projectivized tangent space. This is the infinitesimal form of the
$\Gamma_{00}$ conjecture of van Geemen and van der Geer, known for
$g=4$ by Izadi. The proof uses the first Hodge ideal of the theta divisor and Shiota's theorem on the Kadomtsev--Petviashvili equation. All four results concern the differentials of the local inverses of the Gauss map. On a nonhyperelliptic Jacobian,
rectangles in the Johnson graph recover the canonical quadrics from
Hessians of the theta function, and Fay's trisecant identity places their squares among these quartics. For $g\ge 5$ we also prove, without the theorems of Shiota and Schreieder, that the condition of the graph criterion is equivalent to the existence of a common zero of the quartics together with $\dim\Sing\Theta\le g-4$.
\end{abstract}

\maketitle

\section*{Statement on the use of AI}

This manuscript was generated by artificial intelligence: the
mathematical ideas, the statements, the proofs and the text were produced
by large language models (Claude, Anthropic; ChatGPT, OpenAI) under the
direction of the author. The work began with a request to generalize an elementary statement in
analysis, which led a model to a solution of the tropical Schottky
problem, to appear separately. The author then asked for a classical
counterpart, and for a proof that the classical criterion corresponds
to the tropical one in the limit. The difference criterion resulted from that request, the
Tannakian and wedge power results emerged as applications of its
method, and the quartic criterion of Part~\ref{part:quartic} was
obtained later, by different methods.

The arguments have undergone repeated AI-assisted checks. Results quoted
from the literature, in particular from recent preprints, are used as
stated there. Nothing has been verified independently by a
mathematician.
The author claims no credit for the results and makes no priority claim;
the manuscript is made available so that it can be examined. To help
readers assess the proofs, a one-page guide follows the table of
contents.

\setcounter{tocdepth}{1}
\clearpage
\tableofcontents
\clearpage

\section*{A guide to the proofs}
\enlargethispage{2\baselineskip}
For a reader who wishes to form a first opinion on the proofs, this
page says how each main result is proved and which steps carry the
weight. A \emph{Gauss fibre} is the set of points of a subvariety at
which the tangent space lies in a given general hyperplane.

{\small
\medskip\noindent\textbf{Theorem~\ref{thm:wedge} (wedge powers).}
By \cite[Theorem 7.4]{JKLM} a wedge power $Y$, in the sense recalled
before the theorem, comes with an auxiliary
subvariety $Z$ such that every point of a Gauss fibre of $Y$ is, up to a
fixed multiple, a sum of a fixed number of points of the corresponding
Gauss fibre of $Z$. Pulling back constant differential forms along these points gives
linear relations among their differentials, from which
$\dim Z<\dim Y$, with a sharper bound for sums of several points
(Proposition~\ref{prop:dimbound}). If $2\dim Y\le g+1$,
this gives the hypothesis of \cite[Theorem 7.6]{JKLM}, which concludes; otherwise
\cite{De} and Proposition~\ref{prop:kone} show first
that $Z$ is a curve.
\emph{Where to look:} Lemma~\ref{lem:kernel}, which is linear algebra.

\medskip\noindent\textbf{Theorem~\ref{thm:tannaka} (Tannaka groups).}
Let $g\ge 5$, and assume that $\Theta$ has the Tannaka group of a
Jacobian. (a) The
points of a Gauss fibre of $\Theta$ are, up to a fixed multiple, sums of
auxiliary points, the sums being indexed by the weights of the
representation (Proposition~\ref{prop:M}). (b) By Hodge
theory the perverse sheaf of the adjoint representation is supported in
dimension at most two (Proposition~\ref{prop:H}). (c) By (b), the
linear relations used before and a rigidity lemma for symmetric
matrices, the differential of each auxiliary point has rank at most
one (Proposition~\ref{prop:rankone}). So $\Theta$ is a sum of curves and is
a Jacobian by Schreieder's theorem \cite{Sch}.
\emph{Where to look:} (b), which uses the theory of Hodge modules,
including the book in preparation \cite{SS}; and (a).

\medskip\noindent\textbf{Theorem~\ref{thm:graph} (Johnson graph).}
On a nonhyperelliptic Jacobian the graph of the theorem is the Johnson
graph $J(2N,N)$, $N=g-1$ (Section~\ref{sec:forward}). Conversely,
let $g\ge 5$. (a) The
spectrum of the graph and the descent of differential forms force the
points of a Gauss fibre, which are
labelled by the $N$-subsets of a set of $2N$ elements, to be, up to a
fixed multiple, sums of
$2N$ auxiliary points over these subsets
(Proposition~\ref{prop:additive}). (b) Each auxiliary point moves in
dimension at most two (Lemma~\ref{lem:forms}, Proposition~\ref{prop:rank4}).
(c) Dimension two is excluded geometrically
(Proposition~\ref{prop:rank2}). So $\Theta$ is a sum of curves, and
\cite{Sch} applies.
\emph{Where to look:} (a); and in (c) Lemmas~\ref{lem:count}
and~\ref{lem:ramification}. Dimension four is treated separately in
Appendix~\ref{sec:dim4}, using \cite{CGS}.

\medskip\noindent\textbf{Theorem~\ref{thm:quartic} (quartics).}
A common zero $[u]$ of the quartics of the theorem is the same as a differential
equation of order four for the theta function in the direction $u$,
whose coefficients form a constant symmetric tensor $B$
(Proposition~\ref{prop:bilinear}). Let $r$ be the rank of $B$ modulo
$u$. If $r\le 1$, the equation is that of Kadomtsev and Petviashvili,
and $(A,\Theta)$ is a Jacobian by Shiota's theorem \cite{Shi}. The
proof excludes $r\ge 2$ when the singular locus $\Sing\Theta$ of the
theta divisor has dimension at most $g-4$ and, if $g=4$, the first
Hodge ideal of $\Theta$ is trivial; this is an ideal sheaf which is
trivial when the singularities of $\Theta$ are mild. There are four
steps, described in Section~\ref{ss:plan}. In outline: the equation has a conservation
law; a Lefschetz argument on $\Theta$ turns it into further identities
satisfied by the quartics; and these make a subvariety of $\Theta$
invariant under an abelian subvariety, which leads to a contradiction.
\emph{Where to look:} Lemma~\ref{lem:lefschetz}, the step which
passes from a local identity to a global one;
Theorem~\ref{thm:normalrank} and Proposition~\ref{prop:numerators},
which use the preprint \cite{MP} on the first Hodge ideal; and the local Theorem~\ref{thm:codim3} on formal power series,
which can be checked separately. The hypotheses enter as follows.

\smallskip\noindent\footnotesize
\begin{tabular}{@{}p{0.21\textwidth}p{0.36\textwidth}p{0.38\textwidth}@{}}
\emph{Hypothesis}&\emph{Where it is used}&\emph{Without it}\\\hline
$r\ge 2$&Section~\ref{sec:polar}, which needs three independent
directions&for a Jacobian and $u$ tangent to the curve, $r\le 1$ and
nothing is excluded\\
$\Theta$ irreducible&throughout: $\Theta$ is normal with rational
singularities \cite{EL}&a product is not a Jacobian; the argument does not start\\
$\dim\Sing\Theta\le g-4$&throughout&dimension $g-3$: hyperelliptic Jacobians, by
\cite{MP}, which uses the preprint \cite{Ch} for $g\ge 6$\\
$g\ge 5$&Section~\ref{sec:normalrank}, unless the first Hodge ideal is
trivial&$g=4$: $r=3$ occurs (Remark~\ref{rem:rankthree}); the theorem
is due to Izadi \cite{Iz2}\\
\end{tabular}

\smallskip\noindent\small
If the first Hodge ideal of $\Theta$ is trivial, neither \cite{MP},
\cite{Ch} nor Theorem~\ref{thm:codim3} is used
(Theorem~\ref{thm:trivialI1}). Theorem~\ref{thm:fayjohnson}, Proposition~\ref{prop:graphquartic} and Part~\ref{part:compare} link Theorems~\ref{thm:graph} and~\ref{thm:quartic} and are not used in these proofs.\par}
\clearpage

\section{Introduction}\label{sec:intro}

Let $A$ be a complex abelian variety of dimension $g$, put $W=T_0A$ and
$V=W^*$, and let $Z\subset A$ be a proper closed subvariety. Translating
tangent spaces to the origin, one attaches to $Z$ its projectivized
conormal variety $\PP\Lambda_Z\subset A\times\PP(V)$, the closure of the
set of pairs $(z,[f])$ with $z$ a smooth point of $Z$ and $f$ a covector
vanishing on $T_zZ$, and its \emph{Gauss map}
\[
\gamma_Z\colon\PP\Lambda_Z\longrightarrow\PP(V).
\]
When $\gamma_Z$ is generically finite, its general fibre is a finite set
of points of $A$, and the geometry of these fibres has long been related
to questions about curves. If $Z=C+\dots+C$ is a sum of $r$ copies of a
curve, then a point of a general fibre is a sum of $r$ of the points of
the corresponding fibre for $C$. In this paper we study the converse: we
ask when information about a general fibre of the Gauss map forces $Z$ to
be a sum of curves. We consider three situations, in which the
subvariety is a smooth subvariety of higher codimension in the first and
a theta divisor in the other two, and in which the information is
representation-theoretic in the first two and combinatorial in the third.
A fourth result,
on theta divisors, concerns the terms of order four at the origin of
theta functions of the second order.

The four results have a common object, the differential of a local
inverse of the Gauss map. At a general covector $f$, with $H=\ker f$,
every point $x$ of the Gauss fibre defines a symmetric linear map
\[
D_x\colon H^*\longrightarrow H
\]
(Section~\ref{ss:diff}). The first three results concern additive
relations among these maps, which arise from exterior powers of a
representation, from the weights of a Tannaka group, or from equal
differences among the points of a fibre; in each case the aim is to
recover the contribution of a curve, a summand of rank one. The fourth
result looks at the inverses: for a theta divisor the maps $D_x$ are
invertible, their inverses are the normalized second fundamental forms
of the divisor, and the quartic terms of second-order theta functions
control the variation of these forms along a Gauss fibre
(Proposition~\ref{prop:gaussquartic}).

For theta divisors these results bear on the Schottky problem, the
problem of characterizing Jacobians among principally polarized abelian
varieties: three of them give necessary and sufficient conditions for
an indecomposable principally polarized abelian variety to be a
Jacobian, or the Jacobian of a nonhyperelliptic curve. The second
result (Theorem~\ref{thm:tannaka} and Corollary~\ref{cor:all}) proves
the Tannakian Schottky conjecture of Kr\"amer and Weissauer, according to
which Jacobians are characterized by the Tannaka group of the theta
divisor; the case $g\le 5$ is due to Podelski \cite{Po}, and we treat
$g\ge 5$. The third result (Theorem~\ref{thm:graph}) characterizes
Jacobians of nonhyperelliptic curves by a combinatorial property of a
single general fibre of the Gauss map. Unlike the characterizations of
Shiota \cite{Shi} and Krichever \cite{Kri}, neither condition is expressed through equations
for theta functions. The fourth result (Theorem~\ref{thm:quartic})
characterizes Jacobians by the common zeros of the quartic terms of
second-order theta functions: for an indecomposable principally
polarized abelian variety of dimension at least four which is not a
Jacobian, these quartics have no common zero. This is the infinitesimal
form at the origin, stated by Beauville and Debarre \cite{BD}, of the
$\Gamma_{00}$ conjecture of van Geemen and van der Geer \cite{GG} and
Donagi \cite{Do}; in dimension four it is a theorem of Izadi
\cite{Iz2}. The $\Gamma_{00}$ conjecture itself has recently been
proved by Grushevsky and Shatsila \cite{GS}; the relation between the
two statements is discussed after Theorem~\ref{thm:quartic}. The proof of Theorem~\ref{thm:quartic} ends with Shiota's theorem; Part~\ref{part:compare} compares the result directly with the graph criterion for $g\ge5$.

\subsection{Smooth subvarieties and wedge powers}
By the generic vanishing theorem of Kr\"amer and Weissauer \cite{KW}, the
convolution product turns the category of semisimple perverse sheaves on
$A$, modulo the so-called negligible ones, into a neutral Tannakian
category. Every subvariety $Y\subset A$ thus has a Tannaka group, that of
its intersection complex $\delta_Y$. Following \cite[Definition
7.1]{JKLM}, $Y$ is an \emph{$r$-th wedge power} if the derived group of
the identity component of this Tannaka group is the image of $\SL_n$ in $\GL(\bigwedge^r\C^n)$,
acting in the standard way on the fibre of $\delta_Y$, for some $n$; it
is \emph{nondivisible} if no nonzero translation maps it to itself.
Javanpeykar, Kr\"amer, Lehn and Maculan \cite[Theorem 7.3 and Theorem
B]{JKLM} showed that a smooth nondivisible subvariety with ample normal bundle
and of dimension $d<(g-1)/2$ is a wedge power, with $1<r\le n/2$, if and
only if it is a sum $C+\dots+C$ of $r$ copies of a curve with
$\Sym^rC\to Y$ an isomorphism. The assumption on $d$ enters their proof
through a dimension estimate \cite[Theorem 7.5]{JKLM}. Kr\"amer and
Maculan extended the result, under the same assumption on $d$, to
subvarieties whose normalization is smooth and unramified
\cite[Theorem 6.1]{KM}. Our first result removes the assumption on $d$
for smooth $Y$, in every codimension at least two.

\begin{theorem}[Smooth wedge powers]\label{thm:wedge}
Let $A$ be an abelian variety of dimension $g$ and let $Y\subset A$
be a smooth integral nondivisible subvariety with ample normal bundle and
$2\le d=\dim Y\le g-2$. Suppose that $Y$ is an $r$-th wedge power in the
sense of \cite[Definition 7.1]{JKLM}, with $2\le r\le n/2$, where $n$ is
the dimension of the standard representation. Then $d=r$, and there is a
smooth projective curve $C\subset A$ such that $Y=C+\dots+C$ is the sum of
$r$ copies of $C$ and the addition map $\Sym^rC\to Y$ is an isomorphism.
\end{theorem}

The hypotheses force $g\ge 4$, and no further restriction on $g$ is
needed. The proof uses the construction of an auxiliary subvariety in
\cite[Theorem 7.4]{JKLM} and the final step \cite[Theorem 7.6]{JKLM}; it
replaces the dimension estimate between them, \cite[Theorem 7.5]{JKLM},
by an argument which uses the smoothness of $Y$. As a consequence one
obtains a bound on the dimension.

\begin{corollary}\label{cor:bound}
Under the hypotheses of Theorem~\ref{thm:wedge},
\[
d\le\Bigl\lfloor\frac{g+1}{2}\Bigr\rfloor .
\]
If $2d=g+1$, the homomorphism $J(C)\to A$ induced by the embedding of $C$
is an isomorphism of abelian varieties, $Y$ is a translate of $W_d(C)$
under this identification, and the gonality of $C$ is $d+1$.
\end{corollary}

\subsection{Theta divisors and Tannaka groups}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety, with $\Theta$ a symmetric theta divisor. The Tannakian formalism
recalled above, applied to the intersection complex
\[
\delta_\Theta=\IC_\Theta
\]
(with the perverse normalization), produces a reductive algebraic group
$G=G(\delta_\Theta)$ and a faithful representation $E$ of $G$ whose
dimension is the Euler characteristic of $\delta_\Theta$. These data are
recalled in Section~\ref{sec:tannakaprelim}.

Put $N=g-1$. When $(A,\Theta)$ is the Jacobian of a smooth curve of genus
$g$, the pair $(G,E)$ is known by work of Weissauer \cite{We} (see also
\cite[Example 4.1.1]{Kr2}): after
replacing $\Theta$ by a suitable symmetric translate, the group $G$ is
connected and semisimple, and its universal cover $\widetilde G$ together
with the representation $E$ is
\begin{equation}\label{eq:types}
(\widetilde G,E)=\Bigl(\SL_{2N},\ \bigwedge^{N}\C^{2N}\Bigr)
\qquad\text{or}\qquad
\Bigl(\Sp_{2N},\ \bigwedge^{N}_{0}\C^{2N}\Bigr),
\end{equation}
according to whether the curve is nonhyperelliptic or hyperelliptic.
Here $\bigwedge^N_0\C^{2N}$ denotes the primitive part of the exterior
power, that is, the irreducible representation of $\Sp_{2N}$ whose
highest weight is the $N$-th fundamental weight.

The \emph{Tannakian Schottky problem} is the converse question: if a
symmetric translate of $\Theta$ has one of the two types
\eqref{eq:types}, is $(A,\Theta)$ a Jacobian? In the terminology of
\cite[Section 4.1]{Kr2}, an indecomposable $(A,\Theta)$ of one of these
types is called a (nonhyperelliptic, respectively hyperelliptic)
\emph{fake Jacobian}, and the question is whether every fake Jacobian is
a Jacobian. That this should be so is a conjecture of Kr\"amer and
Weissauer; see \cite[Conjecture 1]{Po}. It is known in dimension $g\le 5$ by work of Podelski \cite{Po}, building
on results of Kr\"amer \cite{Kr2}; these and related results are
recalled in Section~\ref{ss:known}.

Our second result answers this question for $g\ge 5$.

\begin{theorem}[Theta divisors]\label{thm:tannaka}
Let $(A,\Theta)$ be an indecomposable complex principally polarized
abelian variety of dimension $g\ge 5$. Suppose that for some symmetric
translate of $\Theta$ the Tannaka group $G(\delta_\Theta)$ is connected
and semisimple and that its universal cover and the representation $E$
are of one of the two types \eqref{eq:types}. Then $(A,\Theta)$ is
isomorphic to the Jacobian of a smooth projective curve.
\end{theorem}

Combined with Podelski's theorem \cite{Po} for $g\le 5$ this
gives the conjecture in all dimensions:

\begin{corollary}[Tannakian Schottky conjecture]\label{cor:all}
Let $(A,\Theta)$ be an indecomposable complex principally polarized
abelian variety of dimension $g\ge 2$. If $(A,\Theta)$ is a fake
Jacobian, then it is the Jacobian of a smooth projective curve.
\end{corollary}

The equivalence of the formulation used here with those of \cite{Po} is
explained in Remark~\ref{rem:formulations}.

\subsection{A finite graph on a theta divisor}
Let again $(A,\Theta)$ be an indecomposable principally polarized abelian
variety, with $\Theta$ a symmetric theta divisor. The Gauss map of
$\Theta$ is the rational map
\[
\gamma=\gamma_\Theta\colon\Theta\dashrightarrow\PP(V)
\]
sending a smooth point to its tangent hyperplane. It is dominant and
generically finite. Andreotti's proof of the Torelli theorem recovers a
curve from the branch locus of the Gauss map of its Jacobian \cite{An}.
Codogni, Grushevsky and Sernesi \cite{CGS} studied the degree of $\gamma$
systematically. They showed that it is at most $g!$, with equality exactly
when $\Theta$ is smooth, and that in dimension four the loci defined by
bounds on the degree give a weak solution of the Schottky problem. Codogni
and Kr\"amer \cite{CK} proved that the degree is lower semicontinuous in
families and that the locus of Jacobians is a component of the locus where
$\deg\gamma\le\binom{2g-2}{g-1}$. For the Jacobian of a smooth
nonhyperelliptic curve the degree is exactly $\binom{2g-2}{g-1}$. The
degree alone does not single out the Jacobians: in dimension four the
corresponding Gauss locus has a second component
\cite[Proposition 4.2]{CGS}.

Our third result uses the finer structure of the fibres, namely the
coincidences among differences of their points. Put
\[
N=g-1,\qquad m=2N,\qquad\nu=\binom{2N-2}{N-1}.
\]
Over a dense open subset of $\PP(V)$ the fibre $X_f=\gamma^{-1}([f])$ is
finite and reduced. For $\delta\in A$, $\delta\ne 0$, put
\[
n_f(\delta)=\#\{(x,y)\in X_f\times X_f:\ x-y=\delta\}.
\]

\begin{definition}\label{def:graph}
The \emph{difference graph} $\cD_f$ has vertex set $X_f$, and two
distinct points $x,y\in X_f$ are joined by an edge when $n_f(x-y)=\nu$.
\end{definition}

The condition is symmetric, since $n_f(-\delta)=n_f(\delta)$. The
\emph{Johnson graph} $J(m,N)$ has the $N$-element subsets of
$[m]=\{1,\dots,m\}$ as vertices, two subsets being joined when they
differ by exchanging one element.

\begin{theorem}[Difference graph]\label{thm:graph}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension $g\ge 4$. Then $\cD_f\simeq J(2g-2,g-1)$ for general
$[f]\in\PP(V)$ if and only if $(A,\Theta)$ is the Jacobian of a smooth
nonhyperelliptic curve of genus $g$.
\end{theorem}

\begin{remark}[Tropical limit]\label{rem:tropical}
The behaviour of the difference criterion under tropical degeneration
will be treated in a separate paper.
\end{remark}

For the Jacobian of a nonhyperelliptic curve, a general fibre of
$\gamma$ is the set of effective
divisors of degree $g-1$ contained in a general canonical hyperplane
section, and the difference of two such divisors depends only on the
points exchanged. For example, in dimension four the test involves twenty
points and the difference multiplicity six. The converse must in
particular distinguish a nonhyperelliptic Jacobian from a fourfold whose
theta divisor has two nodes and the same Gauss degree. The graph is built
from all points of the fibre, and the proof uses this: the number of
edges with a given difference enters the argument through a trace
identity (Step~3 of the proof of Proposition~\ref{prop:additive}). The
abelian variety $A$ need not be simple.

The first three results are related as follows. In the boundary case $2d=g+1$
of Theorem~\ref{thm:wedge} the sum of $Y$ and $d-2$ further copies of
$C$ is a theta divisor on $A$, to which Theorems~\ref{thm:graph}
and~\ref{thm:tannaka} apply (Corollary~\ref{cor:complete}). For theta
divisors in dimension $g\ge 5$ the graph condition of
Theorem~\ref{thm:graph} is equivalent to the type $A$ case of the
hypothesis of Theorem~\ref{thm:tannaka} (Corollary~\ref{cor:compare}).

\subsection{Quartic theta equations}
The fourth result concerns theta functions of the second order.
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety with $\Theta$ symmetric, and let
\[
\Gamma_{00}=H^0\bigl(A,\cO_A(2\Theta)\otimes\mathfrak m_0^4\bigr)
\]
be the space of sections of $\cO_A(2\Theta)$ vanishing to order at least
four at the origin. Taking the homogeneous term of degree four of such a
section in a trivialization at the origin gives a linear system of
quartics
\[
F_4=j^4_0(\Gamma_{00})\subset\Sym^4V
\]
on the projectivized tangent space $\PP(W)$. We write $B_4\subset\PP(W)$
for the common zero locus of $F_4$. For the Jacobian of a curve $C$ it
contains the canonical image of $C$.

\begin{theorem}[Quartic criterion]\label{thm:quartic}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension $g\ge 4$. The following conditions are equivalent.
\begin{enumerate}
\item $(A,\Theta)$ is the Jacobian of a smooth projective curve.
\item The common zero locus $B_4\subset\PP(W)$ of the quartics $F_4$
contains an integral curve which spans $\PP(W)$.
\item $B_4$ is nonempty.
\end{enumerate}
\end{theorem}

Condition (3) asks for a single common zero, with no hypothesis on the
scheme structure of $B_4$ at it and none on the Gauss map of $\Theta$,
which may contract divisors. Hyperelliptic Jacobians are included: for
them $B_4$ contains a rational normal curve. For $g\ge 5$ and
$\dim\Sing\Theta\le g-4$ the proof gives more: every point of $B_4$ is
a direction in which the theta function satisfies the equation of
Kadomtsev and Petviashvili (Theorem~\ref{thm:rank}).

The implication from (3) to (1) depends on recent preprints, in the
following way. If $\dim\Sing\Theta=g-3$, we quote the theorem of Meng
and Popa that $(A,\Theta)$ is a hyperelliptic Jacobian
\cite[Theorem G]{MP}; for $g\ge 6$ its proof relies on a preprint of
Chen \cite{Ch}. If $\dim\Sing\Theta\le g-4$, the proof
does not use \cite{Ch}: when the first Hodge ideal of $\Theta$ is
nontrivial it uses results of \cite{MP} which are independent of
\cite{Ch}, and when that ideal is trivial it uses neither \cite{MP}
nor \cite{Ch} (Theorem~\ref{thm:trivialI1}). The results used are listed at the
beginning of Part~\ref{part:quartic}.

\medskip\noindent\emph{Relation to the conjecture of van Geemen and van
der Geer.} Let $V_{00}\subset A$ be the base locus of $\Gamma_{00}$. For
the Jacobian of a curve $C$ it contains the surface $C-C$. Van Geemen
and van der Geer \cite{GG} conjectured that Jacobians are characterized
by the base locus $V_{00}$, and Donagi made the conjecture more precise
\cite[p.~110]{Do}. Beauville and Debarre \cite{BD} stated an
infinitesimal version at the origin: for an indecomposable principally
polarized abelian variety which is not a Jacobian, the quartics $F_4$
should have no common zero. They proved it for a general principally
polarized abelian variety \cite{BD}, and Izadi proved both versions in
dimension four \cite[Theorem 4]{Iz2}. For Jacobians the loci $V_{00}$
and $B_4$ were determined by Welters \cite{Wel}, Izadi \cite{Iz1} and Beauville
and Debarre \cite{BD}; see the introduction of \cite{Iz}. After a
special case due to Grushevsky \cite{Gru}, the conjecture of \cite{GG}
has been proved by Grushevsky and Shatsila \cite{GS}: for $g\ge 4$, an
indecomposable principally polarized abelian variety is a Jacobian if
and only if $V_{00}$ has positive dimension \cite[Theorem 1]{GS}. The
stronger statement that $V_{00}$ is reduced to the origin for a
non-Jacobian is false, by an example in dimension six \cite{GruCT}.

Theorem~\ref{thm:quartic} is the infinitesimal version, in every
dimension $g\ge 4$; for $g=4$ it is the theorem of Izadi just quoted,
and in dimension at most three every indecomposable principally
polarized abelian variety is a Jacobian. The criterion of \cite{GS} concerns the dimension of the global base
locus $V_{00}$, whereas Theorem~\ref{thm:quartic} concerns the common
zeros of the jets of order four at the origin. The condition
$\dim V_{00}>0$, taken by itself, gives no immediate information about
these jets. Taken together, \cite[Theorem 1]{GS} and Theorem~\ref{thm:quartic} say that
for a non-Jacobian the set $V_{00}$ is finite and the quartics $F_4$
have no common zero. In the other direction there is a passage which does not use a characterization of Jacobians: for $g\ge5$ and $\dim\Sing\Theta\le g-4$, a common zero $[u]$ of the quartics gives a curve $C$ with $C-C\subset V_{00}$ such that a translate of $C$ in $C-C$ passes through the origin with the tangent direction $[u]$ (Proposition~\ref{prop:gf-global}); this uses the assertion on the restricted rank in Theorem~\ref{thm:rank}. The methods are different as well. The first proof
in \cite{GS} uses the Gauss map and Riemann's addition theorem to
produce a curve summand of $\Theta$ and concludes by the theorem of
Schreieder \cite{Sch}, as do the proofs of
Theorems~\ref{thm:tannaka} and~\ref{thm:graph} here; the second, which treats the case $\dim V_{00}\ge2$, reduces to the case of \cite{Gru}. The proof of Theorem~\ref{thm:quartic}
works with a single direction, in which no curve is available, and leads to the equation of Kadomtsev and Petviashvili; in Section~\ref{sec:gf-flow} the direction is moved, and a curve is obtained. In \cite{GS} it
is also shown that Jacobians are characterized by the existence of a
nondegenerate irreducible curve at whose general point $[u]$ the
divisor $\theta=\partial_u\theta=0$ is reducible \cite[Proposition 11]{GS};
for a common zero $[u]$ of the quartics this divisor is studied in
Section~\ref{sec:polar}; its components which are not contracted by
the Gauss map lie in two explicit loci when the tensor $B$ of
Proposition~\ref{prop:bilinear} has rank at most one modulo $u$
(Remark~\ref{rem:gaussform}).

The link with the Gauss map is the following identity. For a general direction $[f]$ and
$H=\ker f$, every sheet $x$ of $\Theta$ defines the quadratic form
$q_x(u)=\langle dx^{-1}u,u\rangle$ on $H$, the normalized second
fundamental form of $\Theta$ at the point $x$. Then for any two sheets
$x,y$
\[
q_x^2-q_y^2\in F_4|_H
\]
(Proposition~\ref{prop:gaussquartic}). Thus a common zero $[u]$ of the
quartics has the following property: on the fibres of the Gauss map
over the hyperplanes containing $u$, the square $q_x(u)^2$ of the second
fundamental form in the direction $u$ takes the same value at all
points $x$ of a fibre. If the polar divisor $\partial_u\theta=0$ of
$\Theta$ is reduced, this property, with a common value which is a
quadratic form in the covector, characterizes the common zeros
(Remark~\ref{rem:gaussform}). So Theorem~\ref{thm:quartic}, like
Theorem~\ref{thm:graph}, characterizes Jacobians by a property of
fibres of the Gauss map.

On a Jacobian the two points of view are related as follows. Let $C$
be a nonhyperelliptic curve and let a general canonical hyperplane cut
$C$ in the points $p_1,\dots,p_{2g-2}$. The differential of the sheet
labelled by a $(g-1)$-subset $S$ is a sum $D_S=\sum_{i\in S}M_i$ of
symmetric maps of rank one, $M_i=a_i\,u_i\otimes u_i$, where $u_i$ spans
the line corresponding to $p_i$. If $i\in S$, then $\langle
D_S^{-1}u_i,u_i\rangle=1/a_i$, whatever the other elements of $S$ are,
and passing to the complement of $S$ changes the sign
(Remark~\ref{rem:addsecond}). So the additive form of the sheets and the
equality of the squares of their second fundamental forms in the
directions of the curve both come from the summands of rank one. The
relation can be made explicit (Theorem~\ref{thm:fayjohnson}): for each
rectangle among the neighbours of a vertex of the Johnson graph, the
alternating sum $Q_R$ of the normalized Hessians of the theta function
at its four vertices is a quadric containing the canonical curve;
these quadrics span the space of all quadrics containing the canonical
curve; and by Fay's trisecant identity $Q_R^2$ is an explicit
combination of the quartic terms attached to the six vertices of an
octahedron of the graph, so that $Q_R^2\in F_4$. Before a Jacobian is
known to be present the two conditions can also be compared. For
$g\ge 5$ the hypothesis of Theorem~\ref{thm:graph} implies directly,
without Schreieder's theorem, that the quartics have a curve of common
zeros (Proposition~\ref{prop:graphquartic}); with
Theorem~\ref{thm:quartic} this gives a second proof of the converse
direction of Theorem~\ref{thm:graph}. Conversely, for $g\ge5$ and
$\dim\Sing\Theta\le g-4$ a common zero of the quartics gives the
Johnson graph (Proposition~\ref{prop:gf-compare}).

\subsection{The method}
The proofs of the first three results, and the comparison in Part~\ref{part:compare}, work on a smooth projective model $X$ of a finite Galois extension of the function field of $\PP(V)$, over which
the Gauss fibres in question split. A point of a fibre then becomes a
morphism $X\to A$, which we call a \emph{sheet}. Two facts are used
throughout. First, the differential of a sheet, viewed in suitable
coordinates as a linear map $H^*\to H$ with $H=\ker f$, is symmetric
(Lemma~\ref{lem:symmetric}). Second, a holomorphic form on $X$ invariant
under the stabilizer of a sheet of $Z$ comes from a resolution of $Z$,
and a form of positive degree invariant under the whole Galois group
vanishes
(Lemmas~\ref{lem:descentZ} and~\ref{lem:descent}). In each of the three
situations the sheets of the given subvariety are, up to a fixed integer
multiple, sums
\[
\sum_{i\in S}z_i
\]
of auxiliary morphisms $z_i\colon X\to A$ over subsets $S$ of an index
set, and summing pullbacks $z_i^*\alpha$ of constant forms over $i\in S$
produces invariant forms to which descent applies. The resulting
identities among the differentials $M_i=dz_i$ are then analysed by linear
algebra, with the aim of showing that each $M_i$ has rank one.

The three situations differ in how the labels arise and in how the
Galois group acts on them. For wedge powers the labels are all
$r$-subsets of the sheets of the auxiliary variety of \cite{JKLM}, the
Galois group permutes them, and all sums over labels descend. In the
Tannakian situation the labels are weights of the representation. The
characteristic cycle may have components over the singular locus, so
that some labels need not correspond to points of the Gauss fibre of
$\Theta$; the adjoint representation compensates for this, since a
Hodge-theoretic argument shows that its perverse sheaf is supported in
dimension at most two. In the graph situation the labels are all
$N$-subsets of $[2N]$ and come from the graph Laplacian; the monodromy
may complement them, which reverses the signs of the summands, and only
products with an even number of sign changes descend. In the second and
the third situation the final step is the theorem of Schreieder
\cite{Sch} that an indecomposable principally polarized abelian variety
whose theta divisor has a curve summand is a Jacobian, as in \cite{Kr2}
and \cite{Po}.

The proof of the quartic criterion (Theorem~\ref{thm:quartic}) starts
from a single direction and not from a labelling of a fibre; it is
outlined in the guide which precedes this introduction and in
Section~\ref{ss:plan}. Its hypothesis is a condition on the inverses of
the maps $D_x$, the restricted rank plays the role which the rank of
the summands plays in the other proofs, and it is linked to the graph criterion in three concrete ways. On a nonhyperelliptic Jacobian, the Johnson graph of a Gauss fibre
produces the quadrics containing the canonical curve, and their squares
are among the quartics (Theorem~\ref{thm:fayjohnson}). Secondly, for
$g\ge 5$ the hypothesis of the graph criterion implies directly that
the quartics have a curve of common zeros
(Proposition~\ref{prop:graphquartic}), so that the quartic criterion
gives a second proof of the converse direction of the graph criterion
in these dimensions, with Schreieder's theorem replaced by the inputs
of Theorem~\ref{thm:quartic} (Remark~\ref{rem:secondproof}).
Thirdly, for $g\ge5$ the condition of the graph criterion and the existence of a common zero of the quartics, with $\dim\Sing\Theta\le g-4$, are shown to be equivalent without the theorems of Schreieder and Shiota (Proposition~\ref{prop:gf-compare}). Both are compared with one
condition on a curve $C$ in $A$: for every sheet $x$ of $\Theta$ and
every sheet $p$ of $C$ the trace of $D_x^{-1}dp$ is $1$ or $-1$, so that for a suitable sign removing $dp$ from $D_x$ lowers the rank by one; from this condition the curve and the labels are recovered by the descent of Section~\ref{sec:prelim}. The labels of the graph give this condition, because every point
of the curve occurs in a label or in its complement. In the other
direction a common zero of the quartics of restricted rank at most one
is moved, and the resulting directions are integrated to a curve. In this way the converse directions of the graph criterion and, for $\dim\Sing\Theta\le g-4$, of the quartic criterion are obtained for $g\ge5$ without the theorems of Schreieder and Shiota; for the quartic criterion the assertion on the restricted rank in Theorem~\ref{thm:rank}, and with it \cite{MP}, is still used (Remark~\ref{rem:gf-schreieder}, where the relation to the algebraic proof of Shiota's theorem in \cite{ACP} is also described).

\subsection{Organization and how to read the paper}
Section~\ref{sec:prelim} contains the common tools: sheets, the symmetry
of their differentials, descent of forms, sums over labels, some
linear algebra,
and the passage from summands of rank one to a Jacobian; the proof of Theorem~\ref{thm:quartic} does not use it, and Part~\ref{part:compare} uses its first three subsections directly. The first four parts which follow prove the four main results. Their proofs do not depend on
each other, and a reader interested in one of them needs only the parts of
Section~\ref{sec:prelim} listed in the table below; the only exceptions are Section~\ref{sec:compare} at the end of Part~\ref{part:graph}, which
compares the first three results and uses all of them, and
Corollary~\ref{cor:quarticgraph} and Sections~\ref{ss:fay}
and~\ref{ss:graphquartic}, which relate
the third and the fourth. Part~\ref{part:compare} gives a second proof
of the equivalence of (2) and (3) in Corollary~\ref{cor:quarticgraph}
for $g\ge5$; it uses Sections~\ref{ss:conormal}--\ref{ss:descent},
Part~\ref{part:graph} up to the statement that the summands have rank
one, and from Part~\ref{part:quartic} the polar divisor and the
assertion on the restricted rank. The four main results do not depend
on it.

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{5.1cm}>{\raggedright\arraybackslash}p{3.4cm}}
\hline
Result & Where & Needed from Section~\ref{sec:prelim} & Character of the proof\\
\hline
Smooth wedge powers (Thm~\ref{thm:wedge}) & Part~\ref{part:wedge} &
\S\S\ref{ss:conormal}, \ref{ss:diff}, \ref{ss:descent} (first two
lemmas), \ref{ss:labelsums} & descent
and linear algebra; the shortest part\\
Tannakian Schottky (Thm~\ref{thm:tannaka}) & Part~\ref{part:tannaka} &
\S\S\ref{ss:conormal}, \ref{ss:diff}, \ref{ss:descent},
Lemma~\ref{lem:curvesum} & Hodge modules and representation theory,
then a rigidity lemma\\
Difference graph (Thm~\ref{thm:graph}) & Part~\ref{part:graph},
Appendix~\ref{sec:dim4} & \S\S\ref{ss:conormal}--%
\ref{ss:labelsums}, the linear algebra of the preliminaries,
Lemma~\ref{lem:curvesum} & spectral graph theory, exterior identities,
geometry of surfaces\\
Quartic criterion (Thm~\ref{thm:quartic}) & Part~\ref{part:quartic},
Appendix~\ref{app:codim3} &
none for the proof of Theorem~\ref{thm:quartic} &
polar divisors, the first Hodge ideal, a conservation law and a
Lefschetz argument; Shiota's theorem in rank one\\
Direct comparison (Prop.~\ref{prop:gf-compare}) & Part~\ref{part:compare} &
\S\S\ref{ss:conormal}, \ref{ss:diff}, \ref{ss:descent}; to be read after Part~\ref{part:graph} (up to rank one) and Sections~\ref{sec:bilinear} and~\ref{sec:polar} & signed differentials, monodromy of hyperplane sections, a deformation of the
polar divisor\\
\hline
\end{tabular}
\end{center}

Each of the first four parts begins with an outline of its argument, the model case of a Jacobian, and the results from the literature on which it depends, so
that it can be read after the indicated parts of
Section~\ref{sec:prelim}. Within a part, the main line of the argument
is stated in the outline and in short paragraphs before the longer
proofs; in Parts~\ref{part:tannaka} and~\ref{part:graph} some technical
lemmas whose proofs may be skipped at first reading are marked as such. An index of notation, arranged by part, is given at
the end of the paper.

We work over $\C$. A variety is an integral separated scheme of finite
type over $\C$. A property holds for a \emph{general} point if it holds
on a dense Zariski open subset, and for a \emph{very general} point if it
holds outside a countable union of proper closed subsets. For a vector
space $H$ we identify $\Sym^2H$ with the space of symmetric linear maps
$H^*\to H$, that is, maps $M$ with $\langle Ma,b\rangle=\langle
Mb,a\rangle$ for $a,b\in H^*$. For a subspace $P$ of a vector space we
write $\Ann P$ for its annihilator in the dual space. For $k\in\Z$ we
write $[k]\colon A\to A$ for multiplication by $k$. For a morphism
$u\colon Z'\to A$ from a smooth variety and $\alpha\in\Lw^pV$ we write
$u^*\alpha$ for the pullback of the corresponding constant $p$-form; it
does not change when $u$ is replaced by a translate.

\section{Sheets, differentials and descent}\label{sec:prelim}

Throughout the paper $A$ is a complex abelian variety of dimension $g$,
and
\[
W=T_0A,\qquad V=W^*,\qquad N=g-1.
\]
We identify the cotangent bundle of $A$ with $A\times V$ by translation.

This section is used in Parts~\ref{part:wedge}--\ref{part:graph} and, through Sections~\ref{ss:conormal}--\ref{ss:descent}, in Part~\ref{part:compare}.
Sections~\ref{ss:conormal}, \ref{ss:diff} and~\ref{ss:descent} are used
in all three, Section~\ref{ss:labelsums} in Parts~\ref{part:wedge}
and~\ref{part:graph}, the passage to a Jacobian in
Section~\ref{ss:curvesum} in Parts~\ref{part:tannaka}
and~\ref{part:graph}, and the linear algebra mainly in
Part~\ref{part:graph}.

\subsection{Conormal varieties and sheets}\label{ss:conormal}
For a closed subvariety $Z\subset A$ let $\Lambda_Z\subset A\times V$ be
its conormal variety, the closure of the set of pairs $(z,f)$ with
$z\in Z_{\mathrm{reg}}$ and $f|_{T_zZ}=0$. It is conic of dimension $g$.
For $Z=A$ it is the zero section, which will play no role. For
$Z\ne A$ its projectivization $\PP\Lambda_Z\subset A\times\PP(V)$ is
irreducible of dimension $N$, and the second projection restricts to the
\emph{Gauss map}
\[
\gamma_Z\colon\PP\Lambda_Z\longrightarrow\PP(V).
\]
We call $\Lambda_Z$ \emph{clean} if $\gamma_Z$ is dominant, equivalently
generically finite. The degree of a clean conormal variety is the degree
of its Gauss map. Over $Z_{\mathrm{reg}}$ the projection
$\PP\Lambda_Z\to Z$ is the projectivization of the conormal bundle, a
Zariski locally trivial bundle of projective spaces of dimension
$N-\dim Z$. If $Z$ is a divisor, $\PP\Lambda_Z\to Z$ is birational and
$\gamma_Z$ is the usual Gauss map $z\mapsto[T_zZ]$.

Let $K=\C(\PP(V))$ and fix an algebraic closure $\Kbar$. If $\Lambda_Z$
is clean, the generic fibre of $\gamma_Z$ is a finite reduced
$K$-scheme, and each of its $\Kbar$-points has a first coordinate
$x\in A(\Kbar)$.

\begin{definition}\label{def:sheet}
A \emph{sheet} of a clean conormal variety $\Lambda_Z$ is an element
$x\in A(\Kbar)$ arising in this way. We also call it a sheet of $Z$.
\end{definition}

Concretely, let $K'\subset\Kbar$ be a finite Galois extension of $K$ with
group $\Pi$, and let $X$ be a smooth projective variety with function
field $K'$, so that $X$ comes with a generically finite dominant rational
map
\[
\varpi\colon X\dashrightarrow\PP(V).
\]
We call $X$ a \emph{splitting model} for $\Lambda_Z$ if all sheets of
$\Lambda_Z$ are defined over $K'$. An element $x\in A(K')$ is the same as
a rational map $X\dashrightarrow A$, and this map is automatically a
morphism $x\colon X\to A$, because a rational map from a smooth variety to
an abelian variety is everywhere defined. A morphism $x\colon X\to A$ is a sheet of
$\Lambda_Z$ if and only if the rational map $(x,\varpi)\colon
X\dashrightarrow A\times\PP(V)$ has image in $\PP\Lambda_Z$; it then
dominates $\PP\Lambda_Z$, both varieties being irreducible of dimension
$N$. The sheets are the points of the fibres of $\gamma_Z$, regarded as
multivalued functions on $\PP(V)$.

Each $\sigma\in\Pi$ is a birational automorphism of $X$ over $\PP(V)$, and
$x\circ\sigma$ is again a sheet of $\Lambda_Z$ for every sheet $x$. Since
$\PP\Lambda_Z$ is irreducible, $\Pi$ acts transitively on the sheets of
$\Lambda_Z$. For a sheet $x$ let
\[
\Pi_x=\{\sigma\in\Pi:\ x\circ\sigma=x\}
\]
be its stabilizer. The sheet $x$ corresponds to an embedding of the
function field $\C(\PP\Lambda_Z)$ into $K'$ over $K$, namely pullback
under $(x,\varpi)$. This field is generated over $K$ by the coordinates of
the point $x$, so $\Pi_x$ is the Galois group of $K'$ over its image.

\subsection{Differentials of sheets}\label{ss:diff}
Let $X$ and $\varpi$ be as above, and let $X^\circ\subset X$ be a dense
open subset on which $\varpi$ is defined and \'etale. For $\xi\in X^\circ$
choose a representative $f\in V$ of $\varpi(\xi)$ and put
\[
H=H_\xi=\ker f\subset W.
\]
The tangent space of $\PP(V)$ at $[f]$ is canonically
$\mathrm{Hom}(\C f,V/\C f)$. The choice of $f$ identifies it with
$V/\C f=H^*$, and since $\varpi$ is \'etale at $\xi$ we obtain an
identification
\begin{equation}\label{eq:tangent}
T_\xi X\cong H^*.
\end{equation}
Changing $f$ by a scalar changes \eqref{eq:tangent} by the same scalar.
None of the statements below depends on this choice.

Let $y\colon X\to A$ be a morphism. Its differential at $\xi$ is a linear
map $dy_\xi\colon T_\xi X\to W$. Globally, $dy$ is a holomorphic one-form
on $X$ with values in $W$; it does not change if $y$ is replaced by a
translate.

\begin{definition}\label{def:conormal}
A morphism $y\colon X\to A$ is called \emph{conormal} if
$f(dy_\xi(v))=0$ for all $\xi\in X^\circ$ and $v\in T_\xi X$, where
$[f]=\varpi(\xi)$.
\end{definition}

Sums and integer multiples of conormal morphisms are conormal, and if
$[k]\circ y$ is conormal for some $k\ne 0$, then so is $y$.

\begin{lemma}\label{lem:conormal}
Let $\Lambda_Z$ be a clean conormal variety and let $y\colon X\to A$ be a
sheet of $\Lambda_Z$. Then $y(X)=Z$, and $y$ is conormal. For general
$\xi\in X$ the image of $dy_\xi$ is the tangent space $T_{y(\xi)}Z$; in
particular $\rank dy_\xi=\dim Z$.
\end{lemma}

\begin{proof}
The rational map $(y,\varpi)\colon X\dashrightarrow A\times\PP(V)$
dominates $\PP\Lambda_Z$. The projection $\PP\Lambda_Z\to Z$ is surjective
and $X$ is projective, so $y(X)=Z$. By generic smoothness, for general
$\xi$ the point $y(\xi)$ lies in $Z_{\mathrm{reg}}$ and $dy_\xi$ maps
onto $T_{y(\xi)}Z$. Moreover $f$ vanishes on $T_{y(\xi)}Z$. Thus
$f\circ dy_\xi=0$ for general $\xi$, hence on all of $X^\circ$ by
continuity.
\end{proof}

\begin{lemma}\label{lem:symmetric}
Let $y\colon X\to A$ be conormal and let $\xi\in X^\circ$. Under the
identification \eqref{eq:tangent}, the differential $dy_\xi$ is a
symmetric linear map $H^*\to H$.
\end{lemma}

\begin{proof}
The image of $dy_\xi$ lies in $H=\ker f$ by definition. For the
symmetry, choose a basis of $V$ with coordinates $f_1,\dots,f_g$ such
that $f_g\ne 0$ at $\varpi(\xi)$, and use the affine chart $f_g=1$ of
$\PP(V)$. Then $f_1,\dots,f_N$ are local coordinates on $X$ near $\xi$.
Let $y_1,\dots,y_g$ be the components of a local lift of $y$ to $W$ in
the dual basis. The conormal condition reads
\[
\sum_{k=1}^{N}f_k\,dy_k+dy_g=0.
\]
Applying the exterior derivative gives
$\sum_{k=1}^{N}df_k\wedge dy_k=0$, that is,
\[
\frac{\partial y_k}{\partial f_j}=\frac{\partial y_j}{\partial f_k}
\qquad(1\le j,k\le N).
\]
The classes of the first $N$ basis vectors of $V$ form a basis of
$V/\C f=H^*$, and in this basis the bilinear form
$(a,b)\mapsto\langle dy_\xi(a),b\rangle$ on $H^*$ has matrix
$(\partial y_k/\partial f_j)$. Hence it is symmetric.
\end{proof}

We shall use the following consequences of symmetry without further
comment. If $M\colon H^*\to H$ is symmetric, then $\ker M=\Ann(\im M)$.
For $a\in V$ we write $Ma$ for $M(a|_H)$. If $y\colon X\to A$ is conormal
with $dy_\xi=M$ and $\alpha=a_1\wedge\dots\wedge a_p\in\Lw^pV$, then the
value of the $p$-form $y^*\alpha$ at $\xi$ is
\begin{equation}\label{eq:pullbackgeneral}
(y^*\alpha)_\xi=Ma_1\wedge\dots\wedge Ma_p\in\Lw^pH=\Lw^pT^*_\xi X,
\end{equation}
because the covector $a\circ M$ on $H^*$ is the vector $Ma\in H$.

For a sheet $x$ of a divisor $Z$, such as a theta divisor, the Gauss map
of $Z$ is \'etale at $x(\xi)$ for general $\xi$, and $x$ is a local
inverse of it. Therefore
\begin{equation}\label{eq:Dinvertible}
dx_\xi\colon H^*\longrightarrow H=T_{x(\xi)}Z\quad\text{is an isomorphism
for general }\xi.
\end{equation}

\subsection{Descent of holomorphic forms}\label{ss:descent}
Since spaces of holomorphic forms are birational invariants of smooth
projective varieties, the group $\Pi$ acts on $H^0(X,\Omega^p_X)$ for
every $p$, and a dominant rational map between smooth projective varieties
induces an injective pullback map on holomorphic forms.

\begin{lemma}[Galois descent]\label{lem:galois}
Let $\phi\colon X\dashrightarrow X_1$ be a dominant, generically finite
rational map of smooth projective varieties such that $\C(X)/\C(X_1)$ is
Galois with group $\Pi'$. Then pullback induces an isomorphism
\begin{equation}\label{eq:invariants}
H^0(X_1,\Omega^p_{X_1})\xrightarrow{\ \sim\ }H^0(X,\Omega^p_X)^{\Pi'}
\qquad(p\ge 0).
\end{equation}
\end{lemma}

\begin{proof}
Replacing $X$ by a resolution of the closure of the graph of $\phi$ does
not change the right hand side, so we may assume that $\phi$ is a
morphism. Injectivity is clear. Let $\eta$ be an invariant holomorphic
$p$-form on $X$. In characteristic zero the module of rational $p$-forms
on $X$ is $\C(X)\otimes_{\C(X_1)}\Omega^p_{\C(X_1)/\C}$, with $\Pi'$ acting
on the first factor, so the invariant rational forms are exactly the
pullbacks of rational forms on $X_1$. Thus $\eta=\phi^*\eta'$ for a
rational $p$-form $\eta'$ on $X_1$, and we must show that $\eta'$ has no
poles. Suppose $\eta'$ has a pole of order $a\ge 1$ along a prime
divisor $\Xi\subset X_1$. Since $\phi$ is surjective, some prime divisor
$\Xi'\subset X$ dominates $\Xi$. Near a general point of $\Xi'$ there are
local coordinates $(t,u_2,\dots,u_n)$ on $X$ and $(z,u_2,\dots,u_n)$ on
$X_1$ such that $\Xi'=\{t=0\}$, $\Xi=\{z=0\}$ and $\phi$ is given by
$z=t^e$ for some $e\ge 1$. Write
\[
\eta'=z^{-a}\bigl(dz\wedge\alpha_1+\alpha_2\bigr),
\]
where $\alpha_1,\alpha_2$ are holomorphic forms not involving $dz$,
whose restrictions to $z=0$ are not both zero. Then
\[
\phi^*\eta'=e\,t^{-(ea-e+1)}\,dt\wedge\phi^*\alpha_1
+t^{-ea}\,\phi^*\alpha_2.
\]
The two terms are of different type with respect to $dt$, so they cannot
cancel, and both exponents $ea-e+1$ and $ea$ are at least one. Hence
$\phi^*\eta'$ has a pole along $\Xi'$, a contradiction.
\end{proof}

\begin{lemma}[Descent to a subvariety]\label{lem:descentZ}
Let $\Lambda_Z$ be a clean conormal variety, let $X$ be a splitting model
for it, let $x$ be a sheet of $\Lambda_Z$, and let $\widetilde Z\to Z$ be
a resolution of singularities. Denote by $\tilde x\colon
X\dashrightarrow\widetilde Z$ the rational map induced by $x$.
\begin{enumerate}
\item A holomorphic $p$-form on $X$ with $p\ge 1$ which is invariant under
$\Pi$ is zero.
\item For every holomorphic $p$-form $\eta$ on $X$ which is invariant
under $\Pi_x$ there is a unique holomorphic $p$-form $\beta$ on
$\widetilde Z$ with $\eta=\tilde x^*\beta$. In particular $\eta=0$ if
$p>\dim Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Apply Lemma~\ref{lem:galois} to $\varpi\colon X\dashrightarrow\PP(V)$
and use that projective space carries no nonzero holomorphic $p$-forms
for $p\ge 1$.

(2) Let $\Lambda'$ be a smooth projective model of $\PP\Lambda_Z$. By the
discussion in Section~\ref{ss:conormal}, the rational map
$(x,\varpi)\colon X\dashrightarrow\Lambda'$ is generically finite and
Galois with group $\Pi_x$, so by Lemma~\ref{lem:galois} $\eta$ is the
pullback of a unique holomorphic $p$-form on $\Lambda'$. Since
$\PP\Lambda_Z$ is a Zariski locally trivial projective bundle over
$Z_{\mathrm{reg}}$, the variety $\Lambda'$ is birational to
$\widetilde Z\times\PP^c$ with $c=N-\dim Z$. By the K\"unneth formula
every holomorphic $p$-form on $\widetilde Z\times\PP^c$ is the pullback
of a holomorphic $p$-form on $\widetilde Z$. The composition
$X\dashrightarrow\widetilde Z\times\PP^c\to\widetilde Z$ is $\tilde x$.
Uniqueness holds because $\tilde x$ is dominant.
\end{proof}

For theta divisors the holomorphic forms on a resolution are known.

\begin{lemma}\label{lem:thetaforms}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety and let $r\colon\widetilde\Theta\to\Theta$ be a resolution of
singularities. Then the restriction map
\begin{equation}\label{eq:restr}
\Lw^pV=H^0(A,\Omega^p_A)\longrightarrow H^0(\widetilde\Theta,
\Omega^p_{\widetilde\Theta}),\qquad\beta\longmapsto r^*(\beta|_\Theta),
\end{equation}
is an isomorphism for $1\le p\le g-1$.
\end{lemma}

\begin{proof}
\emph{Injectivity.} Let $\beta\in\bigwedge^pV$ restrict to zero on
$\Theta_{\mathrm{reg}}$. At a smooth point with tangent hyperplane
$\ker f$ this means that $\beta$ is divisible by $f$ in the exterior
algebra, that is, $f\wedge\beta=0$. Since the Gauss map is dominant,
this holds for all $f$ in a nonempty open subset of $V$, hence for all
$f\in V$ by linearity. As $p<g$, this forces $\beta=0$.

\emph{Dimensions.} By Hodge symmetry on $\widetilde\Theta$ we have
$\dim H^0(\widetilde\Theta,\Omega^p_{\widetilde\Theta})=\dim
H^p(\widetilde\Theta,\cO_{\widetilde\Theta})$. By a theorem of Ein and
Lazarsfeld \cite{EL}, the irreducible theta divisor $\Theta$ is normal
with rational singularities, so $H^p(\widetilde\Theta,
\cO_{\widetilde\Theta})=H^p(\Theta,\cO_\Theta)$. Consider the exact
sequence
\[
0\to\cO_A(-\Theta)\to\cO_A\to\cO_\Theta\to 0.
\]
Since $\cO_A(\Theta)$ is ample, $H^i(A,\cO_A(-\Theta))=0$ for $i<g$.
Hence $H^p(A,\cO_A)\to H^p(\Theta,\cO_\Theta)$ is an isomorphism for
$p\le g-2$. For $p=g-1$ the sequence continues with
\[
0\to H^{g-1}(\cO_A)\to H^{g-1}(\cO_\Theta)\to H^g(\cO_A(-\Theta))\to
H^g(\cO_A)\to 0,
\]
and the last map is Serre dual to the multiplication
$H^0(\cO_A)\to H^0(\cO_A(\Theta))$ by the theta function, which is an
isomorphism because the polarization is principal. In conclusion
\[
\dim H^0(\widetilde\Theta,\Omega^p_{\widetilde\Theta})=\dim
H^p(A,\cO_A)=\binom{g}{p}=\dim\Lw^pV\qquad(1\le p\le g-1),
\]
and the injective map \eqref{eq:restr} is an isomorphism.
\end{proof}

Combining Lemmas~\ref{lem:descentZ} and~\ref{lem:thetaforms} we obtain
the form of descent used for theta divisors. For an indecomposable
principally polarized abelian variety $(A,\Theta)$ we call the sheets of
$\Lambda_\Theta$ the \emph{main sheets} of $\Theta$.

\begin{lemma}[Descent for theta divisors]\label{lem:descent}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety, let $X$ be a splitting model for $\Lambda_\Theta$ with group
$\Pi$, and let $1\le p\le g-1$.
\begin{enumerate}
\item A holomorphic $p$-form on $X$ which is invariant under $\Pi$ is
zero.
\item Let $x$ be a main sheet. For every holomorphic $p$-form $\eta$ on
$X$ which is invariant under $\Pi_x$ there is a unique constant $p$-form
$\beta\in\bigwedge^pV$ on $A$ with $\eta=x^*\beta$.
\end{enumerate}
\end{lemma}

\subsection{Sums over labels}\label{ss:labelsums}
In Parts~\ref{part:wedge} and~\ref{part:graph} we shall arrive at the
following pattern: there are morphisms
$z_1,\dots,z_n\colon X\to A$, permuted by the Galois group up to
translations and, in Part~\ref{part:graph}, signs, and a family of
subsets $S\subset[n]$ labelling
sheets $x_S$ of the given subvariety, such that a fixed multiple of
$x_S$ and
$\sum_{i\in S}z_i$ differ by a constant. We call the $z_i$ the
\emph{summands} and write $M_i$ for their differentials, suitably
normalized.
This subsection formalizes the way in which descent is applied
to sheets which are sums of other morphisms; the proposition is used in
Part~\ref{part:wedge}, the incidence lemma also in
Part~\ref{part:graph}.

\begin{lemma}[Incidence]\label{lem:incidence}
If $t\le\min(r,n-r)$, then the only function $a$ on the $t$-subsets of
$[n]$, with values in a vector space, such that $\sum_{I\subset S}a_I=0$
for all $r$-subsets $S$, is $a=0$.
\end{lemma}

\begin{proof}
We use induction on $t$. For $t=0$ the single equation reads
$a_\emptyset=0$. Let $t\ge 1$, and let $i\ne j$ be elements of $[n]$. For
an $(r-1)$-subset $R$ of $[n]\setminus\{i,j\}$, subtracting the equations
for $R\cup\{i\}$ and $R\cup\{j\}$ gives
\[
\sum_{J\subset R,\ |J|=t-1}\bigl(a_{J\cup\{i\}}-a_{J\cup\{j\}}\bigr)=0 .
\]
This is the same system for the function $J\mapsto
a_{J\cup\{i\}}-a_{J\cup\{j\}}$ on the $(t-1)$-subsets of the set
$[n]\setminus\{i,j\}$ of $n-2$ elements, with $r-1$ in place of $r$, and
$t-1\le\min(r-1,(n-2)-(r-1))$. By induction $a_{J\cup\{i\}}=
a_{J\cup\{j\}}$ for all $(t-1)$-subsets $J$ avoiding $i$ and $j$. Since
any two $t$-subsets are connected by exchanges of one element, $a$ is
constant, and one equation shows that the constant is zero.
\end{proof}

\begin{proposition}[Descent of label sums]\label{prop:labelsums}
Let $\Lambda_Z$ be a clean conormal variety with splitting model $X$ and
group $\Pi$, and let $\widetilde Z\to Z$ be a resolution. Suppose that
$\Pi$ acts on $[n]$, that the sheets of $\Lambda_Z$ are indexed
bijectively by a $\Pi$-stable family $\cF$ of $r$-subsets of $[n]$, with
$x_S\circ\sigma=x_{\sigma(S)}$ for $\sigma\in\Pi$, and that
$z_1,\dots,z_n\colon X\to A$ are morphisms such that $z_i\circ\sigma$ and
$z_{\sigma(i)}$ differ by a translation for all $i$ and $\sigma$. Let
$\alpha_1,\dots,\alpha_t$ be constant forms on $A$ of positive degrees
$p_1,\dots,p_t$, with $1\le t\le r$, and put $p=\sum_jp_j$. For a
$t$-subset $I$ and for $S\in\cF$ define the holomorphic $p$-forms
\[
\eta_I=\sum_{\tau\colon[t]\xrightarrow{\sim}I}z_{\tau(1)}^*\alpha_1\wedge
\dots\wedge z_{\tau(t)}^*\alpha_t,\qquad
\eta^{[t]}_S=\sum_{I\subset S,\ |I|=t}\eta_I .
\]
\begin{enumerate}
\item There is a unique holomorphic $p$-form $\beta$ on $\widetilde Z$
with $\eta^{[t]}_S=\tilde x_S^*\beta$ for all $S\in\cF$.
\item If $p>\dim Z$, then $\eta^{[t]}_S=0$ for all $S\in\cF$. If moreover
$\cF$ consists of all $r$-subsets and $t\le\min(r,n-r)$, then $\eta_I=0$
for every $t$-subset $I$.
\item For $t=1$ and $p\ge 1$ one has $\sum_{i=1}^nz_i^*\alpha_1=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since pullbacks of constant forms are not affected by translations,
$\sigma^*\eta_I=\eta_{\sigma(I)}$ and hence
$\sigma^*\eta^{[t]}_S=\eta^{[t]}_{\sigma(S)}$ for $\sigma\in\Pi$. The
labelling is bijective, so $\Pi_{x_S}$ is the stabilizer of $S$, and
$\eta^{[t]}_S$ is invariant under it. By Lemma~\ref{lem:descentZ}(2),
$\eta^{[t]}_S=\tilde x_S^*\beta_S$ for a unique $\beta_S$. Given
$S,S'\in\cF$ choose $\sigma$ with $\sigma(S)=S'$, which is possible by
transitivity on sheets. Then
$\tilde x_{S'}^*\beta_S=\sigma^*\tilde x_S^*\beta_S=\sigma^*\eta^{[t]}_S=
\eta^{[t]}_{S'}$, so $\beta_{S'}=\beta_S$. This proves (1). The first
assertion of (2) follows since $\widetilde Z$ has no nonzero holomorphic
forms of degree greater than its dimension, and the second one from
Lemma~\ref{lem:incidence}. In (3) the sum is invariant under $\Pi$ and
vanishes by Lemma~\ref{lem:descentZ}(1).
\end{proof}

\subsection{Linear algebra}
We collect three elementary facts. Lemma~\ref{lem:proportional} upgrades
a pointwise proportionality of two linear maps to a proportionality of
the maps; it is used whenever an exterior identity shows that two vectors
depending linearly on a parameter are always dependent.
Lemma~\ref{lem:config} describes families of subspaces which pairwise
meet in hyperplanes; in Part~\ref{part:graph} it is applied to the images
of the summands. Lemma~\ref{lem:divisibility} is the tool by which a
descended form is recognized as a multiple of the form one started with.

\begin{lemma}[Proportionality]\label{lem:proportional}
Let $\phi,\psi\colon U_1\to U_2$ be linear maps of finite-dimensional
vector spaces with $\rank\psi\ge 2$, and suppose that $\phi(u)\wedge
\psi(u)=0$ in $\Lw^2U_2$ for all $u$ in a dense subset of $U_1$. Then
$\phi=c\,\psi$ for a constant $c$.
\end{lemma}

\begin{proof}
By continuity the identity holds for all $u$. If $\psi(u_1)$ and
$\psi(u_2)$ are independent, then $\phi(u_k)=c_k\psi(u_k)$ and
$\phi(u_1+u_2)=c\,(\psi(u_1)+\psi(u_2))$ give $c_1=c=c_2$. If $\psi(u_1)$
and $\psi(u_2)$ are dependent and nonzero, compare both with some $u_3$
for which $\psi(u_3)$ is independent of them. If $\psi(u)=0$, then
$\phi(u)+\phi(u_k)$ is a multiple of $\psi(u_k)$ for $k=1,2$, so
$\phi(u)$ lies in two independent lines and vanishes.
\end{proof}

\begin{lemma}[Configurations]\label{lem:config}
Let $P_1,P_2,\dots$ be pairwise distinct $d$-dimensional subspaces of a
vector space, $d\ge 2$, such that any two meet in a subspace of dimension
$d-1$. Then either all $P_k$ contain a common $(d-1)$-dimensional
subspace, or all lie in a common $(d+1)$-dimensional subspace.
\end{lemma}

\begin{proof}
Put $P_{12}=P_1\cap P_2$ and $\Sigma=P_1+P_2$, of dimensions $d-1$ and $d+1$.
For $k\ge 3$, the subspaces $P_k\cap P_1$ and $P_k\cap P_2$ are
hyperplanes of $P_k$. If they are distinct they span $P_k$, so
$P_k\subset\Sigma$. If they coincide, they equal $P_{12}$, so $P_k\supset
P_{12}$. Suppose some $P_k\not\subset\Sigma$ and some $P_l\not\supset P_{12}$.
Then $P_k\supset P_{12}$ and $P_k\cap\Sigma=P_{12}$ by dimension, while
$P_l\subset\Sigma$. Hence $P_k\cap P_l\subset P_{12}\cap P_l$, which has
dimension at most $d-2$, a contradiction.
\end{proof}

\begin{lemma}[Divisibility]\label{lem:divisibility}
Let $1\le p\le g-2$ and let $\Phi\colon\Lw^pV\to\Lw^pV$ be linear. Suppose
that for every $f\in V$ in a dense open subset and every
$\beta\in\Lw^{p-1}V$ the form $\Phi(f\wedge\beta)$ restricts to zero on
$\ker f$. Then $\Phi$ is a scalar multiple of the identity. Similarly, if
$g\ge 5$ and $F\colon\Lw^2V\times\Lw^2V\to\Lw^4V$ is bilinear and
$F(f\wedge b,\vartheta)$ and $F(\vartheta,f\wedge b)$ restrict to zero on $\ker
f$ for all $b$, $\vartheta$ and general $f$, then $F(\alpha,\beta)=
\kappa\,\alpha\wedge\beta$ for a constant $\kappa$.
\end{lemma}

\begin{proof}
A form vanishing on $\ker f$ is divisible by $f$ in the exterior algebra.
By continuity the hypothesis holds for all $f$. Hence $\Phi(a_1\wedge
\dots\wedge a_p)$ is divisible by each $a_k$, and for independent $a_k$ it
is a multiple $\kappa(\omega)\,\omega$ of $\omega=a_1\wedge\dots\wedge a_p$.
If two decomposable forms $\omega,\omega'$ are independent and share
$p-1$ factors, then $\omega+\omega'$ is decomposable, and comparing
$\Phi(\omega+\omega')$ with $\Phi(\omega)+\Phi(\omega')$ gives
$\kappa(\omega)=\kappa(\omega')$. Any two nonzero decomposable forms are
joined by a chain of such moves, so $\kappa$ is constant, and
decomposable forms span $\Lw^pV$.

For $F$, the same divisibility shows that $F(a\wedge b,c\wedge d)=
\kappa(a,b,c,d)\,a\wedge b\wedge c\wedge d$ for independent $a,b,c,d$.
For fixed independent $b,c,d$, the map $a\mapsto F(a\wedge b,c\wedge d)$
is linear and its value is a multiple of $a\wedge(b\wedge c\wedge d)$.
Since $a\mapsto a\wedge b\wedge c\wedge d$ is injective on a complement of
$\langle b,c,d\rangle$, of dimension $g-3\ge 2$,
Lemma~\ref{lem:proportional} shows that $\kappa$ is constant on each
such complement. Two vectors outside $\langle b,c,d\rangle$ which are
independent modulo this subspace lie in a common complement, and two
dependent ones are each independent of a third; so $\kappa$ does not
depend on $a$. By symmetry it does not depend on any single argument, and moving one
argument at a time shows that it is constant. For dependent arguments
both sides vanish by continuity. Bilinearity gives the claim.
\end{proof}

\subsection{From summands of rank one to a Jacobian}\label{ss:curvesum}
For theta divisors the final step of the argument is the same in all
cases, and we isolate it here.

\begin{lemma}[Curve summands]\label{lem:curvesum}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension $g\ge 2$, let $X$ be a splitting model for
$\Lambda_\Theta$, and let $x$
be a main sheet. Suppose that there are an integer $l\ge 1$ and morphisms
$u_1,\dots,u_s\colon X\to A$ with $s\le N$, each with differential of
rank at most one at a general point, such that $[l]\circ x-\sum_iu_i$ is
constant. Then $(A,\Theta)$ is the Jacobian of a smooth projective curve.
\end{lemma}

\begin{proof}
By \eqref{eq:Dinvertible} the differential $l\,dx=\sum_idu_i$ has rank
$N$ at a general point. Hence $s=N$ and every $du_i$ has rank exactly
one, so the image of $u_i$ is an irreducible curve. Pulling back the
isogeny $[l]\colon A\to A$ along the $u_i$ successively and passing to a
connected component, we find a connected finite \'etale cover $X'\to X$
and morphisms $a_i\colon X'\to A$ with $[l]\circ a_i=u_i$. The image
$C_i=a_i(X')$ is an irreducible curve in $A$. The morphism
$x-\sum_ia_i\colon X'\to A$ becomes constant after composition with
$[l]$, so it takes values in a finite set and is constant, equal to some
$c\in A$. Thus
\[
\Theta=x(X)\subset c+C_1+\dots+C_N .
\]
The right hand side is the image of a product of $N$ irreducible curves
under the addition map, hence closed and irreducible of dimension at
most $N$. Since $\Theta$ is irreducible of dimension $N$, equality
holds. Write $\Theta=C_1+\Theta'$ with $\Theta'=c+C_2+\dots+C_N$. Then
$\dim\Theta'\le N-1$, and $\dim\Theta'\ge N-1$ because
$\dim\Theta\le 1+\dim\Theta'$. So $\Theta$ is the sum of a curve and a
subvariety of codimension two. By Schreieder's theorem
\cite[Theorem 1]{Sch}, an indecomposable principally polarized abelian
variety whose theta divisor has such a curve summand is the Jacobian of
a smooth curve.
\end{proof}

\part{Smooth wedge powers}\label{part:wedge}

\section{Labels and a dimension bound for wedge powers}\label{sec:wedge}

In this part we prove Theorem~\ref{thm:wedge} and
Corollary~\ref{cor:bound}. Throughout, $Y\subset A$ is a smooth integral
nondivisible subvariety with ample normal bundle and
$2\le d=\dim Y\le g-2$.

\subsection*{Outline}
The results of \cite{JKLM} recalled below attach to a wedge power $Y$ an
auxiliary subvariety $Z\subset A$ whose Gauss fibres generate those of
$Y$ by taking sums of $r$ points, and they show that $Y$ is a symmetric
power of a curve as soon as $r\dim Z<g$. We prove this inequality in
three steps. First, the sheets of $Y$ are labelled by all $r$-subsets of
the sheets $z_1,\dots,z_n$ of $Z$ (Section~\ref{ss:wedgelabels}). Second,
the sums over a label of wedge products of pullbacks $z_i^*\alpha$
descend to $Y$ and vanish in degrees larger than $d$; with the
injectivity of the incidence map, evaluating them at points where the
tangent spaces of $Z$ are independent gives $t\dim Z\le d$ for all
admissible $t$, which settles the case $2d\le g+1$
(Section~\ref{ss:dimbound}). Third, for $2d\ge g+2$ every holomorphic
two-form on $Y$ comes from $A$ by a Barth--Lefschetz theorem, and the
resulting operator on bivectors forces $\dim Z=1$
(Section~\ref{sec:twoform}).

\subsection*{The model case}
Let $C$ be a smooth curve of genus $g$, embedded in $A=J(C)$, and
$Y=W_d(C)$ with $d<\gon(C)$. In the notation of
Theorem~\ref{thm:JKLM74} below, $Z=C$ and $e=1$. For a general
hyperplane $[f]$ the sheets $z_1,\dots,z_n$, $n=2g-2$, are the points of
the canonical divisor cut out by $f$, the sheets of $Y$ are the sums
$x_S=\sum_{i\in S}z_i$ over $d$-subsets $S$, and each differential
$dz_i$ has rank one, its image being the tangent line of $C$ at $z_i$.
The proof shows that this picture is forced by the hypothesis on the
Tannaka group.

\subsection*{Inputs from the literature}
Apart from standard facts, this part depends on Theorems 7.4 and 7.6 of
\cite{JKLM}, recalled below, and on Debarre's Barth--Lefschetz theorem
\cite{De}.

\subsection{The input from Javanpeykar, Kr\"amer, Lehn and Maculan}
We use two results of Javanpeykar, Kr\"amer, Lehn and Maculan. For an
integral subvariety $Z\subset A$ with clean conormal variety of degree
$n$, and $1\le r\le n$, let $\Alt^r\Lambda_Z$ denote the $r$-th exterior
power of $\Lambda_Z$ for the convolution of clean cycles: its fibre over
a general $[f]\in\PP(V)$ consists of the points $\sum_{i\in S}z_i$, where
$z_1,\dots,z_n$ are the points of the fibre of $\gamma_Z$ and $S$ runs
over the $r$-subsets of $[n]$, counted with multiplicity.

\begin{theorem}[{\cite[Theorem 7.4]{JKLM}}]\label{thm:JKLM74}
Let $Y\subset A$ be a smooth nondivisible subvariety of positive
dimension which is an $r$-th wedge power, with standard representation of
dimension $n$. Then there are an integral subvariety $Z\subset A$ and an
integer $e\ge 1$ with
\begin{equation}\label{eq:alt}
\Alt^r\Lambda_Z=\Lambda_{[e](Y)}
\end{equation}
as cycles, the degree of $\Lambda_Z$ is $n$, the degree of $\Lambda_Y$ is
$\binom nr$, and if $\gamma_Y$ is finite, then $\gamma_Z$ is finite.
\end{theorem}

\begin{theorem}[{\cite[Theorem 7.6]{JKLM}}]\label{thm:JKLM76}
Let $Y,Z\subset A$ be integral subvarieties with finite Gauss maps, with
$Y$ smooth and nondivisible, such that \eqref{eq:alt} holds for some
$e\ge 1$, $r\ge 2$ and $r\dim Z<g$. Then $Z$ is a curve, its normalization $C$
embeds in $A$, and for a suitable such embedding $Y=C+\dots+C$ is the sum
of $r$ copies of $C$ and the addition map $\Sym^rC\to Y$ is an
isomorphism.
\end{theorem}

In \cite{JKLM} the inequality $r\dim Z<g$ is obtained from
\cite[Theorem 7.5]{JKLM} under the assumption $2d<g-1$. Our task is to
prove it for all $d\le g-2$.

\begin{lemma}\label{lem:gaussfinite}
The Gauss map $\gamma_Y\colon\PP\Lambda_Y\to\PP(V)$ is finite and
surjective.
\end{lemma}

\begin{proof}
Since $Y$ is smooth, $\PP\Lambda_Y$ is the projective bundle of lines in
the conormal bundle $\cN^\vee\subset Y\times V$. The tautological line
subbundle of $\cN^\vee$ is the pullback of $\cO_{\PP(V)}(-1)$ under
$\gamma_Y$. Its dual is the tautological quotient line bundle on the
bundle of one-dimensional quotients of $\cN$, which is ample because
$\cN$ is ample. Hence $\gamma_Y^*\cO_{\PP(V)}(1)$ is ample, so $\gamma_Y$
contracts no curve and is finite. It is surjective because both
varieties have dimension $g-1$.
\end{proof}

\subsection{Labels}\label{ss:wedgelabels}
Assume from now on that $Y$ is an $r$-th wedge power with $2\le r\le n/2$,
and let $Z$ and $e$ be as in Theorem~\ref{thm:JKLM74}. By
Lemma~\ref{lem:gaussfinite} and Theorem~\ref{thm:JKLM74} the Gauss map of
$Z$ is finite of degree $n$. Put
\[
k=\dim Z .
\]
Then $k\ge 1$, because the conormal variety of a point has degree one,
and $k\le g-1$.

For a nonzero point $t\in A[e]$ we have $Y+t\ne Y$, so $Y\cap(Y+t)$ is a
proper closed subset of $Y$. Outside the union of these finitely many
subsets the restriction of $[e]$ to $Y$ is injective. Hence
$[e]\colon Y\to[e](Y)$ is finite and birational, and since $[e]$ is
\'etale, $[e]\times\mathrm{id}$ maps $\PP\Lambda_Y$ birationally onto
$\PP\Lambda_{[e](Y)}$. In particular $\Lambda_{[e](Y)}$ is clean of
degree $\binom nr$.

Let $X$ be a splitting model for $\Lambda_Z$ and $\Lambda_Y$, with group
$\Pi$. Let $z_1,\dots,z_n\colon X\to A$ be the sheets of $\Lambda_Z$. The
group $\Pi$ permutes them, and we let it act on $[n]$ accordingly, so
that $z_i\circ\sigma=z_{\sigma(i)}$. By \eqref{eq:alt} the multiset of the $\binom nr$
sums $\sum_{i\in S}z_i$ is the set of sheets of
$\Lambda_{[e](Y)}$. As this conormal variety has
exactly $\binom nr$ sheets, the sums are pairwise distinct. Therefore the
sheets of $\Lambda_Y$ are indexed bijectively by all $r$-subsets
$S\subset[n]$ in such a way that
\begin{equation}\label{eq:wedgelabels}
[e]\circ x_S=\sum_{i\in S}z_i,\qquad x_S\circ\sigma=x_{\sigma(S)}\quad
(\sigma\in\Pi).
\end{equation}
At a general point $\xi\in X$ we put, in the notation of
Section~\ref{ss:diff},
\[
M_i=dz_i,\qquad U_i=\im M_i,\qquad D_S=\sum_{i\in S}M_i=e\,dx_S,\qquad
C_i=\Lw^2M_i .
\]
By Lemmas~\ref{lem:conormal} and~\ref{lem:symmetric} these are symmetric
maps $H^*\to H$, and
\[
U_i=T_{z_i(\xi)}Z,\quad\rank M_i=k,\qquad\im D_S=T_{x_S(\xi)}Y,\quad
\rank D_S=d .
\]
The hypotheses of Proposition~\ref{prop:labelsums} are satisfied for
$\Lambda_Y$, with $\cF$ the family of all $r$-subsets, and
$\widetilde Y=Y$. Part (3) of that proposition, applied to all constant
one-forms and two-forms and combined with \eqref{eq:pullbackgeneral},
gives
\begin{equation}\label{eq:wedgesums}
\sum_{i=1}^nM_i=0,\qquad\sum_{i=1}^nC_i=0 .
\end{equation}

\subsection{The dimension bound}\label{ss:dimbound}
\begin{lemma}\label{lem:directsum}
Let $1\le t\le n$ with $tk<g$. Then at a general point of $X$ there are
$t$ distinct indices $i_1,\dots,i_t$ such that the sum
$U_{i_1}+\dots+U_{i_t}$ is direct.
\end{lemma}

\begin{proof}
Consider the set of tuples $(z^{(1)},\dots,z^{(t)},[f])$ with
$z^{(j)}\in Z_{\mathrm{reg}}$ and $f$ vanishing on all $T_{z^{(j)}}Z$.
Over $Z_{\mathrm{reg}}^t$ its fibres are projective spaces of dimension
at least $g-tk-1\ge 0$, with equality exactly over the tuples whose
tangent spaces are in direct sum. Hence it has an irreducible component
$\cI$ dominating $Z^t$, of dimension at least $tk+(g-tk-1)=g-1$. The
projection $\cI\to\PP(V)$ has finite fibres, since the fibre over $[f]$
is contained in the $t$-th power of the fibre of $\gamma_Z$, which is
finite. Therefore
$\dim\cI=g-1$, the tangent spaces at a general tuple are in direct sum,
and $\cI$ dominates $\PP(V)$. Over a general $[f]$ we thus find $t$
points of the fibre of $\gamma_Z$ whose tangent spaces are in direct
sum; they are distinct since $k>0$, and they are the values of $t$
distinct sheets.
\end{proof}

\begin{proposition}\label{prop:dimbound}
One has $k<d$. Moreover $tk\le d$ for every $t$ with $1\le t\le r$ and
$tk<g$.
\end{proposition}

\begin{proof}
Let $1\le t\le r$ with $tk<g$, and choose a general point and indices
$i_1,\dots,i_t$ as in Lemma~\ref{lem:directsum}. Since the sum of the
$U_{i_j}$ is direct, there are covectors in $V$ whose restrictions form a
basis of the dual of $\bigoplus_jU_{i_j}$ adapted to the decomposition.
Let $\alpha_j\in\Lw^kV$ be the wedge of those belonging to $U_{i_j}$. It
restricts to a volume form on $U_{i_j}$ and to zero on $U_{i_l}$ for
$l\ne j$. Form $\eta_I$ as in Proposition~\ref{prop:labelsums} for
$I=\{i_1,\dots,i_t\}$, of degree $p=tk$. By \eqref{eq:pullbackgeneral},
$z_{i_l}^*\alpha_j$ vanishes at our point for $l\ne j$, and
$z_{i_j}^*\alpha_j$ is a generator of the line $\Lw^kU_{i_j}\subset
\Lw^kH$. Hence only one term of $\eta_I$ survives, and it is a generator
of $\Lw^{tk}\bigl(\bigoplus_jU_{i_j}\bigr)$. Thus $\eta_I\ne 0$. Since
$t\le r\le n-r$, Proposition~\ref{prop:labelsums}(2) shows that $p\le d$,
that is, $tk\le d$.

For $t=1$ this gives $k\le d$. Suppose $k=d$. If $U_i\ne U_j$ at a
general point for some $i\ne j$, choose $\alpha_1\in\Lw^dV$ restricting
to a volume form on $U_i$ and to zero on $U_j$, and let $\alpha_2\in V$
be arbitrary. Then $p=d+1>d$, so $\eta_{\{i,j\}}=0$ by
Proposition~\ref{prop:labelsums}(2). At our point this reads
\[
z_i^*\alpha_1\wedge M_j\alpha_2=0,
\]
where $z_i^*\alpha_1$ generates $\Lw^dU_i$. Hence $M_j\alpha_2\in U_i$
for all $\alpha_2$, so $U_j\subset U_i$ and then $U_j=U_i$, a
contradiction. Thus all $U_i$ coincide at a general point, and so do the
images of all $D_S$, which have the same dimension $d$. In other words,
the points of a general fibre of $\gamma_Y$ all have the same tangent
space.

Let $\tau\colon Y\to\mathrm{Gr}(d,W)$ be the tangent map of $Y$ and $B_Y$
its image, with the reduced structure. Since $\gamma_Y$ is finite, $\tau$ contracts no curve, so
$\dim B_Y=d>0$. The variety
\[
\cI_Y=\{(T,[f]):\ T\in B_Y,\ f|_T=0\}
\]
is a bundle of projective spaces of dimension $g-d-1>0$ over $B_Y$, and
$\PP\Lambda_Y$ maps onto it. Its projection to $\PP(V)$ is finite, because
$\gamma_Y$ is, and it is generically injective by what we have just
shown. Since $\PP(V)$ is normal, $\cI_Y\to\PP(V)$ is an isomorphism. This
is impossible: the pullback of an ample line bundle from $B_Y$ to
$\cI_Y\simeq\PP^{g-1}$ would be a nontrivial, hence ample, line bundle
which is trivial on the positive-dimensional fibres over $B_Y$.
\end{proof}

\begin{corollary}\label{cor:rk}
If $2d\le g+1$, then $rk<g$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:dimbound}, $k\le d-1$, so $2k\le g-1$. Suppose
$rk\ge g$, and put $t=\lfloor(g-1)/k\rfloor$. Then $t\ge 2$, $tk\le
g-1<g$, and $t<r$. Moreover $(t+1)k\ge g$, so
\[
tk\ge\frac{t}{t+1}\,g\ge\frac23\,g>\frac{g+1}{2},
\]
the last inequality because $g\ge d+2\ge 4$. This contradicts
$tk\le d\le(g+1)/2$ from Proposition~\ref{prop:dimbound}.
\end{proof}

\section{The summands are curves: the two-form operator}\label{sec:twoform}

We keep the notation of Section~\ref{sec:wedge}. For symmetric maps
$M,M'\colon H^*\to H$ let
\[
B(M,M')=\Lw^2(M+M')-\Lw^2M-\Lw^2M',\qquad
B(M,M')(a\wedge b)=Ma\wedge M'b+M'a\wedge Mb,
\]
and put $B_{ij}=B(M_i,M_j)$.

\begin{lemma}\label{lem:kernel}
Let $M_1,\dots,M_n\colon H^*\to H$ be symmetric maps of the same rank
$k\ge 1$, with images $U_i$, and put $C_i=\Lw^2M_i$ and
$B_{ij}=B(M_i,M_j)$. Suppose that an endomorphism $L$ of $\Lw^2W$ and a
scalar $c$ with $c\ne 0$ and $c^2\ne 1$ satisfy
\[
L\,C_i=C_i,\qquad L\,B_{ij}=-c\,(C_i+C_j)\quad(i\ne j).
\]
Then $k=1$, or all the subspaces $U_i$ coincide.
\end{lemma}

\begin{proof}
Suppose that $k\ge 2$ and that two of the maps, which we call $M$ and
$M'$, have distinct images $U$ and $U'$. Put $P=U\cap U'$, and write
$C,C'$ and $B=B(M,M')$ for the corresponding maps. Since the image of
$C$ is $\Lw^2U$, the first hypothesis says that $L$ is the identity on
$\Lw^2U$, and likewise on $\Lw^2U'$.

On $\Lw^2\ker M'$ the maps $B$ and $C'$ vanish, so by the second
hypothesis $C$ vanishes there, that is, $\dim M(\ker M')\le 1$. The
kernel of $M$ on $\ker M'=\Ann U'$ is $\Ann(U+U')$, so
\[
\dim M(\ker M')=\dim(U+U')-\dim U'=k-\dim P ,
\]
which is positive because $U\ne U'$. Hence $\dim P=k-1$ and
$M(\ker M')=\C u$ for a vector $u\in U$; by symmetry
$M'(\ker M)=\C v$ with $v\in U'$. Choose $a\in\ker M'$ with $Ma=u$.
Evaluating the second hypothesis on $a\wedge b$ gives
\begin{equation}\label{eq:kernelstar}
L(u\wedge M'b)=-c\,u\wedge Mb\qquad\text{for all }b\in H^* .
\end{equation}
We claim that $u\notin P$. Otherwise $u\wedge M'b\in\Lw^2U'$ is fixed by
$L$, and \eqref{eq:kernelstar} gives $u\wedge(M'b+cMb)=0$ for all $b$;
then the image of $M'+cM$ lies in $\C u\subset U$, so $U'\subset U$,
which is not the case. Thus $u\notin P$, and likewise $v\notin P$.
Consequently $U=P\oplus\C u$, $U'=P\oplus\C v$ and
$U+U'=P\oplus\C u\oplus\C v$.

Since $k\ge 2$, the space $P$ is not zero, and we may choose $b\in H^*$
which vanishes at $u$ and $v$ but not on $P$. For $a'\in\ker M'$ we have
$\langle a',Mb\rangle=\langle b,Ma'\rangle=0$, because $Ma'\in\C u$. So
$Mb$ lies in $U$ and is annihilated by $\Ann U'$, that is, $Mb\in P$;
likewise $M'b\in P$. Moreover $Mb\ne 0$, since $b$ does not vanish on
$U$. Now $u\wedge M'b$ lies in $\Lw^2U$ and is fixed by $L$, so
\eqref{eq:kernelstar} gives $u\wedge(M'b+cMb)=0$, and therefore
$M'b+cMb\in P\cap\C u=0$. The same argument with the roles of $M$ and
$M'$ exchanged gives $Mb+cM'b=0$. Hence $Mb=c^2Mb$, which contradicts
$c^2\ne 1$.
\end{proof}

\begin{proposition}\label{prop:kone}
Suppose that every holomorphic two-form on $Y$ is the restriction of a
constant two-form on $A$. Then $k=1$.
\end{proposition}

The idea is to compare two ways of writing the two-forms
$\sum_{i\in S}z_i^*\alpha$: by descent they come from two-forms on $Y$,
hence by assumption from $A$, which gives a single linear operator $T$
on bivectors relating $\bigwedge^2D_S$ and $\sum_{i\in S}C_i$ for all
labels $S$ at once (Step~1). Since $\bigwedge^2$ of a sum contains
mixed terms, inverting the incidence relation separates the $C_i$ from
the mixed terms $B_{ij}$ and shows that both are eigenvectors of $T$ in
a suitable sense (Step~2). Lemma~\ref{lem:kernel}, which restricts the
mixed terms to the kernel of one summand, then gives $k=1$ (Step~3).

\begin{proof}
\emph{Step 1: an operator on bivectors.} For $\alpha\in\Lw^2V$,
Proposition~\ref{prop:labelsums}(1) with $t=1$ gives a holomorphic
two-form $\beta(\alpha)$ on $Y$, depending linearly on $\alpha$, such
that $\sum_{i\in S}z_i^*\alpha=x_S^*\beta(\alpha)$ for all $S$. By
assumption $\beta(\alpha)$ is the restriction of a constant two-form, and
we may choose a linear map $\alpha\mapsto\beta_A(\alpha)$ from $\Lw^2V$
to itself lifting $\beta$. Let $T\in\End(\Lw^2W)$ be $e^{-2}$ times its
transpose. Evaluating at a general point and using
\eqref{eq:pullbackgeneral} and $e\,dx_S=D_S$, we obtain the identity of
maps $\Lw^2H^*\to\Lw^2W$
\begin{equation}\label{eq:T}
T\,\Lw^2D_S=\sum_{i\in S}C_i\qquad\text{for all }S .
\end{equation}

\emph{Step 2: eigenvalues.} Expanding
$\Lw^2D_S=\sum_{i\in S}C_i+\sum_{\{i,j\}\subset S}B_{ij}$, we rewrite
\eqref{eq:T} as
\[
\sum_{\{i,j\}\subset S}\Bigl(T\,B_{ij}-\frac{(1-T)(C_i+C_j)}{r-1}\Bigr)=0,
\]
because each index of $S$ lies in $r-1$ pairs. By
Lemma~\ref{lem:incidence} with $t=2\le\min(r,n-r)$,
\begin{equation}\label{eq:TB}
T\,B_{ij}=\frac{(1-T)(C_i+C_j)}{r-1}\qquad(i\ne j).
\end{equation}
Fix $i$ and sum over $j\ne i$. By \eqref{eq:wedgesums},
$\sum_{j\ne i}B_{ij}=B(M_i,-M_i)=-2C_i$ and
$\sum_{j\ne i}(C_i+C_j)=(n-2)C_i$. Hence
$-2(r-1)\,TC_i=(n-2)(1-T)C_i$, that is,
\[
(n-2r)\,TC_i=(n-2)\,C_i .
\]
If $n=2r$, then $C_i=0$, so $k\le 1$ and we are done. Assume $n>2r$ and
put $\kappa=(n-2)/(n-2r)$. Then, by \eqref{eq:TB},
\begin{equation}\label{eq:kappa}
T\,C_i=\kappa\,C_i,\qquad T\,B_{ij}=-\frac{2}{n-2r}\,(C_i+C_j).
\end{equation}

\emph{Step 3: the kernel of one summand.} Put $L=T/\kappa$ and
$c=2/(n-2)$. By \eqref{eq:kappa}, $L\,C_i=C_i$ and
$L\,B_{ij}=-c\,(C_i+C_j)$ for $i\ne j$, and $0<c<1$ because
$n>2r\ge 4$. At a general point the maps $M_i$ are symmetric of the
same rank $k$. By Lemma~\ref{lem:kernel}, either $k=1$ or all their
images $U_i$ coincide. In the second case the image of
$D_S=\sum_{i\in S}M_i$ lies in $U_1$, so that $d=\rank D_S\le k$,
against $k<d$ (Proposition~\ref{prop:dimbound}). Hence $k=1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:wedge}}
By Theorem~\ref{thm:JKLM74} and Lemma~\ref{lem:gaussfinite} we are in the
situation of Section~\ref{sec:wedge}. By Theorem~\ref{thm:JKLM76} it
suffices to prove $rk<g$. If $2d\le g+1$, this is
Corollary~\ref{cor:rk}.

Let $2d\ge g+2$. By Debarre's Barth--Lefschetz theorem for subvarieties
of abelian varieties with ample normal bundle \cite[Theorem 4.5]{De},
\begin{equation}\label{eq:barth}
H^i(A,Y;\C)=0\qquad\text{for }i\le 2d-g+1 .
\end{equation}
Here $2d-g+1\ge 3$, so the restriction $H^2(A,\C)\to H^2(Y,\C)$ is
surjective. It is a morphism of Hodge structures, so it is surjective on
the $(2,0)$-parts: every holomorphic two-form on $Y$ comes from $A$. By
Proposition~\ref{prop:kone}, $k=1$. If $r\ge g-1$, then
Proposition~\ref{prop:dimbound} with $t=g-1$ would give $g-1\le d$,
contrary to $d\le g-2$. Hence $rk=r<g$ in this range as well. Finally
$d=\dim\Sym^rC=r$. \qed

\subsection{The bound on the dimension}
\begin{proof}[Proof of Corollary~\ref{cor:bound}]
Suppose $2d\ge g+1$. Let $C\subset A$ be the curve of
Theorem~\ref{thm:wedge}, so that $r=d$, and let $\iota\colon J(C)\to A$
be the homomorphism induced by the embedding of $C$. After identifying
$\Pic^d(C)$ with $J(C)$, the addition map factors as
\[
\Sym^dC\longrightarrow W_d(C)\xrightarrow{\ \iota\ }Y
\]
up to a translation. Since the composition is bijective and the first map
is surjective, both maps are injective.

By \eqref{eq:barth} with $i=1,2$ the restriction $H^1(A,\C)\to H^1(Y,\C)$
is an isomorphism, so $Y$ has exactly $g$ independent holomorphic
one-forms, the restrictions of the constant ones. The holomorphic
one-forms on $\Sym^dC$ are the symmetrizations of those on $C$, so the
genus of $C$ is $g$ and $\iota^*$ is an isomorphism on one-forms. Thus
$\iota$ is an isogeny.

Since $2d\ge g$, every point of $J(C)$ is a difference of two points of
$W_d(C)$: the differential of the map $C^{2d}\to J(C)$, $(p,q)\mapsto
\sum_ip_i-\sum_iq_i$, at a general point is surjective, because $g$
general points of the canonical curve span the canonical space, and the
map is proper. A nonzero point of the kernel of $\iota$ would therefore
be a difference $u-v$ of two distinct points of $W_d(C)$ with
$\iota(u)=\iota(v)$, contradicting the injectivity of $\iota$ on
$W_d(C)$. Hence $\iota$ is an isomorphism and $Y$ is a translate of
$W_d(C)$.

If $C$ had a pencil of degree at most $d$, adding base points would give
a pencil of degree $d$ and the map $\Sym^dC\to W_d(C)$ would not be
injective. Hence $\gon(C)\ge d+1$. By the existence theorem of
Brill--Noether theory \cite[Chapter~V]{ACGH}, $\gon(C)\le\lfloor(g+3)/2
\rfloor$. Therefore $d\le\lfloor(g+1)/2\rfloor$. Together with $2d\ge g+1$
this forces $g$ to be odd and $2d=g+1$, and then
$d+1\le\gon(C)\le(g+3)/2=d+1$.
\end{proof}

\part{Theta divisors and Tannaka groups}\label{part:tannaka}

\section{Tannakian preliminaries}\label{sec:tannakaprelim}

In Sections~\ref{sec:tannakaprelim}--\ref{sec:proof} we prove
Theorem~\ref{thm:tannaka}. Throughout these sections $(A,\Theta)$ is an
indecomposable principally polarized abelian variety of dimension $g$,
with $\Theta$ a symmetric theta divisor. The main notation is as
follows: $G$ is the Tannaka group of $\delta_\Theta$ and $E$ its
representation; $\Pad$ is the perverse sheaf of the adjoint
representation; $K=\C(\PP(V))$, and $B=A(\Kbar)/A(\C)$ is the group in
which classes of sheets are taken; $y_i$ are the summands constructed in
Section~\ref{sec:labels}, $l$ is the integer multiple, and
$M_i=\frac1l\,dy_i$. The proof has four steps: the support of $\Pad$ has
dimension at most two (Section~\ref{sec:hodge}); the sheets of
$\delta_\Theta$ and $\Pad$ are labelled by weights and roots
(Section~\ref{sec:labels}); a family of symmetric maps with differences
of rank at most two is, up to a common translation, of rank at most one
(Section~\ref{sec:rigid}); and descent shows that the translation is
zero (Section~\ref{sec:proof}).

\subsection*{The model case}
For the Jacobian of a nonhyperelliptic curve $C$, the summands $y_i$ are,
up to the multiple $l$ and translations, the $2N$ points of the canonical
divisor cut out by a general hyperplane. The label of a main sheet is the
set of $N$ points forming the corresponding divisor, the weights of $E$
are the $N$-subsets of the $2N$ points, and each $M_i$ has rank one, its
image being a tangent line of $C$. Up to the multiple $l$ and translations, the differences $y_i-y_j$ are
sheets of the surface $C-C$, which is the support of $\Pad$. The proof shows
that the last statement, in the weak form $\dim\Supp\Pad\le 2$, holds for
every fake Jacobian, and that it forces the rest of the picture.

\subsection*{Inputs from the literature}
Apart from standard facts, this part depends on the following results:
the rationality of the singularities of theta divisors due to Ein and
Lazarsfeld \cite{EL}; the $\lambda$-ring homomorphism of Kr\"amer
(Theorem~\ref{thm:kraemer}); the comparison of Tannaka groups and the
Hodge cocharacter of Kr\"amer, Lehn and Maculan ((HM1)--(HM3) in
Section~\ref{ss:hm}), together with the basic properties of polarizable
complex Hodge modules collected in (HM4) and (HM5); Schnell's
codimension bound for the Fourier--Mukai transform of a simple holonomic
$\mathcal D$-module and the continuous global generation of M-regular
sheaves of Pareschi and Popa (both used in Lemma~\ref{lem:survival}); and
Schreieder's theorem \cite{Sch}.

The Hodge grading on the fibre functor, the fact that the two extreme
Hodge pieces attached to the theta divisor have dimension one, and
bounds for the width of a representation were used earlier by Chen
\cite[Section~5, in particular Proposition~5.5 and Lemmas~5.6
and~5.7]{Ch}, for the classification of generic vanishing subschemes
of codimension three; Lemma~\ref{lem:thetahodge} corresponds to a
part of \cite[Proposition~5.5]{Ch}. The use made of the grading here
is different: it is applied to the adjoint representation, and
Lemma~\ref{lem:survival} turns the bound for its width into a bound
for the dimension of the support of $\Pad$.

\subsection{Known results}\label{ss:known}
The conjecture of Kr\"amer and Weissauer stated in the introduction, see
\cite[Conjecture 1]{Po}, asserts that every fake Jacobian is a Jacobian.
The following is known.
\begin{itemize}
\item Kr\"amer \cite[Corollary 4.2.1]{Kr2} proved that in dimension
five the closure of the Jacobian locus is an irreducible component of
the closure of the locus of fake Jacobians. He further proved
\cite[Theorem 4.1.2]{Kr2} that for a fake Jacobian there is a cycle
$\Lambda$ on the cotangent bundle such that, with $e$ the degree of
$\widetilde G\to G$,
\[
[e]_*\cc(\delta_\Theta)=\mathrm{Alt}^{*N}(\Lambda)
\quad\text{or}\quad
[e]_*\cc(\delta_\Theta)=\mathrm{Alt}^{*N}(\Lambda)-\mathrm{Alt}^{*(N-2)}(\Lambda)
\]
in the nonhyperelliptic and the hyperelliptic case respectively, where
$\mathrm{Alt}^{*k}$ denotes the $k$-th exterior power for the
convolution product. He explained that $(A,\Theta)$ is a Jacobian as
soon as $\Lambda$ lies over a curve, since $\Theta$ is then a sum of
curves and Schreieder's theorem \cite{Sch} applies.
\item Podelski \cite{Po} proved the conjecture in
dimension $g\le 5$, and proved its nonhyperelliptic case on the
bielliptic Prym locus in every dimension. His main tool is a criterion: a fake Jacobian is a Jacobian if the Chern--Mather
classes of its characteristic cycle take the values they have for
Jacobians in low degrees, and if a certain locus $S_\Theta$ attached to
the Gauss map has codimension greater than two. The proof of this
criterion starts from Kr\"amer's cycle $\Lambda$, deduces from these
conditions that $\Lambda$ lies over a curve, so that $\Theta$ is a sum
of curves, and concludes with Schreieder's theorem. Theorem~\ref{thm:tannaka} needs neither of these additional conditions,
but it requires $g\ge 5$.
\item The principle that an exterior power representation forces a
decomposition into a sum of curves also underlies the classification of
wedge powers by Javanpeykar, Kr\"amer, Lehn and Maculan
\cite[Theorem B]{JKLM}, recalled in the introduction; a theta divisor,
of dimension $g-1$, lies outside its range.
\end{itemize}

Theorem~\ref{thm:tannaka} builds directly on these works. Its starting point is
the picture in \cite[Section 4.1]{Kr2}. Rather than working with the
cycle $\Lambda$ itself, we construct substitutes for its sheets and show
directly that $\Theta$ is a sum of $N$ curves when $g\ge 5$. The final
step, from a decomposition of $\Theta$ as a sum of curves to a Jacobian
by Schreieder's theorem, is thus the same as in \cite{Kr2} and
\cite{Po}; what is different is the way in which the curves are
obtained.

\subsection{Tannaka groups of perverse sheaves}\label{ss:tannaka}
We recall the formalism of \cite{KW} in the form we need. The Euler
characteristic of a perverse sheaf on $A$ is nonnegative
\cite[Theorem 1.1.1]{Kr2}. A semisimple perverse sheaf on $A$ is called
\emph{negligible} if its Euler characteristic is zero. The convolution product
$P_1*P_2=Ra_*(P_1\boxtimes P_2)$, where $a\colon A\times A\to A$ is the
addition map, induces a tensor structure on the quotient of the category
of semisimple perverse sheaves by the negligible ones, and this quotient
is a neutral Tannakian category. The unit object is the skyscraper sheaf
$\delta_0$ at the origin, and the dual of $P$ is $P^\vee=(-1)^*\mathbb DP$, where
$\mathbb D$ denotes Verdier duality.

Let $\langle\delta_\Theta\rangle$ be the full tensor subcategory
generated by $\delta_\Theta=\IC_\Theta$. A fibre functor $\omega$
identifies it with the category of finite-dimensional representations of
a reductive group
\[
G=G(\delta_\Theta)\subset\GL(E),\qquad E=\omega(\delta_\Theta).
\]
For a very general unitary character $\chi$ of $\pi_1(A)$, with
associated rank-one local system $L_\chi$, one may take
$\omega(P)=H^0(A,P\otimes L_\chi)$, the other cohomology groups being
zero; see (HM3) in Section~\ref{ss:hm}. We write $R(G)$ for the representation ring of $G$. For a
representation $U$ of $G$ we denote by $P_U$ a semisimple perverse sheaf
without negligible summands corresponding to $U$; it is unique up to
isomorphism. In particular we put
\[
\Pad=P_{\Lie(G)}
\]
for the adjoint representation. Since
$\Lie(G)\subset\End(E)=E\otimes E^\vee$, the perverse sheaf $\Pad$ is a
direct summand of $\delta_\Theta*\delta_\Theta^\vee$ up to negligible
summands.

\subsection{Characteristic cycles and their generic fibres}\label{ss:cc}
A conormal variety (Section~\ref{ss:conormal}) which is not clean is
called \emph{negligible}; this is the terminology of
\cite[Section 1.1 and Definition 1.2.2]{Kr2}. The degree
of a clean conormal variety is the degree of its Gauss map, and the
Euler characteristic of a perverse sheaf is the degree of its
characteristic cycle \cite[Theorem 1.1.1]{Kr2}; in particular a
semisimple perverse sheaf is negligible if and only if all components of
its characteristic cycle are negligible.

The characteristic cycle of a perverse sheaf $P$ on $A$ is a finite sum
\[
\cc(P)=\sum_Zm_Z(P)\,\Lambda_Z,\qquad m_Z(P)\in\Z_{\ge 0},
\]
over closed subvarieties $Z\subset\Supp P$. We write
$\cc(P)^{\mathrm{cl}}$ for the part of $\cc(P)$ consisting of the clean
components, and call it the \emph{clean cycle} of $P$.

For the theta divisor we have
\begin{equation}\label{eq:cctheta}
\cc(\delta_\Theta)=\Lambda_\Theta+\sum_{Z\subset\Sing\Theta}m_Z\Lambda_Z,
\end{equation}
since $\delta_\Theta$ restricts to a shifted constant sheaf on
$\Theta_{\mathrm{reg}}$. The Gauss map $\gamma_\Theta$ is the usual
Gauss map $x\mapsto[T_x\Theta]$ of $\Theta$; it is dominant and
generically finite because $\Theta$ is an irreducible ample divisor (see
\cite[Introduction]{CGS}). Thus $\Lambda_\Theta$ is clean.

A sheet of a clean cycle
$\sum m_Z\Lambda_Z$ is a sheet of one of its components, and its
\emph{multiplicity} is the corresponding coefficient $m_Z$. A sheet of a
perverse sheaf $P$ is a sheet of $\cc(P)^{\mathrm{cl}}$. The sheets of
$\Lambda_\Theta$ are the main sheets of $\Theta$; each has multiplicity
one in $\cc(\delta_\Theta)$ by \eqref{eq:cctheta}. In the Tannakian
sections we consider sheets of several conormal varieties at once and
therefore work in $A(\Kbar)$, passing to a finite Galois extension
$K'\subset\Kbar$ of $K$ and a smooth projective model $X$ of $K'$ when
needed, as in Section~\ref{ss:conormal}.

The group $A(\C)$ of constant points is a subgroup of $A(\Kbar)$. We put
\begin{equation}\label{eq:B}
B=A(\Kbar)/A(\C)
\end{equation}
and write $\bar x\in B$ for the class of $x$. For a finite extension $K'$ of $K$ with smooth projective model $X$, two
elements of $A(K')$ have
the same class if and only if the corresponding morphisms $X\to A$
differ by a translation.

\begin{lemma}\label{lem:Btf}
The group $B$ is torsion-free.
\end{lemma}

\begin{proof}
Let $x\in A(\Kbar)$ and $k\ge 1$ with $kx\in A(\C)$. Viewing $x$ as a
morphism $X\to A$ from a connected variety, the image of $x$ is
contained in the preimage under $[k]$ of a point, which is finite. Hence
$x$ is constant.
\end{proof}

To a clean cycle $\Lambda=\sum_Zm_Z\Lambda_Z$ we attach the element
\begin{equation}\label{eq:epsilon}
\epsilon(\Lambda)=\sum_xm_x[\bar x]\in\Z[B]
\end{equation}
of the group ring of $B$, where $x$ runs over the sheets of $\Lambda$
and $m_x$ is the multiplicity of $x$. Note that distinct sheets may have
the same class in $B$.

We shall use the following results of Kr\"amer on the behaviour of
characteristic cycles under convolution.

\begin{theorem}[Kr\"amer {\cite[Theorem 2.1.1, Proposition 1.3.3 and
Corollary 2.2.2]{Kr2}}]\label{thm:kraemer}
The assignment $U\mapsto\cc(P_U)^{\mathrm{cl}}$ extends to an additive
map from $R(G)$ to the group of clean cycles with the following
properties.
\begin{enumerate}
\item It takes tensor products to convolution products of clean cycles.
Here the convolution product of two clean cycles $\Lambda_1,\Lambda_2$
is defined as follows: over a dense open subset of $V$ over which both
are finite and flat, form the fibre product
$\Lambda_1\times_{V}\Lambda_2$, push it forward under the addition map
$a\times\mathrm{id}$, and take the closure
\cite[Example 1.3.2]{Kr2}.
\item It takes the Adams operation $\Psi^k$ on $R(G)$ to the pushforward
of cycles under $[k]\times\mathrm{id}$, for every integer $k\ne 0$.
\end{enumerate}
\end{theorem}

In \cite{Kr2} these results are stated for regular holonomic
$\mathcal D$-modules; we use them for perverse sheaves through the
Riemann--Hilbert correspondence, which is compatible with convolution
and with characteristic cycles. The case $k=-1$ of (2) says that the
clean cycle of the dual $P^\vee$ is the image of that of $P$ under
inversion.

\begin{remark}[Two formulations of the hypothesis]\label{rem:formulations}
In \cite{Po} the hypothesis is stated in terms of the group $G$ itself:
$G\cong\SL_{2N}/\mu_N$ acting on $\bigwedge^N\C^{2N}$, or
$G\cong\Sp_{2N}/\mu_{\gcd(2,N)}$ acting on $\bigwedge^N_0\C^{2N}$. This
is equivalent to the formulation \eqref{eq:types} through the universal
cover. Indeed, $G$ is the image of $\widetilde G$ in $\GL(E)$, and the
kernel of $\widetilde G\to\GL(E)$ is central. A scalar matrix $\zeta$ in
$\SL_{2N}$, $\zeta^{2N}=1$, acts on $\bigwedge^N\C^{2N}$ by $\zeta^N$,
so the kernel is $\mu_N$; and $-1\in\Sp_{2N}$ acts on
$\bigwedge^N_0\C^{2N}$ by $(-1)^N$, so the kernel is $\mu_{\gcd(2,N)}$.

In \cite[Conjecture 1]{Po} the conjecture is stated as the equality
$\mathcal J^{\mathrm{fake}}_g=\mathcal J_g$ of closed subsets of
$\mathcal A_g$, where $\mathcal J^{\mathrm{fake}}_g$ is the closure of
the locus of fake Jacobians and $\mathcal J_g$ the closure of the
Jacobian locus. The inclusion $\mathcal J_g\subset
\mathcal J^{\mathrm{fake}}_g$ holds by \cite{We}. A decomposable
principally polarized abelian variety is never a fake Jacobian: its
theta divisor is reducible, each component is of the form
$\Theta_1\times A_2$ for a decomposition $A=A_1\times A_2$, and the
intersection complex of such a component has Euler characteristic
$\chi(\IC_{\Theta_1})\cdot\chi(A_2)=0$. Thus the intersection complex of
$\Theta$, which is the direct sum of those of its components, is
negligible. Since $\mathcal J_g$ is closed, Corollary~\ref{cor:all}
therefore gives the equality $\mathcal J^{\mathrm{fake}}_g=\mathcal J_g$.

Finally, it makes no difference whether the hypothesis is imposed on
some translate of $\Theta$ or on some symmetric translate. Indeed, let
$\Theta'$ be a translate for which the Tannaka group and its
representation $E$ are of one of the types above. In both types $E$ is
self-dual. Hence $\delta_{\Theta'}$ is isomorphic to its dual
$\delta_{\Theta'}^\vee=\delta_{-\Theta'}$ in the Tannakian category, and
since both are simple and not negligible, they are isomorphic as
perverse sheaves. Comparing supports gives $\Theta'=-\Theta'$.
\end{remark}

\section{The adjoint perverse sheaf is supported in dimension at most two}\label{sec:hodge}

In this section we prove that $\Pad$ is supported in dimension at most
two (Proposition~\ref{prop:H}). This holds in every dimension $g$. The
essential point is short: the Hodge cocharacter acts on the adjoint
representation with weights in $\{-1,0,1\}$
(Lemma~\ref{lem:width} together with Lemma~\ref{lem:thetahodge}), whereas
a Hodge module supported in dimension $d$ contributes weights spread over
an interval of length at least $d$ (Lemma~\ref{lem:survival}). The
proof of the latter lemma is the technical part of the section and may
be skipped at first reading.

\subsection{A lemma on cocharacters}

\begin{lemma}\label{lem:width}
Let $G\subset\GL(E)$ be a connected semisimple group whose universal
cover $\widetilde G$ and representation $E$ are of one of the two types
\eqref{eq:types}. Let $\lambda\colon \Gm\to\GL(E)$ be a cocharacter such that
\begin{enumerate}
\item $\lambda(t)$ normalizes $G$ for all $t$;
\item the difference between the largest and the smallest weight of
$\lambda$ on $E$ is $N$;
\item for the largest and for the smallest weight of $\lambda$ on $E$,
the weight space is one-dimensional.
\end{enumerate}
Then all weights of $\Gm$ on $\Lie(G)$, acting by conjugation through
$\lambda$, lie in $\{-1,0,1\}$.
\end{lemma}

\begin{proof}
\emph{Reduction to the torus.} Conjugation by $\lambda$ defines a
homomorphism $\Gm\to\Aut(G)$. Since $\Gm$ is connected, its image lies
in the identity component of $\Aut(G)$, which is the adjoint group
$G^{\mathrm{ad}}$ acting by inner automorphisms. Thus there is a
cocharacter $\mu\colon \Gm\to G^{\mathrm{ad}}$ such that
$\lambda(t)h\lambda(t)^{-1}=\mu(t)\cdot h$ for all $h\in G$. Choose a
maximal torus of $G^{\mathrm{ad}}$ containing the image of $\mu$, and
let $T\subset G$ and $\widetilde T\subset\widetilde G$ be the
corresponding maximal tori. Then $\lambda(t)$ commutes with $T$. Choose
$n\ge 1$ such that $n\mu$ lifts to a cocharacter
$\widetilde\mu\colon \Gm\to\widetilde T$, and let $\widetilde\mu$ act on $E$
through $\widetilde G\to G$. The cocharacter
$t\mapsto\lambda(t)^n\widetilde\mu(t)^{-1}$ of $\GL(E)$ centralizes $G$.
Since $E$ is an irreducible representation of $G$, it acts by a scalar
$t^k$. Consequently, on the weight space $E_\chi$ of a character $\chi$
of $\widetilde T$, the cocharacter $\lambda$ acts with the single weight
\begin{equation}\label{eq:lambdaweight}
\langle\chi,\nu\rangle+\tfrac kn,\qquad
\nu=\tfrac1n\widetilde\mu\in X_*(\widetilde T)\otimes\Q,
\end{equation}
while on the root space of a root $\alpha$ it acts with weight
$\langle\alpha,\nu\rangle=\langle\alpha,\mu\rangle$, which is an
integer. After conjugating by an element of the Weyl group we may
assume that $\nu$ lies in the closed Weyl chamber specified below.

\emph{Type $A$.} Let $\widetilde T$ be the diagonal torus of
$\SL_{2N}$ and write $\nu=(b_1,\dots,b_{2N})$ with rational numbers
$b_1\le\dots\le b_{2N}$. The weights of $\bigwedge^N\C^{2N}$ are indexed
by the $N$-element subsets $S\subset\{1,\dots,2N\}$, each with
multiplicity one, and pair with $\nu$ to $b_S=\sum_{i\in S}b_i$. The
smallest value is $b_1+\dots+b_N$. By \eqref{eq:lambdaweight} and
assumption (3) it is attained for only one subset, which forces
$b_N<b_{N+1}$. By assumption (2),
\[
N=\sum_{i=1}^{N}(b_{N+i}-b_i).
\]
Each summand is a value $\langle\alpha,\nu\rangle$ for a root $\alpha$,
hence an integer, and it is positive because
$b_{N+i}\ge b_{N+1}>b_N\ge b_i$. A sum of $N$ positive integers equal to
$N$ has all summands equal to one. From $b_{2N}-b_N=1$ and
$b_{2N}\ge b_{N+1}\ge b_N+1$ we get $b_{N+1}=\dots=b_{2N}=b_N+1$, and
from $b_{N+1}-b_1=1$ and $b_1\le b_N\le b_{N+1}-1$ we get
$b_1=\dots=b_N$. Hence all root values $b_i-b_j$ lie in $\{-1,0,1\}$.

\emph{Type $C$.} Let $\widetilde T$ be the standard maximal torus of
$\Sp_{2N}$, with weights $\pm e_1,\dots,\pm e_N$ on $\C^{2N}$, and write
$\nu=(s_1,\dots,s_N)$ with $s_i=\langle e_i,\nu\rangle\ge 0$. The
weights $\sum_i\varepsilon_ie_i$ with $\varepsilon_i\in\{\pm 1\}$ form
the Weyl group orbit of the highest weight of $\bigwedge^N_0\C^{2N}$;
they occur with multiplicity one. Every weight of $\bigwedge^N\C^{2N}$
is a sum of $N$ distinct elements of $\{\pm e_i\}$, so the largest and
smallest values on $E$ are $\pm\sum_is_i$. If some $s_i$ were zero,
changing the sign $\varepsilon_i$ would give a second weight with the
largest value, contradicting (3). Hence $s_i>0$ for all $i$. The long
roots $2e_i$ give $2s_i\in\Z$, so $s_i\ge 1/2$. By (2) we have
$2\sum_is_i=N$, and therefore $s_i=1/2$ for all $i$. The roots
$\pm 2e_i$ and $\pm e_i\pm e_j$ then take values in $\{-1,0,1\}$.
\end{proof}

\subsection{Hodge modules and the Hodge cocharacter}\label{ss:hm}
We use the refinement of the Tannakian formalism by Hodge modules from
\cite{KLM}, based on the polarizable complex Hodge modules of Sabbah and
Schnell \cite{SS}. The first three items are the results of \cite{KLM}
that we use; the last two are standard properties of Hodge modules.

\begin{itemize}
\item[(HM1)] Polarizable pure complex Hodge modules on $A$ form a
semisimple abelian category. Modulo those whose underlying perverse
sheaf is negligible, they form a neutral Tannakian category under
convolution, and the functor $\DR$ to perverse sheaves is a tensor
functor \cite[Section 2 and Corollary 2.3]{KLM}. Here finite direct
sums of pure Hodge modules of different weights are allowed, since the
convolution of pure objects of weights $w_1$ and $w_2$ has weight
$w_1+w_2$.
\item[(HM2)] Let $\cC$ be the tensor category generated by the Hodge
module $\IC^H_\Theta$ underlying $\delta_\Theta$, and $\cG\subset\GL(E)$
its Tannaka group. Then $G\subset\cG\subset N_{\GL(E)}(G)$; in
particular $G$ is normal in $\cG$ \cite[Proposition 2.4 and Corollary
2.5]{KLM}.
\item[(HM3)] For a very general unitary rank-one local system $L$, every
simple constituent of an object of $\cC$, twisted by $L$, has cohomology
only in degree zero \cite{KW,Schn}, and
\[
\omega(M)=H^0(A,M\otimes L)
\]
is a fibre functor on $\cC$ and on $\langle\delta_\Theta\rangle$
\cite[Section 2.5 and Lemma 2.6]{KLM}. We use these fibre functors
throughout, with $E=\omega(\IC^H_\Theta)$; the type \eqref{eq:types} of
$(G,E)$ does not depend on the choice. The Hodge decomposition of
$\omega(M)$ is compatible with tensor products, hence given by a
homomorphism $\Gm^2\to\cG$ \cite[Proposition 3.1 and Corollary 3.2]{KLM}.
Its first component
\[
\lambda\colon\Gm\longrightarrow\cG\subset\GL(E),
\]
which grades by the first Hodge index $p$, is the \emph{Hodge
cocharacter}. ``General $L$'' means such an $L$, subject to finitely
many further conditions of the same kind.
\item[(HM4)] \emph{Filtrations.} We use right $\mathcal D$-modules with
increasing Hodge filtration \cite[Section 2.3]{KLM}. For a polarizable
complex Hodge module $M$ with filtered module $(\cM,F_\bullet)$, such as
a twist $M\otimes L$, strictness of the direct image to a point
\cite[Theorem 14.3.2(1) and Remark 14.3.4]{SS} gives
\[
\gr^F_pH^k(A,\DR(\cM))\cong H^k(A,\gr^F_p\DR(\cM)).
\]
If $M$ has strict support $Z$ of dimension $d$, it is determined by a
polarizable variation of Hodge structure $\cV$ of some weight $w$ on a
smooth dense open subset $Z^\circ$ \cite[Theorems 14.6.1 and
16.2.1]{SS}; $M$ has weight $w+d$, and outside $Z\smallsetminus Z^\circ$
the module $\cM$ is the direct image of $\omega_{Z^\circ}\otimes\cV$
with $F_p=\omega_{Z^\circ}\otimes F^{-p-d}\cV$ \cite[proof of Lemma
3.6]{KLM}.
\item[(HM5)] \emph{Conjugation.} The conjugate variation
$\overline{\cV}$ defines a polarizable complex Hodge module $\overline M$
with the same strict support and the conjugate perverse sheaf
\cite[Section 16.3.d]{SS}. Since $M\oplus\overline M$ is a real Hodge
module \cite[Corollary 16.3.6]{SS}, complex conjugation identifies the
piece of type $(p,q)$ of $H^k(A,M)$ with the piece of type $(q,p)$ of
$H^k(A,\overline M)$. Moreover $\overline{M\otimes L}=\overline M\otimes
L^{-1}$.
\end{itemize}

\subsection{Survival of the extreme Hodge indices}\label{ss:survival}
For a Hodge module $Q$ as in (HM3) and a general $L$, the \emph{Hodge
width} $\hwd(Q)$ is the difference between the largest and the smallest
first Hodge index occurring in $H^0(A,Q\otimes L)$.
The next lemma computes the Hodge width of a Hodge module in terms of
the dimension of its support and the Hodge indices of its generic
variation; in particular the width is at least the dimension of the
support.

\begin{lemma}[Survival of the extreme indices]\label{lem:survival}
Let $Q$ be a polarizable pure complex Hodge module on $A$ whose
underlying perverse sheaf is simple and has positive Euler
characteristic. Let $d$ be the dimension of its support, and let
$a\le b$ be the smallest and the largest first Hodge index of the
variation of Hodge structure underlying $Q$ on a dense open subset of
its support. Then for a general unitary rank-one local system $L$, the
largest first Hodge index occurring in $H^0(A,Q\otimes L)$ is $b+d$ and
the smallest is $a$. In particular
\[
\hwd(Q)=d+b-a\ge d.
\]
\end{lemma}

The proof occupies the rest of this subsection. Its structure is as
follows. The lowest piece $\cS$ of the Hodge filtration of the
underlying $\mathcal D$-module is a coherent sheaf, and the part of
$H^0(A,Q\otimes L)$ of largest first Hodge index is the space of global
sections of a twist of $\cS$. To see that this space is nonzero for a
general twist, we show that $\cS$ is M-regular, using a codimension
bound of Schnell for the Fourier--Mukai transform, and apply a theorem
of Pareschi and Popa. The smallest index is then obtained by applying
the same argument to the complex conjugate Hodge module.

\begin{proof}
\emph{Conventions.} We use right $\mathcal D$-modules with increasing
Hodge filtration $F_\bullet$, as in (HM4).
On a Hodge structure the
decreasing filtration is $F^p=F_{-p}$, and the \emph{first Hodge index}
of a piece of type $(p,q)$ is $p$. A variation of Hodge structure $\cV$
of weight $w$ on a smooth variety $Z^\circ$ of dimension $d$ defines a Hodge
module of weight $w+d$ whose perverse sheaf is $\cV[d]$. The reader may
check all index conventions below on the following example.

\emph{Example.} Let $Z\subset A$ be smooth of dimension $d$ and let $Q$
be the Hodge module of the constant variation of type $(0,0)$, so that
$a=b=0$. Then $H^0(A,Q\otimes L)=H^d(Z,L)$ has Hodge types $(p,d-p)$
with $0\le p\le d$. The piece of first index $d$ is
$H^0(Z,\omega_Z\otimes L_0)$, where $L_0$ is the holomorphic line
bundle underlying $L$, in accordance with $b+d=d$, and the piece
of first index $0$ is $H^d(Z,L_0)$, in accordance with $a=0$. The right
$\mathcal D$-module is generated by $\omega_Z$, placed in filtration
degree $p_0=-d$.

\emph{The lowest piece of the Hodge filtration.} Let $\cM$ be the
filtered right $\mathcal D_A$-module underlying $Q$, with increasing
good filtration $F_\bullet\cM$. Let $p_0$ be the smallest index with
$F_{p_0}\cM\ne 0$, and put
\[
\cS=F_{p_0}\cM,
\]
a coherent $\cO_A$-module. Let $Z$ be the support of $Q$, let
$Z^\circ\subset Z$ be a smooth dense open subset on which $Q$ is given by a
variation of Hodge structure $\cV$, and let
$i\colon Z^\circ\hookrightarrow A\smallsetminus(Z\smallsetminus Z^\circ)$ be the closed
embedding. By (HM4) the right module of $\cV$ is
$\omega_{Z^\circ}\otimes\cV$ with $F_p=\omega_{Z^\circ}\otimes
F^{-p-d}\cV$, which is nonzero exactly for $p\ge -b-d$. The direct image under the
closed embedding $i$ of a filtered right module $\mathcal N$ has
$F_p(i_+\mathcal N)=\sum_{k\ge 0}i_*F_{p-k}\mathcal N\cdot
F_k\mathcal D$, which starts in the same degree as the filtration of
$\mathcal N$. Since $\cM$ restricts to $i_+(\omega_{Z^\circ}\otimes\cV)$, we conclude $p_0\le -b-d$. In fact
\begin{equation}\label{eq:p0}
p_0=-b-d.
\end{equation}
Indeed, if $p_0<-b-d$, then $\cS$ vanishes on the complement of
$Z\smallsetminus Z^\circ$, so it is supported in $Z\smallsetminus Z^\circ$. Then
$\cS\cdot\mathcal D_A$ is a nonzero $\mathcal D_A$-submodule of $\cM$
supported in $Z\smallsetminus Z^\circ$. But $\cM$ is a simple
$\mathcal D_A$-module, because its perverse sheaf is simple, and its
support is $Z$; a contradiction.

\emph{Comparison with coherent cohomology.} The de Rham complex of
$\cM$ is
\[
\DR(\cM)=\bigl[\cM\otimes\Lw^gT_A\to\dots\to\cM\otimes T_A\to\cM\bigr]
\]
in degrees $-g,\dots,0$, filtered by
$F_p\DR(\cM)=[F_{p-g}\cM\otimes\bigwedge^gT_A\to\dots\to F_p\cM]$. For
$p=p_0$ only the term in degree zero survives, so
\[
\gr^F_{p_0}\DR(\cM)=\cS[0].
\]
Let $L$ be a unitary rank-one local system with underlying holomorphic
line bundle $L_0\in\Pic^0(A)$. Then $Q\otimes L$ is a polarizable
complex Hodge module whose filtered module is $\cM\otimes L_0$ with
filtration $F_\bullet\cM\otimes L_0$. By (HM4), strictness for the
direct image to a point gives
\begin{equation}\label{eq:filtered}
\gr^F_{p_0}H^i(A,Q\otimes L)\cong H^i(A,\cS\otimes L_0)\qquad(i\in\Z).
\end{equation}
The increasing index $p_0$ corresponds to the first Hodge index $-p_0$,
and no first Hodge index larger than $-p_0$ occurs because
$F_p\cM=0$ for $p<p_0$. Thus, by \eqref{eq:p0}, the largest first Hodge
index of $H^0(A,Q\otimes L)$ equals $b+d$ once we show
\begin{equation}\label{eq:nonvan}
H^0(A,\cS\otimes L_0)\ne 0\quad\text{for general }L_0\in\Pic^0(A).
\end{equation}

\emph{Nonvanishing.} We show that $\cS$ is M-regular in the sense of
Pareschi and Popa, that is,
\begin{equation}\label{eq:mreg}
\codim_{\Pic^0(A)}\{L_0:H^i(A,\cS\otimes L_0)\ne 0\}>i
\qquad\text{for all }i>0.
\end{equation}
In the formalism of \cite{PPS} the M-regularity of all graded pieces
$\gr^F_k$ is \cite[Lemma 15.1]{PPS}. For the lowest piece the argument
is short, and we give it in the present setting, so that no comparison
between different formalisms of complex Hodge modules is needed.

\emph{(a) From coherent to topological cohomology.} Let $P$ be the
perverse sheaf underlying $Q$. By \eqref{eq:filtered}, if
$H^i(A,\cS\otimes L_0)\ne 0$ for the line bundle $L_0$ underlying a
unitary local system $L$, then $H^i(A,P\otimes L)\ne 0$.

\emph{(b) Schnell's bound.} Regard $\cM$ as a simple regular holonomic
$\mathcal D_A$-module; it is simple because $P$ is. The results of
\cite{Schn} are stated for left $\mathcal D$-modules. We apply them to
the left module $\cM\otimes\omega_A^{-1}$ corresponding to $\cM$; this
correspondence preserves simplicity and the de Rham complex, and the
filtration plays no role in this step. Let $A^\natural$ be
the moduli space of line bundles with integrable connection on $A$, of
dimension $2g$, and let $\mathrm{FM}_A(\cM)$ be the Fourier--Mukai
transform of \cite{Schn}, a bounded complex of coherent sheaves on
$A^\natural$. We use the following facts.
\begin{itemize}
\item[(i)] The derived fibre of $\mathrm{FM}_A(\cM)$ at a point
$(\mathcal L,\nabla)$ is the de Rham cohomology of
$\cM\otimes(\mathcal L,\nabla)$, that is, the cohomology of the twist of
$P$ by the corresponding rank-one local system
\cite[proof of Proposition 16.2]{Schn}.
\item[(ii)] The complex $\mathrm{FM}_A(\cM)$ is concentrated in
nonnegative degrees. Its cohomology sheaves $\mathcal H^k$ have
supports which are finite unions of linear subvarieties of
$A^\natural$. These supports have codimension at least $2k$. For these
facts see Theorem 3.2, Corollary 4.3 and Theorem 19.1 of \cite{Schn}.
\item[(iii)] If moreover $\mathcal H^0\ne 0$, then
$\codim\Supp\mathcal H^k\ge 2k+2$ for all $k>0$
\cite[Corollary 21.5]{Schn}.
\end{itemize}
To apply (iii) we check that $\mathcal H^0\ne 0$. Otherwise $\mathrm{FM}_A(\cM)$ would be
supported in codimension at least two by (ii), so by (i) all cohomology
groups of the twist of $P$ by a general rank-one local system would
vanish; since the Euler characteristic does not change under such
twists, this contradicts $\chi(P)>0$.

By the base change spectral
sequence, the $i$-th cohomology of the derived fibre of a complex at a
point can be nonzero only if the point lies in the support of
$\mathcal H^k$ for some $k\ge i$. Hence, by (i) and (iii), for $i>0$ the
set of rank-one local systems $L'$ with $H^i(A,P\otimes L')\ne 0$ is
contained in a finite union of linear subvarieties of codimension at
least $2i+2$. (Whether one twists by a local system or by its inverse
is immaterial here, since inversion preserves linear subvarieties and
their codimensions.)

\emph{(c) Unitary local systems.} Identify $A^\natural$ with the group
$\mathrm{Char}(A)$ of characters of $\pi_1(A)$ \cite[(2.5)]{Schn}. A
linear subvariety is a translate of the image of
$f^*:\mathrm{Char}(A')\to\mathrm{Char}(A)$ for a surjective homomorphism
$f\colon A\to A'$ of abelian varieties with connected fibres
\cite[Definition 2.3]{Schn}; its codimension is $2(g-\dim A')$. The
unitary characters form a subgroup which maps isomorphically onto
$\Pic^0(A)$, because every line bundle in $\Pic^0(A)$ carries a unique
unitary flat connection. Since $\pi_1(A)\to\pi_1(A')$ is surjective, a
character $f^*\rho$ is unitary if and only if $\rho$ is. Therefore, if
a translate of $f^*\mathrm{Char}(A')$ contains a unitary character $u$,
its unitary points form the coset of $u$ by the unitary characters of
$A'$, which corresponds to a translate of $f^*\Pic^0(A')$ in $\Pic^0(A)$.
This has codimension $g-\dim A'$, half the codimension of the linear
subvariety. Together with (b), the unitary local systems $L$ with
$H^i(A,P\otimes L)\ne 0$ correspond to a subset of $\Pic^0(A)$
contained in a finite union of translated abelian subvarieties of
codimension at least $i+1$. By (a) this proves \eqref{eq:mreg}.

\emph{(d) Global sections.} An M-regular
sheaf is continuously globally generated \cite[Corollary 5.3]{PP}: for
every nonempty open subset $\mathcal U\subset\Pic^0(A)$ the sum of the
evaluation maps
\[
\bigoplus_{\alpha\in\mathcal U}H^0(A,\cS\otimes\alpha)\otimes\alpha^{-1}
\longrightarrow\cS
\]
is surjective. Since $\cS\ne 0$, the set of $\alpha$ with
$H^0(A,\cS\otimes\alpha)\ne 0$ meets every nonempty open subset. This
set is closed by semicontinuity, so it is all of $\Pic^0(A)$. This
proves \eqref{eq:nonvan}, and the first assertion.

\emph{The other endpoint.} Let $w$ be the weight of $\cV$, so that the
Hodge types of $\cV$ are $(p,w-p)$ with $a\le p\le b$, and
$H^0(A,Q\otimes L)$ is pure of weight $w+d$. Apply what has been proved
to the conjugate Hodge module $\overline Q$ of (HM5) and to $L^{-1}$.
The perverse sheaf of $\overline Q$ is the complex conjugate of that of
$Q$, hence again simple, with the same Euler characteristic and the
same support, and $L^{-1}$ is general if $L$ is. The variation of
$\overline Q$ is $\overline{\cV}$, with Hodge types $(w-p,p)$,
$a\le p\le b$; its largest first Hodge index is $w-a$. Hence the largest
first Hodge index in $H^0(A,\overline Q\otimes L^{-1})$ is $w-a+d$. By
(HM5), applied to $Q\otimes L$,
\begin{equation}\label{eq:conj}
H^0(A,Q\otimes L)^{p,q}\cong
\overline{H^0(A,\overline Q\otimes L^{-1})^{q,p}} .
\end{equation}
Therefore the largest second Hodge index in $H^0(A,Q\otimes L)$ is
$w-a+d$. As $p+q=w+d$ there, the smallest first Hodge index in
$H^0(A,Q\otimes L)$ is $a$.
\end{proof}

\subsection{The Hodge structure of the theta divisor}

\begin{lemma}\label{lem:thetahodge}
For a general unitary rank-one local system $L$, the first Hodge
indices occurring in $E=H^0(A,\IC^H_\Theta\otimes L)$ lie in the
interval $[0,N]$, and the components of index $0$ and of index $N$ are
one-dimensional.
\end{lemma}

\begin{proof}
We normalize $\IC^H_\Theta$ so that its variation of Hodge structure on
$\Theta_{\mathrm{reg}}$ is the constant variation of type $(0,0)$. Then
$a=b=0$, $w=0$ and $d=N$ in the notation of Lemma~\ref{lem:survival},
which applies since $\delta_\Theta$ is simple with positive Euler
characteristic. By that lemma the largest first Hodge index of $E$ is
$N$ and the smallest is $0$. It remains to compute the dimensions of the
two extreme pieces. Let $L_0$ be the holomorphic line bundle underlying
$L$; it is nontrivial for general $L$.

\emph{The piece of index $N$.} Let $(\cM,F_\bullet)$ be the filtered
right $\mathcal D_A$-module of $\IC^H_\Theta$ and $\cS=F_{-N}\cM$ its
lowest piece; see \eqref{eq:p0}. By \eqref{eq:filtered} the piece of $E$
of first index $N$ is $H^0(A,\cS\otimes L_0)$, and it is nonzero by
\eqref{eq:nonvan}. To bound its dimension we show that $\cS$ is a
subsheaf of the line bundle $\omega_\Theta$.

By (HM4), on the complement of $\Sing\Theta$ the module $\cM$ is the
direct image of $\omega_{\Theta_{\mathrm{reg}}}$ and
$\cS=\omega_{\Theta_{\mathrm{reg}}}$. The subsheaf of $\cM$ consisting
of the local sections supported in $\Sing\Theta$ is a
$\mathcal D_A$-submodule of $\cM$, defined globally. It is zero, since
$\cM$ is simple and its support is $\Theta$, not contained in
$\Sing\Theta$. Thus $\cM$ has no nonzero local sections supported in
$\Sing\Theta$. Let $s$ be a local section of $\cS$ and $h$ a local
equation of $\Theta$. On $\Theta_{\mathrm{reg}}$ the section $s\cdot h$
vanishes, because there $s$ is a section of
$\omega_{\Theta_{\mathrm{reg}}}$; so $s\cdot h$ is supported in
$\Sing\Theta$, hence zero. Therefore $\cS$ is an $\cO_\Theta$-module,
and it has no nonzero sections supported in $\Sing\Theta$. Hence, with
$j\colon \Theta_{\mathrm{reg}}\hookrightarrow\Theta$ the inclusion,
\[
\cS\hookrightarrow j_*j^*\cS=j_*\omega_{\Theta_{\mathrm{reg}}}=\omega_\Theta .
\]
The last equality holds because $\Theta$ is normal \cite{EL} and
$\omega_\Theta=\cO_\Theta(\Theta)$ is a line bundle, by adjunction.

Consequently the piece of index $N$ has dimension at most
$h^0(\Theta,\omega_\Theta\otimes L_0)$. From the exact sequence
\[
0\to L_0\to L_0(\Theta)\to\omega_\Theta\otimes L_0\to 0
\]
and the vanishing of all cohomology groups of the nontrivial $L_0$ we
get
\[
h^0(\Theta,\omega_\Theta\otimes L_0)=h^0(A,L_0(\Theta))=1,
\]
because the polarization is principal. Thus the piece of index $N$ is
one-dimensional.

\emph{The piece of index $0$.} The constant variation is its own
conjugate, so $\overline{\IC^H_\Theta}=\IC^H_\Theta$ in the notation of
(HM5). By \eqref{eq:conj} the piece of $E$ of type $(0,N)$ is conjugate
to the piece of type $(N,0)$ of $H^0(A,\IC^H_\Theta\otimes L^{-1})$,
which is one-dimensional by what we have shown, applied to $L^{-1}$.
\end{proof}

\subsection{The bound on the support}

\begin{proposition}[Adjoint support]\label{prop:H}
Suppose that $G=G(\delta_\Theta)$ is connected and semisimple of one of
the two types \eqref{eq:types}. Then
\begin{equation}\label{eq:H}
\dim\Supp\Pad\le 2.
\end{equation}
\end{proposition}

\begin{proof}
\emph{A Hodge module for the adjoint representation.} We use the notation of (HM1)--(HM3). The order of the constructions is the
following: the adjoint representation is first realized as an object of
the Tannakian category of Hodge modules, then represented by a simple
Hodge module $Q$, and only then is the perverse sheaf underlying $Q$
identified with $\Pad$. Since $G$ is a normal
subgroup of $\cG$, the subspace
\[
\Lie(G)\subset\End(E)=E\otimes E^\vee
\]
is stable under conjugation by $\cG$. It is therefore a
subrepresentation of the representation $E\otimes E^\vee$ of $\cG$, and
by Tannaka duality it corresponds to an object of $\cC$. This object is
simple, because its restriction to $G$ is the adjoint representation,
which is irreducible since $\Lie(G)$ is a simple Lie algebra. Let $Q$ be
the simple polarizable Hodge module, without negligible summands,
representing this object; it is unique up to isomorphism since the
category of polarizable pure Hodge modules is semisimple.

The underlying perverse sheaf of $Q$ is simple and isomorphic to
$\Pad$. Indeed, the regular holonomic $\mathcal D_A$-module underlying
a polarizable Hodge module on the projective variety $A$ is semisimple,
and by \cite[Proposition 16.3.1]{SS} each of its isotypic parts
underlies a Hodge submodule; see also the proof of
\cite[Proposition 2.4]{KLM}. Thus for every simple perverse constituent
of $Q$ the corresponding isotypic part of the underlying perverse sheaf
underlies a Hodge submodule of $Q$. As $Q$ is simple, there is only one
such isotypic part. By (HM1) and (HM2) its image in the perverse
Tannakian category is the restriction of the representation $\Lie(G)$ to
$G$, which is the irreducible adjoint representation; hence this
isotypic part is not negligible and has multiplicity one. Consequently
the underlying perverse sheaf of $Q$ is $\Pad$, so that
\[
\Supp\Pad=\Supp Q\qquad\text{and}\qquad\chi(\Pad)=\dim\Lie(G)>0.
\]

\emph{The Hodge width of $Q$.} Choose the unitary local system $L$
general for $\IC^H_\Theta$, for $Q$ and for their duals, so that (HM3)
and Lemmas~\ref{lem:survival} and \ref{lem:thetahodge} apply. Let
$\lambda$ be the Hodge cocharacter. It takes values in $\cG$, which
normalizes $G$. By Lemma~\ref{lem:thetahodge} its weights on $E$ lie in
an interval of length $N$, with one-dimensional extreme weight spaces.
Lemma~\ref{lem:width} shows that the weights of $\lambda$ on $\Lie(G)$
under conjugation lie in $\{-1,0,1\}$.

Because $Q$ was defined as a subobject of
$\IC^H_\Theta*(\IC^H_\Theta)^\vee$ inside $\cC$, and the Hodge grading
is compatible with tensor products and subobjects, the grading of
$\omega(Q)=\Lie(G)$ by the first Hodge index is the restriction of the
conjugation grading on $\End(E)$. Hence
\[
\hwd(Q)\le 2.
\]

\emph{Conclusion.} By Lemma~\ref{lem:survival},
$\dim\Supp\Pad=\dim\Supp Q\le\hwd(Q)\le 2$.
\end{proof}

\section{Labelling the sheets by weights}\label{sec:labels}

In this section we assume that $G=G(\delta_\Theta)$ is connected
semisimple of one of the types \eqref{eq:types}, and we relate the
sheets of $\delta_\Theta$ and of $\Pad$ to the weights of $E$ and to the
roots. The outcome is Proposition~\ref{prop:M}, which is all that is
used later; its proof is formal, given Kr\"amer's homomorphism
(Theorem~\ref{thm:kraemer}) and the torsion-freeness of the group $B$.

\subsection{The generic fibre homomorphism}
Recall the group $B=A(\Kbar)/A(\C)$ from \eqref{eq:B} and the map
$\epsilon$ from \eqref{eq:epsilon}. The group ring $\Z[B]$ carries its
standard $\lambda$-ring structure, in which the elements $[\beta]$,
$\beta\in B$, are of rank one; its Adams operations are
$\Psi^k[\beta]=[k\beta]$. Define
\[
\phi\colon R(G)\longrightarrow\Z[B],\qquad
\phi(U)=\epsilon\bigl(\cc(P_U)^{\mathrm{cl}}\bigr).
\]

\begin{lemma}\label{lem:phi}
The map $\phi$ is a homomorphism of $\lambda$-rings. It is invariant
under the action of $\Gal(\Kbar/K)$ on $B$. For every representation $U$
the element $\phi(U)$ has nonnegative coefficients.
\end{lemma}

\begin{proof}
Additivity holds by Theorem~\ref{thm:kraemer}. For the product, let
$\Lambda_1,\Lambda_2$ be clean cycles. Over a dense open subset of
$\PP(V)$ their components are finite \'etale, and the generic fibre of
the fibre product $\Lambda_1\times_{\PP(V)}\Lambda_2$ consists of the
pairs $(x_1,x_2)$ of sheets, with multiplicity $m_{x_1}m_{x_2}$. Its
image under addition has generic fibre
$\sum m_{x_1}m_{x_2}[\bar x_1+\bar x_2]$, and components of the image
which are not clean have empty generic fibre. Hence $\epsilon$ takes
the convolution of clean cycles to the product in $\Z[B]$, and $\phi$
is multiplicative by Theorem~\ref{thm:kraemer}(1). In the same way the
pushforward under $[k]\times\mathrm{id}$ has generic fibre
$\sum_xm_x[k\bar x]$, so $\phi\circ\Psi^k=\Psi^k\circ\phi$ by Theorem~\ref{thm:kraemer}(2).

The ring $\Z[B]$ is torsion-free as an abelian group. In a torsion-free
$\lambda$-ring the operations $\lambda^k$ are determined by the Adams
operations through Newton's identities. Hence a ring homomorphism
between $\lambda$-rings with torsion-free target which commutes with all
$\Psi^k$ commutes with all $\lambda^k$.

The Galois group permutes the $\Kbar$-points of the generic fibre of a
cycle defined over $K$, preserving multiplicities, which gives the
invariance. The coefficients are nonnegative because the characteristic
cycle of a perverse sheaf is effective.
\end{proof}

\subsection{A torus point}
Let $\Gamma\subset B$ be the subgroup generated by the classes of the
sheets of $\delta_\Theta$. It is finitely generated, torsion-free by
Lemma~\ref{lem:Btf}, hence free abelian of finite rank, and it is
stable under $\Gal(\Kbar/K)$.

\begin{lemma}\label{lem:Gamma}
The image of $\phi$ is contained in $\Z[\Gamma]$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:phi}, $\phi(E)\in\Z[\Gamma]$ and
$\phi(E^\vee)=\Psi^{k}\phi(E)\in\Z[\Gamma]$ with $k=-1$, so
$\phi(E^{\otimes a}\otimes(E^\vee)^{\otimes b})\in\Z[\Gamma]$ for all
$a,b$. Every irreducible representation $U$ of $G$ is a direct summand
of such a tensor product, because $E$ is faithful. Since the values of
$\phi$ on the summands have nonnegative coefficients and add up to an
element of $\Z[\Gamma]$, each of them lies in $\Z[\Gamma]$.
\end{proof}

The group algebra $\C[\Gamma]$ is a Laurent polynomial ring, in
particular an integral domain. Let
\[
F=\overline{\Frac(\C[\Gamma])}
\]
be an algebraic closure of its fraction field. The elements
$[\beta]\in F^\times$, $\beta\in\Gamma$, will be called
\emph{monomials}. The map $\beta\mapsto[\beta]$ is an injective group
homomorphism $\Gamma\to F^\times$.

Let $T_G\subset G$ be a maximal torus with Weyl group $W_G$, and let
$\widetilde T\subset\widetilde G$ be its preimage. Restriction of
characters is an isomorphism $\C\otimes_\Z R(G)\cong\C[T_G]^{W_G}$. By
Lemmas~\ref{lem:phi} and \ref{lem:Gamma}, $\phi$ induces a $\C$-algebra
homomorphism $\C[T_G]^{W_G}\to F$, that is, an $F$-valued point of
$T_G/W_G$. Since $F$ is algebraically closed and the maps
$\widetilde T\to T_G\to T_G/W_G$ are finite and surjective, this point
lifts to a point
\[
z\in\widetilde T(F).
\]
By construction, for every representation $U$ of $G$ with weights $\mu$
(regarded as characters of $\widetilde T$ and counted with
multiplicity),
\begin{equation}\label{eq:phiz}
\phi(U)=\sum_\mu\mu(z)\quad\text{in }F.
\end{equation}

\begin{lemma}\label{lem:eigen}
For every representation $U$ of $G$, the multiset $\{\mu(z)\}$, where
$\mu$ runs over the weights of $U$ with multiplicity, coincides with
the multiset of monomials $\{[\bar x]\}$, where $x$ runs over the
sheets of $P_U$ with multiplicity.
\end{lemma}

\begin{proof}
Write $\phi(U)=\sum_xm_x[\bar x]$. Applying \eqref{eq:phiz} to the
exterior powers of $U$ and using that $\phi$ commutes with the
$\lambda$-operations, we get in $F[t]$
\[
\prod_\mu(1+t\mu(z))=\sum_{k\ge 0}t^k\phi(\Lw^kU)
=\sum_{k\ge 0}t^k\lambda^k\bigl(\phi(U)\bigr)
=\prod_x(1+t[\bar x])^{m_x}.
\]
The last equality holds because the elements $[\bar x]$ have rank one in
the $\lambda$-ring $\Z[B]$ and the $m_x$ are nonnegative. The claim
follows from unique factorization in $F[t]$.
\end{proof}

\subsection{The labelling}

\begin{proposition}[Simultaneous labels]\label{prop:M}
There are a finite Galois extension $K'/K$ inside $\Kbar$ with group
$\Pi$, a smooth projective variety $X$ with function field $K'$, and an
integer $l>0$ with the following properties. All sheets of
$\delta_\Theta$ and of $\Pad$ are defined over $K'$, and:

\smallskip
\noindent\emph{Type $A$ ($l=2N$).} There are morphisms
$y_1,\dots,y_{2N}\colon X\to A$ such that
\begin{enumerate}
\item[(A1)] $\sum_{i=1}^{2N}y_i$ is constant;
\item[(A2)] the sheets of $\delta_\Theta$, counted with multiplicity,
correspond bijectively to the $N$-element subsets
$S\subset\{1,\dots,2N\}$ in such a way that the sheet $x_S$
corresponding to $S$ satisfies
\[
[l]\circ x_S=\sum_{i\in S}y_i+\text{constant};
\]
\item[(A3)] for all $i\ne j$ there is a sheet $r_{ij}$ of $\Pad$ with
$y_i-y_j=[l]\circ r_{ij}+\text{constant}$;
\item[(A4)] for every $\sigma\in\Pi$ there is a permutation $\pi_\sigma$
of $\{1,\dots,2N\}$ such that
$y_i\circ\sigma=y_{\pi_\sigma(i)}+\text{constant}$ for all $i$.
\end{enumerate}

\smallskip
\noindent\emph{Type $C$ ($l=2$).} There are morphisms
$y_1,\dots,y_N\colon X\to A$ such that
\begin{enumerate}
\item[(C1)] every sheet $x$ of $\delta_\Theta$ satisfies
\[
[l]\circ x=\sum_{i\in I}\varepsilon_iy_i+\text{constant}
\]
for some subset $I\subset\{1,\dots,N\}$ and signs
$\varepsilon_i\in\{\pm 1\}$;
\item[(C2)] each $y_i$ is, up to a constant, a sheet of $\Pad$, and for
all $i\ne j$ and all signs there is a sheet $r$ of $\Pad$ with
$y_i\pm y_j=[l]\circ r+\text{constant}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Type $A$.} Let $z=(z_1,\dots,z_{2N})$, $z_i\in F^\times$, with
$\prod_iz_i=1$. The weights of $E=\bigwedge^N\C^{2N}$ are the characters
$z\mapsto z_S=\prod_{i\in S}z_i$, one for each $N$-element subset $S$.
The nonzero weights of the adjoint representation are
$z\mapsto z_i/z_j$ for $i\ne j$. By Lemma~\ref{lem:eigen} applied to $E$
and to $\Lie(G)$, there are a bijection $S\mapsto x_S$ from the
$N$-element subsets to the sheets of $\delta_\Theta$ (counted with
multiplicity) and sheets $r_{ij}$ of $\Pad$ such that
\begin{equation}\label{eq:zS}
z_S=[\bar x_S],\qquad z_i/z_j=[\bar r_{ij}]\quad(i\ne j).
\end{equation}
In particular all $\bar r_{ij}$ lie in $\Gamma$. Since $\prod_jz_j=1$,
\[
z_i^{2N}=\prod_{j\ne i}\frac{z_i}{z_j}=[b_i],\qquad
b_i=\sum_{j\ne i}\bar r_{ij}\in\Gamma.
\]
With $l=2N$ we obtain from \eqref{eq:zS}, using that
$\beta\mapsto[\beta]$ is injective,
\begin{equation}\label{eq:classes}
l\,\bar x_S=\sum_{i\in S}b_i,\qquad b_i-b_j=l\,\bar r_{ij},\qquad
\sum_ib_i=0.
\end{equation}

Next we determine the Galois action. The function
$z\mapsto\sum_iz_i^{\,l}$ on $\widetilde T$ is invariant under the Weyl
group and under translation by the kernel of $\widetilde T\to T_G$,
which is contained in the centre $\mu_{2N}$ of $\SL_{2N}$. It is
therefore the character of a virtual representation $\psi\in R(G)$:
the image under the Adams operation $\Psi^l$ of the class of $\C^{2N}$
in the representation ring of $\widetilde G$ descends to $G$. By \eqref{eq:phiz}, extended additively
to virtual representations,
\[
\phi(\psi)=\sum_iz_i^{\,l}=\sum_i[b_i]\in\Z[\Gamma].
\]
By Lemma~\ref{lem:phi} this element is invariant under
$\Gal(\Kbar/K)$. Hence for every $\sigma\in\Gal(\Kbar/K)$ there is a
permutation $w$ of $\{1,\dots,2N\}$ with
\begin{equation}\label{eq:galois}
\sigma(b_i)=b_{w(i)}\qquad(1\le i\le 2N).
\end{equation}

Finally choose representatives $y_i\in A(\Kbar)$ of the classes $b_i$,
and let $K'$ be a finite Galois extension of $K$ over which the $y_i$ and
all sheets of $\delta_\Theta$ and $\Pad$ are defined. On a smooth
projective model $X$ of $K'$ the $y_i$ are morphisms, and equalities in
$B$ are equalities of morphisms up to translation. Now (A1)--(A3) are
\eqref{eq:classes} and (A4) is \eqref{eq:galois}.

\emph{Type $C$.} Let $z=(z_1,\dots,z_N)$ be the coordinates of the
standard torus of $\Sp_{2N}$, so that the weights of $\C^{2N}$ are
$z_i^{\pm 1}$. The roots are $z_i^{\pm 2}$ and
$z_i^{\pm 1}z_j^{\pm 1}$ for $i\ne j$. Every weight of
$E\subset\bigwedge^N\C^{2N}$ is a product of $N$ distinct elements of
$\{z_i^{\pm 1}\}$; after cancelling pairs $z_iz_i^{-1}$ it has the form
$\prod_{i\in I}z_i^{\varepsilon_i}$. By Lemma~\ref{lem:eigen} for
$\Lie(G)$ there are sheets of $\Pad$ with classes $b_i$ and $\bar r$
such that $z_i^2=[b_i]$ and $z_i^{\pm 1}z_j^{\pm 1}=[\bar r]$, and by
Lemma~\ref{lem:eigen} for $E$ every sheet $x$ of $\delta_\Theta$
satisfies $[\bar x]=\prod_{i\in I}z_i^{\varepsilon_i}$ for suitable $I$
and $\varepsilon$. Squaring gives
\[
2\bar x=\sum_{i\in I}\varepsilon_ib_i,\qquad b_i\pm b_j=2\bar r.
\]
Choosing representatives $y_i$ of the $b_i$ and $K'$, $X$ as before
gives (C1) and (C2) with $l=2$.
\end{proof}

\begin{remark}\label{rem:kraemer}
Proposition~\ref{prop:M} is a variant of results of Kr\"amer. In
\cite[Theorem 2.2.3]{Kr2} the characters of a maximal torus of $G$ are
related to the points in a very general fibre of the characteristic
cycle, and \cite[Theorem 2.3.1]{Kr2} produces, for representations of an
isogenous cover of $G$, cycles that are effective up to isogeny; for
fake Jacobians this gives the cycle $\Lambda$ of
\cite[Theorem 4.1.2]{Kr2} recalled in Section~\ref{ss:known}. The morphisms $y_i$ are analogous to the sheets of
$\Lambda$, but we do not identify them with these sheets, and nothing
below depends on $\Lambda$. We have given a direct argument because we
need the
statement simultaneously for $\delta_\Theta$ and $\Pad$, modulo
constants rather than modulo torsion, and together with (A4). In (A4) the
permutation $\pi_\sigma$ need not depend multiplicatively on $\sigma$.
\end{remark}

\section{A rigidity lemma for symmetric matrices}\label{sec:rigid}

Let $H$ be a finite-dimensional complex vector space. Recall that we
regard elements of $\Sym^2H$ as symmetric maps $H^*\to H$. For
$e,v\in H$ we write
\[
e^2=e\otimes e,\qquad e\odot v=e\otimes v+v\otimes e .
\]
The image of a symmetric map $M$ is a subspace $\Sigma\subset H$ of dimension
$\rank M$, and $M\in\Sym^2\Sigma$.

\begin{lemma}[Rigidity]\label{lem:rigid}
Let $\dim H\ge 4$ and let $\mathcal F\subset\Sym^2H$ be a finite set. Suppose
that
\begin{enumerate}
\item $\rank(M-M')\le 2$ for all $M,M'\in\mathcal F$, and
\item the linear span of the differences $M-M'$, $M,M'\in\mathcal F$, contains
an invertible map.
\end{enumerate}
Then there is a unique $R\in\Sym^2H$ such that $\rank(M-R)\le 1$ for all
$M\in\mathcal F$.
\end{lemma}

\begin{proof}
\emph{Existence.} Fix $M_0\in\mathcal F$ and put $\widehat M=M-M_0$ for $M\in\mathcal F$. The
maps $\widehat M$ have rank at most two, their pairwise differences have rank
at most two, and their span is the span in (2). Since this span contains
an invertible map,
\begin{equation}\label{eq:spanning}
\sum_{M\in\mathcal F}\im \widehat M=H.
\end{equation}
If all $\widehat M$ have rank at most one we may take $R=M_0$. Assume that
some $\widehat M$ has rank two, and call the images of the rank-two maps among
the $\widehat M$ the \emph{planes}.

\emph{Step 1.} Any two planes meet in at least a line, and the image of
every $\widehat M$ of rank one is contained in every plane. Indeed, let
$\widehat M,\widehat M'$ be two of the maps with images $\Sigma,\Sigma'$ such
that $\Sigma\cap \Sigma'=0$. Then $\widehat M-\widehat M'\in\Sym^2(\Sigma\oplus \Sigma')$
is block diagonal with respect to the decomposition $\Sigma\oplus \Sigma'$, with
blocks $\widehat M$ and $-\widehat M'$, so its rank is
$\rank\widehat M+\rank\widehat M'$. This is at most two only if both ranks are one.

\emph{Step 2.} There are at least two distinct planes. Otherwise, by
Step 1, all images $\im \widehat M$ lie in a single plane, contradicting
\eqref{eq:spanning} since $\dim H\ge 4$.

\emph{Step 3.} All planes contain a common line $\C e$, and every
rank-one image equals $\C e$. Choose distinct planes $\Sigma_1,\Sigma_2$. By Step
1 they meet in a line $\C e$, and $H_3=\Sigma_1+\Sigma_2$ has dimension three.
Suppose some plane $\Sigma_3$ does not contain $e$. Then $\Sigma_3\cap \Sigma_1$ and
$\Sigma_3\cap \Sigma_2$ are distinct lines (a common line would lie in
$\Sigma_1\cap \Sigma_2=\C e$), so $\Sigma_3\subset H_3$. Let $\Sigma$ be any plane not
contained in $H_3$. Then $\Sigma\cap H_3$ is a line containing the lines
$\Sigma\cap \Sigma_1$ and $\Sigma\cap \Sigma_2$, so $\Sigma\cap H_3=\C e$. But $\Sigma\cap \Sigma_3$ is a
line in $\Sigma\cap H_3$ and $e\notin \Sigma_3$, a contradiction. Hence all planes
lie in $H_3$. By Step 1 all rank-one images lie in $H_3$ as well,
contradicting \eqref{eq:spanning}. Therefore every plane contains $e$.
By Step 1 every rank-one image lies in $\Sigma_1\cap \Sigma_2=\C e$.

\emph{Step 4.} By Step 3 every $\widehat M$ of rank at most one is a multiple
of $e^2$, and every $\widehat M$ of rank two can be written, after choosing
$v_M$ with $\im \widehat M=\langle e,v_M\rangle$, as
\begin{equation}\label{eq:abc}
\widehat M=a_Me^2+b_M\,e\odot v_M+c_Mv_M^2,\qquad a_Mc_M-b_M^2\ne 0.
\end{equation}
If $c_M\ne 0$, there is exactly one scalar $t$ such that
$\rank(\widehat M-te^2)\le 1$, namely
\[
t_M=a_M-b_M^2/c_M ,
\]
because the determinant of $\widehat M-te^2$ on the plane is
$(a_M-t)c_M-b_M^2$. In particular $t_M$ does not depend on the choice
of $v_M$.

Let $M,M'$ give rank-two maps with distinct planes. Then
$e,v_M,v_{M'}$ are linearly independent, and
$\widehat M-\widehat M'\in\Sym^2\langle e,v_M,v_{M'}\rangle$ has rank at most two.
Its determinant in this basis is
\[
\det\begin{pmatrix}a_M-a_{M'}&b_M&-b_{M'}\\ b_M&c_M&0\\ -b_{M'}&0&-c_{M'}
\end{pmatrix}
=-c_Mc_{M'}(a_M-a_{M'})+b_M^2c_{M'}-b_{M'}^2c_M ,
\]
so that
\begin{equation}\label{eq:det}
c_Mc_{M'}(a_M-a_{M'})-b_M^2c_{M'}+b_{M'}^2c_M=0.
\end{equation}

We claim that $c_M\ne 0$ for every rank-two map. If $c_M=0$ for all of
them, then all $\widehat M$ lie in the subspace $e\odot H$, all of whose
elements have rank at most two; this contradicts (2) as $\dim H\ge 4$.
So $c_{M_1}\ne 0$ for some $M_1$. If $M$ has a plane different from that
of $M_1$ and $c_M=0$, then \eqref{eq:det} gives $b_M^2c_{M_1}=0$, hence
$b_M=0$, contradicting \eqref{eq:abc}. Thus $c_M\ne 0$ for all maps
whose plane differs from that of $M_1$; by Step 2 there is such a map,
and repeating the argument with it in place of $M_1$ gives $c_M\ne 0$
also for the maps whose plane is that of $M_1$.

Dividing \eqref{eq:det} by $c_Mc_{M'}$ shows $t_M=t_{M'}$ whenever the
planes of $M$ and $M'$ are distinct. If they coincide, comparing both
with a third map whose plane is different (Step 2) gives the same
conclusion. Let $t$ be the common value. Then $\rank(\widehat M-te^2)\le 1$ for
all rank-two maps by the definition of $t_M$, and trivially for the
remaining maps, which are multiples of $e^2$. Hence
$R=M_0+te^2$ has the required property.

\emph{Uniqueness.} Suppose $R\ne R'$ both have the property, and put
$\Delta=R'-R$. For every $M\in\mathcal F$,
\[
\Delta=(M-R)-(M-R')
\]
is a difference of two symmetric maps of rank at most one, so
$\rank\Delta\le 2$. Write $M-R=\alpha u^2$ and $M-R'=\beta w^2$. If
$\Delta$ has rank two, then $u,w$ are independent and
$\im\Delta=\langle u,w\rangle\supset\im(M-R)$. If $\Delta$ has rank
one, then either one of the two maps vanishes and the other is
$\pm\Delta$, or $u$ and $w$ are proportional and span $\im\Delta$. In
all cases $\im(M-R)\subset\im\Delta$. Hence all differences
$M-M'=(M-R)-(M'-R)$ have image in the fixed subspace $\im\Delta$ of
dimension at most two, contradicting (2).
\end{proof}

\section{Proof of Theorem~\ref{thm:tannaka}}\label{sec:proof}

We now prove Theorem~\ref{thm:tannaka}. Replacing $\Theta$ by the
symmetric translate in the hypothesis, we assume that $g\ge 5$, that
$G=G(\delta_\Theta)$ is connected and semisimple, and that its universal
cover and the representation $E$ are of one of the two types
\eqref{eq:types}.

We fix $K'$, $X$, $\Pi$, $l$ and the morphisms $y_i$ as in Proposition~\ref{prop:M}, and use the notation of Section~\ref{ss:diff}. All
statements about differentials are understood at a general point
$\xi\in X$, where $T_\xi X=H^*$ with $H=\ker f$ of dimension
$N=g-1\ge 4$. Put
\[
M_i=\tfrac1l\,dy_i .
\]
We also fix a main sheet $x\colon X\to\Theta\subset A$ and put $D=dx$. By
\eqref{eq:Dinvertible}, $D\colon H^*\to H$ is an isomorphism.

\subsection{The differentials of the labels}

\begin{lemma}\label{lem:Mi}
The maps $M_i$ are symmetric maps $H^*\to H$. Moreover:

\smallskip
\noindent\emph{Type $A$.} One has $\sum_{i=1}^{2N}M_i=0$, and
$\rank(M_i-M_j)\le 2$ for all $i,j$.

\smallskip
\noindent\emph{Type $C$.} One has $\rank M_i\le 2$ and
$\rank(M_i\pm M_j)\le 2$ for all $i\ne j$.
\end{lemma}

\begin{proof}
Let $r$ be a sheet of $\Pad$. It is a sheet of a clean conormal variety
$\Lambda_Z$ with $Z\subset\Supp\Pad$. By Lemmas~\ref{lem:conormal} and
\ref{lem:symmetric}, $dr$ is a symmetric map $H^*\to H$, and by
Proposition~\ref{prop:H} its rank is at most $\dim Z\le 2$.

In type $A$, (A3) gives $M_i-M_j=dr_{ij}$, which is symmetric of rank
at most two, and (A1) gives $\sum_iM_i=0$. Hence
\[
M_i=\frac{1}{2N}\sum_{j}(M_i-M_j)
\]
is symmetric with image in $H$ as well.

In type $C$, (C2) shows that $dy_i$ is the differential of a sheet of
$\Pad$, so $M_i$ is symmetric of rank at most two, and that
$M_i\pm M_j=dr$ for a sheet $r$ of $\Pad$.
\end{proof}

\subsection{A label of the main sheet}
In type $A$ the main sheet $x$ is one of the sheets of $\delta_\Theta$,
so by (A2) there is an $N$-element subset $S$ with
\begin{equation}\label{eq:label}
[l]\circ x=\sum_{i\in S}y_i+\text{constant}.
\end{equation}
We fix such a subset; it need not be unique for what follows. For every
$N$-element subset $T$ put
\begin{equation}\label{eq:D}
D_T=\sum_{i\in T}M_i,\qquad\text{so that}\qquad D_S=D
\end{equation}
by differentiating \eqref{eq:label}.

For a symmetric map $M\colon H^*\to H$ we write $\bigwedge^2M$ for its
second exterior power, a map from $\bigwedge^2H^*$ to $\bigwedge^2H$. If $y\colon X\to A$ is a morphism with $dy=lM$ and
$\alpha\in\bigwedge^2V$ is a constant two-form on $A$, then
\begin{equation}\label{eq:pullback}
(y^*\alpha)(u,v)=l^2\,\alpha\bigl(\Lw^2M(u\wedge v)\bigr)
\qquad(u,v\in T_\xi X=H^*).
\end{equation}

\subsection{The summands have rank one}

\begin{proposition}\label{prop:rankone}
In both types, $\rank M_i\le 1$ for all $i$.
\end{proposition}

\begin{proof}
\emph{Type $A$.} Consider the family $\cM=\{M_1,\dots,M_{2N}\}$. Its
pairwise differences have rank at most two by Lemma~\ref{lem:Mi}. By
\eqref{eq:D} and $\sum_iM_i=0$,
\[
D=\sum_{i\in S}M_i-\frac12\sum_{i=1}^{2N}M_i
=\frac12\Bigl(\sum_{i\in S}M_i-\sum_{i\notin S}M_i\Bigr),
\]
which is a linear combination of differences $M_i-M_j$ because $S$ and
its complement both have $N$ elements. As $D$ is invertible and
$\dim H=N\ge 4$, Lemma~\ref{lem:rigid} provides a symmetric map $R$ with
\[
\rank(M_i-R)\le 1\qquad(1\le i\le 2N).
\]
The map $R$ is chosen at each general point separately; no regularity
of $R$ as a function of the point is used. We show $R=0$. For symmetric
maps $M,M'\colon H^*\to H$ let
$\{M,M'\}\colon \bigwedge^2H^*\to\bigwedge^2H$ be the symmetric bilinear
expression
\[
\{M,M'\}(u\wedge v)=Mu\wedge M'v+M'u\wedge Mv ,
\]
so that $\bigwedge^2(M+M')=\bigwedge^2M+\{M,M'\}+\bigwedge^2M'$. Since
$M_i-R$ has rank at most one,
\begin{equation}\label{eq:expand}
\Lw^2M_i=\{M_i,R\}-\Lw^2R\qquad(1\le i\le 2N).
\end{equation}
For an $N$-element subset $T$ consider the centred sum
\[
E_2(T)=\sum_{i\in T}\Lw^2M_i-\frac12\sum_{i=1}^{2N}\Lw^2M_i .
\]
Summing \eqref{eq:expand} and using $\sum_iM_i=0$ and $|T|=N$, the terms
$\Lw^2R$ cancel, and
\begin{equation}\label{eq:centred}
E_2(T)=\{D_T,R\}\qquad\text{for all $T$, at the same point}.
\end{equation}

We now use descent. For a constant two-form $\alpha\in\Lw^2V$ let
\[
\eta_T=l^{-2}\Bigl(\sum_{i\in T}y_i^*\alpha-\frac12\sum_{i=1}^{2N}
y_i^*\alpha\Bigr),
\]
a holomorphic two-form on $X$ whose value at a general point is
$\alpha\circ E_2(T)$ by \eqref{eq:pullback}. Let $\sigma\in\Pi$ and let
$\pi_\sigma$ be a permutation as in (A4). Then
$\sigma^*(y_i^*\alpha)=y_{\pi_\sigma(i)}^*\alpha$, so
\begin{equation}\label{eq:sigmaeta}
\sigma^*\eta_S=\eta_{\pi_\sigma(S)},
\end{equation}
and composing \eqref{eq:label} with $\sigma$ shows that
$[l]\circ x\circ\sigma-\sum_{i\in\pi_\sigma(S)}y_i$ is constant, hence
\begin{equation}\label{eq:Dsigma}
D_{\pi_\sigma(S)}=d(x\circ\sigma).
\end{equation}

Let $\sigma\in\Pi_x$, so that $x\circ\sigma=x$. By \eqref{eq:Dsigma},
$D_{\pi_\sigma(S)}=D$, and by \eqref{eq:centred} the forms
$\eta_{\pi_\sigma(S)}$ and $\eta_S$ have the same value
$\alpha\circ\{D,R\}$ at every general point. So they are equal, and
$\sigma^*\eta_S=\eta_S$ by \eqref{eq:sigmaeta}. By
Lemma~\ref{lem:descent}(2) for $p=2$ there is a constant two-form
$\beta$ on $A$ with $\eta_S=x^*\beta$.

Next we use the symmetry of $\Theta$. The morphism $-x$ is again a main
sheet, because $\Theta=-\Theta$ and the tangent hyperplanes of $\Theta$
at $x$ and at $-x$ are parallel. The Galois group $\Pi$ acts
transitively on the main sheets, since they correspond to the
embeddings of the field $\C(\Theta)$ into $K'$ over $K$. Choose
$\tau\in\Pi$ with $x\circ\tau=-x$. By \eqref{eq:Dsigma},
$D_{\pi_\tau(S)}=-D$, so by \eqref{eq:centred} the value of
$\eta_{\pi_\tau(S)}$ at a general point is $-\alpha\circ\{D,R\}$, and
$\tau^*\eta_S=-\eta_S$ by \eqref{eq:sigmaeta}. On the other hand
\[
\tau^*\eta_S=\tau^*x^*\beta=(-x)^*\beta=x^*\beta=\eta_S ,
\]
because inversion on $A$ acts trivially on constant two-forms. Hence
$\eta_S=0$ for every $\alpha$, and since the two-forms
$\alpha\in\Lw^2V$ separate the points of $\Lw^2W\supset\Lw^2H$,
\[
\{D,R\}=0,\qquad\text{that is,}\qquad Du\wedge Rv+Ru\wedge Dv=0
\quad(u,v\in H^*).
\]
Put $J=D^{-1}R\colon H^*\to H^*$. Applying $\bigwedge^2D^{-1}$ we get
\[
u\wedge Jv+Ju\wedge v=0\qquad(u,v\in H^*).
\]
Let $e_1,\dots,e_N$ be a basis of $H^*$ and $Je_j=\sum_kJ_{kj}e_k$. For
$i\ne j$ the coefficient of $e_i\wedge e_k$, $k\ne i,j$, in
$e_i\wedge Je_j+Je_i\wedge e_j$ is $J_{kj}$, and the coefficient of
$e_i\wedge e_j$ is $J_{ii}+J_{jj}$. Since $N\ge 3$, all off-diagonal
entries vanish and $J_{ii}+J_{jj}=0$ for all $i\ne j$, which forces
$J=0$. Hence $R=0$ and $\rank M_i\le 1$.

\emph{Type $C$.} Consider the family
$\cM=\{0,\pm M_1,\dots,\pm M_N\}$. By Lemma~\ref{lem:Mi} all pairwise
differences, namely $\pm M_i$, $\pm 2M_i$ and $\pm M_i\pm M_j$, have
rank at most two. By (C1) the invertible map $D$ is a sum of elements
of $\cM$, hence lies in the span of the differences because $0\in\cM$.
Lemma~\ref{lem:rigid} gives a unique $R$ with $\rank(M-R)\le 1$ for all
$M\in\cM$. Since $\cM=-\cM$, the map $-R$ has the same property, so
$R=-R$ by uniqueness. Thus $R=0$ and $\rank M_i\le 1$.
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:tannaka}]
By \eqref{eq:label} in type $A$, respectively (C1) in type $C$, there
are a set $S$ of at most $N$ indices and signs $\varepsilon_i$ such that
$[l]\circ x-\sum_{i\in S}\varepsilon_iy_i$ is constant. By Proposition~\ref{prop:rankone} each $y_i$ has differential of rank at most one. The
assertion follows from Lemma~\ref{lem:curvesum}, applied to the
morphisms $\varepsilon_iy_i$, $i\in S$.
\end{proof}

\subsection{Remarks}

\begin{remark}[The hypothesis $g\ge 5$]
The assumption on the dimension is used only through $\dim H=N\ge 4$ in
the rigidity lemma (Lemma~\ref{lem:rigid}); the other places where the
dimension enters, namely $2\le g-2$ in Lemma~\ref{lem:descent} and
$N\ge 3$ in the proof of Proposition~\ref{prop:rankone}, are weaker. The
uniqueness statement of Lemma~\ref{lem:rigid} is used only in type $C$.
In dimension at most five
the conjecture was proved by Podelski \cite{Po}.
\end{remark}

\begin{remark}[What the proof does not use]
The characteristic cycle of $\delta_\Theta$ may have components over the
singular locus of $\Theta$: the descent argument in the proof of
Proposition~\ref{prop:rankone} involves only one main sheet and its
negative, and it does not need the label $S$ of the main sheet in
\eqref{eq:label} to be unique.
Nor is the standard representation $\C^{2N}$ of $\widetilde G$ assumed
to be realized by a perverse sheaf; the morphisms $y_i$ of
Proposition~\ref{prop:M} take the place of its sheets
(Remark~\ref{rem:kraemer}). The connectedness of $G$, which is part of
the hypothesis, is used in Lemma~\ref{lem:width} and in
Section~\ref{sec:labels}.
\end{remark}

\begin{remark}[Equality in Proposition~\ref{prop:H}]
The proof of Theorem~\ref{thm:tannaka} shows a posteriori that
\[
\dim\Supp\Pad=2 .
\]
Indeed, for two distinct indices $i,j\in S$ the maps $M_i$ and $M_j$
have rank one and independent images, so $M_i-M_j$ has rank two. By
(A3), respectively (C2), it is the differential of a sheet of $\Pad$,
and by Lemma~\ref{lem:conormal} the rank of such a differential is at
most $\dim\Supp\Pad$. Moreover, for the Hodge module $Q$ of Proposition~\ref{prop:H}, Lemma~\ref{lem:survival} gives
$2\ge\hwd(Q)=2+b-a$, hence $a=b$: the variation of Hodge structure
underlying $Q$ on a dense open subset of its support has a single first
Hodge index.
\end{remark}

\begin{remark}[The adjoint perverse sheaf]
The perverse sheaf attached to the adjoint representation was
considered in \cite[Section 5.4]{Kr2}, where lower bounds for the
dimension of its support are used to obstruct decompositions of a
subvariety as a sum. For the Jacobian of a nonhyperelliptic curve $C$
it is the intersection complex of the surface $C-C$. In the
hyperelliptic case the adjoint representation is $\mathrm{Sym}^2$ of the
standard representation, whereas the intersection complex of the surface
$C-C$, a translate of $C+C$, corresponds to the primitive part of the
second exterior power; so there the adjoint perverse sheaf is a
different summand of the convolution square of $\delta_C$, whose
support is again contained in that surface. Proposition~\ref{prop:H} gives an upper bound
for the support, in the direction opposite to
\cite[Section 5.4]{Kr2}.
\end{remark}

\part{The difference graph}\label{part:graph}

\section{The Johnson graph, Jacobians, and the set-up for the converse}\label{sec:johnson}

In this part and in Appendix~\ref{sec:dim4} we
prove Theorem~\ref{thm:graph}. We keep the notation
\[
N=g-1,\qquad m=2N,\qquad\nu=\binom{2N-2}{N-1}
\]
of the introduction.

\subsection*{Outline}
That Jacobians satisfy the criterion is proved in
Section~\ref{sec:forward}. For the converse in dimension $g\ge 5$ the
argument has five steps. An isomorphism of the difference graph with the
Johnson graph labels the sheets $x_S$ of $\Theta$ by the $N$-subsets
$S\subset[m]$ (Section~\ref{subsec:labels}). The spectrum of the graph
Laplacian then shows that the labelling is additive: there are summands
$y_1,\dots,y_m$ with $[m]\circ x_S=c_0+\sum_{i\in S}y_i$
(Section~\ref{sec:additivity}). Descent of forms of degree two, three and
four gives two exterior identities for the differentials
$M_i=\frac1m\,dy_i$, from which the common rank $d$ of the $M_i$ is at
most two (Section~\ref{sec:exterior}). Rank two is excluded by a
geometric argument (Section~\ref{sec:surface}), and rank one gives a Jacobian
(Section~\ref{sec:rankone}). Dimension four requires a different argument
(Appendix~\ref{sec:dim4}). Throughout, $c$ denotes complementation of
subsets, and $D_S=dx_S$.

\subsection*{The model case}
For the Jacobian of a nonhyperelliptic curve $C$ and a general canonical
divisor $p_1+\dots+p_m$, the sheets are $x_S=\sum_{i\in S}p_i-\kappa$,
the summands are $y_i=[m]p_i$ up to a translation, and $M_i$ has rank
one, its image being the tangent line of $C$ at $p_i$. The monodromy is
the full symmetric group and does not involve complementation; in the
converse direction complementation cannot be excluded a priori, and it
is responsible for the signs which appear from
Section~\ref{sec:exterior} on.

\subsection*{Inputs from the literature}
Apart from standard facts, this part depends on the rationality of the
singularities of theta divisors \cite{EL}, on Schreieder's theorem
\cite{Sch}, and, in dimension four, on the description of the Gauss
degree by Codogni, Grushevsky and Sernesi \cite{CGS}, which rests in
turn on results of Beauville \cite{Bea} and of Grushevsky and Salvati
Manni \cite{GSM}.

\subsection{The Johnson graph}
Let $v=\binom{m}{N}$ be the number of vertices of $J(m,N)$, $m=2N$. Each
vertex has $N^2$ neighbours. Let $c$ denote complementation
$S\mapsto[m]\setminus S$, an automorphism of $J(m,N)$ commuting with the
action of the symmetric group $S_m$.

The lemmas of this subsection are elementary combinatorics. The
reader may wish to take them for granted at first and to return to
their proofs when they are used. The first lemma will be used to
describe how the monodromy can act on the labels.

\begin{lemma}\label{lem:aut}
For $N\ge 2$ the automorphism group of $J(2N,N)$ is $S_{2N}\times\langle
c\rangle$.
\end{lemma}

This is due to Ramras and Donovan for $m\ne 2N$ and to Ganesan for
$m=2N$ \cite{RD,Ga}.

The next lemma computes the spectrum of the graph Laplacian. Its first
nonzero eigenspace consists of the additive functions, which is how
additivity of the labels will be detected in
Section~\ref{sec:additivity}.

Let $L$ be the Laplacian of $J(m,N)$, acting on functions $u$ on the
vertices by $(Lu)(S)=\sum_{T\sim S}(u(S)-u(T))$. For $I\subset[m]$ let
$h_I(S)=1$ if $I\subset S$ and $h_I(S)=0$ otherwise.

\begin{lemma}\label{lem:spectrum}
For $|I|=j\le N$,
\[
Lh_I=j(m+1-j)\,h_I-(N-j+1)\sum_{i\in I}h_{I\setminus\{i\}}.
\]
Consequently $L$ has the eigenvalues $j(m+1-j)$, $0\le j\le N$, which are
pairwise distinct, and the eigenspace for $j=1$, with eigenvalue $m$,
consists of the functions $S\mapsto\sum_{i\in S}a_i$ with
$\sum_ia_i=0$.
\end{lemma}

\begin{proof}
If $I\subset S$, a neighbour $T=S\setminus\{a\}\cup\{b\}$ contains $I$
unless $a\in I$, so $(Lh_I)(S)=N^2-(N-j)N=jN$, which equals the right
side $j(m+1-j)-(N-j+1)j$. If $I\setminus S=\{i\}$, exactly the neighbours
with $b=i$ and $a\notin I$ contain $I$, so $(Lh_I)(S)=-(N-j+1)$, and on
the right side only $h_{I\setminus\{i\}}$ contributes. If $|I\setminus
S|\ge 2$, both sides vanish. Thus $L$ preserves the filtration by the
spans $\cF_j$ of the $h_I$ with $|I|\le j$ and acts on $\cF_j/\cF_{j-1}$ by
$j(m+1-j)$. These numbers increase strictly for $0\le j\le N$, and
$\cF_N$ contains all functions. Each quotient is nonzero: since
$\sum_{i\notin I}h_{I\cup\{i\}}=(N-|I|)h_I$, the space $\cF_j$ is spanned
by the $h_I$ with $|I|=j$, which are linearly independent by
Lemma~\ref{lem:incidence}, so $\dim\cF_j=\binom mj$. Since $L$ is symmetric, its eigenspaces are
orthogonal complements of $\cF_{j-1}$ in $\cF_j$. For $j=1$, a function
$\sum a_ih_i+b$ is an eigenvector for $m$ exactly when $b=-\frac Nm\sum
a_i$, that is, when it equals $S\mapsto\sum_{i\in S}a'_i$ with
$a'_i=a_i-\frac1m\sum_ka_k$.
\end{proof}

The following two lemmas control the monodromy on pairs of indices in
the presence of complementation; the first is an auxiliary statement
for the second.

\begin{lemma}\label{lem:arrays}
Let $N\ge 3$ and let $q$ be a symmetric function on unordered pairs of
distinct elements of $[2N]$ with values in a vector space. Suppose that
for some function $a$ on $[2N]$ the sum
$\sum_{s\in S}a_s+\sum_{\{s,t\}\subset S}q_{st}$ is independent of the
$N$-subset $S$. Then $q_{ij}=u_i+u_j$ for some function $u$ on $[2N]$.
\end{lemma}

\begin{proof}
Let $i,j,k,l$ be distinct and $R$ an $(N-2)$-subset disjoint from them.
Evaluating the constant sum on $R\cup\{i,j\}$, $R\cup\{k,l\}$,
$R\cup\{i,k\}$ and $R\cup\{j,l\}$, all terms cancel except
$q_{ij}+q_{kl}-q_{ik}-q_{jl}$, which therefore vanishes. Applying this
identity to the quadruples $(i,k,j,l)$ and $(i,l,j,k)$ gives
$q_{ik}+q_{jl}=q_{il}+q_{jk}$. Hence
$u_i=\frac12(q_{ij}+q_{ik}-q_{jk})$ is independent of the choice of
distinct $j,k\ne i$, and choosing the same $k$ for $u_i$ and $u_j$ gives
$u_i+u_j=q_{ij}$.
\end{proof}

\begin{lemma}[Pair transitivity]\label{lem:pairs}
Let $N\ge 3$ and let $\Gamma\subset S_{2N}\times\langle c\rangle$ act
transitively on the $N$-subsets of $[2N]$. Let $\bar\Pi\subset S_{2N}$ be its
image. Then either $\bar\Pi$ is transitive on unordered pairs of $[2N]$, or
$\bar\Pi$ fixes one element $i_0$ and is transitive on unordered pairs of
$[2N]\setminus\{i_0\}$.
\end{lemma}

\begin{proof}
Let $O$ be a $\bar\Pi$-orbit of unordered pairs and let $b$ be its indicator
function. The cut size $\sum_{s\in S,\,t\notin S}b_{st}$ is invariant
under $\bar\Pi$ and under complementation, hence constant on $N$-subsets. It
equals $\sum_{s\in S}\deg_b(s)-2\sum_{\{s,t\}\subset S}b_{st}$, so
Lemma~\ref{lem:arrays} gives $b_{ij}=u_i+u_j$. If $u_i\ne u_j$, then for
every $k\ne i,j$ the two numbers $u_k+u_i$ and $u_k+u_j$ are distinct
elements of $\{0,1\}$, so $|u_i-u_j|=1$. Thus $u$ takes at most two values
$\alpha,\alpha+1$, and if both are taken twice, then $2\alpha$ and
$2\alpha+2$ both lie in $\{0,1\}$, which is impossible. Hence either $u$
is constant and $O$ consists of all pairs, or $u$ takes a different value
only at one element $i_0$, and $O$ is the set of pairs containing $i_0$
or the set of pairs not containing it. In the latter case $\bar\Pi$ fixes
$i_0$, and the two sets are the two orbits.
\end{proof}

\subsection{Jacobians}\label{sec:forward}

We now prove that the Jacobian $(J(C),\Theta)$ of a smooth
nonhyperelliptic curve $C$ of genus $g\ge 3$ satisfies the condition of
Theorem~\ref{thm:graph}.

Identify $V$ with $H^0(C,K_C)$ and $\PP(W)$ with the canonical space, so
that a point $[f]\in\PP(V)$ is a hyperplane in $\PP(W)$. Up to
translation, $\Theta=W_{g-1}$ is the image of the symmetric product
$C^{(g-1)}$. By the Riemann singularity theorem, the smooth points of
$\Theta$ are the effective divisors $D$ of degree $g-1$ with $h^0(D)=1$,
and the tangent hyperplane at such a point is the linear span
$\overline{D}$ of $D$ in the canonical space \cite[Chapter~IV]{ACGH}. Thus
the fibre of $\gamma$ over a hyperplane $\Lambda$ consists of the
divisors $D\le\Lambda\cdot C$ of degree $g-1$ with
$\overline D=\Lambda$.

For a general hyperplane, $\Lambda\cdot C=p_1+\dots+p_m$ consists of $m$
distinct points. By the general position theorem \cite[Chapter~III,
\S1]{ACGH}, any $N=g-1$ of them span $\Lambda$; by Riemann--Roch this
means $h^0(D)=1$ for every such $D$. Hence the fibre is
\[
X_\Lambda=\Bigl\{x_S=\textstyle\sum_{i\in S}p_i-\kappa\ :\ S\subset[m],\
|S|=N\Bigr\},
\]
with $\kappa$ a fixed theta characteristic, and $\deg\gamma=\binom mN$. By
the uniform position theorem \cite[Chapter~III, \S1]{ACGH} the monodromy
of the points $p_i$, as $\Lambda$ varies, is the full symmetric group.

Suppose that two differences agree identically,
$x_S-x_T=x_{S'}-x_{T'}$, for $\Lambda$ in an open set. With
$c=1_S-1_T-1_{S'}+1_{T'}\in\Z^m$ this means
$\sum_ic_ip_i\sim 0$, and $\sum_ic_i=0$. Applying the monodromy, the same
relation holds with the $p_i$ permuted arbitrarily. Exchanging $p_i$ and
$p_j$ and subtracting gives $(c_i-c_j)(p_i-p_j)\sim 0$. Through a general
pair of points of $C$ passes a general hyperplane, and the difference of a
general pair of points is not torsion of order at most four, since the
difference map $C\times C\to J(C)$ is not constant. Hence all $c_i$ are
equal, and since their sum vanishes, $c=0$: that is,
$1_S-1_T=1_{S'}-1_{T'}$.

Consequently, if $|S\setminus T|=k\ge 1$, the number of ordered pairs
with difference $x_S-x_T$ is the number of $(N-k)$-subsets of the
$2N-2k$ indices outside $(S\setminus T)\cup(T\setminus S)$, namely
\[
n_\Lambda(x_S-x_T)=\binom{2N-2k}{N-k}.
\]
This is strictly decreasing in $k$ and equals $\nu$ exactly for $k=1$.
Thus $\cD_\Lambda=J(m,N)$.

For a hyperelliptic Jacobian the Gauss degree is $2^{g-1}$: the canonical
map is two-to-one onto a rational normal curve, a general hyperplane
meets this curve in $N$ points, and a divisor in the Gauss fibre is
obtained by choosing one preimage of each of them. Since
$2^N<\binom{2N}{N}$ for $N\ge 2$, the difference graph of a hyperelliptic
Jacobian is not $J(m,N)$. This proves one implication of
Theorem~\ref{thm:graph}.

\subsection{The Galois closure and the labels}\label{subsec:labels}
We now turn to the converse. Let $(A,\Theta)$ be an indecomposable
principally polarized abelian variety of dimension $g\ge 4$, with
$\Theta$ symmetric, and let $\gamma=\gamma_\Theta$ be its Gauss map. Since $(A,\Theta)$ is indecomposable, $\Theta$ is irreducible and normal,
with rational singularities \cite{EL}, and $\gamma$ is generically finite
and dominant. Let $X$ be a smooth projective model of the Galois closure
of the extension of function fields $\C(\Theta)/\C(\PP(V))$, and let $\Pi$
be its Galois group, the monodromy group of $\gamma$. Thus $X$ is a splitting model for $\Lambda_\Theta$ in the sense of
Section~\ref{ss:conormal}; replacing $X$ by a blowup we may assume that
$\varpi\colon X\to\PP(V)$ is a morphism. The points of a general fibre $X_f$
correspond to the cosets of the stabilizer of one sheet. They are given by
rational maps $X\dashrightarrow\Theta$, which extend to morphisms
$X\to A$ because $X$ is smooth.

For two ordered pairs of sheets, the coincidence of their differences
either holds identically on $X$ or holds on a proper closed subset. After
removing the images of the finitely many such subsets, we obtain a dense
open set $\PP(V)^\circ$ over which all coincidences among differences of
points of the fibre are identities on $X$. In particular the isomorphism
type of $\cD_f$ is constant on $\PP(V)^\circ$, and $\Pi$ acts on the
vertices of $\cD_f$, for $[f]\in\PP(V)^\circ$, by graph automorphisms.
The hypothesis of Theorem~\ref{thm:graph} means that $\cD_f\simeq J(m,N)$
for $[f]\in\PP(V)^\circ$.

Assume this hypothesis. Fix $[f_*]\in\PP(V)^\circ$, a point of $X$ over
it, and an isomorphism $\cD_{f_*}\simeq J(m,N)$. Transporting it over $X$
gives morphisms
\[
x_S\colon X\longrightarrow A,\qquad S\subset[m],\ |S|=N,
\]
such that for every point $\xi\in X$ over $\PP(V)^\circ$ the points
$x_S(\xi)$ are the points of the fibre over $\varpi(\xi)$, with the
graph structure of $J(m,N)$. The group $\Pi$ acts on the labels through
$\operatorname{Aut}J(m,N)$: for $\sigma\in \Pi$ we have
$x_S\circ\sigma=x_{\sigma(S)}$. The action is transitive on labels, since
$\Theta$ is irreducible, and faithful, since $\Pi$ acts faithfully on the
fibre.

Put $D_S=dx_S$, a holomorphic one-form on $X$ with values in $W$. At a
general point $\xi\in X$ over $[f]$, the map $x_S$ is a local isomorphism
onto a neighbourhood of a smooth point of $\Theta$, so $D_S(\xi)$ maps the
tangent space $T_\xi X$ isomorphically onto the hyperplane
\[
H=\ker f\subset W.
\]
The same hyperplane occurs for all $S$, since all $x_S(\xi)$ lie in the
same Gauss fibre.

\section{From the graph to additive labels}\label{sec:additivity}

From now on we assume the hypothesis of Theorem~\ref{thm:graph} and use
the notation of \S\ref{subsec:labels}. In this section and the next three
we assume $g\ge 5$, that is, $N\ge 4$.

\begin{lemma}\label{lem:distinct}
The sum $\sum_Sx_S$ is constant, and the differentials $D_S$ are
pairwise distinct.
\end{lemma}

\begin{proof}
The sum $\sum_Sx_S$ is $\Pi$-invariant, so $\sum_SD_S=0$ by
Lemma~\ref{lem:descent}(1), and the sum is constant. If $D_S=D_T$ for
some $S\ne T$, then $x_S-x_T$ is a constant $a$, and $\Theta=\Theta+a$
since both $x_S$ and $x_T$ map onto $\Theta$. A principal polarization
has no nonzero translation preserving the theta divisor, so $a=0$ and
$x_S=x_T$, contrary to the fact that the $x_S$ are distinct sheets.
\end{proof}

\begin{proposition}\label{prop:additive}
For $N\ge 4$ there are holomorphic $W$-valued one-forms
$\beta_1,\dots,\beta_m$ on $X$ with $\sum_i\beta_i=0$ such that
$D_S=\sum_{i\in S}\beta_i$ for all $S$. Moreover the difference
$x_{R\cup\{i\}}-x_{R\cup\{j\}}$ is independent of the $(N-1)$-subset $R$
disjoint from $\{i,j\}$.
\end{proposition}

The idea of the proof is as follows. Summing differences over the
neighbours of a vertex produces one-forms to which descent applies, and
this shows that the vector of differentials $(D_S)_S$ is an eigenvector
of the graph Laplacian (Step~1). By Lemma~\ref{lem:spectrum} the
assertion amounts to saying that the eigenvalue is the smallest nonzero
one. To prove this we consider all eigenvectors with the same pattern of
equal differences along edges; they form a rational representation
$\cU$ of the monodromy group (Step~2). Counting edges with a given
difference bounds the dimension of $\cU$ in terms of the eigenvalue
(Step~3). Complementation excludes the even values of $j$, and for the
odd values other than the smallest the bound is too
small for a faithful rational representation of a group containing an
element of large prime order (Step~4). The remaining steps translate the
eigenvector property back into statements about the sheets.

\begin{proof}
\emph{Step 1: an eigenvector.} For $\alpha\in V$, the one-form
$\sum_{T\sim S}(x_S-x_T)^*\alpha$ is invariant under $\Stab(S)$, which
permutes the neighbours of $S$. By Lemma~\ref{lem:descent} it equals
$x_S^*(B_S^t\alpha)$ for a unique $B_S^t\alpha\in V$, linear in $\alpha$.
In other words, $(LD)_S=B_SD_S$ for an endomorphism $B_S$ of $W$, where
$L$ acts on the vector $D=(D_S)_S$. Applying $\sigma\in \Pi$ shows that
$B_{\sigma(S)}=B_S$, so $B=B_S$ is independent of $S$. At a general point
$D_S$ and $(LD)_S$ both take values in $H=\ker f$, and $D_S$ maps onto
$H$. Hence $B$ preserves every general hyperplane and is a scalar
$\lambda$. Thus $LD=\lambda D$.

By Lemma~\ref{lem:distinct}, $D$ is not constant on the connected graph,
so $\lambda\ne 0$, and by Lemma~\ref{lem:spectrum} $\lambda=j(m+1-j)$ for
some $1\le j\le N$.

\emph{Step 2: a rational representation.} For $[f]\in\PP(V)^\circ$, call
an oriented edge $(S,T)$ of colour $\delta$ if $x_S-x_T=\delta$ on the
fibre; by the choice of $\PP(V)^\circ$ the partition of oriented edges
into colours does not depend on $[f]$, and $\Pi$ permutes the colours. Let
$\cU\subset\Q^v$ be the space of functions $u$ on the vertices with
$Lu=\lambda u$ and $u_S-u_T=u_{S'}-u_{T'}$ whenever $(S,T)$ and
$(S',T')$ have the same colour. It is invariant under $\Pi$, acting by
permutation of vertices. For $\alpha\in V$ and a tangent vector $\zeta$
at a general point of $X$, the function $S\mapsto D_S(\zeta)(\alpha)$
lies in $\cU\otimes\C$, because edges of the same colour have equal
differences and hence equal differentials. Since the $D_S$ are pairwise
distinct, $\cU$ separates the vertices, and therefore $\Pi$ acts faithfully
on $\cU$.

\emph{Step 3: a bound on $\dim\cU$.} Each oriented colour $\delta$
consists of exactly $\nu$ oriented edges by definition of the graph. Put
$b_\delta=\sum(e_S-e_T)$, the sum over the edges of colour $\delta$. In
a colour the heads are pairwise distinct and so are the tails, so
$\|b_\delta\|^2\le 2\nu$. For $u\in\cU$ the difference $u_S-u_T$ takes a
single value $c_\delta(u)$ on the edges of colour $\delta$, and
$b_\delta\cdot u=\nu\,c_\delta(u)$. Summing over unoriented edges,
\[
\lambda\|u\|^2=u\cdot Lu=\sum_{\{S,T\}}(u_S-u_T)^2
=\frac12\sum_\delta\nu\,c_\delta(u)^2
=\frac1{2\nu}\sum_\delta(b_\delta\cdot u)^2 .
\]
Thus $\lambda$ times the identity of $\cU$ is the compression to $\cU$ of
$\frac1{2\nu}\sum_\delta b_\delta b_\delta^t$. Taking traces, and using
that the number of oriented colours is $vN^2/\nu$,
\[
\lambda\dim\cU\le\frac1{2\nu}\sum_\delta\|b_\delta\|^2\le
\frac{vN^2}{\nu}=\frac{\binom{2N}{N}N^2}{\binom{2N-2}{N-1}}=m(m-1).
\]

\emph{Step 4: $j=1$.} Complementation $c$ commutes with $L$ and
preserves the spaces $\cF_j$. For $|I|=j$ we have $(h_I\circ c)(S)=1$ if
$I\cap S=\emptyset$ and $0$ otherwise, so
$h_I\circ c=\sum_{J\subset I}(-1)^{|J|}h_J\equiv(-1)^jh_I$ modulo
$\cF_{j-1}$. The eigenspace of $j(m+1-j)$ is a complement of $\cF_{j-1}$
in $\cF_j$ which is stable under $c$; hence $c$ acts on it by $(-1)^j$.
If $j$ were even, we would get $D_{c(S)}=D_S$ for all $S$, against
Lemma~\ref{lem:distinct}. So $j$ is odd. Suppose $j\ge 3$. The function
$j(m+1-j)$ increases on $[0,N]$, so $\lambda\ge 3(m-2)$, and by Step~3
\[
\dim\cU\le\frac{m(m-1)}{3(m-2)}=\frac{N(2N-1)}{3(N-1)}<N .
\]
By Bertrand's postulate there is a prime $p$ with $N<p<2N$. Such a
prime divides
$v=\binom{2N}N$, and $v$ divides $|\Pi|$ by transitivity. So
$\Pi$ contains an element of order $p$. Its faithful action on the rational
vector space $\cU$ contains a nontrivial irreducible rational
representation of $\Z/p$, which has dimension $p-1\ge N>\dim\cU$. This
contradiction shows $j=1$ and $\lambda=m$.

\emph{Step 5: additivity.} By Lemma~\ref{lem:spectrum} each component of
$D$ has the form $S\mapsto\sum_{i\in S}a_i$ with $\sum_ia_i=0$, the $a_i$
being uniquely determined. Hence $D_S=\sum_{i\in S}\beta_i$ for unique
$W$-valued one-forms $\beta_i$ with $\sum\beta_i=0$.

\emph{Step 6: directed exchanges.} It remains to identify the colours,
which is a routine verification. An edge from $S=R\cup\{i\}$ to
$T=R\cup\{j\}$ has $D_S-D_T=\beta_i-\beta_j$, which we call its directed
exchange. We claim that the forms $\beta_i-\beta_j$ for ordered pairs
$i\ne j$ are pairwise distinct. If $\beta_i-\beta_j=\beta_k-\beta_l$ with
$\{i,j\}\cap\{k,l\}=\emptyset$, then $D_{R\cup\{i,l\}}=D_{R\cup\{j,k\}}$
for an $(N-2)$-subset $R$ avoiding $i,j,k,l$, contradicting
Lemma~\ref{lem:distinct}. If
the pairs overlap, the only possibilities not immediately reducing to
$\beta_k=\beta_l$ for some $k\ne l$ (which again gives two equal $D_S$)
are relations $2\beta_i=\beta_j+\beta_k$ with $i,j,k$ distinct. Choose a
$\Pi$-invariant Hermitian inner product on the finite-dimensional space
spanned by the forms $D_S$. By transitivity all $D_S$ have the same
norm. For an $(N-1)$-subset $R$ avoiding $i,j,k$, the relation makes
$D_{R\cup\{i\}}$ the midpoint of the distinct vectors $D_{R\cup\{j\}}$
and $D_{R\cup\{k\}}$ of the same norm, so its norm is strictly smaller, a
contradiction.

Edges of the same colour have the same differential, hence the same
directed exchange. Each colour has $\nu$ edges, and each directed exchange
$(i,j)$ is realized by exactly $\binom{m-2}{N-1}=\nu$ edges. Therefore
each colour consists exactly of the edges with a given directed exchange,
which is the last assertion.
\end{proof}

\begin{remark}
The proof of Proposition~\ref{prop:additive} does not use the
assumption $N\ge 4$ and applies for $N=3$: in Step~4 one then has
$j=3$, the bound reads $\dim U\le 5/2$, and the prime is $p=5$. The
assumption is needed from Section~\ref{sec:exterior} on, where forms
of degree four are descended; dimension four is treated in
Appendix~\ref{sec:dim4}.
\end{remark}

\section{Exterior identities: the summands have rank at most two}\label{sec:exterior}

\subsection{The summands}
Keep $N\ge 4$. By Proposition~\ref{prop:additive} we may define
\[
\Delta_{ij}=x_{R\cup\{i\}}-x_{R\cup\{j\}},\qquad\Delta_{ii}=0,\qquad
y_i=\sum_j\Delta_{ij}\colon X\to A .
\]
Choosing an $(N-1)$-subset $R$ avoiding $i,j,k$ gives the cocycle
identity $\Delta_{ij}+\Delta_{jk}=\Delta_{ik}$, valid also when indices
coincide. Hence $y_i-y_j=\sum_k(\Delta_{ik}-\Delta_{jk})=m\Delta_{ij}$, and
$\sum_iy_i=0$ by antisymmetry. Along an edge from $R\cup\{i\}$ to
$R\cup\{j\}$ the morphism $[m]x_S-\sum_{k\in S}y_k$ does not change, so
it is a morphism $c_0\colon X\to A$ independent of $S$. Summing over all
$S$ gives $[v]c_0=[m]\sum_Sx_S$, which is constant, so $c_0$ is constant.
We obtain
\begin{equation}\label{eq:additive}
\sum_iy_i=0,\qquad [m]\,x_S=c_0+\sum_{i\in S}y_i,\qquad
D_S=\sum_{i\in S}M_i,\quad M_i=\tfrac1m\,dy_i .
\end{equation}
Thus $M_i=\beta_i$. The monodromy acts on the $y_i$ by signed
permutations: if $\sigma\in \Pi$ acts on labels by $\pi$ followed by
$c^{\epsilon}$, then $y_i\circ\sigma=(-1)^{\epsilon}y_{\pi(i)}$, since
complementation reverses every difference $\Delta_{ij}$. We call
$\epsilon(\sigma)\in\{0,1\}$ the sign of $\sigma$, and write $\bar\Pi\subset
S_m$ for the image of $\Pi$.

\subsection{Symmetry}
The morphisms $x_S$ are the main sheets of $\Theta$, so they are conormal
by Lemma~\ref{lem:conormal}, and hence so are the differences
$\Delta_{ij}$ and the sums $y_i$. By Lemma~\ref{lem:symmetric} the
differentials $D_S$ and $M_i$ are symmetric maps $H^*\to H$ at a general
point, and by \eqref{eq:pullbackgeneral} the two-form $y_i^*(a\wedge b)$
there is $m^2\,M_ia\wedge M_ib$.

\subsection{Pair transitivity}
By Lemma~\ref{lem:pairs} there is a set $I\subset[m]$, either all of
$[m]$ or $[m]\setminus\{i_0\}$ for a single $\bar\Pi$-fixed index $i_0$, on
whose unordered pairs $\bar\Pi$ acts transitively. In the second case
$y_{i_0}\circ\sigma=\pm y_{i_0}$ for all $\sigma\in \Pi$, so the two-forms
$y_{i_0}^*(a\wedge b)$ are $\Pi$-invariant and vanish by
Lemma~\ref{lem:descent}(1). Hence $\rank M_{i_0}\le 1$. We call the
elements of $I$ the \emph{main} indices and $i_0$, if it exists, the
\emph{exceptional} index.

Put $P_i=\im M_i\subset H$. By transitivity of $\bar\Pi$ on $I$, the
dimension $d=\dim P_i$ is the same for all $i\in I$ at a general point.
Since $D_S$ maps onto $H$, the $P_i$ for $i\in[m]$ span $H$. If an
exceptional index exists, $M_{i_0}=-\sum_{i\in I}M_i$, so the $P_i$ with
$i\in I$ already span $H$.

\subsection{Two exterior identities}
The following lemma is the main output of descent in this part. The rest
of the section is linear algebra applied to its two identities.

\begin{lemma}\label{lem:forms}
For all $i\ne j$ and $a,b\in V$,
\begin{equation}\label{eq:four}
M_ia\wedge M_ib\wedge M_ja\wedge M_jb=0\quad\text{in }\Lw^4H.
\end{equation}
There is a constant $\kappa$ such that for every $N$-subset $S$ and all
$a,b,e\in V$,
\begin{equation}\label{eq:three}
\sum_{i\in S}M_ia\wedge M_ib\wedge M_ie-\frac12\sum_{i=1}^m M_ia\wedge
M_ib\wedge M_ie=\kappa\,D_Sa\wedge D_Sb\wedge D_Se .
\end{equation}
\end{lemma}

\begin{proof}
For $\alpha\in\Lw^2V$ put $C_i(\alpha)=m^{-2}y_i^*\alpha$, a holomorphic
two-form on $X$, and $L_S(\alpha)=\sum_{i\in S}C_i(\alpha)$. The sum
$\sum_iC_i(\alpha)$ is $\Pi$-invariant, because the sign of $\sigma$ enters
twice, so it vanishes by Lemma~\ref{lem:descent}(1). Consequently
$L_{c(S)}=-L_S$, and for $\sigma\in \Pi$ we have $L_S(\alpha)\circ\sigma=
\pm L_{\sigma(S)}(\alpha)$, the sign being negative exactly when $\sigma$
has sign one. For $\alpha,\beta\in\Lw^2V$ the four-form
$L_S(\alpha)\wedge L_S(\beta)$ is therefore $\Stab(S)$-invariant. By
Lemma~\ref{lem:descent}(2) it equals $x_S^*F_S(\alpha,\beta)$ for a unique
$F_S(\alpha,\beta)\in\Lw^4V$, bilinear and symmetric in $\alpha,\beta$.
Applying elements of $\Pi$ shows that $F=F_S$ is independent of $S$.

If $\alpha=f'\wedge b$, then at a point over $[f']$ every $C_i(\alpha)$
vanishes, because $y_i$ takes values in $\ker f'$ to first order. Hence
$x_S^*F(f'\wedge b,\vartheta)$ vanishes at such points. Since $D_S$ maps the
tangent space onto $\ker f'$, the form $F(f'\wedge b,\vartheta)$ restricts to
zero on $\ker f'$. Lemma~\ref{lem:divisibility} gives $F(\alpha,\beta)=
\kappa'\alpha\wedge\beta$.

Take $\alpha=a\wedge b$ decomposable, so that $\alpha\wedge\alpha=0$ and
$L_S(\alpha)\wedge L_S(\alpha)=0$ for all $S$. Put $q_{ij}=C_i(\alpha)
\wedge C_j(\alpha)$, a symmetric array of four-forms. Each $C_i(\alpha)$
is decomposable at every point, so $q_{ii}=0$, and therefore
\[
0=L_S(\alpha)\wedge L_S(\alpha)=2\sum_{\{i,j\}\subset S}q_{ij}
\]
for every $N$-subset $S$. Lemma~\ref{lem:incidence}, applied with $t=2$,
$r=N$ and $n=2N$, gives $q_{ij}=0$ for $i\ne j$. Thus $C_i(\alpha)\wedge C_j(\alpha)=0$ for $i\ne j$, which at a general
point is \eqref{eq:four}.

For \eqref{eq:three}, put $K_S(\varphi)=m^{-3}\bigl(\sum_{i\in
S}y_i^*\varphi-\frac12\sum_iy_i^*\varphi\bigr)$ for $\varphi\in\Lw^3V$.
Under complementation $K_{c(S)}=-K_S$, and a sign of $\sigma$ changes
$y_i^*\varphi$ to $-y_{\pi(i)}^*\varphi$. Hence $K_S(\varphi)$ is
$\Stab(S)$-invariant and equals $x_S^*\Phi_S(\varphi)$ for a linear map
$\Phi=\Phi_S\colon\Lw^3V\to\Lw^3V$ independent of $S$. As before,
$\Phi(f'\wedge\beta)$ restricts to zero on $\ker f'$, and
Lemma~\ref{lem:divisibility} gives $\Phi=\kappa\cdot\mathrm{id}$. At a
general point this is \eqref{eq:three}.
\end{proof}

\begin{remark}\label{rem:whycubic}
Identity \eqref{eq:four} alone does not bound the ranks of the $M_i$: if
$M$ is an invertible symmetric map, $u\in H$ and $M_i=t_iM+\rho_i\,
u\otimes u$, the four vectors in \eqref{eq:four} lie in the span of $Ma$,
$Mb$ and $u$. This is why the cubic identity \eqref{eq:three} is needed.
\end{remark}

\subsection{Excluding ranks above two}
The argument has two stages. First, \eqref{eq:four} shows that for
$d\ge 3$ all images $P_i$ coincide, so that $d=N$ and the $M_i$ are
invertible, and that any two of them differ by a scalar factor and a map
of rank at most one (Lemma~\ref{lem:pairrank}); that is, the family has
the form of Remark~\ref{rem:whycubic}. Second, \eqref{eq:three} forces
two of the scalars to coincide, pair transitivity then forces all of
them to coincide, and this contradicts $\sum_iM_i=0$.

\begin{lemma}\label{lem:pairrank}
Let $A,B\colon H^*\to H$ be symmetric maps of the same rank $d\ge 3$
such that $Ax\wedge Ay\wedge Bx\wedge By=0$ for all $x,y\in H^*$. Then
$\im A=\im B$. If $d\ge 4$, there is a scalar $s\ne 0$ with
$\rank(B-sA)\le 1$.
\end{lemma}

\begin{proof}
If $B$ is a multiple of $A$, or if $d=3$ and $\im A=\im B$, there is
nothing to prove. So we assume that $A$ and $B$ are not proportional,
and that $d\ge 4$ or $\im A\ne\im B$. By Lemma~\ref{lem:proportional}
the vectors $Ax$ and $Bx$ are independent for general $x$; let
$L_x$ be the plane which they span and $\pi_x\colon H\to H/L_x$ the
projection. The rank of $\pi_x\circ A$ is
$\dim(\im A+\C\,Bx)-2$. This is at least two: for $d\ge 4$ this is
clear, and for $d=3$ we have $Bx\notin\im A$ for general $x$, as the
images differ. By hypothesis $\pi_xAy\wedge\pi_xBy=0$ for all $y$, so
Lemma~\ref{lem:proportional} gives a scalar $s_x$ with
$\pi_x\circ B=s_x\,\pi_x\circ A$, that is,
\begin{equation}\label{eq:inLx}
\im(B-s_xA)\subset L_x .
\end{equation}
In particular $\rank(B-s_xA)\le 2$. Choose a minor of order three of $A$
which does not vanish. The corresponding minor of $B-sA$ is a polynomial
of degree three in $s$ which vanishes at $s_x$, so $s_x$ belongs to a
finite set independent of $x$. For a fixed scalar $s$ the inclusion
$\im(B-sA)\subset L_x$ is a closed condition on the irreducible open set
of all $x$ for which $L_x$ is a plane, and these finitely many closed
sets cover a dense subset. Hence one scalar $s$ satisfies
$\im(B-sA)\subset L_x$ for all such $x$.

If $B-sA$ had rank two, its image would be the plane $L_x$ for general
$x$, so $Ax$ would lie in a fixed plane and $\rank A\le 2$. Hence
$\rank(B-sA)\le 1$, and $s\ne 0$ because $\rank B\ge 3$. As $A$ and $B$
are not proportional, $B=sA+\rho\,u\otimes u$ with $\rho\ne 0$ and
$u\in H$. If $u\notin\im A$, then $Bx=0$ forces $Ax=0$ and
$\langle x,u\rangle=0$, so the kernel of $B$ is a hyperplane of the
kernel of $A$ and $\rank B=d+1$, which is not the case. Hence
$u\in\im A$, so $\im B\subset\im A$, and the two images coincide.
\end{proof}

\begin{proposition}\label{prop:rank4}
The common rank satisfies $d\le 2$.
\end{proposition}

\begin{proof}
Suppose $d\ge 3$. By \eqref{eq:four} and Lemma~\ref{lem:pairrank} all
$P_i$, $i\in I$, coincide, and since they span $H$, $d=N\ge 4$ and
every $M_i$, $i\in I$, is invertible. By the same lemma, for $i,j\in I$
we have $M_j=s_{ij}M_i+(\text{rank}\le 1)$ with a scalar $s_{ij}\ne 0$.
The scalar
$s_{ij}$ is unique, since two such expressions would make a nonzero
multiple of $M_i$ of rank at most two. Fix $1\in I$ (after renumbering)
and write $M_i=t_iM_1+R_i$ with $\rank R_i\le 1$, $t_1=1$, $R_1=0$. Each
$t_i\ne 0$ since $M_i$ is invertible. For $i,j\in I$,
$M_i-\frac{t_i}{t_j}M_j=R_i-\frac{t_i}{t_j}R_j$ has rank at most two, while
$M_i-s_{ji}M_j$ has rank at most one; their difference is a multiple of
$M_j$ of rank at most three $<N$, so $s_{ji}=t_i/t_j$ and
$R_i-\frac{t_i}{t_j}R_j$ has rank at most one. Since the $R_i$ are
symmetric of rank at most one, the nonzero ones then all have the same
image line, and the $R_i$ are multiples of a single symmetric rank-one
map.

Let $a,b,e$ be independent vectors in the common kernel of the $R_i$,
which has dimension at least $N-1\ge 3$. For an $N$-subset $S\subset I$,
evaluating \eqref{eq:three} on $a,b,e$ gives, after dividing by the
nonzero vector $M_1a\wedge M_1b\wedge M_1e$,
\[
\sum_{i\in S}t_i^3-\frac12\sum_{i\in I}t_i^3=\kappa\Bigl(\sum_{i\in
S}t_i\Bigr)^3 ;
\]
an exceptional term does not contribute, since $\Lw^3M_{i_0}=0$. If
$\kappa=0$, the left side is independent of $S$, and exchanging one
element shows that all $t_i^3$, $i\in I$, are equal. Since $|I|\ge 7$, two of the $t_i$ coincide at the point considered; as $\rank(M_p-M_q)\le1$ is a closed condition and there are finitely many pairs, one pair $p,q$ satisfies it on all of $X$. If $\kappa\ne 0$, take three disjoint pairs
$\{p_k,q_k\}\subset I$ and an $(N-3)$-subset $F_0\subset I$ disjoint from
them, possible since $|I|\ge 2N-1\ge N+3$. Form the alternating sum of the
identity over the eight sets $F_0\cup\{r_1,r_2,r_3\}$ with
$r_k\in\{p_k,q_k\}$, the sign being $(-1)$ to the number of $r_k=q_k$. The
left side is additive in the choices and contributes zero, while the
right side contributes $6\kappa\prod_k(t_{p_k}-t_{q_k})$. Hence two of
the $t_i$ coincide in this case too.

If $t_p=t_q$ for main indices $p\ne q$, then $M_p-M_q=R_p-R_q$ has rank
at most one. This property is invariant under the monodromy, which acts
on $\{\pm M_i\}$ through $\bar\Pi$, so by pair transitivity
$\rank(M_i-M_j)\le 1$ for all $i,j\in I$. By uniqueness of the scalar,
$t_i/t_j=1$, so $M_i=M_1+R_i$ for all $i\in I$. Then
$0=\sum_{i=1}^mM_i=|I|\,M_1+\sum_{i\in I}R_i+M_{i_0}$, where the last term
is present only if there is an exceptional index. The right side is the
sum of an invertible map and a map of rank at most two, while $N\ge 4$, a
contradiction.
\end{proof}

\section{Excluding rank two}\label{sec:surface}

In this section we show that $d\ne 2$. The argument is geometric. If
$d=2$, the images of the $M_i$ share a line $\ell$, and all summands
$y_i$ map onto one surface $\cY\subset A$ whose Gauss map has degree at
most $4N$ (Section~\ref{ss:surface}). The line $\ell$ is cut out on the
hyperplane $H$ by the tangent plane of an abelian surface
$A_0\subset A$ (Section~\ref{ss:abeliansurface}). The quotient by $A_0$
and the direction of $\ell$ then map $\cY$ onto a product of two curves,
with degrees $a$ and $b$, and counting the points of a Gauss fibre of
$\cY$ along this map gives at least $ab(2N-4)$ points, where
$a,b\ge 2$ (Section~\ref{ss:twocurves}). Finally the ramification of a
double cover shows that $a$ and $b$ are not both equal to two, so that
$ab\ge 6$ (Section~\ref{ss:ramification}). The two bounds
$4N\ge 6(2N-4)$ are incompatible for $N\ge 4$.

The core of the argument is the count in Lemma~\ref{lem:count}. The
construction of the abelian surface in Lemma~\ref{lem:K} is more
technical, and its proof may be skipped at first reading.

\begin{remark}\label{rem:ranktwoexample}
Rank two cannot be excluded by the identities of
Lemma~\ref{lem:forms} alone. Let $N\ge 4$, $H=\C e\oplus\C^{N-1}$,
let $t_1,\dots,t_{2N}$ be general numbers, $p(z)=\prod_i(z-t_i)$, and
\[
M_i=b_i\,e\otimes e+a_i\,v_i\otimes v_i,\qquad
a_i=\frac{1}{p'(t_i)},\quad b_i=t_i-\frac{1}{2N}\sum_jt_j,\quad
v_i=(1,t_i,\dots,t_i^{N-2}).
\]
Since $\sum_ia_it_i^k=0$ for $0\le k\le 2N-2$, we have $\sum_iM_i=0$
and $\sum_i\Lw^2M_i=\sum_ia_ib_i\,(e\wedge v_i)\otimes(e\wedge v_i)=0$.
All images contain $e$, which gives \eqref{eq:four}, and
\eqref{eq:three} holds with $\kappa=0$. Every sum $D_S$ over an
$N$-subset is invertible: $\sum_{i\in S}b_i\ne 0$ for general $t_i$, the determinant of $D_S$ is for each $S$ a polynomial in the $t_i$, and for real $t_i$ ordered so that the elements of $S$ occupy every
second position the numbers $a_i$, $i\in S$, have the same sign, so
that $\sum_{i\in S}a_iv_i\otimes v_i$ is definite. These maps of rank
two do not come from a Gauss fibre, but they show that the geometry of
the surface $\cY$ is needed.
\end{remark}

Assume $d=2$. The planes $P_i$, $i\in I$, are pairwise distinct: if two
of them coincided, all would coincide by pair transitivity, whereas
they span $H$ of dimension $N\ge 4$. If $P_i\cap P_j=0$ for some $i\ne j$, then
for general $a,b$ the four vectors in \eqref{eq:four} are independent.
Hence any two planes meet in a line, and since they span $H$ of dimension
$N\ge 4$, Lemma~\ref{lem:config} gives a common line
\[
\ell=\bigcap_{i\in I}P_i .
\]

\subsection{The surface}\label{ss:surface}
\begin{lemma}\label{lem:signs}
Some element of $\Pi$ has sign one, and the image $\bar\Pi^+$ of the subgroup
$\Pi^+$ of elements of sign zero acts transitively on $I$.
\end{lemma}

\begin{proof}
Suppose all signs are zero. Then $L_S(\alpha)$, defined in the proof of
Lemma~\ref{lem:forms}, is $\Stab(S)$-invariant, so $L_S(\alpha)=
x_S^*\Psi(\alpha)$ with $\Psi=\mu\cdot\mathrm{id}$ by
Lemmas~\ref{lem:descent} and~\ref{lem:divisibility}. Since
$D_{c(S)}=-D_S$, the pullback $x_{c(S)}^*\alpha=x_S^*\alpha$ for
$\alpha\in\Lw^2V$, while $L_{c(S)}=-L_S$. As $\Lw^2D_S\ne 0$, we get
$\mu=0$ and $L_S=0$ for all $S$. Then $C_i=L_{R\cup\{i\}}-L_{R\cup\{j\}}+
C_j=C_j$ for all $i,j$, and $\sum C_i=0$ gives $C_i=0$, so $\rank
M_i\le 1$, a contradiction.

The group $\bar\Pi$ is transitive on unordered pairs of $I$, hence primitive
on $I$. The normal subgroup $\bar\Pi^+$ of index at most two is therefore
transitive or trivial on $I$. If it were trivial, every element of $\Pi^+$
would act trivially on labels, so $\Pi^+$ would be trivial by faithfulness
and $|\Pi|\le 2$, contradicting transitivity on $v>2$ labels.
\end{proof}

Fix a main index $i$. By Lemma~\ref{lem:signs} the $\Pi$-conjugates
$y_i\circ\sigma$ are exactly the $2|I|$ morphisms $\pm y_j$, $j\in I$.
They are pairwise distinct: $y_j\ne\pm y_k$ for $j\ne k$ since $P_j\ne
P_k$, and $y_j\ne -y_j$ since $y_j$ is not constant. Let $\cY$ be the closure
of the image of $y_i$. It is an irreducible surface, since $\rank dy_i=2$
at a general point, and it is the closure of the image of each $\pm y_j$;
in particular $\cY=-\cY$. At a general point $\xi$, the tangent plane of $\cY$
at $\pm y_j(\xi)$ is $P_j(\xi)$.

Let $\cN_\cY\subset A\times\PP(V)$ be the conormal variety of $\cY$, the
closure of the set of $(y,[f'])$ with $y\in \cY_{\mathrm{reg}}$ and
$f'|_{T_y\cY}=0$. It is irreducible of dimension $2+(g-3)=N$. The morphism
$\xi\mapsto(y_i(\xi),\varpi(\xi))$ maps $X$ into $\cN_\cY$, since
$f$ annihilates $P_i\subset\ker f$, and its image has dimension $N$.
Hence it is dense, the projection $\cN_\cY\to\PP(V)$ is generically finite,
and its general fibre over $[f]$ is
\[
\{\pm y_j(\xi):j\in I\},\qquad\text{of cardinality } n_\cY=2|I|\le 4N,
\]
for any $\xi$ over $[f]$. Two distinct points of a general fibre with the
same tangent plane are negatives of each other.

\subsection{An abelian surface}\label{ss:abeliansurface}
\begin{lemma}\label{lem:K}
There is an abelian surface $A_0\subset A$ such that, with $W_0=T_0A_0$, the
line $\ell$ equals $W_0\cap H$ at a general point.
\end{lemma}

\begin{proof}
\emph{The line.} We first show that $\ell$, as a function of the
hyperplane, moves in a pencil of lines. The line $\ell(\xi)\in\PP(W)$
is $\Pi$-invariant, so it
descends to a rational map $\PP(V)\dashrightarrow\PP(W)$. We compute its
derivative at a general point, identifying $T_\xi X$ with $H^*$. For
$\zeta\in\ker M_i$ the point $y_i(\xi)$ does not move to first order in
the direction $\zeta$, so neither does the tangent plane $P_i$ of the
smooth surface $\cY$ there. Since $\ell\subset P_i$, the derivative of
$\ell$ in the direction $\zeta$ is a homomorphism $\ell\to P_i/\ell$.

Choose main indices $i_1,\dots,i_{N-1}$ such that the lines
$P_{i_r}/\ell$ form a basis of $H/\ell$, and let $\zeta_1,\dots,
\zeta_{N-1}$ be the dual basis of $(H/\ell)^*=\Ann\ell\subset H^*$. Then
$\zeta_k$ annihilates $P_{i_r}$ for $r\ne k$, and there are at least two
such $r$. The derivative of $\ell$ along $\zeta_k$ therefore takes values
in $(P_{i_r}/\ell)\cap(P_{i_s}/\ell)=0$ for two distinct $r,s$. So the
derivative vanishes on the hyperplane $\Ann\ell$ of $H^*$, and the image
of the map $\ell$ is a point or a curve $\Gamma\subset\PP(W)$. It is not
a point, since a fixed line cannot lie in a general hyperplane $\ker f$.

It remains to see that the curve $\Gamma$ is a line. The incidence $\{(z,[f']):z\in\tilde\Gamma,\ f'(z)=0\}$ over the
normalization $\tilde\Gamma$ is irreducible, being a projective bundle
over $\tilde\Gamma$, and its projection to $\PP(V)$ is generically
finite of degree $\deg\Gamma$. The map $[f]\mapsto(\ell,[f])$ is a
rational section, so $\deg\Gamma=1$. Thus $\Gamma=\PP(W_0)$ for a
two-dimensional subspace $W_0\subset W$, and $\ell=W_0\cap\ker f$.

\emph{The abelian subvariety.} At a general $y=y_i(\xi)\in \cY$, the space
$T_y\cY+W_0=P_i+W_0$ has dimension three, since $P_i\cap W_0=\ell$. Consider the
incidence of pairs $(y,[u])$ with $y\in \cY$ general and $u$ annihilating
$T_y\cY+W_0$. It has dimension $2+(g-4)=g-2$ and maps to $\PP(\Ann W_0)$, of
dimension $g-3$. Hence through a general point of the incidence passes a
curve along which $[u]$ is fixed, giving an irreducible curve $Z\subset
\cY$ such that $u$ annihilates the tangent planes of $\cY$, and in particular
the tangent lines of $Z$, along $Z$.

Let $\tilde Z$ be the normalization of $Z$. The abelian subvariety $A_Z$
generated by the differences of points of $Z$ is the image of the
homomorphism $\Alb(\tilde Z)\to A$ induced by $\tilde Z\to A$. Its
tangent space is the image of the dual of $H^0(\tilde Z,\Omega^1)$, which
is spanned by the images of the tangent vectors of $\tilde Z$ since no
nonzero one-form vanishes on all of them. Hence $u$ annihilates
$T_0A_Z\ne 0$. There are only countably many abelian subvarieties of
$A$. Let $\Omega\subset\PP(\Ann W_0)$ be the closure of the image of the
incidence, and let $A_0$ be the sum of all abelian subvarieties whose
tangent space is annihilated by every $u\in\Omega$. For a positive
dimensional abelian subvariety $B'$ not contained in $A_0$, the set of
$u\in\Omega$ annihilating $T_0B'$ is a proper closed subset. A very
general $u\in\Omega$ avoids these countably many subsets, and for such
$u$ we get $A_Z\subset A_0$. In particular $A_0\ne 0$.

For a general $y$, every $[u]$ annihilating $T_y\cY+W_0$ lies in $\Omega$,
so $T_0A_0\subset T_y\cY+W_0$. Applying this at the points $y_i(\xi)$ for all
main $i$ and a general $\xi$ gives $T_0A_0\subset\bigcap_{i\in I}(P_i+W_0)$.
The spaces $(P_i+W_0)/W_0\simeq P_i/\ell$ are distinct lines in $W/W_0\simeq
H/\ell$, so the intersection is $W_0$ and $T_0A_0\subset W_0$. If $A_0$ were an
elliptic curve, each curve $Z$ belonging to a very general $u$ would
generate $A_0$ and hence be a
translate of $A_0$. Then a translate of $A_0$ contained in $\cY$ would
pass through a very general point of $\cY$, hence through every point, and
$T_0A_0$ would lie in the tangent plane $P_i\subset\ker f$ at a general
point, which is impossible for a fixed line. Hence $A_0$ is an abelian
surface with $T_0A_0=W_0$.
\end{proof}

\subsection{Two maps to curves}\label{ss:twocurves}
Let $q\colon A\to A/A_0$ be the quotient. The differential of $q$ maps
$T_y\cY=P_i$ onto the line $(P_i+W_0)/W_0$, so $q(\cY)$ is a curve; let $C$ be its
normalization. The images of the $P_i$ span $W/W_0$, so $C$ generates $A/A_0$
up to translation, and pullback of one-forms identifies $\Ann W_0=(W/W_0)^*$
with a $(g-2)$-dimensional space of holomorphic one-forms on $C$.

For a general $y\in \cY$ put $t(y)=T_y\cY\cap W_0\in\PP(W_0)$, which is the line
$\ell$ at $y=y_i(\xi)$. The rational map $(q,t)\colon \cY\dashrightarrow
C\times\PP(W_0)$ is dominant. Otherwise $t$ would be constant on every
irreducible component of the
fibres of $q$, which are curves contained in translates of $A_0$. The
tangent line of such a curve lies in $T_y\cY\cap W_0=t(y)$, so it would be
constant along the curve, and the curve would be a translate of an
elliptic curve in $A_0$. There are countably many such elliptic curves, so
$t$ would be constant on $\cY$, contradicting the fact that $\ell$ varies.

Let $\cY'\to \cY$ be a resolution on which $q$ and $t$ are morphisms, and let
$\cY'\to C'\to\PP(W_0)$ be the Stein factorization of $t$, with $C'$ a smooth
curve and $C'\to\PP(W_0)$ finite of degree $b$. The induced morphism
$\cY'\to C\times C'$ is dominant and generically finite; let $a$ be its
degree. Over a general $t_0\in\PP(W_0)$ lie $b$ points of $C'$, and over
each of them a smooth irreducible curve $F\subset \cY'$, finite of degree
$a$ over $C$.

\begin{lemma}\label{lem:count}
One has $b\ge 2$ and $n_\cY\ge ab(2N-4)$.
\end{lemma}

\begin{proof}
Fix a general $t_0\in\PP(W_0)$ and a nonzero linear form $\varphi_0$ on $W_0$
with kernel $t_0$. The covectors $f'$ with $f'|_{W_0}=\varphi_0$ form an
affine space $\mathbb{A}_{t_0}$ modelled on $\Ann W_0$, and their classes
form an open subset of the hyperplane of $\PP(V)$ consisting of the
$[f']$ with $t_0\subset\ker f'$. Every $[f']\in\PP(V)$ with
$f'|_{W_0}\ne 0$, in particular every general $[f']$, lies in exactly one
such hyperplane, namely for $t_0=W_0\cap\ker f'$, so a general point of
$\mathbb{A}_{t_0}$, for general $t_0$, is a general point of $\PP(V)$. If
$y$ lies in the conormal fibre over $[f']\in\mathbb{A}_{t_0}$, then
$t(y)\subset\ker f'\cap W_0=t_0$, so $y$ lies on one of the curves $F$
over $t_0$.

\emph{The inequality $b\ge 2$.} On one curve $F$ over $t_0$ consider the
open set of ordered pairs $(y,y')$ whose tangent planes have distinct
images in $W/W_0$. Since $T_y\cY$ is spanned by $t_0$ and a vector with
nonzero image in $W/W_0$, the conditions $f'\perp T_y\cY$ and $f'\perp
T_{y'}\cY$ on $f'\in\mathbb{A}_{t_0}$ are two independent affine equations.
Hence the incidence of such triples $(y,y',f')$ is an affine bundle over
an irreducible base, and is irreducible. Its projection to
$\mathbb{A}_{t_0}$ has finite general fibres, and whenever it is dominant
the monodromy of the
corresponding finite cover is transitive on its general fibre.

Suppose $b=1$. Then the whole conormal fibre over a general $[f']$ lies
on $F$, and the fibre of the incidence consists of the ordered pairs of
fibre points with distinct projected tangent lines. Since $H/\ell\to W/W_0$
is an isomorphism and the lines $P_j/\ell$ are distinct, these are the
pairs $(\epsilon y_j(\xi),\epsilon'y_k(\xi))$ with $j\ne k$ and
$\epsilon,\epsilon'\in\{\pm 1\}$. In particular the projection is
dominant. The product $\epsilon\epsilon'$ does
not depend on the choice of $\xi$ over $[f']$, because changing $\xi$
multiplies both signs by the same factor. Over a dense open subset of
$\mathbb{A}_{t_0}$ the projection of the incidence is finite \'etale,
and there the product $\epsilon\epsilon'$ is a locally constant
function on the incidence, since the points $y_j(\xi)$ and their
negatives vary continuously and stay distinct. As the incidence is
irreducible, this open part is connected and the function is constant.
But both values occur, a contradiction. So $b\ge 2$.

\emph{The counting.} The one-forms on $C$ coming from $\Ann W_0$ form a
linear system of dimension $g-3$ with fixed part $B_0$. The line bundle
$K_C(-B_0)$ has at least $g-2$ sections and is special, since $B_0$ is
effective. Clifford's theorem gives $e=\deg(K_C-B_0)\ge 2(g-3)=2N-4$. For
a general $f_0\in\Ann W_0$, the divisor of the corresponding one-form is
$B_0+c_1+\dots+c_e$ with distinct moving zeros $c_r$, which avoid any
given finite set, in particular the branch points of the curves $F$
over $t_0$ and the images of the points where the preceding
constructions degenerate. Over each $c_r$ lie $a$ points of each curve
$F$.

Choose $f_1\in V$ with $\ker(f_1|_{W_0})=t_0$, and put $f_s=f_0+sf_1$. For
$s\ne 0$, $[f_s]$ lies in the hyperplane attached to $t_0$, and $f_s$
annihilates $t_0$. Let $\tau$ be a nowhere vanishing local tangent field
of $F$ near a lift $y$ of some $c_r$, and consider
$\Phi(y',s)=f_s(\tau_{y'})$. At $s=0$, $\Phi(\cdot,0)$ is the pullback to
$F$ of the one-form $f_0$ on $C$, which has a simple zero at $y$ because
$F\to C$ is unramified there. By the implicit function theorem the zero
continues to a zero $y(s)$ of $\Phi(\cdot,s)$ for small $s$. At $y(s)$
the covector $f_s$ annihilates $t_0$ and $\tau$, which span the tangent
plane of $\cY$. So $y(s)$ lies in the conormal fibre over $[f_s]$. Doing this
for all $ab\,e$ lifts and choosing $f_0,f_1$ and small $s$ general, we
obtain $ab\,e$ distinct points in the conormal fibre over $[f_s]$. The
admissible choices of $t_0$, $f_0$, $f_1$ and $s$ contain a nonempty open
set in the analytic topology, on which $(f_0,f_1,s)\mapsto f_0+sf_1$ is a
submersion; so the points $[f_s]$ are not confined to a proper Zariski
closed subset of $\PP(V)$, and the conormal fibre over $[f_s]$ is a
general one. Hence
$n_\cY\ge ab\,e\ge ab(2N-4)$.
\end{proof}

\begin{lemma}\label{lem:a1}
One has $a\ge 2$.
\end{lemma}

\begin{proof}
Suppose $a=1$. Then $\cY'\to C\times C'$ is birational, and the inverse
rational map $C\times C'\dashrightarrow \cY\subset A$ extends to a morphism,
which has the form $(c,c')\mapsto u(c)+v(c')$ for morphisms $u,v$.
Since $q$ factors through $C$, the composition $q\circ v$ is constant, so
$v$ takes values in a translate of $A_0$; moving a constant from $v$ to
$u$ we may assume that $v$ takes values in $A_0$. Its derivative at $c'$ lies in
the line $t(c')$. Fix a general $c\in C$ and a general $t_0$, and let
$c'_1,\dots,c'_b$, $b\ge 2$, be the points over $t_0$. The points
$u(c)+v(c'_k)$ are distinct, avoid the image of the exceptional locus of
$\cY'\to C\times C'$, and have the same tangent plane $du(T_cC)+t_0$. A
covector annihilating this plane gives a general conormal fibre
containing all of them, so they are negatives of each other. This forces
$b=2$ and $q(u(c)+v(c'_1))=-q(u(c)+v(c'_2))$, while both equal
$q(u(c))$. Hence $2q(u(c))$ is constant, which is impossible since $c$
varies on the curve $C$.
\end{proof}

\subsection{Ramification}\label{ss:ramification}
By Lemmas~\ref{lem:count} and~\ref{lem:a1} we have $a\ge 2$ and
$b\ge 2$. We now show that they are not both equal to two. Let
$p\colon\cY'\to C$ and $r\colon\cY'\to C'$ be the two morphisms, let
$\lambda\colon C'\to\PP(W_0)$ be the finite morphism of degree $b$, so
that $t=\lambda\circ r$, and let $\varrho\colon\cY'\to\cY\subset A$ be the
resolution.

\begin{lemma}\label{lem:doublecover}
Let $\lambda\colon C'\to\PP^1$ be a double cover of smooth connected
projective curves, with involution $\iota$, let $h$ be the genus of
$C'$, and let $1\le k<3(h+1)$. Let $s$ be a section of
$\lambda^*\mathcal O(k)$ whose derivative vanishes at every
ramification point of $\lambda$, when $s$ is written in a local frame of
$\mathcal O(k)$ pulled back from $\PP^1$. Then $\iota^*s=s$.
\end{lemma}

\begin{proof}
The condition does not depend on the frame, because the derivative of a
function pulled back from $\PP^1$ vanishes at a ramification point. At
such a point choose a local coordinate $w$ on $C'$ such that $w^2$ is a
coordinate on $\PP^1$; then $\iota$ acts by $w\mapsto -w$. In a frame
pulled back from $\PP^1$ the section $s-\iota^*s$ is an odd function of
$w$ without linear term, so it vanishes to order at least three. There
are $2h+2$ ramification points, and the degree of
$\lambda^*\mathcal O(k)$ is $2k<3(2h+2)$. Hence $s-\iota^*s=0$.
\end{proof}

\begin{lemma}\label{lem:ramification}
If $b=2$, then $a\ge 3$.
\end{lemma}

\begin{proof}
Let $h$ be the genus of $C'$. We suppose that $b=2$ and $a<3(h+1)$ and
derive a contradiction; this gives $a\ge 3(h+1)\ge 3$.

\smallskip\noindent\emph{Injectivity.} There is a dense open subset
$\cY'_0\subset\cY'$ on which $\varrho$ is an isomorphism onto an open subset
of the smooth locus of $\cY$, and such that two distinct points of
$\cY'_0$ with the same image in $C$ have distinct tangent planes
$T_{\varrho(\cdot)}\cY$. Indeed, the pairs $(y,[f'])\in\cN_\cY$ with $y$
smooth and $[f']$ in the dense open subset of $\PP(V)$ over which the
fibres of $\cN_\cY$ are as described in Section~\ref{ss:surface} form a
dense open subset of $\cN_\cY$, and its image contains a dense open
subset $\cY_0$ of $\cY$; we may assume that $2q(y)\ne 0$ for
$y\in\cY_0$, since the curve $q(\cY)$ contains only finitely many points
of order two. Let $y\ne y'$ be points of $\cY_0$ with the same tangent
plane and $q(y)=q(y')$. Choose $[f']$ as above with
$(y,[f'])\in\cN_\cY$. Then $f'$ annihilates $T_{y'}\cY$, so $y'$ lies in
the same fibre, and by Section~\ref{ss:surface} two distinct points of
this fibre with the same tangent plane are negatives of each other.
Thus $q(y)=q(y')=-q(y)$, which is excluded.

\smallskip\noindent\emph{A section on a fibre of $p$.} Fix a general
point $c\in C$, a local coordinate $u$ on $C$ at $c$, and a complement
$W'$ of $W_0$ in $W$. The fibre $G=p^{-1}(c)$ is a smooth curve,
possibly disconnected, along which $p$ is smooth. The morphism $(p,r)$
is generically finite of degree $a$ and contracts curves over finitely
many points of $C\times C'$ only, so for general $c$ the restriction
$r_G\colon G\to C'$ is finite, hence flat, of degree $a$.

The curve $\varrho(G)$ lies in a fibre of $q$, a translate of $A_0$, and at a
general point of $\cY'$ the tangent line of such a curve is
$T_y\cY\cap W_0=t$. So $d\varrho$ maps the kernel of $dp$ into the line $t$,
first at general points and then, the condition being closed, wherever
$p$ is smooth. For $x\in G$ choose a tangent vector $\vartheta$ of
$\cY'$ at $x$ with $dp(\vartheta)=\partial_u$. By what we have said, the
class of the $W_0$-component of $d\varrho(\vartheta)$ in $W_0/t(x)$ does not
depend on the choice of $\vartheta$. The lines $W_0/t$ form the
universal quotient bundle on $\PP(W_0)$, which is isomorphic to
$\mathcal O(1)$, so we obtain a section
\[
n\in H^0\bigl(G,r_G^*\lambda^*\mathcal O(1)\bigr).
\]
The $W'$-component of $d\varrho(\vartheta)$ is the derivative at $c$ of the
map $C\to A/A_0$ in the direction $\partial_u$, read in
$W'\simeq W/W_0$. It is the same for all $x\in G$, and it is not zero
for general $c$. Consequently, for $x\in G\cap\cY'_0$ the tangent plane
of $\cY$ at $\varrho(x)$, which is spanned by $t(x)$ and $d\varrho(\vartheta)$, is
determined by $t(x)$ and $n(x)$.

\smallskip\noindent\emph{Symmetric functions.} The sheaf
$(r_G)_*\mathcal O_G$ is locally free of rank $a$ on $C'$, and
multiplication by $n$ is a homomorphism from it to its twist by
$\lambda^*\mathcal O(1)$. The coefficients of its characteristic
polynomial are sections
\[
s_k\in H^0\bigl(C',\lambda^*\mathcal O(k)\bigr),\qquad 1\le k\le a .
\]
Over a point $c'$ above which $r_G$ is unramified, $s_k(c')$ is, up to
sign, the $k$-th elementary symmetric function of the values of $n$ at
the $a$ points of $G$ over $c'$; these values lie in the line
$W_0/\lambda(c')$.

\smallskip\noindent\emph{Behaviour at the ramification points of
$\lambda$.} Let $c'_0$ be a ramification point of $\lambda$. Choose a
basis $e_1,e_2$ of $W_0$ and an affine coordinate $z$ on $\PP(W_0)$,
vanishing at $\lambda(c'_0)$, such that the point with coordinate $z$
is the line spanned by $e_1+ze_2$, and a local coordinate $w$ on $C'$
at $c'_0$ with $z\circ\lambda=w^2$. The linear form
$(h_1,h_2)\mapsto h_2-zh_1$ on $W_0$ vanishes on that line and gives a
frame of $\mathcal O(1)$ near $\lambda(c'_0)$.

We claim that at every point $x$ of $G$ over $c'_0$ there are local
analytic coordinates $(u,v)$ on $\cY'$, with $u$ pulled back from $C$,
such that
\[
w\circ r=v^m,\qquad\text{hence}\qquad z\circ t=v^{2m},
\]
for an integer $m\ge 1$. Indeed, there are finitely many ramification
points, and $r^{-1}(c'_0)$ is a divisor on the smooth surface $\cY'$.
For general $c$ the curve $G$ avoids the components of this divisor
which do not dominate $C$ and the singular points of its support, and
it is transverse to the components which it meets. Near $x$ we then
have $w\circ r=\varepsilon\,\epsilon^m$, where $\epsilon$ is a local
equation of the component through $x$, $m$ is its multiplicity and
$\varepsilon$ is a unit, and we put $v=\varepsilon^{1/m}\epsilon$; by
transversality $(u,v)$ are coordinates.

Lift $\varrho$ near $x$ to a map to $W$, and let $\chi_1,\chi_2$ be the coordinates
of its $W_0$-component in the basis $e_1,e_2$. The vector field
$\partial_v$ is tangent to the fibres of $p$, so $d\varrho(\partial_v)$ lies
in $t$, that is,
\[
\partial_v\chi_2=z\,\partial_v\chi_1 .
\]
Taking $\vartheta=\partial_u$, the section $n$ is given in our frame by
$n=\partial_u\chi_2-z\,\partial_u\chi_1$. Since $z=v^{2m}$ does not depend on
$u$, differentiating the first relation with respect to $u$ gives
$\partial_u\partial_v\chi_2=z\,\partial_u\partial_v\chi_1$, and therefore
\[
\partial_vn=-(\partial_vz)\,\partial_u\chi_1=-2m\,v^{2m-1}\,\partial_u\chi_1 .
\]
Thus on $G$ near $x$ we have $n=n(x)+O(v^{2m})=n(x)+O(|w\circ r|^2)$.
This holds at every point of $G$ over $c'_0$, whether or not $r_G$ is
ramified there. So for $c'$ near $c'_0$ the values of $n$ at the points
of $G$ over $c'$ differ from its values at the points over $c'_0$ by
$O(|w|^2)$, and the same holds for their symmetric functions. Being
holomorphic, $s_k$ has vanishing derivative at $c'_0$ in our frame.

\smallskip\noindent\emph{Conclusion.} Since $k\le a<3(h+1)$,
Lemma~\ref{lem:doublecover} gives $\iota^*s_k=s_k$ for all $k$. Let
$c'\in C'$ be general. Then $\iota(c')\ne c'$, the points of $G$ over
$c'$ and over $\iota(c')$ lie in $\cY'_0$, and $r_G$ is unramified
there. As $\lambda(c')=\lambda(\iota(c'))$, the values of $n$ at these
points lie in the same line, and the two characteristic polynomials
coincide. So there are points $x$ over $c'$ and $x'$ over $\iota(c')$
with $n(x)=n(x')$. They are distinct, they have the same image $c$ in
$C$ and the same image under $t$, hence the same tangent plane. This
contradicts the injectivity established above.
\end{proof}

By Lemmas~\ref{lem:count}, \ref{lem:a1} and~\ref{lem:ramification},
$a,b\ge 2$ and $(a,b)\ne(2,2)$, so $ab\ge 6$ and
\[
4N\ge n_\cY\ge ab\,(2N-4)\ge 6(2N-4),
\]
that is, $N\le 3$. We conclude:

\begin{proposition}\label{prop:rank2}
For $N\ge 4$ the common rank satisfies $d\ne 2$.
\end{proposition}

\section{Rank one and the proof of the graph criterion}\label{sec:rankone}

\begin{proposition}\label{prop:rank1}
Assume $g\ge 5$ and the hypothesis of Theorem~\ref{thm:graph}. Then
$(A,\Theta)$ is the Jacobian of a smooth nonhyperelliptic curve.
\end{proposition}

\begin{proof}
By Propositions~\ref{prop:rank4} and~\ref{prop:rank2}, $d\le 1$, and
$d=1$ because the images $P_i$ span $H$. Then each $M_i$, including an exceptional one, has rank at most
one. By \eqref{eq:additive}, $[m]\circ x_S-\sum_{i\in S}y_i$ is constant,
so Lemma~\ref{lem:curvesum} shows that $(A,\Theta)$ is the Jacobian of a
smooth curve. The curve is not hyperelliptic, because the Gauss degree
$\binom{2N}{N}$ differs from $2^N$ (Section~\ref{sec:forward}).
\end{proof}

\subsection*{Conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:graph}]
The forward implication is proved in Section~\ref{sec:forward}. The
converse is Proposition~\ref{prop:rank1} for $g\ge 5$ and
Proposition~\ref{prop:dim4} in Appendix~\ref{sec:dim4} for $g=4$.
\end{proof}

\section{Comparing the criteria}\label{sec:compare}

\begin{corollary}[Graph and type $A$]\label{cor:compare}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
variety of dimension $g\ge 5$. The following conditions are equivalent.
\begin{enumerate}
\item The difference graph $\cD_f$ is isomorphic to $J(2g-2,g-1)$ for
general $[f]$.
\item For some symmetric translate of $\Theta$ the Tannaka group
$G(\delta_\Theta)$ is connected and semisimple, with universal cover
$\SL_{2N}$ and representation $E=\bigwedge^N\C^{2N}$.
\end{enumerate}
\end{corollary}

\begin{proof}
The difference graph does not change when $\Theta$ is translated. If (1)
holds, $(A,\Theta)$ is the Jacobian of a nonhyperelliptic curve by
Theorem~\ref{thm:graph}, and (2) holds by the computation of Weissauer
\cite{We} recalled in \cite[Example 4.1.1]{Kr2}. Conversely, if (2)
holds, $(A,\Theta)$ is a Jacobian by Theorem~\ref{thm:tannaka}. The
dimension of $E$ is the Euler characteristic of $\delta_\Theta$, which is
invariant under translation. For a hyperelliptic Jacobian it equals
$\binom{2N}{N}-\binom{2N}{N-2}$, the dimension of the primitive part
$\bigwedge^N_0\C^{2N}$, which is smaller than $\binom{2N}{N}$. Hence the
curve is not hyperelliptic, and (1) holds by Theorem~\ref{thm:graph}.
\end{proof}

\begin{corollary}[Completing a symmetric product to a theta
divisor]\label{cor:complete}
Let $Y\subset A$ be as in Theorem~\ref{thm:wedge} with $2d=g+1$, and let
$C\subset A$ be the curve supplied by that theorem. Then the reduced sum
\[
\Theta_Y=Y+\underbrace{C+\dots+C}_{d-2}
\]
is a theta divisor of a principal polarization on $A$, namely the one
induced by the curve $C$. Its general
difference graph is $J(2g-2,g-1)$, and a symmetric translate of it
satisfies condition (2) of Corollary~\ref{cor:compare}.
\end{corollary}

\begin{proof}
By Corollary~\ref{cor:bound} the homomorphism $J(C)\to A$ induced by the
embedding of $C$ is an isomorphism, and it identifies $Y$ with a
translate of $W_d(C)$. Hence it identifies $\Theta_Y$ with a translate of
$W_{2d-2}(C)=W_{g-1}(C)$, since every effective divisor of degree $2d-2$
is the sum of effective divisors of degrees $d$ and $d-2$. This is a
theta divisor of the canonical polarization of $J(C)$. The gonality of
$C$ is $d+1\ge 4$, so $C$ is not hyperelliptic, and the assertions follow
from Theorem~\ref{thm:graph} and Corollary~\ref{cor:compare}.
\end{proof}

\begin{remark}[Additive labels and second fundamental forms]%
\label{rem:addsecond}
Let $(A,\Theta)$ be the Jacobian of a nonhyperelliptic curve, with the
notation of Section~\ref{sec:forward}. At a general point over $[f]$
the differentials of the sheets are $D_S=\sum_{i\in S}M_i$, where
$M_i=a_i\,u_i\otimes u_i$ is the differential of the point $p_i$; here
$a_i\ne 0$, and $u_i\in H=\ker f$ spans the line corresponding to the
point $p_i$ of the canonical curve; the constant $a_i$ depends on the
choice of $u_i$. For every $S$ the vectors $u_j$,
$j\in S$, form a basis of $H$ by the general position theorem, so for
$i\in S$ the vector
$D_S^{-1}u_i$ is $1/a_i$ times the element of the dual basis which
corresponds to $u_i$. Since $\sum_jM_j=0$, we have $D_{c(S)}=-D_S$.
Hence, for all $S$ and $i$,
\[
\langle D_S^{-1}u_i,u_i\rangle=
\begin{cases}\ \ 1/a_i&\text{if }i\in S,\\-1/a_i&\text{if }i\notin S.\end{cases}
\]
Thus the square of the second fundamental form of $\Theta$ in the
direction $u_i$ takes the same value at all points of the Gauss fibre,
in accordance with Proposition~\ref{prop:gaussquartic} and with the
fact that the canonical curve lies in $B_4$; and the two opposite
values of the form itself distinguish the vertices $S$ of the Johnson
graph which contain $i$ from those which do not. This relates the additive labels of this part to the
quartic criterion of Part~\ref{part:quartic} on a Jacobian; a stronger
form is Theorem~\ref{thm:fayjohnson}. The remark itself gives no
relation between the two criteria for other principally polarized
abelian varieties; for such a relation see Proposition~\ref{prop:graphquartic} and, in both directions for $g\ge5$, Proposition~\ref{prop:gf-compare}.
\end{remark}

On a Jacobian the forms of Remark~\ref{rem:addsecond} determine the
points of the curve.

\begin{proposition}[Recovery of a canonical hyperplane section]%
\label{prop:recovery}
Let $(A,\Theta)$ be the Jacobian of a nonhyperelliptic curve $C$ of
genus $g\ge 4$, let $[f]$ be general and $H=\ker f$, and for a sheet
$x_S$ over $[f]$ let $q_S(x)=\langle D_S^{-1}x,x\rangle$, a quadratic
form on $H$. Then the common zeros in $\PP(H)$ of the quartics
$q_S^2-q_T^2$, for all $S$ and $T$, form a reduced scheme, which
consists of the $2N$ points $[u_1],\dots,[u_{2N}]$ of the canonical
curve on the hyperplane $\PP(H)$. Consequently $B_4\cap\PP(H)$ is the
canonical hyperplane section, as a scheme.
\end{proposition}

\begin{proof}
Replacing $u_i$ by a multiple we may assume $a_i=1$ in
Remark~\ref{rem:addsecond}, so that $D_S=\sum_{i\in S}u_i\otimes u_i$
and $\sum_{i=1}^{2N}u_i\otimes u_i=0$. Any $N$ of the vectors $u_i$
form a basis of $H$. We use the coordinates $x_1,\dots,x_N$ with
respect to the basis $u_1,\dots,u_N$ and write
$u_{N+j}=w_j=(w_{ij})_i$ for $1\le j\le N$. Then $\sum_jw_jw_j^t=-1$,
so the matrix $(w_{ij})$ is invertible with inverse $-(w_{ji})$; in
particular $w_j^tw_j=-1$. All minors of $(w_{ij})$ are different from
zero, because a minor with rows $I$ and columns $J$ is, up to sign, the
determinant of the vectors $u_i$, $i\notin I$, and $w_j$, $j\in J$.
For $S_0=\{1,\dots,N\}$ we have $q_{S_0}=Q$ with $Q(x)=\sum_ix_i^2$.
Let $S_{ij}$ be obtained from $S_0$ by replacing $i$ with $N+j$, and put
$L_j(x)=w_j^tx$. The matrix of $D_{S_{ij}}$ is $1-e_ie_i^t+w_jw_j^t$,
and one checks, using $w_j^tw_j=-1$, that its inverse is
$1-w_{ij}^{-1}(e_iw_j^t+w_je_i^t)$. Hence
\[
q_{S_{ij}}=Q-\frac{2x_iL_j}{w_{ij}},\qquad
q_{S_{ij}}^2-Q^2=\frac{4}{w_{ij}^2}\,x_iL_j\bigl(x_iL_j-w_{ij}Q\bigr).
\]
Let $x\ne 0$ be a common zero of these quartics, and let $I$ be the set
of the $i$ with $x_i\ne 0$ and $J$ the set of the $j$ with
$L_j(x)\ne 0$; neither is empty. If $Q(x)=0$, we would get
$x_iL_j(x)=0$ for all $i,j$, which is not the case. So $Q(x)\ne 0$ and
$w_{ij}=x_iL_j(x)/Q(x)$ for $i\in I$, $j\in J$. This submatrix has rank
one, and since no minor of order two vanishes, $I$ or $J$ has one
element. In the first case $x$ is proportional to some $u_i$ with
$i\le N$; in the second, the vector $(L_j(x))_j$ has only one nonzero entry, and $x$
is proportional to some $w_j$. Conversely the points $[u_i]$ are common
zeros by Remark~\ref{rem:addsecond}. Near $[u_k]$, $k\le N$, the
functions $L_j$ and $x_iL_j-w_{ij}Q$ do not vanish for $i\ne k$, their
values at $u_k$ being $w_{kj}$ and $-w_{ij}$; so the ideal of the common
zeros contains the $x_i$ with $i\ne k$, and the scheme is reduced at
$[u_k]$. The same holds at the other points after a change of the
subset $S_0$. Finally $B_4\cap\PP(H)$ contains the points $[u_i]$
(Remark~\ref{rem:quarticjac}), and its ideal contains the quartics
$q_S^2-q_T^2$ by Proposition~\ref{prop:gaussquartic}.
\end{proof}

\part{Quartic theta equations}\label{part:quartic}

\section{The quartic criterion: statements and plan}\label{sec:quartic}

In this part we prove Theorem~\ref{thm:quartic}. The notation of this part is fixed here. As in the rest of the paper,
$W=T_0A$ is the tangent space at the origin and $V=W^*$; covectors are
elements of $V$. Let
$(A,L)$ be a complex principally polarized abelian variety of dimension
$g\ge 4$ and let $D\subset A$ be a symmetric theta divisor, which we
assume irreducible; this is the same as to say that $(A,L)$ is
indecomposable. We fix a theta function $f$ on $W$ with divisor the
preimage of $D$, so that $L=\cO_A(D)$ and $f(-x)=\pm f(x)$. We put
\[
S=(\Sing D)_{\mathrm{red}},\qquad s=\dim S\quad(s=-1\text{ if
}S=\emptyset).
\]
As in the introduction, $\Gamma_{00}=H^0(A,L^2\otimes\mathfrak m_0^4)$,
the space $F_4\subset\Sym^4V$ consists of the terms of degree four at
the origin of the elements of $\Gamma_{00}$, and $B_4\subset\PP(W)$ is
the set of common zeros of $F_4$; where a scheme structure on $B_4$ is
mentioned, it is the one defined by $F_4$.

\subsection{Statements}
We recall the theorem to be proved.

\medskip\noindent\textbf{Theorem~\ref{thm:quartic}.} \emph{The following
conditions are equivalent.
\begin{enumerate}
\item $(A,L)$ is the Jacobian of a smooth projective curve.
\item $B_4$ contains an integral curve spanning $\PP(W)$.
\item $B_4$ is nonempty.
\end{enumerate}}

\medskip
The implication from (1) to (2) is Remark~\ref{rem:quarticjac}, and (2)
trivially implies (3). The content of the theorem is that (3) implies
(1). The proof gives more, and we state the result in the form in which
it is proved. By Proposition~\ref{prop:bilinear} below, a point
$[u]\in B_4$ is the same as a differential equation of order four for
$f$,
\begin{equation}\label{eq:Q161}
\tfrac13\bigl(ff''''-4f'f'''+3(f'')^2\bigr)
-\sum_{i,j}B^{ij}\bigl(f\,\partial_i\partial_jf-\partial_if\,\partial_jf\bigr)
-cf^2=0,
\end{equation}
in which the primes denote derivatives in the direction $u$, the
constant symmetric tensor $B\in\Sym^2W$ and the constant $c$ depend on
$u$. The \emph{restricted rank} of $[u]$ is the rank $r$ of the
quadratic form $\lambda\mapsto B(\lambda,\lambda)$ on the hyperplane
$\Ann(u)\subset V$. If $r\le 1$, then \eqref{eq:Q161} is the equation
of Kadomtsev and Petviashvili in Hirota's form
(Proposition~\ref{prop:KP}).

\begin{theorem}[Restricted rank]\label{thm:rank}
Suppose that $s\le g-4$ and that either $g\ge 5$, or $g=4$ and the
first Hodge ideal $I_1(D)$ is trivial. Then every point of $B_4$ has
restricted rank at most one. Consequently, if $B_4$ is nonempty, $f$
satisfies the equation of Kadomtsev and Petviashvili and $(A,L)$ is a
Jacobian.
\end{theorem}

The cases excluded in Theorem~\ref{thm:rank} are covered by the
literature. If $s=g-3$, then $(A,L)$ is a hyperelliptic Jacobian by
\cite[Theorem G]{MP}, whose proof for $g\ge 6$ rests on the preprint
\cite{Ch}; this is the only place where \cite{Ch} enters, and
Theorems~\ref{thm:rank} and \ref{thm:trivialI1} do not depend on it.
Recall that $s\le g-3$ by \cite{EL}. If $g=4$,
Theorem~\ref{thm:quartic} is a theorem of Izadi: an indecomposable
principally polarized abelian variety of dimension four which is not a
Jacobian does not lie in the closure of the locus of Jacobians, and for
such a variety the quartics $F_4$ have no common zero
\cite[Theorem 4]{Iz2}. Hence Theorem~\ref{thm:rank} implies
Theorem~\ref{thm:quartic}. In dimension four our argument applies only
when $I_1(D)$ is trivial. This covers all non-Jacobians: by
\cite{Bea} and \cite{GSM}, as recalled in \cite[Section~4]{CGS}, the
theta divisor of an indecomposable principally polarized
abelian fourfold which is not a Jacobian is smooth or has only ordinary
double points, so that $I_1(D)$ is trivial
(Section~\ref{ss:hodgeideal}), and Theorem~\ref{thm:trivialI1} gives
another proof of Izadi's theorem.

\begin{remark}[Restricted rank three in dimension four]\label{rem:rankthree}
In dimension four the condition on $I_1(D)$ cannot be dropped from
Theorem~\ref{thm:rank}. Let $(A,L)$ be the Jacobian of a nonhyperelliptic
curve of genus four with a unique $g^1_3$. Then $D$ has a single
singular point $e$, a point of order two, the Hessian $H$ of $f$ at
$e$ has rank three, and its kernel $\C u$ is the vertex of the quadric
cone which contains the canonical curve. By
\cite[Th\'eor\`eme 1, b$'$)]{BD} this vertex belongs to $B_4$.
After multiplication of $f$ by the exponential of an affine function,
$f(e+z)$ is even in $z$; so, in the notation of Lemma~\ref{lem:hT},
$\eta=0$ and $\ell=0$ at $e$, and \eqref{eq:Hquad} reads
$HB^\sharp H=\tfrac12G(e)H$. The form $\bar H$ induced by $H$ on
$W/\C u$ is nondegenerate. Hence $B=\tfrac12G(e)\bar H^{-1}$ on
$\Ann(u)$, and taking traces, $\Delta f(e)=\tfrac32G(e)$. Since
$G(e)=\Delta f(e)-\tfrac13F(e)$, we find $G(e)=\tfrac23F(e)$ and
\[
B|_{\Ann(u)}=\tfrac13F(e)\,\bar H^{-1}.
\]
Moreover $F(e)\ne 0$. Indeed, by \cite[Corollary 3.6 and Remark
3.7]{CGS}, see also \cite{SV}, there are local coordinates $x_1,\dots,x_4$ at $e$, odd with
respect to $z\mapsto-z$, in which $f(e+z)$ is a unit times
$x_1^2+x_2^2+x_3^2+x_4^4$. The differentials of $x_1,x_2,x_3$ vanish on
the kernel $\C u$ of the Hessian, so on the line $e+tu$ these three
coordinates have order at least three in $t$, while $x_4$ has a nonzero
linear term; thus $f(e+tu)$ has order exactly four. Therefore the
restricted rank of $[u]$ is three. Here $s=0=g-4$, and $I_1(D)$ is not
trivial by Lemma~\ref{lem:slice}.
\end{remark}

The proof of Theorem~\ref{thm:rank} uses the recent results of Meng and
Popa \cite{MP} on the first Hodge ideal of a theta divisor. We separate
a case in which these results are not needed. Recall that $I_1(D)$ is
trivial if and only if the minimal exponent of $D$ is at least two at
every point \cite[Corollary 1]{SaHI}; this holds if $D$ is smooth, and more generally
if the Hessian of $f$ has rank at least four at every singular point of
$D$, by the theorem of Thom and Sebastiani.

\begin{theorem}[Trivial first Hodge ideal]\label{thm:trivialI1}
Suppose that $I_1(D)=\cO_A$. Then $s\le g-4$, and for every
$[u]\in B_4$ the following holds.
\begin{enumerate}
\item The restricted rank of $[u]$ is at most one. In particular $(A,L)$
is a Jacobian if $B_4$ is nonempty.
\item Let $E\subset W$ be the span of $u$ and of the vectors
$B^\sharp\lambda$, $\lambda\in\Ann(u)$. Then $\varphi(u,u,u,v)=0$ for every
$\varphi\in F_4$ and every $v\in E$. In other words, the Zariski tangent space
at $u$ of the cone over the scheme $B_4$ contains $E$.
\end{enumerate}
The proof uses, besides the theorem of Shiota, only the rationality of
the singularities of $D$ \cite{EL} and general results on Hodge modules and Hodge ideals
\cite{Sa1,Sa2,SchV,SchO,Ol,MPres,SaHI}; it does not use \cite{MP} and it does not use
Appendix~\ref{app:codim3}.
\end{theorem}

We note two consequences of Theorem~\ref{thm:quartic}.

\begin{corollary}[Common directions and the difference graph]%
\label{cor:quarticgraph}
Let $(A,L)$ be an indecomposable principally polarized abelian variety
of dimension $g\ge 4$. The following conditions are equivalent.
\begin{enumerate}
\item $(A,L)$ is the Jacobian of a nonhyperelliptic curve.
\item $B_4\neq\emptyset$ and $\dim\Sing D\le g-4$.
\item The graph of equal differences on a general fibre of the Gauss
map of $D$ is the Johnson graph $J(2g-2,g-1)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Conditions (1) and (3) are equivalent by Theorem~\ref{thm:graph}. If (1)
holds, then $B_4\ne\emptyset$ by Remark~\ref{rem:quarticjac} and
$\dim\Sing D=g-4$ by the Riemann singularity theorem and Martens'
theorem \cite[Chapters IV and VI]{ACGH}. Conversely, (2) implies by
Theorem~\ref{thm:quartic} that $(A,L)$ is a Jacobian, and the singular
locus of the theta divisor of a hyperelliptic Jacobian has dimension
$g-3$.
\end{proof}

The equivalence of (2) and (3) is obtained here through the
characterization of Jacobians. For $g\ge 5$
Proposition~\ref{prop:gf-compare} proves it directly. From (3) to (2) it uses Proposition~\ref{prop:graphquartic}, Proposition~\ref{prop:gf-sign} and the geometry of the addition map (Proposition~\ref{prop:gf-sing}); from (2) to (3) it uses
the assertion of Theorem~\ref{thm:rank} on the restricted rank, before
the theorem of Shiota is applied. In dimension four the proof above
remains the only one. For a
nonhyperelliptic Jacobian, Theorem~\ref{thm:fayjohnson} gives an
explicit relation between the graph in (3) and the quartics in (2) on
a single general Gauss fibre.

\begin{corollary}[Pointwise form]\label{cor:pointwise}
Suppose that $g\ge 5$ and that $(A,L)$ is the Jacobian of a
nonhyperelliptic curve. Then every point of $B_4$, with no assumption
on the scheme structure of $B_4$ at this point, is a direction $u$ for
which the theta function satisfies the equation of Kadomtsev and
Petviashvili with first vector $u$.
\end{corollary}

This is Theorem~\ref{thm:rank}, since $s=g-4$ for such a Jacobian.

\subsection{Plan of the proof}\label{ss:plan}
Under the hypotheses of Theorem~\ref{thm:rank}, let $[u]\in B_4$ have
restricted rank $r\ge 2$.
We have to reach a contradiction. The proof has four steps, of which
the first and the last are elementary.

\smallskip\noindent\emph{Step 1} (Section~\ref{sec:polar}). The divisor
$f'=0$ on $D$, the first polar of $D$ with respect to $u$, is cut again
by $f''=0$. A positivity argument produces an irreducible component $U$
of the locus $f=f'=f''=0$, of dimension $g-3$, whose tangent spaces are
transverse to a fixed three-dimensional subspace $E_2\subset E$
(Proposition~\ref{prop:transverse}). Restricted rank two is excluded at
this point (Proposition~\ref{prop:ranktwo}).

\smallskip\noindent\emph{Step 2} (Section~\ref{sec:normalrank}). At a
general point of every component of $S$ of dimension $g-4$, the Hessian
of $f$ has rank four, the codimension of the component
(Theorem~\ref{thm:normalrank}). When $I_1(D)$ is trivial this is
immediate. In general a component along which the rank is smaller is
the zero scheme of $I_1(D)$; by \cite{MP} it is geometrically
nondegenerate, and the rank is bounded from below by the spectrum of the
transversal singularity and by the tangent cone of the theta-dual
\cite{PP2}. Here $r\ge 3$ is used.

\smallskip\noindent\emph{Step 3} (Section~\ref{sec:closedform}).
Equation \eqref{eq:Q161} has a conservation law which is a meromorphic
vector field on $A$, without divergence and with poles of order two
along $D$ (Proposition~\ref{prop:conservation}). A Lefschetz argument on
the intersection complex of $D$ (Lemma~\ref{lem:lefschetz}) shows that
its components are constant combinations of $1$ and of the functions
$\partial_i\partial_j\log f$. This gives the \emph{mixed identities}
(Proposition~\ref{prop:mixed}), which say that $\varphi(u,u,u,v)=0$ for
$\varphi\in F_4$ and $v\in E$. When $I_1(D)$ is not trivial, the hypotheses of
the Lefschetz argument have to be checked along the zero scheme of
$I_1(D)$; this uses Step 2 and, in one case, the local theorem of
Appendix~\ref{app:codim3}.

\smallskip\noindent\emph{Step 4} (Section~\ref{sec:endquartic}). By the
mixed identities, a vector field $B^\sharp df+\delta f'''u$ is tangent
to $U$ and to the fibres of the restriction to $U$ of the Gauss map of
$D$, and its direction is
constant on these fibres. Hence $U$ is stable under an abelian
subvariety on whose cosets the Gauss map is constant. On a general
coset the gradient of $f$ vanishes on an ample divisor, whose
components lie in components of $S$ of dimension $g-4$, and by Step 2 and a computation
with the Hessian a nonzero constant vector field is tangent to this
ample divisor. This is absurd.

\subsection*{The model case}
Let $(A,L)$ be the Jacobian of a curve $C$ and let $u$ be the tangent
vector of the Abel--Jacobi curve at a point $p$. Then \eqref{eq:Q161}
is the equation of Kadomtsev and Petviashvili: the restricted rank is
at most one, and the space $E$ of Theorem~\ref{thm:trivialI1} is
spanned by the first two derivatives of the Abel--Jacobi curve at $p$, for a point $p$ at which these are independent, that is, at which the canonical map is unramified.
The mixed identities of Step 3 say that the tangent line of the
canonical curve at the image of $p$ is tangent to $B_4$. For a general
point $p$ the first
polar of $D$ with respect to $u$ has two components, $W_{g-2}+p$ and
its image under $x\mapsto-x$, in a suitable normalization; this is the
limit, as $q$ tends to $p$, of the classical decomposition of the
intersection of the theta divisor with its translate by $p-q$. For the locus $B_4$ of a Jacobian see \cite{BD},
\cite{Iz1} and the introduction of \cite{Iz}.

\subsection*{Inputs from the literature}
Steps 1 and 4 use no input from the literature. Step 3 uses the
rationality of the singularities of $D$ \cite{EL}, the description of
the lowest piece of the Hodge filtration on the intersection complex by
the adjoint ideal \cite{Ol}, and Saito's theory
\cite{Sa1,Sa2,SchV,SchO}. Step 2, and the part of Step 3 concerning the
zero scheme of $I_1(D)$, use \cite{MP}: the vanishing
\cite[Theorem 4.1(2)]{MP}, the structure of the zero scheme
\cite[Theorem A, Corollary 5.4 and Section 8]{MP} and the bound on
triple points \cite[Theorem F]{MP}; they also use the restriction
theorem for Hodge ideals \cite[Theorem A]{MPres}, the comparison with
the microlocal $V$-filtration \cite{SaHI}, its relation with the
spectrum \cite[Proposition 1.4]{JKSY}, the semicontinuity of the
spectrum \cite{St}, and the results on theta-duals \cite[Theorem 5.2]{PP2}, \cite[Definition 2.3 and Propositions 2.5--2.6]{GL}. The theta-dual, its tangent cone and Hessians of rank three along a subvariety of the singular locus also occur in the work of Chen on generic vanishing subschemes of codimension three \cite[Sections~3 and~4]{Ch}; Step 3 does not use that work. The hyperelliptic case and the case of dimension four
are taken from \cite[Theorem G]{MP} and \cite[Theorem 4]{Iz2}, and the
last step in restricted rank at most
one is the theorem of Shiota \cite{Shi}.

\section{The bilinear identity}\label{sec:bilinear}

\subsection{Second fundamental forms on a Gauss fibre}\label{ss:gaussquartic}
We begin with the relation between the quartics $F_4$ and the Gauss map,
which motivates what follows. For a smooth point $x$ of $D$ write
$df_x=c_x\xi$, with a covector $\xi$ representing the Gauss image of $x$
and $c_x\ne 0$, and put
\[
q_x(v)=\frac{\partial_v^2f(x)}{c_x}\qquad(v\in\ker\xi).
\]
This quadratic form on $\ker\xi$ is the second fundamental form of $D$
at $x$, normalized by $\xi$; it does not change when $f$ is multiplied
by a nowhere vanishing function. If $x$ is the value at $\xi$ of a sheet
in the sense of Section~\ref{ss:conormal}, then differentiating
$df=c\,\xi$ along the sheet shows that the Hessian of $f$ at $x$,
restricted to $\ker\xi$, is $c_x$ times the inverse of the differential
$dx_\xi\colon(\ker\xi)^*\to\ker\xi$ of the sheet; thus
$q_x(v)=\langle dx_\xi^{-1}v,v\rangle$.

\begin{proposition}[Comparison on a Gauss fibre]\label{prop:gaussquartic}
Let $x$ and $y$ be smooth points of $D$ with the same Gauss image
$[\xi]$. Then
\[
q_x^2-q_y^2\in F_4|_{\ker\xi}.
\]
In particular $q_x(v)^2=q_y(v)^2$ for every $v\in\ker\xi$ with
$[v]\in B_4$.
\end{proposition}

\begin{proof}
For $x\in W$ consider the function $z\mapsto f(x+z)f(x-z)$. The
translates of $f$ by periods are products of $f$ with exponentials of
affine functions, so the factor by which this function is multiplied
under a translation of $z$ by a period does not depend on $x$. Hence
these functions are sections of $L^2$ in one and the same trivialization.
They are even in $z$. Let $x$ be a smooth point of $D$. Since $f(x)=0$,
\[
f(x+z)f(x-z)=-\bigl(df_x(z)\bigr)^2
+\Bigl(\tfrac14\bigl(\partial_z^2f(x)\bigr)^2-\tfrac13\,df_x(z)\,
\partial_z^3f(x)\Bigr)+O(|z|^6).
\]
So the section $P_x(z)=f(x+z)f(x-z)/c_x^2$ vanishes at the origin, its
term of degree two is $-\xi(z)^2$, and its term of degree four restricts
to $\tfrac14q_x^2$ on $\ker\xi$. If $y$ has the same Gauss image, then
$P_x-P_y$ belongs to $\Gamma_{00}$, and the term of degree four of
$4(P_x-P_y)$ restricts to $q_x^2-q_y^2$ on $\ker\xi$.
\end{proof}

\begin{remark}[Jacobians]\label{rem:quarticjac}
For the Jacobian of a curve $C$, the surface $C-C$ is contained in the
base locus of $\Gamma_{00}$; see \cite{GG} and \cite[p.~110]{Do}.
Expanding a section of $\Gamma_{00}$ along the difference
$a(p(t))-a(p)$ of the Abel--Jacobi images of a moving point and a fixed
point, the coefficient of $t^4$ is its term of degree four evaluated at
the tangent vector of the Abel--Jacobi curve at $p$. These tangent
directions are the points of the canonical image of $C$. Hence $B_4$
contains the canonical image, which is an integral curve spanning
$\PP(W)$, also in the hyperelliptic case, where it is a rational normal
curve. This is the implication from (1) to (2) in
Theorem~\ref{thm:quartic}.
\end{remark}

\subsection{Quadrics and quartics from a Gauss fibre of a Jacobian}%
\label{ss:fay}
In this subsection $(A,L)$ is the Jacobian of a nonhyperelliptic curve
$C$ of genus $g\ge 4$, and we use the notation of
Section~\ref{sec:forward} and of Remark~\ref{rem:addsecond}: a general
covector $\xi$ cuts the canonical curve in the points
$p_1,\dots,p_{2N}$, and the Gauss fibre over $[\xi]$ consists of the
points $x_S$. Fix a vertex $S_0$ of the Johnson graph. Its neighbours
are the subsets $S_0\setminus\{a\}\cup\{c\}$ with $a\in S_0$ and
$c\notin S_0$; we write $x_0=x_{S_0}$ and $x_{ac}$ for the corresponding
points. A \emph{rectangle} $R$ consists of two elements $a\ne b$ of
$S_0$ and two elements $c\ne d$ outside $S_0$. With
$x_2=x_{S_0\setminus\{a,b\}\cup\{c,d\}}$ we have in $A$
\begin{equation}\label{eq:octahedron}
x_{ac}+x_{bd}=x_{ad}+x_{bc}=x_0+x_2 ;
\end{equation}
the six points are the vertices of an octahedron in the Johnson graph.
We choose lifts of these six points to $W$, denoted by the same
letters, for which \eqref{eq:octahedron} holds in $W$. For such a lift
$x$, with $df_x=c_x\xi$, put
\[
h_x(z)=\frac{f(x+z)}{c_x}=\xi(z)+H_x(z)+O(|z|^3),\qquad
h_x(z)h_x(-z)=-\xi(z)^2+F_x(z)+O(|z|^6),
\]
where $H_x$ and $F_x$ are homogeneous of degrees two and four. Thus
$H_x|_{\ker\xi}=\tfrac12q_x$, and $F_x$ is the term of degree four of
the section $P_x$ of the proof of Proposition~\ref{prop:gaussquartic};
it depends only on the image of $x$ in $A$, a change of the theta
function adds the same quartic to all $F_x$, and $F_x-F_y\in F_4$ for
any two points of the fibre. The quadratic form
\[
Q_R=H_{ac}+H_{bd}-H_{ad}-H_{bc}
\]
on $W$ does not depend on the lifts, nor on the choice of the theta
function $f$; it is homogeneous of degree one in the representative
$\xi$ of $[\xi]$, which we keep fixed. Indeed, a change of the lift of $x$ by a period $\gamma$
multiplies $h_x$ by the exponential of a linear form $\ell_\gamma$,
additive in $\gamma$, and replaces $H_x$ by $H_x+\ell_\gamma\xi$; the
periods of a change of lifts respecting \eqref{eq:octahedron} satisfy
$\gamma_{ac}+\gamma_{bd}=\gamma_{ad}+\gamma_{bc}$. Multiplying $f$ by
the exponential of a polynomial of degree at most two adds to $H_x$ a
term $\ell_x\xi$ with $\ell_x$ affine in $x$, and the alternating sum
of these terms vanishes by \eqref{eq:octahedron}.

\begin{theorem}[Quadrics and quartics from a Johnson graph]%
\label{thm:fayjohnson}
\begin{enumerate}
\item For every rectangle $R$ there are nonzero constants
$\alpha,\beta$ with $\alpha+\beta=1$ such that
\[
\alpha\beta\,Q_R^2=\alpha(F_{ac}+F_{bd})+\beta(F_{ad}+F_{bc})-F_0-F_2 .
\]
In particular $Q_R^2\in F_4$.
\item Every $Q_R$ vanishes on the canonical curve, and the forms $Q_R$,
for all rectangles at the fixed vertex $S_0$, span the space $I_2(C)$
of quadrics containing the canonical curve.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Put $X=h_{ac}h_{bd}$, $Y=h_{ad}h_{bc}$ and $Z=h_0h_2$, functions of
$z$. Fay's trisecant identity \cite[formula (45), p.~34]{Fay} for the four
distinct points $p_a,p_b,p_c,p_d$ of $C$ is a linear relation between
the three functions $f(x_{ac}+z)f(x_{bd}+z)$, $f(x_{ad}+z)f(x_{bc}+z)$
and $f(x_0+z)f(x_2+z)$, whose coefficients are products of values of
the prime form at pairs of distinct points and are not zero. The lifts
used there, given by abelian integrals, satisfy
\eqref{eq:octahedron}; for lifts
satisfying \eqref{eq:octahedron} a change of the lifts, or of the
theta function, multiplies the three functions by constant multiples of
one and the same exponential of an affine function. Hence $Z=\alpha X+\beta Y$ with
$\alpha\beta\ne 0$. The terms of degree two of $X$, $Y$ and $Z$ are all
equal to $\xi^2$, so $\alpha+\beta=1$. For a function $\phi$ of $z$
write $\phi^-(z)=\phi(-z)$. Then $\alpha+\beta=1$ gives
\[
ZZ^-=\alpha XX^-+\beta YY^--\alpha\beta(X-Y)(X^--Y^-).
\]
Now $X-Y=\xi Q_R+O(|z|^4)$, so the even function $(X-Y)(X^--Y^-)$ is
$-\xi^2Q_R^2+O(|z|^8)$, while
$XX^-=\xi^4-\xi^2(F_{ac}+F_{bd})+O(|z|^8)$, and similarly for $Y$ and
$Z$. Comparing the terms of degree six and dividing by $\xi^2$ we
obtain the formula. Its right hand side is a combination of the $F_x$
with coefficients of sum zero, hence an element of $F_4$.

(2) The canonical curve is contained in $B_4$
(Remark~\ref{rem:quarticjac}) and is reduced, so $Q_R$ vanishes on it
by (1). We use the coordinates $x_1,\dots,x_N$ on $H=\ker\xi$, the
matrix $(w_{ij})$ and the forms $L_j$ of the proof of
Proposition~\ref{prop:recovery}, with $S_0=\{1,\dots,N\}$. By that
proof, with its normalization of the $u_i$, for $a=i$, $b=k$, $c=N+j$ and $d=N+l$,
\[
-Q_R|_H=g_{ij}+g_{kl}-g_{il}-g_{kj},\qquad g_{ij}=\frac{x_iL_j}{w_{ij}} .
\]
The combinations of these expressions are the sums
$\sum_{i,j}c_{ij}g_{ij}$ in which all row sums and all column sums of
$(c_{ij})$ vanish; such coefficients form a space of dimension
$(N-1)^2$. A sum $\sum c_{ij}g_{ij}$ is the quadratic form of the matrix
$\mathsf AW^t$, where $W=(w_{ij})$ and $\mathsf A=(c_{ij}/w_{ij})$. It
vanishes if and only if $\mathsf AW^t$ is antisymmetric, that is,
$\mathsf A=-KW$ with $K$ antisymmetric, because $W^{-1}=-W^t$. For such
$\mathsf A$ the row sums $-(KWW^t)_{ii}=K_{ii}$ and the column sums
$-(W^tKW)_{jj}$ of $(c_{ij})$ vanish. Hence the forms $Q_R|_H$ span a
space of dimension $(N-1)^2-\tfrac12N(N-1)=\tfrac12(N-1)(N-2)$. This is
the dimension of $I_2(C)$ by Noether's theorem
\cite[Chapter~III, \S2]{ACGH}, and restriction to $H$ is injective on
$I_2(C)$, since a quadric which contains $C$ and the hyperplane
$\PP(H)$ is zero. Therefore the $Q_R$ span $I_2(C)$.
\end{proof}

\begin{corollary}\label{cor:petri}
If $C$ is neither trigonal nor a smooth plane quintic, the canonical
curve is the intersection of the quadrics $Q_R$, as a scheme. In
particular it is determined by the first and second derivatives of the theta
function at the neighbours of one vertex of the Johnson graph of a
general Gauss fibre, and the quartics $Q_R^2\in F_4$ cut it out
set-theoretically.
\end{corollary}

\begin{proof}
By Petri's theorem \cite[Chapter~III, \S3]{ACGH} the canonical curve is
then the intersection of the quadrics containing it.
\end{proof}

Theorem~\ref{thm:fayjohnson} concerns Jacobians only: it relates the
graph of Theorem~\ref{thm:graph} to the quartics of
Theorem~\ref{thm:quartic} on a single Gauss fibre, and it is not used
in the proofs of these theorems. The linear span of a fibre of the
Gauss map in the Kummer embedding, and its relation with
$\Gamma_{00}$, are discussed in \cite[Section 6]{ACS}.

\subsection{Common directions and bilinear equations}%
\label{ss:displacement}
For a vector $a\in W$ we write $\partial_a$ for the derivative in the
direction $a$, and for a function $\phi$ on $W$ and $a,b\in W$ we put
\[
\phi\ast_{ab}\phi=\phi\,\partial_a\partial_b\phi-\partial_a\phi\,\partial_b\phi,
\qquad
\phi\ast_{a^4}\phi=\phi\,\partial_a^4\phi-4\,\partial_a\phi\,\partial_a^3\phi
+3(\partial_a^2\phi)^2 .
\]
These are half of the derivatives $\partial_{z,a}\partial_{z,b}$ and
$\partial_{z,a}^4$ at $z=0$ of the function $\phi(x+z)\phi(x-z)$ of
$z$. Since $\lambda(x+z)+\lambda(x-z)=2\lambda(x)$ for an affine
function $\lambda$, all derivatives in $z$ at $z=0$ of
$\phi(x+z)\phi(x-z)$ are multiplied by $e^{2\lambda(x)}$ when $\phi$ is
replaced by $e^\lambda\phi$. In particular
\begin{equation}\label{eq:gauge}
(e^\lambda\phi)\ast_{ab}(e^\lambda\phi)=e^{2\lambda}\,\phi\ast_{ab}\phi,
\qquad
(e^\lambda\phi)\ast_{a^4}(e^\lambda\phi)=e^{2\lambda}\,\phi\ast_{a^4}\phi
\end{equation}
for every affine function $\lambda$. Since the translates of $f$ by
periods are of the form $e^\lambda f$, the functions $f\ast_{ab}f$,
$f\ast_{a^4}f$ and $f^2$ are sections of $L^2$.

\begin{proposition}[The bilinear identity]\label{prop:bilinear}
Let $u\in W$ be nonzero. Then $[u]\in B_4$ if and only if there are a
symmetric tensor $B=\sum B^{ij}e_i\otimes e_j\in\Sym^2W$ and a constant
$c$ such that
\begin{equation}\label{eq:Qdef}
Q:=\tfrac13\,f\ast_{u^4}f-\sum_{i,j}B^{ij}\,f\ast_{e_ie_j}f-c\,f^2=0
\end{equation}
identically on $W$.
\end{proposition}

\begin{proof}
For $x\in W$ the function $z\mapsto f(x+z)f(x-z)$ is a section of $L^2$
in a trivialization which does not depend on $x$, as in
Section~\ref{ss:gaussquartic}, and it is even in $z$. Let
$\psi_1,\dots,\psi_N$, $N=2^g$, be a basis of the space of sections of
$L^2$ in this trivialization. Then
\[
f(x+z)f(x-z)=\sum_\sigma\varphi_\sigma(x)\psi_\sigma(z)
\]
with holomorphic functions $\varphi_\sigma$ on $W$, and the
$\varphi_\sigma$ are linearly independent: a linear relation among them
would be a nonzero linear form on $H^0(A,L^2)$ vanishing on all the
sections $f(x+\cdot)f(x-\cdot)$, whereas the divisors
$D_x+D_{-x}$ span the linear system $|L^2|$. Write $\psi=(\psi_\sigma)$.
A linear form $\mu$ on $\C^N$ defines the section $\mu\cdot\psi$, and
this section belongs to $\Gamma_{00}$ if and only if $\mu$ kills
$\psi(0)$ and the vectors $\partial_i\partial_j\psi(0)$; the derivatives
of odd order of $\psi$ at the origin vanish. Its term of degree four,
evaluated at $u$, is $\mu\cdot\partial_u^4\psi(0)/24$. Hence
$[u]\in B_4$ if and only if
\[
\partial_u^4\psi(0)=6c\,\psi(0)+3\sum_{i,j}B^{ij}\partial_i\partial_j\psi(0)
\]
for some constants $c$ and $B^{ij}=B^{ji}$. Since the $\varphi_\sigma$
are linearly independent, this relation is equivalent to the relation
obtained by pairing with $\varphi(x)$ for all $x$, which is
\[
2\,f\ast_{u^4}f=6c\,f^2+6\sum_{i,j}B^{ij}\,f\ast_{e_ie_j}f .
\]
This is \eqref{eq:Qdef}.
\end{proof}

From now on $[u]\in B_4$, and $B$, $c$ are as in the proposition. We
write a prime for $\partial_u$ and put
\[
P=f',\qquad h=f'',\qquad T=f''',\qquad F=f'''' .
\]
For covectors $\lambda,\mu$ we write $B(\lambda,\mu)=\sum
B^{ij}\lambda_i\mu_j$, and $B^\sharp\lambda\in W$ for the vector with
$\mu(B^\sharp\lambda)=B(\lambda,\mu)$. For a function $\phi$ we write
$d\phi$ for its differential, $d^2\phi$ for its Hessian, a symmetric
bilinear form on $W$, and $\Delta\phi=\sum B^{ij}\partial_i\partial_j\phi$.
With
\[
G=cf+\Delta f-\tfrac13F
\]
the identity \eqref{eq:Qdef} reads
\begin{equation}\label{eq:Q}
Q=h^2+B(df,df)-\tfrac43PT-fG=0 .
\end{equation}
By \eqref{eq:gauge}, $Q$ is multiplied by $\mathsf a^2$ when $f$ is replaced by
$\mathsf af$ with $\mathsf a$ the exponential of an affine function; the tensor $B$ and
the constant $c$ do not change. We shall use this freedom repeatedly: a
statement about $f$ at a point may be proved after such a change of $f$.
We write $\mu=d\log \mathsf a$, a constant covector.

\begin{remark}[The equation for the second logarithmic derivative]%
\label{rem:zequation}
Put $l=\log f$ and $z=l''$, a meromorphic function on $A$. Dividing
\eqref{eq:Qdef} by $f^2$ gives $z''+6z^2-3\Delta l-3c=0$, and after two
derivatives along $u$
\[
z''''+6(z^2)''=3\Delta z .
\]
When $B$ has rank one on $\Ann(u)$ this is the equation of Kadomtsev and
Petviashvili for $z$; in general the operator $\partial_v^2$ of that
equation is replaced by a constant operator of order two of higher rank.
Theorem~\ref{thm:rank} says that, on an indecomposable principally
polarized abelian variety of dimension at least five with
$\dim\Sing D\le g-4$, the theta function satisfies no equation
\eqref{eq:Qdef} of higher rank.
\end{remark}

\subsection{The restricted rank}\label{ss:restrictedrank}
The tensor $B$ and the constant $c$ in \eqref{eq:Qdef} are determined
by $u$. Indeed, if $(B',c')$ is a second solution and $\beta=B-B'$,
then $\sum\beta^{ij}f\ast_{e_ie_j}f+(c-c')f^2=0$, which on $D$ reads
$\beta(df,df)=0$; since the Gauss map of the ample divisor $D$ is
dominant, $\beta=0$, and then $c=c'$. Replacing $u$ by a multiple
multiplies $B$ and $c$ by a constant. Thus the following rank depends
only on the point $[u]\in B_4$.

Let $r$ be the rank of the quadratic form $B|_{\Ann(u)}$. Diagonalizing
this form we find vectors $v_1,\dots,v_r\in W$, linearly independent
modulo $u$, such that $B-\sum_iv_i\otimes v_i$ vanishes on
$\Ann(u)\times\Ann(u)$. A symmetric tensor with this property is of the
form $u\otimes w+w\otimes u$. Hence
\begin{equation}\label{eq:Bnormal}
B=\sum_{i=1}^rv_i\otimes v_i+u\otimes w+w\otimes u,\qquad
B^\sharp\lambda=\sum_i\lambda(v_i)v_i+\lambda(u)w+\lambda(w)u
\end{equation}
for some $w\in W$. We put
\[
E=\C u+B^\sharp(\Ann(u))=\langle u,v_1,\dots,v_r\rangle,\qquad\dim E=r+1,
\]
and $q_i(\lambda)=\lambda(v_i)$ for a covector $\lambda$.

\begin{proposition}[Rank at most one]\label{prop:KP}
If $r\le 1$, then $f$ satisfies the equation of Kadomtsev and
Petviashvili in Hirota's bilinear form, with first vector $u$, and
$(A,L)$ is a Jacobian.
\end{proposition}

\begin{proof}
By \eqref{eq:Bnormal}, $B=v\otimes v+u\otimes w+w\otimes u$, where $v=0$
if $r=0$. In Hirota's notation, in which
$D_aD_b\,f\cdot f=2f\ast_{ab}f$ and $D_a^4\,f\cdot f=2f\ast_{a^4}f$,
equation \eqref{eq:Qdef} multiplied by six is
\[
\bigl(D_u^4-3D_v^2-6D_uD_w-6c\bigr)f\cdot f=0 .
\]
With $U_1=u$, $U_2=\sqrt{-1}\,v$ and $U_3=\tfrac32w$ this is
$(D_{U_1}^4+3D_{U_2}^2-4D_{U_1}D_{U_3}-6c)f\cdot f=0$, the bilinear form
of the equation of Kadomtsev and Petviashvili. Multiplying $f$ by the
exponential of a quadratic form changes $w$ and $c$ only, so the form
of the equation does not depend on the normalization of the theta
function. Since $U_1\ne 0$ and
$(A,L)$ is indecomposable, $(A,L)$ is a Jacobian by Shiota's theorem
\cite{Shi}.
\end{proof}

\subsection{Consequences at singular points}
The following derivatives of \eqref{eq:Q} will be used:
\begin{align}
0=\tfrac12\,dQ&=h\,dh+(d^2f)(B^\sharp df,\cdot\,)-\tfrac23\bigl(T\,dP+P\,dT\bigr)
-\tfrac12G\,df-\tfrac12f\,dG,\label{eq:dQ}\\
0=Q'&=\tfrac23hT+2B(df,dP)-\bigl(\tfrac43F+G\bigr)P-fG'.\label{eq:Qprime}
\end{align}

\begin{lemma}\label{lem:hT}
At every point of $S$ we have $P=h=T=0$. Let $x\in S$ and write
\[
H=d^2f_x,\qquad\eta=dP_x=H(u,\cdot\,),\qquad\ell=dh_x,\qquad\tau=dT_x .
\]
Then
\begin{equation}\label{eq:Hquad}
HB^\sharp H+\ell\otimes\ell=\tfrac12G(x)\,H+\tfrac23(\eta\otimes\tau+\tau\otimes\eta),
\end{equation}
where $HB^\sharp H$ is the symmetric form $(a,b)\mapsto
B(H(a,\cdot\,),H(b,\cdot\,))$. Moreover $\eta(u)=\ell(u)=0$,
$\tau(u)=F(x)$, and
\begin{equation}\label{eq:HBeta}
H\bigl(B^\sharp\eta,\cdot\,\bigr)=\bigl(\tfrac12G(x)+\tfrac23F(x)\bigr)\eta .
\end{equation}
At a point of $S$, the forms $H$ and $\eta$ and the numbers $G$, $F$ are
multiplied by $\mathsf a$ when $f$ is replaced by $\mathsf af$, and
$\ell$ becomes $\mathsf a(\ell+2\mu(u)\eta)$.
\end{lemma}

\begin{proof}
At $x$ we have $f=0$ and $df=0$, hence $P=0$, and \eqref{eq:Q} gives
$h(x)^2=0$. The linear term of $Q$ at $x$ is then $-\tfrac43T(x)\eta$,
so $T(x)=0$ if $\eta\ne 0$. If $\eta=0$, restrict to the line $x+tu$: we
have $f=\tfrac16T(x)t^3+O(t^4)$, the gradient $df$ and the function $fG$
are $O(t^2)$ and $O(t^3)$, and the coefficient of $t^2$ in $Q$ is
$T(x)^2-\tfrac43\cdot\tfrac12T(x)^2=\tfrac13T(x)^2$. Hence $T(x)=0$ in
both cases. The term of degree two of $Q$ at $x$ is the quadratic form
of $\ell\otimes\ell+HB^\sharp H-\tfrac23(\eta\otimes\tau+\tau\otimes\eta)
-\tfrac12G(x)H$, which gives \eqref{eq:Hquad}. Further
$\eta(u)=h(x)=0$, $\ell(u)=T(x)=0$ and $\tau(u)=F(x)$, and
\eqref{eq:HBeta} is \eqref{eq:Hquad} evaluated on $u$. The last
assertion follows from the product rule, since $f$, $df$, $P$, $h$, $T$
vanish at $x$.
\end{proof}

\subsection{From the difference graph to the quartics}%
\label{ss:graphquartic}
The additive labels of Part~\ref{part:graph} lead to common zeros of the
quartics without passing through the characterization of Jacobians.

\begin{proposition}[From the difference graph to the quartics]%
\label{prop:graphquartic}
Let $g\ge 5$ and assume the hypothesis of Theorem~\ref{thm:graph}. Then
there is an integral curve $C\subset A$ which generates $A$ and such
that $C-C$ is contained in the base locus $V_{00}$ of $\Gamma_{00}$.
Consequently $B_4$ contains the closure of the set of tangent
directions of $C$, an integral curve which spans $\PP(W)$.
\end{proposition}

The proof uses Part~\ref{part:graph} up to the statement that every
auxiliary point moves on a curve, that is,
Proposition~\ref{prop:additive}, Lemma~\ref{lem:forms} and
Propositions~\ref{prop:rank4} and~\ref{prop:rank2}, but neither Schreieder's theorem nor any
characterization of Jacobians.

\begin{proof}
We use the notation of Sections~\ref{sec:additivity}
and~\ref{sec:exterior}, with $m=2N$; in particular $\Theta$ is
symmetric, and in this proof $S$, $N$ and $c$ have the meaning of
Part~\ref{part:graph}. From Step 2 on we write $D=\Theta$.

\smallskip\noindent\emph{Step 1: curves.} As in the proof of
Proposition~\ref{prop:rank1}, every $M_i$ has rank at most one, and
since $D_S=\sum_{i\in S}M_i$ has rank $N$, every $M_i$ has rank one. As
in the proof of Lemma~\ref{lem:curvesum} there are a connected finite
\'etale cover $X'\to X$ and morphisms $p_i\colon X'\to A$ with
$[m]\circ p_i=y_i$. By \eqref{eq:additive} the morphisms
$x_S-\sum_{i\in S}p_i$ and $\sum_{i=1}^mp_i$ take values in finite
sets, a fibre of $[m]$ and $A[m]$, so
they are constants $b_S$ and $b$. Let $C_i=p_i(X')$, an irreducible
curve. Comparing dimensions as in Lemma~\ref{lem:curvesum},
\begin{equation}\label{eq:twosums}
\Theta=b_S+\sum_{i\in S}C_i=b_S+b-\sum_{i\notin S}C_i
\qquad\text{for all }S .
\end{equation}
For $\sigma\in\Pi$ we have $y_i\circ\sigma=\pm y_{\pi(i)}$, so
$[m]C_{\pi(i)}=\pm[m]C_i$ and $C_{\pi(i)}$ is a translate of $\pm C_i$.
Hence the abelian subvariety $A_0$ generated by $C_i-C_i$ is the same
for all main indices $i$. Choose a label $S$ consisting of main
indices. The images of the $dp_j$, $j\in S$, lie in $T_0A_0$ and span
the image $H$ of $D_S$; as $H$ is a general hyperplane, $A_0=A$. Fix a
main index $i$ and put $C=C_i$. By \eqref{eq:twosums}, for every point
$z\in X'$ and $p=p_i(z)$,
\begin{equation}\label{eq:pmC}
x_S(z)-p+C\subset\Theta\ \text{ if }i\in S,\qquad
x_S(z)+p-C\subset\Theta\ \text{ if }i\notin S .
\end{equation}

\smallskip\noindent\emph{Step 2: polar divisors.} For a smooth point
$p$ of $C$ with tangent vector $u$ let $P_p$ be the divisor of the
section $\partial_uf$ of $L|_D$. We claim that for general $p$ the
divisor $P_p$ is reduced and that a general point $x$ of each of its
components satisfies
\begin{equation}\label{eq:pmCx}
x-p+C\subset D\qquad\text{or}\qquad x+p-C\subset D .
\end{equation}
The pairs $(p,[\xi])$ with $p$ a smooth point of $C$ and $\xi$ a
covector vanishing on $T_pC$ form an irreducible variety of dimension
$g-1$. The map $z\mapsto(p_i(z),[\xi(z)])$ from $X'$ to it, where
$[\xi(z)]$ is the image of $z$ in $\PP(V)$, is defined on a dense open
set, because the image of $dp_i$ lies in $H$, and it is generically
finite, hence dominant. The points $x_S(z)$ are all the points of the
Gauss fibre over $[\xi(z)]$. So by \eqref{eq:pmC}, for a general $p$
and a general covector $\xi$ vanishing on $T_pC$, every point of the
Gauss fibre over $[\xi]$ satisfies \eqref{eq:pmCx}. Now let
$E_1,\dots,E_k$ be the divisors in $D$ along which the Gauss map
$\gamma$ of $D$ is not \'etale. For general $p$ none of them is
contained in $P_p$: otherwise $df_x$ would vanish on $T_pC$ for general
$x\in E_j$ and general $p$, hence on $W$, since the tangent lines of
$C$ span $W$; but $D$ is smooth in codimension one. So $\gamma$ is
\'etale at a general point of each component of $P_p$. Near such a
point $P_p$ is the preimage of the hyperplane $\PP(\Ann(u))$; thus
$P_p$ is reduced there, the component dominates this hyperplane, and
its general point lies over a general $[\xi]$ and satisfies
\eqref{eq:pmCx}. As $D$ is Cohen--Macaulay, the Cartier divisor $P_p$
has no embedded components and is reduced.

\smallskip\noindent\emph{Step 3: a theta identity.} Let $p\ne q$ be
general points of $C$ with tangent vectors $u,v$, choose a lift $a\in
W$ of $p-q$, and consider the function $K(z)=f(z+a)f(z-a)$, which, like $f^2$ and the
functions $f\ast_{ab}f$, is a section of $L^2$. Its
restriction to $D$ is not zero, because $D\ne D\pm(p-q)$. By
\eqref{eq:pmCx} applied to $p$ and to $q$, at a general point $x$ of
each component of $P_p$ or of $P_q$ one of the points $x\pm(p-q)$ lies
in $D$; hence $K$ vanishes on $P_p$ and on $P_q$. These two divisors
have no common component: a component of $P_p$ contained in $P_q$ for
general $q$ would consist of singular points of $D$, as before. So the
divisor of $K|_D$ is at least $P_p+P_q$, the divisor of the section
$\partial_uf\,\partial_vf$ of $L^2|_D$. As $D$ is normal, the quotient
is a constant $\lambda$:
$K=\lambda\,\partial_uf\,\partial_vf$ on $D$. The function
$\partial_uf\,\partial_vf-f\,\partial_u\partial_vf=-f\ast_{uv}f$ is a
section of $L^2$ on $A$, so $K+\lambda\,f\ast_{uv}f$ is a section of
$L^2$ vanishing on $D$, hence the product of $f$ and a section of $L$:
\begin{equation}\label{eq:Kidentity}
f(z+a)f(z-a)=c\,f(z)^2-\lambda\,f\ast_{uv}f(z)
\end{equation}
for a constant $c$.

\smallskip\noindent\emph{Step 4: conclusion.} In the notation of the
proof of Proposition~\ref{prop:bilinear}, the left hand side of
\eqref{eq:Kidentity} is $\sum_\sigma\varphi_\sigma(z)\psi_\sigma(a)$,
and the right hand side is a combination of the functions
$\sum_\sigma\varphi_\sigma(z)\psi_\sigma(0)$ and
$\sum_\sigma\varphi_\sigma(z)\partial_i\partial_j\psi_\sigma(0)$. Since
the $\varphi_\sigma$ are linearly independent, $\psi(a)$ is a
combination of $\psi(0)$ and the vectors $\partial_i\partial_j\psi(0)$.
Hence every section $\mu\cdot\psi$ in $\Gamma_{00}$ vanishes at $a$,
that is, $p-q\in V_{00}$. This holds for general $p,q$, so
$C-C\subset V_{00}$. Finally, expanding a section of $\Gamma_{00}$
along $p(t)-p(0)$ for a local parametrization $p(t)$ of $C$, as in
Remark~\ref{rem:quarticjac}, shows that its term of degree four
vanishes on the tangent vectors of $C$. The tangent directions of $C$
form an irreducible curve in $\PP(W)$, which spans $\PP(W)$ because $C$
generates $A$.
\end{proof}

\begin{remark}\label{rem:secondproof}
Proposition~\ref{prop:graphquartic} and Theorem~\ref{thm:quartic} give
a second proof of the converse direction of Theorem~\ref{thm:graph} for
$g\ge 5$, in which Schreieder's theorem is replaced by the quartic
criterion: under the hypothesis of Theorem~\ref{thm:graph} the set
$B_4$ is not empty, so $(A,\Theta)$ is a Jacobian, and it is not
hyperelliptic because of its Gauss degree. This second proof still
uses Sections~\ref{sec:additivity}--\ref{sec:surface}; in place of \cite{Sch} it uses the inputs
of Theorem~\ref{thm:quartic}, namely Shiota's theorem, \cite{MP} and,
for $g\ge 6$, to exclude $\dim\Sing\Theta=g-3$, the preprint
\cite{Ch}. Conversely
Proposition~\ref{prop:graphquartic} is not used in the proof of
Theorem~\ref{thm:quartic}. In \eqref{eq:Kidentity} the tensor of the coefficients of the second derivatives, $u\otimes v+v\otimes u$, has rank at most two; this is the case of the $\Gamma_{00}$ conjecture treated by Grushevsky \cite[Theorem~1]{Gru} by means of the theorem of Krichever \cite{Kri}, which gives another way to conclude. This second proof is to be distinguished from Proposition~\ref{prop:gf-compare}, which uses the labels and
Proposition~\ref{prop:graphquartic} but neither Theorem~\ref{thm:graph}
nor Theorem~\ref{thm:quartic} as a characterization of Jacobians.
\end{remark}

\section{The polar divisor}\label{sec:polar}

In this section $s\le g-4$ and $[u]\in B_4$. Only \eqref{eq:Q} is used.
We write $\gamma\colon D_{\mathrm{sm}}\to\PP(V)$, $x\mapsto[df_x]$, for
the Gauss map. A constant vector tangent to an integral subvariety at
its general points generates a translation flow which preserves the
subvariety; we use this repeatedly, together with the fact that the
support of an ample divisor on an abelian variety is preserved only by
finitely many translations.

\subsection{Contracted divisors}
\begin{lemma}\label{lem:contracted}
Let $U\subset D$ be an integral subvariety of dimension $g-2$ such that
the closure of $\gamma(U\cap D_{\mathrm{sm}})$ has dimension $g-2-a$ with
$a>0$. Let $M\subset W$ be the annihilator of the linear span of this
image. Then $M$ is the tangent space of an abelian subvariety
$A_0\subset A$ of dimension $a+1$, the variety $U$ is stable under
translation by $A_0$, and $\gamma(U\cap D_{\mathrm{sm}})$ is dense in
$\PP(\Ann M)$.
\end{lemma}

\begin{proof}
Since $s\le g-4$, a general point of $U$ is a smooth point of $D$. Let
$A_0$ be the largest abelian subvariety with $T_0A_0\subset M$. Let
$\Phi$ be an irreducible component of a fibre of $\gamma|_U$ over a
very general point $[\lambda]$ of the image; it has dimension at least
$a$. The tangent spaces of $\Phi$ lie in $T_xD=\ker\lambda$, so $\lambda$
vanishes on the tangent space of the abelian subvariety generated by
the differences of points of $\Phi$. There are countably many abelian
subvarieties of $A$, and one which is killed by a very general covector
of the image is killed by all of them. Hence this abelian subvariety is
contained in $A_0$, and $\Phi$ lies in a coset of $A_0$.

Choose $e\in W$ with $\lambda(e)=1$. On the closure $\bar\Phi$ we have
$df=\partial_ef\cdot\lambda$, and $\partial_ef$ is a section of the
ample line bundle $L|_{\bar\Phi}$, not identically zero. Its divisor of
zeros lies in $S$ and has dimension at least $a-1$. Such components $\Phi$ pass through a very general point of $U$.
Therefore the fibre of $S\cap U$ over a very general point of the image
$\bar U$ of $U$ in
$A/A_0$ has dimension at least $a-1$, and
$\dim\bar U\le(g-4)-(a-1)$. The fibres of $U\to\bar U$ thus have
dimension at least $a+1$. They lie in cosets of $A_0$, and
$\dim A_0\le\dim M\le a+1$, because the span of an irreducible variety
of dimension $g-2-a$ in $\PP(V)$ has projective dimension at least
$g-2-a$. Hence all these inequalities are equalities: $T_0A_0=M$,
$\dim A_0=a+1$, the fibres of $U\to\bar U$ are cosets of $A_0$, and the
image of $\gamma$, of dimension $g-2-a$ in $\PP(\Ann M)$, is dense
there.
\end{proof}

\begin{definition}\label{def:polar}
The \emph{first polar} of $D$ is the divisor $V_D(P)$ of the section
$P$ of $L|_D$; it is not all of $D$ because $D$ is not stable under
translation along $u$. An irreducible component of $V_D(P)$ is
\emph{contracted} if the closure of its image under $\gamma$ has
dimension less than $g-2$. On $V_D(P)$ the function $h$ transforms as a
section of $L$.
\end{definition}

At a smooth point $x$ of $D$ with $P(x)=0$ write $df_x=\xi$. Then
$\xi(u)=0$ and \eqref{eq:Q} gives
\begin{equation}\label{eq:hxi}
h(x)^2=-B(\xi,\xi).
\end{equation}
This is the form which Proposition~\ref{prop:gaussquartic} takes for a
single direction. The image under $\gamma$ of a component of $V_D(P)$
lies in $\PP(\Ann(u))$, of dimension $g-2$. Hence on a component which is
not contracted this image is dense in $\PP(\Ann(u))$, and if $r\ge 1$
the function $h$ does not vanish identically on such a component.

\begin{remark}[The hypothesis in terms of Gauss fibres]\label{rem:gaussform}
Equation \eqref{eq:hxi} says that on the fibres of the Gauss map over
the hyperplane $\PP(\Ann(u))$ the number $h(x)^2/c_x^2$, where
$df_x=c_x\xi$, is the same at all points $x$ of a fibre. This number is the square
$q_x(u)^2$ of the second fundamental form of
Section~\ref{ss:gaussquartic}.
Conversely, suppose that the first polar is reduced and that there is a
tensor $B_0\in\Sym^2W$ with $h^2+B_0(df,df)=0$ at the smooth points of
$D$ where $P=0$. Then $[u]\in B_4$. Indeed, the section
$\tfrac13f\ast_{u^4}f-\sum B_0^{ij}f\ast_{e_ie_j}f$ of $L^2$ restricts
on $D$ to $h^2+B_0(df,df)-\tfrac43PT$, which vanishes on the first
polar. Since $D$ is normal \cite{EL} and the first polar is reduced, on $D$
it is the product of $P$ and of a section of $L|_D$.
The sections of $L|_D$ are the restrictions of the functions
$\partial_wf$, $w\in W$, as in the proof of
Lemma~\ref{lem:lefschetz}, and $P\,\partial_wf=-f\ast_{uw}f$ on $D$.
Hence, after adding a multiple of $u\otimes w+w\otimes u$ to $B_0$, the
section vanishes on $D$; it is then a constant multiple of $f^2$, and
Proposition~\ref{prop:bilinear} applies. Thus Theorem~\ref{thm:quartic}
is, like Theorem~\ref{thm:graph}, a characterization of Jacobians by a
property of fibres of the Gauss map.

Where $B(\xi,\xi)\ne 0$, the two square roots $\pm\sqrt{-B(\xi,\xi)}$ of
$q_x(u)^2$ divide the fibre into two classes, exchanged by
$x\mapsto-x$. If $r\le 1$,
the square root is a linear form $\sqrt{-1}\,\xi(v)$, the two classes are
defined globally, and every component of the first polar
which is not contracted lies in one of the two loci
$h=\pm\sqrt{-1}\,\partial_vf$. For a Jacobian and the tangent
direction $u$ of the Abel--Jacobi curve at a general point these are
the two
components of the first polar described in
Section~\ref{sec:quartic}. If $r\ge 2$ the square root is not a linear form, and the two classes
are not separated in this way. In this
sense the restricted rank plays for Theorem~\ref{thm:quartic} the role
which the rank of the differentials $dz_i$ plays for the other three
results.
\end{remark}

\begin{lemma}\label{lem:contractedpolar}
Let $U$ be a contracted component of the first polar. Then $U$ is
stable under translation by an abelian subvariety whose tangent space
contains $E$. In particular $E\subset T_xU$ at the smooth points of
$U$, and $h=T=0$ on $U$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:contracted} to $U$, with $M$ and $A_0$ as there.
Since $P=0$ on $U$, the vector $u$ is killed by the image of $\gamma$,
so $u\in M=T_0A_0$. As $U$ is stable under $A_0$, the functions
$h=P'$ and $T=h'$ vanish on $U$. By \eqref{eq:hxi}, $B(\xi,\xi)=0$ for
all $\xi$ in the image of $\gamma$, which is dense in $\PP(\Ann M)$.
Hence
\begin{equation}\label{eq:BAnnM}
B(\lambda,\mu)=0\quad\text{for }\lambda,\mu\in\Ann M,\qquad\text{that
is,}\qquad B^\sharp(\Ann M)\subset M .
\end{equation}

The image $\bar U$ of $U$ in $A/A_0$ has dimension $g-3-a$, and
$U$ is its preimage. Fix a general coset $\kappa\subset U$ of $A_0$.
The tangent space $R=T_xU$ is the same at all points $x\in\kappa$ lying
over a smooth point of $\bar U$; it has codimension two and contains
$M$. For $x\in\kappa$ the covector $df_x$ kills $R$. Hence $df|_\kappa$
is a pair of sections of the ample line bundle $L|_\kappa$, with values
in the plane $\Ann R$. Its base locus is $S\cap\kappa$, of dimension at
most $(g-4)-(g-3-a)=a-1=\dim\kappa-2$. Therefore the two sections are
linearly independent, and for a general $[\xi_0]\in\PP(\Ann R)$ the
closure $\Phi$ of $\{x\in\kappa:[df_x]=[\xi_0]\}$ is the support of a
divisor of a section of $L|_\kappa$. By generic smoothness, at a general
point of a general $\Phi$ the tangent space of $\Phi$ is the kernel of
the differential of the map $x\mapsto[df_x]$ on $\kappa$.

Now $\xi_0\in\Ann R\subset\Ann M$, so the constant vector
$B^\sharp\xi_0$ lies in $M$ by \eqref{eq:BAnnM} and is tangent to
$\kappa$. On $\Phi$ write $df=\sigma\xi_0$. Evaluating \eqref{eq:dQ} at
a point of $\Phi$, where $f=P=h=T=0$, we get
\[
\sigma\,(d^2f)(B^\sharp\xi_0,\cdot\,)=\tfrac12G\sigma\,\xi_0 .
\]
Hence the derivative of $df$ in the direction $B^\sharp\xi_0$ is
proportional to $\xi_0$, the vector $B^\sharp\xi_0$ is tangent to
$\Phi$ at its general points, and translation by its multiples preserves
$\Phi$. As $\Phi$ is the support of an ample divisor on $\kappa$, we
get $B^\sharp\xi_0=0$. This holds for general $\xi_0\in\Ann R$, hence
$B^\sharp(\Ann R)=0$, which means that $B^\sharp\lambda\in R$ for all
$\lambda\in V$. Together with $u\in M\subset R$ this gives
$E\subset R=T_xU$. This holds at a general point of $U$, hence at all
its smooth points. The translations by the vectors of $E$ therefore
preserve $U$, and so does the abelian subvariety which they generate.
\end{proof}

\subsection{A transverse component}
From now on $r\ge 2$. We fix $v_1,\dots,v_r$ as in \eqref{eq:Bnormal},
and put
\[
E_2=\langle u,v_1,v_2\rangle\subset E,\qquad I=(f,P,h).
\]
The zero locus $V(I)\subset D$ is the locus $h=0$ in the first polar.

\begin{proposition}[A transverse component]\label{prop:transverse}
There is an irreducible component $U$ of $V(I)$, of dimension $g-3$ and
not contained in $S$, such that at a general point $x\in U$ the tangent
space $R=T_xU$ satisfies $R\cap E_2=0$. For such a point put
$\xi=df_x$ and $\eta=dP_x$. Then $\xi$ and $\eta$ belong to the plane
$\Ann(R+\C u)$, and the map
\begin{equation}\label{eq:P}
(q_1,q_2)\colon\Ann(R+\C u)\longrightarrow\C^2,\qquad
\lambda\longmapsto(\lambda(v_1),\lambda(v_2)),
\end{equation}
is an isomorphism. In particular $(q_1(\xi),q_2(\xi))\ne 0$.
\end{proposition}

\begin{proof}
Let $U_1,\dots,U_m$ be the components of the first polar, with their
multiplicities $n_j$. If $U_j$ is not contracted, let $\Sigma_j$ be the
divisor of the section $h$ of $L|_{U_j}$, which is not zero by the
observation following \eqref{eq:hxi}. If $U_j$ is contracted, let $\Sigma_j$ be
$1/k$ times the divisor on $U_j$ of a general section of $L^k$, with
$L^k$ very ample. Then $\Sigma=\sum_jn_j\Sigma_j$ is an effective cycle
of dimension $g-3$ with rational coefficients, of class $c_1(L)^3$.

Choose a basis $\lambda_1,\dots,\lambda_{g-3}$ of $\Ann(E_2)$ and let
$\Omega=\prod_k\sqrt{-1}\,\lambda_k\wedge\bar\lambda_k$, a translation
invariant form of type $(g-3,g-3)$ which is nonnegative on every
complex subvariety of dimension $g-3$, and which vanishes on such a
subvariety if and only if its tangent spaces meet $E_2$ nontrivially.
Since $c_1(L)$ is represented by a positive definite invariant form,
$\int_\Sigma\Omega=\int_Ac_1(L)^3\wedge\Omega>0$. Hence there is a
component $U$ of the support of $\Sigma$ on which $\Omega$ does not
vanish, that is, with $T_xU\cap E_2=0$ at a general point.

This $U$ does not lie in a contracted component $U_j$, whichever
$\Sigma_i$ it comes from. Indeed, by
Lemma~\ref{lem:contractedpolar} such a $U_j$ is stable under translation
by an abelian subvariety $A'$ whose tangent space contains $E_2$. Let
$a=\dim A'$ and let $q\colon A\to A/A'$ be the quotient map. If
$U\subset U_j$, then $\dim q(U)\le\dim q(U_j)=g-2-a$, so at a general
point $x$ of $U$, by generic smoothness of $q|_U$,
\[
\dim(T_xU\cap T_0A')\ge\dim U-\dim q(U)\ge a-1,\qquad
\dim(T_xU\cap E_2)\ge(a-1)+3-a=2,
\]
against $T_xU\cap E_2=0$. Hence $U$ is a component of the divisor of $h$ on a component
of the first polar which is not contracted, and so a component of
$V(I)$. It has dimension $g-3>s$.

At a general point of $U$ the covectors $\xi=df$ and $\eta=dP$ vanish
on $R$, because $f=P=0$ on $U$, and on $u$, because $P=h=0$ there. The
space $\Ann(R+\C u)$ has dimension two, and a covector in the kernel of
\eqref{eq:P} vanishes on $R+E_2=W$. Finally $\xi\ne 0$.
\end{proof}

\subsection{Two vector fields}
On $W$ consider the vector fields
\[
X=B^\sharp df-\tfrac23Tu,\qquad Y=B^\sharp df+\tfrac13Tu=X+Tu .
\]
By \eqref{eq:Q}, \eqref{eq:dQ} and \eqref{eq:dQ} evaluated on $u$,
\begin{equation}\label{eq:Xformulas}
\begin{aligned}
Xf&=fG-h^2+\tfrac23PT,\\
(d^2f)(X,\cdot\,)&=\tfrac12G\,df-h\,dh+\tfrac23P\,dT+\tfrac12f\,dG,\\
XP&=\tfrac12GP-hT+\tfrac23PF+\tfrac12fG' .
\end{aligned}
\end{equation}
Consequently
\begin{equation}\label{eq:Yformulas}
Yf=fG-h^2+\tfrac53PT,\qquad YP=\tfrac12GP+\tfrac23PF+\tfrac12fG' .
\end{equation}
At a point $x$ of $D_{\mathrm{sm}}\cap V(I)$ both fields have the value
$B^\sharp\xi+\delta Tu$ with $\xi=df_x$ and $\delta=-\tfrac23$ or
$\tfrac13$; they are tangent to $D$ there, and by the second formula
\begin{equation}\label{eq:KX}
(d^2f)(X,\cdot\,)=\tfrac12G\xi,\qquad
(d^2f)(Y,\cdot\,)=\tfrac12G\xi+T\eta\qquad\text{at }x .
\end{equation}

\begin{lemma}\label{lem:dependent}
Let $U$ be as in Proposition~\ref{prop:transverse}, and suppose that
$\eta\in\C\xi$ at the general point of $U$. Then $Y$ is tangent to $U$
at its general points, and the derivative of $df$ along $Y$ is
proportional to $df$ there.
\end{lemma}

\begin{proof}
Let $\Sigma'$ be the set of points of $D_{\mathrm{sm}}$ with $P=0$ at
which $dP$ is proportional to $df$. At such a point
$h=dP(u)\in\C\,df(u)=0$, so $\Sigma'\subset V(I)$. By assumption
$\Sigma'$ contains a dense open subset of $U$, and $U$ is a component of
$V(I)$; hence near a general point of $U$ the sets $\Sigma'$ and $U$
coincide. The set $\Sigma'$ is the locus where the scheme $V(f,P)$ is
not a smooth complete intersection, so it is preserved by the flow of
any vector field preserving the ideal $(f,P)$. Near a general point of
$U$ choose a vector field $n$ with $nf=1$ and put
\[
\widetilde Y=Y+h^2n-h\,(nP)\,u .
\]
By \eqref{eq:Yformulas}, $\widetilde Yf=Yf+h^2-h(nP)P\in(f,P)$ and
$\widetilde YP=YP\in(f,P)$. Hence $\widetilde Y$ is tangent to $U$, and
$\widetilde Y=Y$ on $U$. The last assertion is \eqref{eq:KX}.
\end{proof}

\begin{proposition}[Rank two]\label{prop:ranktwo}
The restricted rank $r$ is not two.
\end{proposition}

\begin{proof}
Suppose $r=2$, so that $E=E_2$, and let $U$, $R$, $\xi$, $\eta$ be as in
Proposition~\ref{prop:transverse}. At a general point of $U$ we have
$B(\xi,\xi)=0$ by \eqref{eq:hxi} and $B(\xi,\eta)=0$ by
\eqref{eq:Qprime}. Both covectors lie in $\Ann(R+\C u)$, on which
$B(\lambda,\mu)=q_1(\lambda)q_1(\mu)+q_2(\lambda)q_2(\mu)$ by
\eqref{eq:Bnormal}. By \eqref{eq:P} this is a nondegenerate form on a
plane. The nonzero covector $\xi$ is isotropic for it, so the orthogonal
of $\xi$ is $\C\xi$, and $\eta\in\C\xi$. By Lemma~\ref{lem:dependent}
the vector $Y=B^\sharp\xi+\tfrac13Tu$ is tangent to $U$. By
\eqref{eq:Bnormal} it is congruent to $q_1(\xi)v_1+q_2(\xi)v_2$ modulo
$u$; hence it is a nonzero vector of $E_2\cap R=0$, a contradiction.
\end{proof}

\section{The Hessian along the singular locus}\label{sec:normalrank}

In this section $s\le g-4$ and $[u]\in B_4$, except in the last
assertion of Lemma~\ref{lem:slice}. A component of $S$ of
dimension $g-4$ is called \emph{maximal}; there need not be any. The
aim is Theorem~\ref{thm:normalrank}: along a maximal component the
Hessian of $f$ has generically the largest possible rank, four.

\subsection{The first Hodge ideal}\label{ss:hodgeideal}
Let $I_1=I_1(D)\subset\cO_A$ be the first Hodge ideal of $D$ in the
sense of Musta\c{t}\u{a} and Popa, so that
$F_1\cO_A(*D)=I_1\otimes\cO_A(2D)$ for the Hodge filtration on the
sheaf of functions with poles along $D$, and let $Z_1=V(I_1)$ be its
zero scheme. It is contained in $S$, it is invariant under
$x\mapsto-x$, and it is preserved by every local automorphism of $A$
preserving $D$; in particular $I_1$ is preserved by the flow of a local
vector field $\nu$ with $\nu f\in(f)$. The ideal $I_1$ is trivial at a
point if and only if the minimal exponent of $f$ there is at least two
\cite[Corollary 1]{SaHI}. We use the following results of \cite{MP}.
\begin{enumerate}
\item[(MP1)] $H^1(A,I_1\otimes L^2)=0$ \cite[Theorem 4.1(2)]{MP}.
\item[(MP2)] $Z_1$ is empty, or a reduced point, or an integral normal
scheme of positive dimension which is geometrically nondegenerate and
such that $\cI_{Z_1}\otimes L$ is a $GV$-sheaf \cite[Theorem A, Corollary 5.4, Remark 7.1 and the proof of Theorem 8.1]{MP}; these statements do not depend on \cite{Ch}. In particular $Z_1$ is reduced.
\item[(MP3)] The points of $D$ of multiplicity at least three form a
set of dimension at most $g-5$ \cite[Theorem F]{MP}.
\end{enumerate}
Here an integral subvariety $Y\subset A$ of dimension $k$ is
\emph{geometrically nondegenerate} if no nonzero decomposable invariant
form $\lambda_1\wedge\dots\wedge\lambda_k$, $\lambda_i\in V$, vanishes
on the smooth locus of $Y$.

The next lemma does not use \cite{MP}.

\begin{lemma}[Transversal slices]\label{lem:slice}
Let $S_0$ be a maximal component of $S$ and let $\rho$ be the rank of
the Hessian of $f$ at a general point of $S_0$. Then $\rho\le 4$, and if
$\rho\le 3$ then $S_0\subset Z_1$. In particular, if $I_1$ is trivial,
then $\rho=4$ for every maximal component. Moreover, if $I_1$ is
trivial, then $s\le g-4$ holds automatically.
\end{lemma}

\begin{proof}
The kernel of the Hessian at a point of $S_0$ contains the tangent
space of $S_0$, because $df=0$ on $S_0$; hence $\rho\le 4$. Cut $A$
by $g-4$ general members of a very ample linear system and let $x$ be
a point of $S_0$ on the slice. As the members vary, these points cover
a dense subset of $S_0$, so $x$ may be taken to be a general point of
$S_0$. The slice is a
smooth fourfold on which $f$ has an isolated critical point at $x$, and
the Hessian of the restriction has rank $\rho$. In suitable coordinates
the restriction is a sum of $\rho$ squares and of a function $p_0$ of
$4-\rho$ further variables of order at least three. The minimal
exponent of $p_0$ is at most $(4-\rho)/3$, and by the theorem of Thom
and Sebastiani the minimal exponent of the restriction is at most
$\rho/2+(4-\rho)/3$, which is less than two if $\rho\le 3$. Then the
first Hodge ideal of the restriction is not trivial. By the restriction
theorem \cite[Theorem A]{MPres}, for general slices this ideal is the
restriction of $I_1$. Hence $x\in Z_1$.

For the last assertion, suppose $s=g-3$ and cut by $g-3$ general
divisors. The restriction of $f$ to the threefold slice has an isolated
critical point, with minimal exponent at most $3/2$, and $I_1$ is not
trivial.
\end{proof}

\subsection{Geometrically nondegenerate subvarieties}
\begin{lemma}\label{lem:nondeg}
Let $Y\subset A$ be an integral geometrically nondegenerate subvariety
of dimension $k$ and codimension $c$.
\begin{enumerate}
\item For every subspace $N\subset W$ and a general point $y\in Y$,
\[
\dim(N\cap T_yY)=\max(0,\dim N-c).
\]
\item Let $y\mapsto[\nu_y]$ be a rational map from $Y$ to $\PP(V)$
such that $\nu_y$ vanishes on $T_yY$. Then this map is generically
finite onto its image.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $\dim N=c$, let $\lambda_1,\dots,\lambda_k$ be a basis of
$\Ann N$. The form $\lambda_1\wedge\dots\wedge\lambda_k$ does not vanish
on $T_yY$, which means $N\cap T_yY=0$. For a smaller or larger $N$ apply
this to a subspace of dimension $c$ containing $N$ or contained in $N$.

(2) Suppose that the image has dimension $j<k$. Let $A'$ be the largest
abelian subvariety whose tangent space is killed by the span of the
image; this span has dimension at least $j+1$. As in the proof of
Lemma~\ref{lem:contracted}, a component $\Phi$ of a very general fibre
lies in a coset of $A'$: its tangent spaces are killed by the constant
covector $\nu$, hence so is the tangent space of the abelian subvariety
generated by its differences. So the fibres of $Y\to A/A'$ have
dimension at least $k-j$, and the image of $Y$ in $A/A'$ has dimension
at most $j$. Choose $j+1$ independent covectors
$\lambda_1,\dots,\lambda_{j+1}$ in the span of the image of the map;
they are pulled back from $A/A'$, so
$\lambda_1\wedge\dots\wedge\lambda_{j+1}$ vanishes on $Y$. Completing
them to $k$ independent covectors contradicts the geometric
nondegeneracy.
\end{proof}

\subsection{Parity}
Let $\varepsilon\in\{\pm1\}$ be the sign with
$f(-x)=\varepsilon f(x)$. Let $\phi$ be a holomorphic function defined
near the preimage $\widetilde Z_1\subset W$ of $Z_1$, or a tensor with
such coefficients. We say that $\phi|_{Z_1}$ is a \emph{section of
$L^k$ of parity $\pm$} if on $\widetilde Z_1$ it is multiplied by
$e^{k\lambda}$ under each translation by a period, where $e^{\lambda}$
is the corresponding factor of $f$, and if
$\phi(-x)=\pm\varepsilon^k\phi(x)$ there. A derivative of order $m$ of
$f$ which transforms in this way for $k=1$ has parity $(-1)^m$.

\begin{lemma}[Parity]\label{lem:parity}
Suppose that $Z_1$ is not empty.
\begin{enumerate}
\item Every section of $L^2$ on $Z_1$, in the above sense, which is odd
vanishes on $Z_1$.
\item If there is a section of $L$ on $Z_1$ of parity $+$ which is not
identically zero, then every section of $L$ on $Z_1$ of parity $-$
vanishes on $Z_1$, and conversely.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (MP1) the restriction $H^0(A,L^2)\to H^0(Z_1,L^2|_{Z_1})$ is
surjective. The sections of $L^2$ on $A$ are the combinations of the
functions $z\mapsto f(x+z)f(x-z)$, which are even. Hence every section
of $L^2|_{Z_1}$ is even, and an odd one is zero.

(2) The product of two sections of $L$ on $Z_1$ of opposite parities is
an odd section of $L^2$, hence zero by (1). Since $Z_1$ is integral by
(MP2), one of the factors vanishes.
\end{proof}

We apply this to the tensors of Lemma~\ref{lem:hT}. Along $S$ the
Hessian $H$ and the covector $\eta$ are sections of $L$ of parity $+$,
by Lemma~\ref{lem:hT}. By the transformation rule for $\ell$ in that
lemma, the tensor $\eta\wedge\ell$ is a section of $L^2$ along $S$, of
parity $-$. Hence, if $Z_1\ne\emptyset$,
\begin{equation}\label{eq:etaell}
\eta\wedge\ell=0\quad\text{on }Z_1 .
\end{equation}
If $\eta$ vanishes identically on $Z_1$, then $\ell$ is a section of
$L$ on $Z_1$ of parity $-$; hence
\begin{equation}\label{eq:ellzero}
\eta|_{Z_1}=0\ \text{ and }\ H|_{Z_1}\ne 0\quad\Longrightarrow\quad
\ell|_{Z_1}=0 .
\end{equation}

\subsection{A vector field along the Hodge scheme}
Consider the vector field
\[
\Lambda=2B^\sharp dP-\bigl(\tfrac43F+G\bigr)u
\]
on $W$. By \eqref{eq:Qprime},
\begin{equation}\label{eq:Lambdaf}
\Lambda f=fG'-\tfrac23hT .
\end{equation}

\begin{lemma}\label{lem:etaZ}
Suppose that $Z_1$ is not empty and that $\eta$ does not vanish
identically on $Z_1$. Then $\Lambda$ vanishes at every point of $Z_1$,
the covector $\eta$ vanishes on $E$ at every point of $Z_1$, and
\[
r\le g-\dim Z_1-2 .
\]
\end{lemma}

\begin{proof}
Let $x$ be a general point of $Z_1$, with maximal ideal $\mathfrak m$;
then $\eta_x\ne 0$. Choose $e\in W$ with $\eta_x(e)\ne 0$. Evaluating
\eqref{eq:dQ} on $e$ expresses $T\,dP(e)$ as an element of the ideal
$(h,f)+(\partial_if)$, and $dP(e)$ is a unit near $x$. Hence
$T\in(h,f)+(\partial_if)$. By \eqref{eq:Q},
$h^2\in(f)+\mathfrak m\cdot(\partial_if)$, since $P$ and the
$\partial_if$ and $T$ vanish at $x$. With \eqref{eq:Lambdaf} we get
$\Lambda f\in(f)+\mathfrak m\cdot(\partial_if)$. Subtracting from
$\Lambda$ a vector field which vanishes at $x$, we obtain a vector field
$\widetilde\Lambda$ with $\widetilde\Lambda f\in(f)$ and
$\widetilde\Lambda(x)=\Lambda(x)$. Its flow preserves $I_1$, hence the
reduced scheme $Z_1$. Therefore $\Lambda(x)\in T_xZ_1$; if $Z_1$ is a
point this already says $\Lambda(x)=0$.

We compute the derivative of the covector $\eta=dP$ in the direction
$\Lambda(x)$. Differentiating \eqref{eq:Qprime} once more along $u$ and
then taking the differential at $x$, where $f$, $df$, $P$, $h$, $T$
vanish, gives
\[
4\,(d^2P)(B^\sharp\eta,\cdot\,)+2H(B^\sharp\ell,\cdot\,)
-\bigl(\tfrac23F+G\bigr)\ell-\bigl(\tfrac43F'+2G'\bigr)\eta=0 .
\]
By \eqref{eq:etaell}, $\ell$ is proportional to $\eta$ at $x$, so by
\eqref{eq:HBeta} the second term is proportional to $\eta$. Hence
$(d^2P)(B^\sharp\eta,\cdot\,)\in\C\eta$. Since
$(d^2P)(u,\cdot\,)=\ell\in\C\eta$, we conclude
\[
(d^2P)(\Lambda(x),\cdot\,)\in\C\eta .
\]
Now $P$ vanishes on $S\supset Z_1$, so $\eta$ vanishes on the tangent
spaces of $Z_1$, and $y\mapsto[\eta_y]$ is a rational map on $Z_1$ of
the kind considered in Lemma~\ref{lem:nondeg}(2). If $\dim Z_1>0$ it is
generically finite, by (MP2), so its differential is injective at the
general point $x$; the last display says that the tangent vector
$\Lambda(x)$ is in its kernel. Hence $\Lambda(x)=0$. This holds on a
dense open subset of $Z_1$, hence everywhere on $Z_1$.

Thus $B^\sharp\eta\in\C u$ at the points of $Z_1$. For
$\lambda\in\Ann(u)$ this gives
$\eta(B^\sharp\lambda)=\lambda(B^\sharp\eta)=0$, and $\eta(u)=0$; so
$\eta$ vanishes on $E$. The values of $\eta$ at the points of $Z_1$
span a space of dimension at least $\dim Z_1+1$, by the generic
finiteness, inside $\Ann E$, of dimension $g-r-1$.
\end{proof}

\subsection{Normal rank four}
\begin{theorem}[Normal rank]\label{thm:normalrank}
Suppose that $s\le g-4$, that $[u]\in B_4$, and that one of the
following holds:
\begin{enumerate}
\item[(a)] $I_1$ is trivial;
\item[(b)] $g\ge 5$ and the restricted rank of $[u]$ is at least three.
\end{enumerate}
Then at a general point of every maximal component $S_0$ of $S$ the
Hessian of $f$ has rank four, and its kernel is the tangent space of
$S_0$.
\end{theorem}

In case (a) this is Lemma~\ref{lem:slice}. The rest of this subsection
is the proof in case (b). We suppose that $S_0$ is a maximal component
along which the generic rank $\rho$ of the Hessian is at most three,
and derive a contradiction. For a general point $x\in S_0$ we write
$H_x=d^2f_x$, $K_x=\ker H_x$, of dimension $g-\rho$, and
$T_x=T_xS_0\subset K_x$, of dimension $g-4$.

\medskip\noindent\emph{Step 1: $Z_1=S_0$, and $\eta=0$, $\ell=0$ on
$S_0$.} By Lemma~\ref{lem:slice}, $S_0\subset Z_1$. As $g\ge 5$, the
scheme $Z_1$ has positive dimension, so by (MP2) it is integral, and it
is contained in $S$, of dimension $g-4$. Hence $Z_1=S_0$ with its
reduced structure; in particular $S_0$ is geometrically nondegenerate
and normal. If $\eta$ did not vanish identically on $S_0$,
Lemma~\ref{lem:etaZ} would give $r\le g-(g-4)-2=2$. Hence $\eta=0$ on
$S_0$, that is, $u\in K_x$. By (MP3) the multiplicity of $D$ at a
general point of $S_0$ is two, so $\rho\ge 1$ and $H|_{Z_1}\ne 0$; by
\eqref{eq:ellzero}, $\ell=0$ on $S_0$. By
Lemma~\ref{lem:nondeg}(1), $u\notin T_x$ at a general point.

\medskip\noindent\emph{Step 2: $\rho=3$.} Let $x\in S_0$ be general and
restrict $f$ to a general transversal fourfold slice through $x$ as in
the proof of Lemma~\ref{lem:slice}. The restriction $f_0$ has an
isolated critical point, and its first Hodge ideal is the restriction of
$I_1=\cI_{S_0}$, that is, the maximal ideal $\mathfrak m$ of the slice
at $x$. Let $\widetilde V^\bullet$ be the microlocal $V$-filtration of
$f_0$. By \cite[Theorem 1]{SaHI}, $I_1+(f_0)=\widetilde V^2+(f_0)$. Since
$f_0\in\mathfrak m^2$, Nakayama's lemma gives
$\widetilde V^2=\mathfrak m$. By \cite[Proposition 1.4]{JKSY} the image
of $\widetilde V^2$ in the Milnor algebra of $f_0$ is the part of the
spectral filtration of exponents at least two. Hence, counting the
spectral numbers of $f_0$ in the normalization in which the smallest is
the minimal exponent,
\begin{equation}\label{eq:onespectral}
\text{exactly one spectral number of $f_0$ is smaller than $2$.}
\end{equation}

Suppose $\rho\le 2$. In suitable coordinates on the slice, $f_0$ is a
sum of $\rho$ squares and of a function $p_0$ of order at least three in
$4-\rho$ residual variables, which are linear coordinates on
$K_x/T_x$ to first order. The cubic term of $p_0$ is the restriction to
the kernel of the Hessian of the third derivative of $f$; it is well
defined on $K_x/T_x$, because $d^3f(t,k,k')=0$ for $t\in T_x$ and
$k,k'\in K_x$, as one sees by differentiating $H(k,\cdot\,)=0$ along
$S_0$. Choose the residual coordinates $x_1,y$, and $x_2$ if $\rho=1$,
such that the $y$-axis is the class of $u$. Since
$\ell=d^3f(u,u,\cdot\,)$ vanishes, the cubic term of $p_0$ contains no
monomial divisible by $y^2$.

Consider the deformation
$f_\epsilon=f_0+\epsilon(a_1x_1^2y+a_2y^4+a_3x_2^2)$, with general
constants $a_i$, the last term being present only if $\rho=1$. Give the
weights $\tfrac38$ to $x_1$, $\tfrac14$ to $y$ and $\tfrac12$ to the
other variables. The monomials of weight at most one which can occur in
$f_\epsilon$ are the squares, $x_1^2y$ and $y^4$, all of weight one:
the other cubic monomials not divisible by $y^2$ have weight at least
$\tfrac98$, and the other monomials of degree at least four have weight
at least $\tfrac98$. For small general $\epsilon\ne 0$ the part of
weight one of $f_\epsilon$ is therefore a sum of two squares
and of $b_1x_1^2y+b_2y^4$ with $b_1b_2\ne 0$, which has an isolated
critical point. So $f_\epsilon$ is semiquasihomogeneous at $x$, and its
spectrum is that of its part of weight one \cite[Sections 1.5 and 1.6]{JKSY}: the numbers
$\tfrac{13}8+w$, where $\tfrac{13}8$ is the sum of the weights and $w$
runs through the weights $0,\tfrac14,\tfrac38,\tfrac12,\tfrac34$ of the
monomials $1,y,x_1,y^2,y^3$, a basis of the Milnor algebra. Two of them,
$\tfrac{13}8$ and $\tfrac{15}8$, are smaller than $2$. By the
semicontinuity of the spectrum \cite{St}, the number of spectral numbers
of $f_0$ in the interval $(t,t+1]$ is at least that of $f_\epsilon$ at
$x$, for every $t$. Taking $t+1$ slightly smaller than $2$ and not a
spectral number contradicts \eqref{eq:onespectral}. Hence $\rho=3$ and
$K_x=T_x\oplus\C u$.

\medskip\noindent\emph{Step 3: the theta-dual.} Put $\bar W=W/\C u$, of
dimension $g-1$, and let $\bar T_x$ be the image of $T_x$ in $\bar W$.
Since $u\in K_x$, the Hessian $H_x$ descends to a quadratic form
$\bar H_x$ on $\bar W$, of rank three, with kernel $\bar T_x$. We note
that by Lemma~\ref{lem:nondeg}(1), applied to the preimage in $W$,
\begin{equation}\label{eq:fixedplanes}
\text{a fixed subspace of $\bar W$ of dimension at most three meets
$\bar T_x$ trivially for general $x$.}
\end{equation}

Let $\Upsilon\subset A$ be the theta-dual of $S_0$, the closed subscheme
whose points $y$ are those with $S_0+y\subset D$ scheme-theoretically
\cite[Definition 2.3 and Proposition 2.5]{GL}; up to the sign of $y$ it
is the theta-dual of \cite{PP2}, by \cite[Proposition 2.6]{GL}. It
contains the origin. Since $S_0$ is a
geometrically nondegenerate $GV$-subscheme of dimension $g-4$,
\cite[Theorem 5.2]{PP2} shows that $\Upsilon$ is Cohen--Macaulay of pure
dimension three. By the universal property which defines $\Upsilon$
\cite[Definition 2.3]{GL}, a morphism $y\colon\mathcal B\to A$ with image near
the origin factors through $\Upsilon$ if and only if the function
$f(x+y)$ vanishes on $S_0\times\mathcal B$, where $S_0\ni x$ carries its reduced
structure. Since $f$ and $df$ vanish on $S_0$, this holds when $\mathcal B$ is
the first infinitesimal neighbourhood of the origin. Hence $\Upsilon$
contains this neighbourhood and its embedding
dimension at the origin is $g$. A Cohen--Macaulay local ring of
dimension $n$ and embedding dimension $e$ has multiplicity at least
$e-n+1$ (Abhyankar's inequality), so
\begin{equation}\label{eq:D1}
\operatorname{mult}_0\Upsilon\ge g-3+1=g-2 .
\end{equation}

Let $\mathcal C\subset\PP(W)$ be the projectivized tangent cone of
$\Upsilon$ at the origin, with its scheme structure. Its underlying reduced scheme is
equidimensional of dimension two, since $\Upsilon$ is equidimensional
of dimension three, and the degree of $\mathcal C$, counted with its
scheme-theoretic multiplicities, is $\operatorname{mult}_0\Upsilon$. For
general
$x\in S_0$ the quadric $H_x(y,y)=0$ contains $\mathcal C$
scheme-theoretically, because $\tfrac12H_x(y,y)$ is the initial form of
$y\mapsto f(x+y)$. Let $\Sigma$ be a component of $\mathcal C$, with its
reduced structure.

\smallskip\noindent\emph{The projection of $\Sigma$ from $[u]$ is a
curve.} The quadrics $\bar H_x=0$ in $\PP(\bar W)$ are cones over
smooth conics in $\PP(\bar W/\bar T_x)$, and they contain the closure
$\Gamma$ of the projection of $\Sigma$ from $[u]$. If $\Gamma$ were a
surface, the affine tangent space of its cone at a smooth point would
be a subspace of $\bar W$ of dimension three, which by
\eqref{eq:fixedplanes} projects isomorphically to $\bar W/\bar T_x$ for
general $x$; the projection of $\Gamma$ to $\PP(\bar W/\bar T_x)$ would
then be dominant, whereas it lies on a conic. Hence $\Gamma$ is a curve
and $\Sigma$ is the cone over $\Gamma$ with vertex $[u]$. The curve
$\Gamma$ is not a line: a line would be the projectivization of a plane
which, by \eqref{eq:fixedplanes}, maps isomorphically to a plane in
$\bar W/\bar T_x$ which is totally isotropic for a nondegenerate form
in three variables.

\smallskip\noindent\emph{Tangent hyperplanes.} Let $a\in\bar W$ be a
general point of the cone over $\Gamma$, and let $N_a\subset\bar W$ be
the plane tangent to this cone at $a$. For general $x\in S_0$ the
covector $\bar H_x(a,\cdot\,)$ on $\bar W$ is not zero, by
\eqref{eq:fixedplanes}. It vanishes on $N_a$, since $\bar H_x$ vanishes
on the cone over $\Gamma$, and its pullback to $W$ vanishes on $T_x$.
By Lemma~\ref{lem:nondeg}(2) the map
\begin{equation}\label{eq:D2}
S_0\dashrightarrow\PP(\Ann_{\bar W}N_a),\qquad
x\longmapsto[\bar H_x(a,\cdot\,)]
\end{equation}
is generically finite onto its image. Both sides have dimension $g-4$,
so it is dominant. Two consequences follow. First, the gradients at a
lift of $a$ of the quadrics containing $\mathcal C$ span the
annihilator of a space of dimension three, so $\mathcal C$ is reduced at
the general point of $\Sigma$. Secondly, when $a$ varies, the points
$[\bar H_x(a,\cdot\,)]$ fill a dense subset of the dual variety
$\Gamma^\vee\subset\PP(\bar W^*)$, which is a hypersurface because
$\Gamma$ is not a line.

\smallskip\noindent\emph{Duality.} The space $\bar W^*$ is $\Ann(u)$, on
which $B$ is a quadratic form of rank $r$. Since $\eta=\ell=0$ on $S_0$,
equation \eqref{eq:Hquad} reads $H_xB^\sharp H_x=\tfrac12G(x)H_x$, and
for $a$ on the cone over $\Gamma$
\[
B\bigl(\bar H_x(a,\cdot\,),\bar H_x(a,\cdot\,)\bigr)=\tfrac12G(x)\,\bar H_x(a,a)=0 .
\]
Hence $\Gamma^\vee$ is contained in the quadric $B=0$ of
$\PP(\Ann(u))$, which is irreducible because $r\ge 3$. So $\Gamma^\vee$
is this quadric, and by biduality $\Gamma$ is its dual variety, a smooth
quadric of dimension $r-2$ in a linear subspace of dimension $r-1$. As
$\Gamma$ is a curve, $r=3$ and $\Gamma$ is a conic, the same for all
components $\Sigma$. Therefore $\mathcal C$ has only one component, the
cone over this conic, and is generically reduced; its degree is two.
This contradicts \eqref{eq:D1}, since $g-2\ge 3$. The proof of
Theorem~\ref{thm:normalrank} is complete.

\subsection{A scalar identity}
\begin{proposition}\label{prop:N}
Let $x$ be a point of $S$ at which the Hessian $H$ has rank four and
at which $S$ is smooth of dimension $g-4$. Let $e\in W$ be a vector with
$H(e,\cdot\,)=\ell$, and put $d=\ell(e)$. Then
\begin{equation}\label{eq:N}
G(x)=d-F(x)\qquad\text{and}\qquad F(x)^2=d^2 .
\end{equation}
In particular $G(x)=0$ or $F(x)=-\tfrac12G(x)$.
\end{proposition}

\begin{proof}
The kernel of $H$ is $T_xS$. The covectors $\ell$ and $\tau$ vanish on
it, because $h$ and $T$ vanish on $S$; so $e$ exists, and $d$ does not
depend on its choice. Take the trace of \eqref{eq:Hquad} with respect
to the nondegenerate form induced by $H$ on $W/\ker H$, of dimension
four. The trace of $HB^\sharp H$ is $\sum B^{ij}H_{ij}=\Delta f(x)$,
which is $G+\tfrac13F$ at $x$; that of $\ell\otimes\ell$ is $d$; that of
$\eta\otimes\tau+\tau\otimes\eta$ is $2\tau(u)=2F$. Hence
$G+\tfrac13F+d=2G+\tfrac43F$, which is the first equation.

For the second, expand $Q$ along the line $x+tu$. We have
$f=\tfrac1{24}Ft^4+O(t^5)$ and
$df=t\eta+\tfrac12t^2\ell+\tfrac16t^3\tau+O(t^4)$, with $F=F(x)$. The
coefficient of $t^4$ in $h^2-\tfrac43PT$ is
$(\tfrac14-\tfrac29)F^2=\tfrac1{36}F^2$, that of $fG$ is
$\tfrac1{24}FG$, and that of $B(df,df)$ is
$\tfrac14B(\ell,\ell)+\tfrac13B(\eta,\tau)$. By \eqref{eq:Hquad}
evaluated on $(e,e)$, and since $\eta(e)=H(u,e)=\ell(u)=0$,
\[
B(\ell,\ell)=\tfrac12Gd-d^2 .
\]
By \eqref{eq:HBeta}, $B^\sharp\eta\equiv(\tfrac12G+\tfrac23F)u$ modulo
$\ker H$, so $B(\eta,\tau)=\tau(B^\sharp\eta)=(\tfrac12G+\tfrac23F)F$.
Hence
\[
0=\tfrac1{36}F^2+\tfrac14\bigl(\tfrac12Gd-d^2\bigr)
+\tfrac13\bigl(\tfrac12G+\tfrac23F\bigr)F-\tfrac1{24}GF .
\]
Substituting $G=d-F$ gives $\tfrac18(F^2-d^2)=0$.
\end{proof}

\section{A conservation law and the mixed identities}\label{sec:closedform}

In this section $[u]\in B_4$ and $s\le g-4$.

\subsection{The conservation law}
For $v\in W$ the function
\[
\Psi(v)=f\,\partial_vT-T\,\partial_vf+3h\,\partial_vP-3P\,\partial_vh
\]
is half of the derivative $\partial_{z,u}^3\partial_{z,v}$ at $z=0$ of
$f(x+z)f(x-z)$. It is linear in $v$, so $\Psi=f\,dT-T\,df+3h\,dP-3P\,dh$
is a covector field, and by the observation preceding \eqref{eq:gauge} it is a
section of $L^2$ with values in $V$. We have
\begin{equation}\label{eq:Psiu}
\Psi(u)=fF-4PT+3h^2=f\ast_{u^4}f .
\end{equation}
Put $l=\log f$ and $z=l''$, as in Remark~\ref{rem:zequation}. Then
$\Psi/f^2=dz'+6z\,dl'$. Let
\[
\mathcal E=\Delta z+2zz''-(z')^2+8z^3+3B(dl',dl'),\qquad
\vartheta=B^\sharp\bigl(dz'+6z\,dl'\bigr)-\mathcal E\,u .
\]
Since $z$ and the covector $dl'$ are invariant under the periods,
$\vartheta$ is a meromorphic vector field on $A$. Consider also the
vector fields and the function on $W$
\begin{align*}
\chi&=\bigl(\tfrac23F''+\tfrac32G''-3ch\bigr)u-2B^\sharp dT,\\
\zeta&=B^\sharp\Psi+\varrho\,u,\qquad
\varrho=\tfrac43T^2-\tfrac32h\bigl(\tfrac43F+G\bigr)
+f\bigl(\tfrac23F''+\tfrac32G''-3ch\bigr)-3f\Delta h+3B(df,dh),\\
a&=\tfrac32hG'-TG+\chi(f)+3B(df,dT)-3P\Delta h .
\end{align*}

\begin{proposition}[Conservation law]\label{prop:conservation}
\begin{enumerate}
\item The vector field $\vartheta$ on $A$ has no divergence.
\item We have $\zeta(f)=fa$ and $\divv\zeta=2a$.
\item There is an entire function $k$ on $W$ with $k'=0$ such that
$f^2\vartheta=\zeta-kf^2u$. In particular $\vartheta$ has poles of order
at most two along $D$.
\item Let $\omega$ be an invariant volume form on $A$. The meromorphic
form $\beta=\iota_\vartheta\omega$ of degree $g-1$ on $A$ is closed.
If $f_1=e^\lambda f$ with $\lambda$ affine and $\mu=d\lambda$, then
\begin{equation}\label{eq:L}
d\log f_1\wedge\beta=\frac{a_1\,\omega}{f^2},\qquad
a_1=a+\mu(\zeta)-kf\bigl(P+f\mu(u)\bigr).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Put $\mathrm e=z''+6z^2-3\Delta l-3c$, which is $3Q/f^2$ and
therefore vanishes. Since $(dl')'=dz$,
\[
\mathcal E'=\Delta z'+2zz'''+24z^2z'+6B(dz,dl'),\qquad
\divv B^\sharp\bigl(dz'+6z\,dl'\bigr)=\Delta z'+6B(dz,dl')+6z\Delta l' ,
\]
so that $\divv\vartheta=2z\bigl(3\Delta l'-z'''-12zz'\bigr)=-2z\,\mathrm e'=0$.

(2) Collecting the terms of $\zeta$ which do not contain the factor
$f$, and the others, write $\zeta=\zeta_1+\zeta_2$ with
\begin{align*}
\zeta_1&=3h\,B^\sharp dP-T\,B^\sharp df
+\bigl(\tfrac43T^2-\tfrac32h(\tfrac43F+G)\bigr)u,\\
\zeta_2&=f\chi+3B^\sharp(f\,dT-P\,dh)-3\bigl(f\Delta h-B(df,dh)\bigr)u .
\end{align*}
By \eqref{eq:Q} and \eqref{eq:Qprime},
$B(df,df)=-h^2+\tfrac43PT+fG$ and
$2B(df,dP)=-\tfrac23hT+(\tfrac43F+G)P+fG'$. Substituting,
\[
\zeta_1(f)=3h\,B(dP,df)-T\,B(df,df)+\bigl(\tfrac43T^2-\tfrac32h(\tfrac43F+G)\bigr)P
=f\bigl(\tfrac32hG'-TG\bigr),
\]
and $\zeta_2(f)=f\bigl(\chi(f)+3B(df,dT)-3P\Delta h\bigr)$ directly.
This gives $\zeta(f)=fa$. For the divergence we use
$\Delta f=G-cf+\tfrac13F$ and its derivatives along $u$; in particular
$\divv\chi=-\tfrac12G'''-cT$. One finds
\begin{align*}
\divv\zeta_1&=3B(dP,dh)-B(df,dT)+3h\Delta P-T\Delta f
+\tfrac23TF-\tfrac32TG-2hF'-\tfrac32hG',\\
\divv\zeta_2&=\chi(f)+f\divv\chi+6B(df,dT)-6P\Delta h,
\end{align*}
and therefore
\[
\divv\zeta-2a=3B(dP,dh)+B(df,dT)+\bigl(\tfrac13F-\tfrac12G\bigr)T
-\bigl(F'+\tfrac32G'\bigr)h-\bigl(\tfrac23F''+\tfrac32G''\bigr)P-\tfrac12fG''' .
\]
The right hand side is $\tfrac12Q'''$, as one sees by differentiating
\eqref{eq:Qprime} twice along $u$. Hence $\divv\zeta=2a$. Without the
assumption $Q=0$ the same computation gives, for an arbitrary function
$f$,
\[
\zeta(f)-fa=\tfrac32hQ'-TQ,\qquad\divv\zeta-2a=\tfrac12Q''' .
\]

(3) By (2), $\divv(\zeta/f^2)=(\divv\zeta)/f^2-2\zeta(f)/f^3=0$. The
vector fields $\zeta/f^2$ and $\vartheta$ have the same component
$B^\sharp\Psi/f^2$, so their difference is $k\,u$ with
$k=\varrho/f^2+\mathcal E$, and $k'=\divv(ku)=0$ by (1). The function
$k$ is meromorphic on $W$ with poles in the preimage of $D$, and it is
constant on the lines parallel to $u$. If it had a pole, its polar set
would be a hypersurface in the preimage of $D$ stable under translation
along $u$, and $P$ would vanish identically on $D$, which is not the
case. Hence $k$ is entire.

(4) The form $\beta$ is closed because $\vartheta$ has no divergence.
Further $d\log f_1\wedge\iota_\vartheta\omega=\vartheta(\log f_1)\,\omega$,
and by (2) and (3)
\[
f^2\vartheta(\log f_1)=\frac{(\zeta-kf^2u)(f)}f+\mu(\zeta-kf^2u)
=a-kfP+\mu(\zeta)-kf^2\mu(u).\qedhere
\]
\end{proof}

\begin{remark}
In terms of the equation $z''''+6(z^2)''=3\Delta z$ of
Remark~\ref{rem:zequation}, the field $\vartheta$ is the flux of the
conservation law obtained by multiplying the equation, integrated once
along $u$, by $2z$. For the equation of Kadomtsev and Petviashvili this
is the conservation of the density $z^2$. The point of
Proposition~\ref{prop:conservation}(3) is that this flux has poles of
order two only.
\end{remark}

\subsection{The Hodge filtration near the singular locus}
We use left $\cD_A$-modules with increasing Hodge filtrations. Let
\[
\cM=\cO_A(*D),\qquad\cN=\cM/\cO_A,
\]
with their structures of mixed Hodge modules. The module $\cN$ has a
smallest submodule $\mathcal P\subset\cN$ with quotient supported on
$S$; it underlies the pure Hodge module $\IC^H_D(-1)$, the piece of
lowest weight of $\cN$. Put $\mathcal Q=\cN/\mathcal P$. The morphisms
$\cM\to\cN\to\mathcal Q$ and $\mathcal P\to\cN$ are strict for the Hodge
filtrations. Let
\[
\mathcal J=(f)+(\partial_1f,\dots,\partial_gf)+\cI_S\,I_1\subset\cO_A .
\]

\begin{lemma}\label{lem:filtration}
\begin{enumerate}
\item $F_0\cM=\cO_A(D)$ and $F_1\cM=I_1\otimes\cO_A(2D)$, and
$\mathcal J\subset I_1$.
\item $F_0\mathcal Q=0$ and $\cI_S\cdot F_1\mathcal Q=0$.
\item If $\phi\in\mathcal J$, the class of $\phi/f^2$ in $\cN$ belongs to
$F_1\mathcal P$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The second equality is the definition of $I_1$, and the first
holds because $D$ has rational singularities \cite{EL}, so that the
pair $(A,D)$ is log canonical and $I_0=\cO_A$. Since $1/f\in F_0\cM$
and $\partial_i(1/f)=-\partial_if/f^2\in F_1\cM$, the functions $f$ and
$\partial_if$ belong to $I_1$; and $\cI_SI_1\subset I_1$.

(2) By \cite[Theorem A]{Ol} the lowest piece of the Hodge filtration of the piece
of lowest weight of $\cN$ is given by the adjoint ideal of $D$:
$F_0\mathcal P$ is the image of $\mathrm{adj}(D)\otimes\cO_A(D)$. The
adjoint ideal is trivial because $D$ is normal with rational
singularities \cite{EL}. Hence $F_0\mathcal P=F_0\cN$, and
$F_0\mathcal Q=0$ by strictness. The module $\mathcal Q$ underlies a
mixed Hodge module with support in $S$. For such a module, a function
vanishing on the support maps $F_p$ into $F_{p-1}$
\cite{Sa1}; the argument, by Kashiwara's equivalence along each
function vanishing on the support, applies to mixed Hodge modules as
it does to pure ones (see the proof of \cite[Lemma 8.3]{SchV}). Hence
$\cI_SF_1\mathcal Q\subset F_0\mathcal Q=0$.

(3) By (1) the class belongs to $F_1\cN$, and
$F_1\mathcal P=\mathcal P\cap F_1\cN$ by strictness. It remains to see
that the class of $\phi/f^2$ in $\mathcal Q$ is zero. For
$\phi\in\cI_SI_1$ this is (2). For $\phi=f\phi_1$ the function
$\phi_1/f$ lies in $F_0\cM$, which maps to $F_0\mathcal Q=0$. For
$\phi=\phi_1\partial_if$ we have
$\phi_1\partial_if/f^2=\partial_i\phi_1/f-\partial_i(\phi_1/f)$; the
classes of $\partial_i\phi_1/f$ and of $\phi_1/f$ in $\mathcal Q$ are
zero, and $\mathcal Q$ is a $\cD_A$-module.
\end{proof}

\begin{lemma}[A Lefschetz argument]\label{lem:lefschetz}
Let $\beta$ be a closed meromorphic form of degree $g-1$ on $A$ with
poles of order at most two along $D$. Let $\{A_i\}$ be a covering
of $A$ by Stein open sets with local equations $f_i$ of $D$ on $A_i$. Suppose that the
classes in $\cN$ of the coefficients of $\beta$, and of the forms
$d\log f_i\wedge\beta$ on $A_i$, belong to $F_1\mathcal P$. Then every
coefficient of $\beta$ is a linear combination with constant
coefficients of $1$ and of the functions $\partial_j\partial_k\log f$.
\end{lemma}

\begin{proof}
Let $\DR(\mathcal P)$ be the de Rham complex
$\mathcal P\to\Omega^1_A\otimes\mathcal P\to\dots\to\Omega^g_A\otimes\mathcal P$,
placed in degrees $-g,\dots,0$. Its hypercohomology in degree $j$ is
the intersection cohomology of $D$ in degree $j+g-1$. By hypothesis the
class $\bar\beta$ of $\beta$ is a closed global section of
$\Omega^{g-1}_A\otimes F_1\mathcal P$; let
$b\in\mathbb H^{-1}(A,\DR(\mathcal P))$ be its class.

\smallskip\noindent\emph{The class $b$ is zero.} The holomorphic de
Rham complex of $A$ acts on $\DR(\mathcal P)$ by exterior product, and
this induces the cup product with the cohomology of $A$. The class
$c_1(L)$ is represented by the \v{C}ech cocycle $d\log(f_i/f_j)$ of
closed holomorphic one-forms. Hence $c_1(L)\cup b$ is represented, in
the \v{C}ech--de Rham complex of $\DR(\mathcal P)$, by the cochain
$(d\log(f_i/f_j)\wedge\bar\beta)_{ij}$ with values in
$\Omega^g_A\otimes\mathcal P$. By hypothesis the classes $\tau_i$ of
$d\log f_i\wedge\beta$ are sections of $\Omega^g_A\otimes\mathcal P$ on
$A_i$, and $\tau_i-\tau_j=d\log(f_i/f_j)\wedge\bar\beta$. As the
$\tau_i$ are of top degree, they are closed, and the cochain is the
total coboundary of $(\tau_i)$. Since \v{C}ech hypercohomology maps
to hypercohomology, $c_1(L)\cup b=0$. By the hard
Lefschetz theorem for the pure Hodge module $\IC^H_D$ \cite{Sa1},
\cite[Theorem 16.1]{SchO}, the
cup product with $c_1(L)$ is an isomorphism from intersection
cohomology in degree $g-2$ to degree $g$, that is, from
$\mathbb H^{-1}$ to $\mathbb H^{1}$. Hence $b=0$.

\smallskip\noindent\emph{A filtered primitive.} Let $F_p\DR(\mathcal P)$
be the subcomplex with terms $\Omega^{g+j}_A\otimes F_{p+g+j}\mathcal P$
in degree $j$. For $p=2-g$ its term in degree $-1$ is
$\Omega^{g-1}_A\otimes F_1\mathcal P$, its term in degree $-2$ is
$\Omega^{g-2}_A\otimes F_0\mathcal P$, and its terms in lower degrees
vanish because $F_{-1}\mathcal P=0$. By the strictness of the direct
image of a polarizable Hodge module under the projective morphism
$A\to\mathrm{pt}$ \cite{Sa1}, \cite[Theorem 16.1]{SchO}, the map
\[
\mathbb H^{-1}\bigl(A,F_{2-g}\DR(\mathcal P)\bigr)\longrightarrow
\mathbb H^{-1}\bigl(A,\DR(\mathcal P)\bigr)
\]
is injective. The class of $\bar\beta$ on the left maps to $b=0$. Hence
$\bar\beta$ is a coboundary in the \v{C}ech--de Rham complex of
$F_{2-g}\DR(\mathcal P)$. A cochain of total degree $-2$ in this complex
has only a component of \v{C}ech degree zero, with values in
$\Omega^{g-2}_A\otimes F_0\mathcal P$, and the condition that its total
coboundary has no component of \v{C}ech degree one means that it is a
global section. Hence
\[
\bar\beta=d\alpha,\qquad\alpha\in H^0\bigl(A,\Omega^{g-2}_A\otimes
F_0\mathcal P\bigr).
\]

\smallskip\noindent\emph{Conclusion.} By Lemma~\ref{lem:filtration},
$F_0\mathcal P=F_0\cN=\cO_A(D)/\cO_A$. From the exact sequence
$0\to\cO_A\to\cO_A(D)\to\cO_A(D)/\cO_A\to 0$, with $h^0(L)=1$ and
$H^1(A,L)=0$, the space of global sections of $\cO_A(D)/\cO_A$ is
isomorphic to $H^1(A,\cO_A)$, of dimension $g$. The classes of the
functions $\partial_v\log f$, $v\in W$, are global sections, since the
translates of $\log f$ by periods differ from it by affine functions,
and they are linearly independent for independent $v$: otherwise
$\partial_vf$ would vanish on $D$ for some $v\ne 0$. Hence $\alpha$ is
the class of a form $\widetilde\alpha$ whose coefficients are constant
combinations of the $\partial_v\log f$. The coefficients of
$d\widetilde\alpha$ are constant combinations of the functions
$\partial_j\partial_k\log f$, which are meromorphic functions on $A$.
The form $\beta-d\widetilde\alpha$ is then a meromorphic form on $A$
whose class in $\cN$ vanishes, that is, a holomorphic form on $A$; its
coefficients are constant.
\end{proof}

\subsection{The numerators}
By Proposition~\ref{prop:conservation}, the coefficients of the closed
form $\beta=\iota_\vartheta\omega$ are, up to sign, the components of
$\zeta-kf^2u$ divided by $f^2$, and the forms $d\log f_1\wedge\beta$
have the numerators $a_1$ of \eqref{eq:L}. Modulo the ideal $(f)$ these
numerators are the components of $\zeta$ and the functions
$a+\mu(\zeta)$. Recall $\Lambda=2B^\sharp dP-(\tfrac43F+G)u$. Since
$P\in(\partial_if)$ and $T^2\in\cI_SI_1$ by Lemma~\ref{lem:hT}, the
definitions give
\begin{equation}\label{eq:C}
\zeta\equiv\tfrac32h\,\Lambda,\qquad a\equiv\tfrac32hG'-TG
\pmod{\mathcal J}.
\end{equation}

\begin{proposition}[The numerators]\label{prop:numerators}
Suppose that $I_1$ is trivial, or that $g\ge 5$ and $r\ge 3$. Then the
components of $\zeta$ and the function $a$ belong to $\mathcal J$.
\end{proposition}

If $I_1$ is trivial, then $\mathcal J\supset\cI_S$, and the assertion
follows from \eqref{eq:C} because $h$ and $T$ vanish on $S$. The rest
of this subsection is the proof in the other case. We assume $g\ge 5$,
$r\ge 3$ and $Z_1\ne\emptyset$. By (MP2), $I_1=\cI_{Z_1}$. Since
$h,T\in\cI_S$, by \eqref{eq:C} it suffices to prove:
\begin{align}
&\Lambda=0\ \text{ at every point of }Z_1;\label{eq:claimLambda}\\
&\tfrac32hG'-TG\in\mathcal J .\label{eq:claima}
\end{align}
We use the notation $H,\eta,\ell,\tau$ of Lemma~\ref{lem:hT} at the
points of $Z_1$. By Lemma~\ref{lem:hT}, $G$ and $F$ restrict to
sections of $L$ on $Z_1$. By Theorem~\ref{thm:normalrank} and
Proposition~\ref{prop:N},
\begin{equation}\label{eq:GF}
G\bigl(F+\tfrac12G\bigr)=0\quad\text{on every maximal component of }S .
\end{equation}

\begin{lemma}\label{lem:generators}
Suppose that $G$ does not vanish identically on $Z_1$. Then
$F=-\tfrac12G$ on $Z_1$, and $\eta$ does not vanish identically on
$Z_1$.
\end{lemma}

\begin{proof}
Let $x$ be a general point of $Z_1$, with local ring $\cO_x$ and
maximal ideal $\mathfrak m$. Put $\gamma_0=G(x)\ne 0$, $b=F(x)$,
$K=\ker H$ and $\kappa=\rank H$. We have $\kappa\le 3$: at a point where
the Hessian has rank at least four the minimal exponent is at least
two, by the theorem of Thom and Sebastiani, and $I_1$ is trivial. We
also have $\ell\in\C\eta$ at $x$: this is \eqref{eq:etaell} if
$\eta_x\ne 0$; if $\eta$ vanishes identically on $Z_1$, then $\ell=0$,
by \eqref{eq:ellzero} if $H|_{Z_1}\ne 0$ and by \eqref{eq:Hquad} if
$H|_{Z_1}=0$.

Consider the ideal $\mathfrak a=(f,\partial_1f,\dots,\partial_gf,h,T)$
of $\cO_x$. Its zero locus is $S$, by Lemma~\ref{lem:hT}. We claim that
the vector space $\mathfrak a/\mathfrak m\mathfrak a$ has dimension at
most four; we write $[\phi]$ for the class of $\phi\in\mathfrak a$.
First, $[f]=0$: by \eqref{eq:Q},
$fG=h^2+B(df,df)-\tfrac43PT\in\mathfrak m\mathfrak a$, and $G$ is a
unit. Choose a complement $N$ of $K$ in $W$, containing $u$ if
$\eta_x\ne 0$, and let $\alpha(v)$, for $v\in W$, be the class of
$\partial_vf$ in the quotient of $\mathfrak a/\mathfrak m\mathfrak a$ by
the $\kappa$ classes $[\partial_nf]$, $n\in N$. Thus $\alpha$ is linear
and vanishes on $N$. Reducing \eqref{eq:dQ}, evaluated on $v\in W$,
modulo $\mathfrak m\mathfrak a$ we obtain in this quotient
\begin{equation}\label{eq:Gen}
[h]\,\ell(v)+\alpha\bigl(B^\sharp H(v,\cdot\,)\bigr)
-\tfrac23[T]\,\eta(v)-\tfrac23\alpha(u)\,\tau(v)-\tfrac12\gamma_0\,\alpha(v)=0 .
\end{equation}
For $v\in K$ the first three terms vanish, because
$\ell(v)\in\C\,\eta(v)$ and $\eta(v)=H(u,v)=0$. Hence
\begin{equation}\label{eq:GenK}
\tfrac12\gamma_0\,\alpha(v)=-\tfrac23\alpha(u)\,\tau(v)\qquad(v\in K).
\end{equation}

\smallskip\noindent\emph{Case $\eta_x\ne 0$.} Then $u\in N$, so
$\alpha(u)=0$, and $\alpha=0$ by \eqref{eq:GenK}. Now \eqref{eq:Gen} for
a vector $v$ with $\eta(v)\ne 0$ shows that $[T]$ is a multiple of
$[h]$. So $\mathfrak a/\mathfrak m\mathfrak a$ is spanned by the
$\kappa$ classes $[\partial_nf]$ and by $[h]$.

\smallskip\noindent\emph{Case $\eta_x=0$.} Then $\eta$ and $\ell$ vanish
on $Z_1$ and $u\in K$. By \eqref{eq:Hquad}, $HB^\sharp H=\tfrac12\gamma_0H$.
Taking the trace with respect to the form induced by $H$ on $W/K$, as
in the proof of Proposition~\ref{prop:N}, we get
$\gamma_0+\tfrac13b=\tfrac12\kappa\gamma_0$, hence
\begin{equation}\label{eq:traceb}
b=3\gamma_0\bigl(\tfrac12\kappa-1\bigr),\qquad
\tfrac43b+\gamma_0=(2\kappa-3)\gamma_0\ne 0 .
\end{equation}
Since $\tau(u)=b$, equation \eqref{eq:GenK} for $v=u$ gives
$(\tfrac43b+\gamma_0)\alpha(u)=0$, so $\alpha(u)=0$ and then $\alpha=0$.
Thus $\mathfrak a/\mathfrak m\mathfrak a$ is spanned by the $\kappa$
classes $[\partial_nf]$ and by $[h]$, $[T]$. This proves the claim if
$\kappa\le 2$. Let $\kappa=3$, so that $b=\tfrac32\gamma_0$. The
differential of \eqref{eq:Qprime} gives, modulo the ideal
$(f,\partial_1f,\dots,\partial_gf,T)$,
\[
2\,(d^2f)(B^\sharp dP,\cdot\,)-\bigl(\tfrac43F+G\bigr)dP+\tfrac23\,dP(u)\,dT\equiv 0,
\]
where we used $h=dP(u)$. The left hand side is the image of $dP$ under
an endomorphism of the module of covector fields whose value at $x$ is
\[
\lambda\longmapsto\Phi(\lambda)-3\gamma_0\lambda+\tfrac23\lambda(u)\,\tau,
\qquad\Phi(\lambda)=2H(B^\sharp\lambda,\cdot\,).
\]
This value is injective. Indeed, if $\lambda$ is in its kernel,
evaluation on $u$ gives $-3\gamma_0\lambda(u)+\tfrac23b\lambda(u)
=-2\gamma_0\lambda(u)=0$, because $H(\cdot\,,u)=\eta=0$; so
$\Phi(\lambda)=3\gamma_0\lambda$. But $\Phi^2=\gamma_0\Phi$ by
$HB^\sharp H=\tfrac12\gamma_0H$, so $3\gamma_0$ is not an eigenvalue of
$\Phi$ and $\lambda=0$. Hence the endomorphism is invertible near $x$,
the components of $dP$ lie in $(f,\partial_if,T)$, and so does
$h=dP(u)$. Therefore $\mathfrak a/\mathfrak m\mathfrak a$ is spanned by
three classes $[\partial_nf]$ and $[T]$.

\smallskip
By Nakayama's lemma $\mathfrak a$ is generated by four elements, and by
Krull's theorem every component of $S$ through $x$ has codimension at
most four; it is a maximal component. By \eqref{eq:GF} and
$\gamma_0\ne 0$ we get $b=-\tfrac12\gamma_0$. In the case $\eta_x=0$
this contradicts \eqref{eq:traceb}, which would give
$\kappa=\tfrac53$. Hence $\eta_x\ne 0$, and $F=-\tfrac12G$ at the
general point of $Z_1$, hence on $Z_1$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:claimLambda}]
If $\eta$ does not vanish identically on $Z_1$, this is
Lemma~\ref{lem:etaZ}. Suppose $\eta=0$ on $Z_1$. Then $G=0$ on $Z_1$
by Lemma~\ref{lem:generators}, and $\ell=0$ on $Z_1$ as at the beginning
of the proof of that lemma. By \eqref{eq:Hquad}, $HB^\sharp H=0$ at the
points of $Z_1$. The endomorphism $v\mapsto B^\sharp H(v,\cdot\,)$ of $W$
has then square zero, and its trace $\Delta f$ vanishes. Hence
$F=3(\Delta f-G)=0$ on $Z_1$, and
$\Lambda=2B^\sharp\eta-(\tfrac43F+G)u=0$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:claima}]
At the points of $Z_1$, a replacement of $f$ by $\mathsf af$ changes $G'$ into
\begin{equation}\label{eq:Gprimegauge}
\mathsf a\bigl(G'+\mu(\Lambda)+2G\mu(u)\bigr)=\mathsf a\bigl(G'+2G\mu(u)\bigr),
\end{equation}
by the product rule, $\Delta f=G+\tfrac13F$ and \eqref{eq:claimLambda}.

\smallskip\noindent\emph{Case $H|_{Z_1}\ne 0$.} We first find a constant
vector $v$ with $\eta(v)=G$ on $Z_1$. If $G=0$ on $Z_1$ take $v=0$.
Otherwise $F=-\tfrac12G$ on $Z_1$ by Lemma~\ref{lem:generators}, and
\eqref{eq:claimLambda} reads $B^\sharp\eta=\tfrac16Gu$; take
$v=6B^\sharp\nu$ with $\nu(u)=1$, so that
$\eta(v)=6\nu(B^\sharp\eta)=G$. By \eqref{eq:Gprimegauge} and the
transformation rule for $\ell$ in Lemma~\ref{lem:hT}, the function
$G'-\ell(v)$ is a section of $L$ on $Z_1$ of parity $-$. Since $H$ is a
nonzero section of parity $+$, Lemma~\ref{lem:parity} gives
$G'=\ell(v)$ on $Z_1$. Thus $G'-\partial_vh$ and $G-\partial_vP$ belong
to $\cI_{Z_1}=I_1$, and
\[
\tfrac32hG'-TG\equiv\tfrac32\bigl(h\,\partial_vh-\tfrac23T\,\partial_vP\bigr)
\pmod{\cI_SI_1}.
\]
By \eqref{eq:dQ} evaluated on $v$, the right hand side belongs to
$(f)+(\partial_if)$.

\smallskip\noindent\emph{Case $H|_{Z_1}=0$.} Then $\eta=0$ on $Z_1$, and
as in the proof of \eqref{eq:claimLambda} we have $G=0$, $\ell=0$ and
$F=0$ on $Z_1$. It suffices to show that $G'=0$ on $Z_1$, for then
$G,G'\in I_1$. By \eqref{eq:Gprimegauge}, $G'$ is a section of $L$ on
$Z_1$ of parity $-$. Suppose that it is not identically zero. Then all
sections of $L$ on $Z_1$ of parity $+$ vanish, by
Lemma~\ref{lem:parity}. One of them is $\tau=dT$, which is multiplied
by $\mathsf a$ under $f\mapsto \mathsf af$ because $\eta=\ell=0$. Hence $\tau=0$ on
$Z_1$. Let $x\in Z_1$ be general and $\lambda_0=G'(x)\ne 0$. On the line
$x+tu$ we have $f=\tfrac1{120}F'(x)t^5+O(t^6)$ and $df=O(t^4)$. In the
coefficient of $t^6$ of $Q$ the contributions of $h^2$ and of
$\tfrac43PT$ cancel, that of $B(df,df)$ is zero, and that of $fG$ is
$\tfrac1{120}F'(x)\lambda_0$. Hence $F'(x)=0$, and
$\lambda_0=G'(x)=\Delta P(x)$.

Consider the symmetric forms $d^2P$ and $d^2h$ at the points of $Z_1$.
Under $f\mapsto \mathsf af$ they become $\mathsf a\,d^2P$ and $\mathsf a(d^2h+2\mu(u)\,d^2P)$.
So the $2\times 2$ minors of the pair $(d^2P,d^2h)$ are sections of
$L^2$ on $Z_1$ of parity $-$, and they vanish by
Lemma~\ref{lem:parity}. At $x$ the form $d^2P$ is not zero, because its
contraction with $B$ is $\lambda_0$. Hence $d^2h=\kappa_0\,d^2P$ at $x$
for some constant $\kappa_0$. Replace $f$ by $\mathsf af$ with $\mathsf a(x)=1$ and
$\mu(u)=-\tfrac12\kappa_0$. The new function satisfies \eqref{eq:Q} with
the same $B$ and $c$; it vanishes to order at least three at $x$; its
second derivative along $u$ vanishes to order at least three at $x$;
and the value of $G'$ at $x$ is still $\lambda_0\ne 0$. By
Theorem~\ref{thm:codim3}, applied to the Taylor series of the new
function at $x$, the singular locus of $D$ has codimension at
most three at $x$, since its dimension at $x$ is that of its formal
completion. This contradicts $s\le g-4$.
\end{proof}

This completes the proof of Proposition~\ref{prop:numerators}.

\subsection{The mixed identities}
\begin{proposition}[Mixed identities]\label{prop:mixed}
Suppose that $I_1$ is trivial, or that $g\ge 5$ and $r\ge 3$. Then for
every $v\in E$ there are constants $c_v$ and $c_v^{jk}=c_v^{kj}$ such
that
\begin{equation}\label{eq:Mstrong}
\Psi(v)=c_v\,f^2+\sum_{j,k}c_v^{jk}\,f\ast_{e_je_k}f
\end{equation}
identically on $W$. Equivalently, $\varphi(u,u,u,v)=0$ for every $\varphi\in F_4$.
In particular, with the quadratic form $M_v(\lambda)=-\sum
c_v^{jk}\lambda_j\lambda_k$ on $V$,
\begin{equation}\label{eq:M}
-T\,\partial_vf+3h\,\partial_vP-3P\,\partial_vh\equiv M_v(df)\pmod{(f)}.
\end{equation}
\end{proposition}

\begin{proof}
For $v=u$ this is \eqref{eq:Psiu} and \eqref{eq:Qdef}. Let $\beta$ be
the closed form of Proposition~\ref{prop:conservation}. Cover $A$ by
small Stein open sets $A_i$ over which the projection $W\to A$ has sections;
the local equations of $D$ obtained from these sections are of the form
$f_i=e^{\lambda_i}f$ with $\lambda_i$ affine. The numerators of the
coefficients of $\beta$ are the components of $\zeta-kf^2u$, and those
of $d\log f_i\wedge\beta$ are the functions $a_1$ of \eqref{eq:L}. By
Proposition~\ref{prop:numerators} all of them belong to $\mathcal J$.
By Lemma~\ref{lem:filtration}(3) the hypotheses of
Lemma~\ref{lem:lefschetz} are satisfied. Hence every component of the
vector field $\vartheta$ is a constant combination of $1$ and of the
functions $\partial_j\partial_k\log f=f^{-2}f\ast_{e_je_k}f$. For
$\lambda\in\Ann(u)$ the component $\lambda(\vartheta)$ is
$\lambda(B^\sharp\Psi)/f^2=\Psi(B^\sharp\lambda)/f^2$. This gives
\eqref{eq:Mstrong} for $v\in B^\sharp(\Ann(u))$, and
$E=\C u+B^\sharp(\Ann(u))$.

For the reformulation we use the notation of the proof of
Proposition~\ref{prop:bilinear}. We have
$2\Psi(v)=\sum_\sigma\varphi_\sigma(x)\,\partial_u^3\partial_v\psi_\sigma(0)$,
and the right hand side of \eqref{eq:Mstrong} is obtained in the same
way from $\psi(0)$ and the vectors $\partial_j\partial_k\psi(0)$. As the
$\varphi_\sigma$ are linearly independent, \eqref{eq:Mstrong} is
equivalent to the statement that $\partial_u^3\partial_v\psi(0)$ lies in
the span of $\psi(0)$ and of the $\partial_j\partial_k\psi(0)$, that is,
that $\mu\cdot\partial_u^3\partial_v\psi(0)=0$ for every linear form
$\mu$ defining an element of $\Gamma_{00}$. This number is
$24\,\varphi(u,u,u,v)$ for the term $\varphi$ of degree four of that element.
Finally \eqref{eq:M} is \eqref{eq:Mstrong} modulo $f$.
\end{proof}

\section{End of the proof of the quartic criterion}\label{sec:endquartic}

In this section $s\le g-4$, the point $[u]\in B_4$ has restricted rank
$r\ge 2$, and $U$, $R$, $\xi$, $\eta$, $q_1$, $q_2$ are as in
Proposition~\ref{prop:transverse}. We assume the conclusions of
Theorem~\ref{thm:normalrank} and of Proposition~\ref{prop:mixed}, and
derive a contradiction. We write $M_i=M_{v_i}$ for $i=1,2$, so that by
\eqref{eq:M}
\begin{equation}\label{eq:Mi}
-T\,q_i(df)+3h\,\partial_{v_i}P-3P\,\partial_{v_i}h\equiv M_i(df)\pmod{(f)}
\qquad(i=1,2).
\end{equation}

\subsection{A constant direction on the Gauss fibres}
\begin{lemma}\label{lem:independent}
Suppose that $\xi$ and $\eta$ are linearly independent at the general
point of $U$. Then the vector field $X=B^\sharp df-\tfrac23Tu$ is
tangent to $U$ at its general points.
\end{lemma}

\begin{proof}
Work near a general point of $U$. By \eqref{eq:P} the function
\[
\Delta_{12}=q_1(df)\,q_2(dP)-q_2(df)\,q_1(dP)
\]
does not vanish on $U$, since $\xi$ and $\eta$ are independent elements
of the plane $\Ann(R+\C u)$. Let $C=q_1M_2-q_2M_1$, a cubic form on
$V$. By \eqref{eq:Mi},
\[
C(df)\equiv 3h\,\Delta_{12}\pmod{(f,P)} .
\]
By \eqref{eq:Xformulas}, $Xf$ and $XP$ belong to $I=(f,P,h)$, and the
derivative of $df$ along $X$ is congruent to $\tfrac12G\,df$ modulo
$I$. As $C$ is homogeneous of degree three,
$X(C(df))\equiv\tfrac32G\,C(df)\equiv 0$ modulo $I$. Applying $X$ to the
displayed congruence we get $3\Delta_{12}\,Xh\in I$, hence $Xh\in I$.
Thus $X$ preserves the ideal $I$, its flow preserves $V(I)$ and its
irreducible component $U$, and $X$ is tangent to $U$.
\end{proof}

\begin{proposition}\label{prop:direction}
There is $\delta\in\{-\tfrac23,\tfrac13\}$ such that at a general point
$x$ of $U$ the vector
\[
\Xi(x)=B^\sharp\xi+\delta\,T(x)\,u
\]
has the following properties.
\begin{enumerate}
\item $\Xi(x)$ is tangent to $U$, it is not a multiple of $u$, and the
derivative of $df$ in the direction $\Xi(x)$ is proportional to $\xi$.
\item If $q_i(\xi)\ne 0$, then $T(x)=-M_i(\xi)/q_i(\xi)$. In particular
the point $[\Xi(x)]\in\PP(W)$ depends only on $[\xi]=\gamma(x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
If $\xi$ and $\eta$ are generically independent on $U$, take
$\delta=-\tfrac23$ and use Lemma~\ref{lem:independent} and
\eqref{eq:KX}. Otherwise take $\delta=\tfrac13$ and use
Lemma~\ref{lem:dependent}. Modulo $u$ the vector $\Xi(x)$ is
$\sum_iq_i(\xi)v_i$, which is not zero because
$(q_1(\xi),q_2(\xi))\ne 0$. On $U$ we have $f=P=h=0$, so \eqref{eq:Mi}
gives $-Tq_i(\xi)=M_i(\xi)$. Then
$\Xi(x)=B^\sharp\xi-\delta M_i(\xi)q_i(\xi)^{-1}u$ is homogeneous of
degree one in $\xi$.
\end{proof}

\begin{proposition}\label{prop:subgroup}
There is an abelian subvariety $A_1\subset A$ of positive dimension such
that $U$ is stable under translation by $A_1$, the Gauss map is constant
on the cosets of $A_1$ in $U$, and $\Xi(x)\in T_0A_1$ for general
$x\in U$.
\end{proposition}

\begin{proof}
Let $\Gamma_U\subset A\times\PP(V)$ be the closure of the graph of
$\gamma|_U$, and let $A_1$ be the connected component of the group of
translations of $A$ which preserve $\Gamma_U$, acting on the first
factor. Let $(x,[\xi])$ be a very general point of $\Gamma_U$, and let
$\Phi\subset A$ be the irreducible component through $x$ of the fibre
of $\Gamma_U\to\PP(V)$ over $[\xi]$; it is closed in $A$, and the
component through $x$ of the fibre of $\gamma|_U$ is a dense open subset
of it. By
Proposition~\ref{prop:direction}, at a general point $x'$ of $\Phi$
the vector $\Xi(x')$ lies in the kernel of the differential of
$\gamma|_U$, which is $T_{x'}\Phi$, and it is proportional to
$\Xi(x)$. So the constant vector $\Xi(x)$ is tangent
to $\Phi$ at its general points. A closed irreducible subvariety of $A$
to which a constant vector field is tangent at its general points is
preserved by the corresponding translations. So $\Phi$ is stable under the
translations by the multiples of $\Xi(x)$, hence under the abelian
subvariety $A_x$ which they generate, and $A_x+(x,[\xi])\subset\Gamma_U$.
For each of the countably many abelian subvarieties $A'$ of $A$, the
set of points $p\in\Gamma_U$ with $A'+p\subset\Gamma_U$ is closed, and
if it is not all of $\Gamma_U$ it does not contain the very general
point. Hence $A_x$ preserves $\Gamma_U$, so $A_x\subset A_1$ and
$\Xi(x)\in T_0A_1$. This holds for very general $x$, hence for general
$x$, and $\Xi(x)\ne 0$.
\end{proof}

\subsection{The ample divisor on a coset}
Let $A_1$ be as in Proposition~\ref{prop:subgroup}, and let
$\kappa\subset U$ be a general coset of $A_1$. The tangent space
$R$ of $U$ is the same at all points of $\kappa$ lying over a smooth
point of the image of $U$ in $A/A_1$, and $T_0A_1\subset R$. On
$\kappa$ we have
\[
df=\sigma\,\xi_0
\]
with a fixed covector $\xi_0$ and a section $\sigma$ of the ample line
bundle $L|_\kappa$, not identically zero. By
Proposition~\ref{prop:direction}(2), $T=t_0\sigma$ on $\kappa$ with a
constant $t_0$, and $\Xi=\sigma\,v_0$ with the constant vector
\[
v_0=B^\sharp\xi_0+\delta\,t_0\,u\in T_0A_1,\qquad v_0\ne 0 .
\]
The divisor of $\sigma$ on $\kappa$ is not empty, and its support is
$S\cap\kappa$, because $f=0$ and $df=\sigma\xi_0$ on $\kappa$. Let
$\bar U$ be the image of $U$ in $A/A_1$, of dimension
$g-3-\dim A_1$. The components of $S\cap\kappa$, for general $\kappa$,
have dimension $\dim A_1-1$ and lie in components of $S\cap U$ which
dominate $\bar U$; by the theorem on the dimension of fibres such a
component of $S\cap U$ has dimension at least
$(g-3-\dim A_1)+(\dim A_1-1)=g-4$. If $s<g-4$ this is a contradiction
and the proof is finished; so let
$s=g-4$. Then these components of $S\cap U$ are maximal components of
$S$, and every component
of the divisor of $\sigma$ on a general coset is a component of
$S_0\cap\kappa$ for a maximal component $S_0$ of $S$ contained in $U$,
which may depend on the component; a general point $x$ of it is a
general point of $S_0$. Fix such a component, with its
$S_0$ and $x$, and let $H=d^2f_x$, $\eta=H(u,\cdot\,)$, $\ell=dh_x$.

By Theorem~\ref{thm:normalrank}, $H$ has rank four and
$\ker H=T_xS_0\subset R$. Differentiating $df=\sigma\xi_0$ along
$\kappa$ at $x$ gives $H(c,\cdot\,)=d\sigma(c)\,\xi_0$ for
$c\in T_0A_1$. By generic smoothness of $S_0\to U/A_1$, the space
$\ker H\cap T_0A_1$ is the tangent space of the fibre
$S_0\cap\kappa$, of dimension $\dim A_1-1$. Hence
\begin{equation}\label{eq:HT0A1}
H(T_0A_1,\cdot\,)=\C\,\xi_0 .
\end{equation}

\begin{lemma}\label{lem:Gzero}
The covectors $\eta$ and $\xi_0$ are linearly independent, and $G(x)=0$.
\end{lemma}

\begin{proof}
Choose $c\in T_0A_1$ with $H(c,\cdot\,)=\xi_0$. If
$\eta=H(u,\cdot\,)$ were a multiple of $\xi_0$, a vector $u-tc$ would
lie in $\ker H\subset R$, and then $u\in R$, contradicting
$R\cap E_2=0$. Now $H(c,c)=\xi_0(c)=0$ and $H(c,u)=\xi_0(u)=0$,
because $\xi_0$ vanishes on $R+\C u$, and $H(u,u)=h(x)=0$. So the
images of $c$ and $u$ span a totally isotropic plane $\Pi$ in the space
$W/\ker H$, which has dimension four and on which $H$ is nondegenerate;
this plane is its own orthogonal. The covector $\ell$ vanishes on
$\ker H$ and on $u$, as in Proposition~\ref{prop:N}, and on $c$,
because $h=0$ on $U\supset\kappa$. Hence $\ell=H(e,\cdot\,)$ with
$e\in\Pi$, and $d=\ell(e)=H(e,e)=0$. By \eqref{eq:N}, $F(x)^2=0$ and
$G(x)=-F(x)=0$.
\end{proof}

\begin{proof}[End of the proof]
On $\kappa$, where $f=P=h=0$, the second formula of
\eqref{eq:Xformulas} reads
\[
\sigma\,(d^2f)\bigl(B^\sharp\xi_0-\tfrac23t_0u,\cdot\,\bigr)=\tfrac12G\sigma\,\xi_0 .
\]
Dividing by $\sigma$ and passing to the limit at $x$ we get, by
Lemma~\ref{lem:Gzero},
\[
H\bigl(B^\sharp\xi_0-\tfrac23t_0u,\cdot\,\bigr)=0,\qquad\text{hence}\qquad
H(v_0,\cdot\,)=\bigl(\delta+\tfrac23\bigr)t_0\,\eta .
\]
The left hand side is a multiple of $\xi_0$ by \eqref{eq:HT0A1}, and
$\eta$ is not. Therefore $H(v_0,\cdot\,)=0$, so that
$v_0\in\ker H\cap T_0A_1$ is tangent at $x$ to the fibre
$S_0\cap\kappa$. This holds at the general point of every component of
the divisor of $\sigma$ on $\kappa$. So the support of this divisor is
stable under the translations by the multiples of the nonzero vector
$v_0\in T_0A_1$. This is impossible, because it is the support of an
ample divisor on the coset $\kappa$ of the abelian variety $A_1$.
\end{proof}

\subsection{Proof of the theorems}\label{ss:prooftheorems}
\begin{proof}[Proof of Theorem~\ref{thm:trivialI1}]
Suppose $I_1=\cO_A$. Then $s\le g-4$ by Lemma~\ref{lem:slice}.
Assertion (2) is Proposition~\ref{prop:mixed}, which holds for every
$[u]\in B_4$ when $I_1$ is trivial. If $[u]\in B_4$ had restricted rank
$r\ge 2$, Proposition~\ref{prop:transverse} would give a component $U$,
and Theorem~\ref{thm:normalrank}(a) and Proposition~\ref{prop:mixed}
would lead to the contradiction of this section. Hence every point of $B_4$ has restricted rank at most one, and if
$B_4$ is not empty, $(A,L)$ is a Jacobian by
Proposition~\ref{prop:KP}. In this proof the
results of \cite{MP} and Theorem~\ref{thm:codim3} were not used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
If $g=4$ and $I_1$ is trivial this is Theorem~\ref{thm:trivialI1}. Let
$g\ge 5$, $s\le g-4$ and $[u]\in B_4$. By
Proposition~\ref{prop:ranktwo}, $r\ne 2$. If $r\ge 3$, then
Theorem~\ref{thm:normalrank}(b) and Proposition~\ref{prop:mixed} hold,
and this section gives a contradiction. Hence $r\le 1$, and
Proposition~\ref{prop:KP} applies.
\end{proof}

For Part~\ref{part:compare} we note that in both proofs the conclusion
$r\le1$ is reached before Proposition~\ref{prop:KP} is applied.

Theorem~\ref{thm:quartic} follows from Theorem~\ref{thm:rank}, from
\cite[Theorem G]{MP} and from \cite[Theorem 4]{Iz2}, as explained after
the statement of Theorem~\ref{thm:rank}.

\part{The graph and the quartics compared directly}\label{part:compare}

By Corollary~\ref{cor:quarticgraph} the condition of the graph
criterion and the condition of the quartic criterion, the latter with
the bound $\dim\Sing D\le g-4$, are equivalent, because both
characterize the Jacobians of nonhyperelliptic curves. In this part we
prove this equivalence for $g\ge5$ directly, using neither the theorem of Schreieder nor the theorem of Shiota. As a by-product (Corollary~\ref{cor:gf-jacobian}) we obtain, for $g\ge5$, proofs of the converse directions of Theorems~\ref{thm:graph} and, for $\dim\Sing D\le g-4$, of Theorem~\ref{thm:quartic} which avoid these two theorems; for the latter the assertion on the restricted rank in Theorem~\ref{thm:rank}, and with it \cite{MP}, is still used (Remark~\ref{rem:gf-schreieder}). The four main results do not depend on
this part.

\subsection*{Outline}
Both conditions are compared with a third one, the condition
\eqref{eq:gf-trace} on a curve $C\subset A$: for every sheet $x$ of
the theta divisor and every sheet $p$ of the curve, the trace of
$(dx)^{-1}dp$ is $1$ or $-1$.
\begin{itemize}
\item Proposition~\ref{prop:gf-sign}: under \eqref{eq:gf-trace} the
tangent map of $C$ has degree one or two. In degree one the sheets of
$D$ are the sums of $N$ of the $2N$ sheets of $C$ and the graph is the
Johnson graph; in degree two $\dim\Sing D\ge g-3$.
\item Proposition~\ref{prop:gf-sing} and Corollary~\ref{cor:gf-jacobian}: in degree one, $\dim\Sing D\le g-4$, and $(A,L)$ is the Jacobian of the normalization of $C$.
\item Proposition~\ref{prop:gf-arc}: if $\dim\Sing D\le g-4$, a point
$[u_0]$ of $B_4$ of restricted rank at most one is the tangent direction at a point of a curve $C\subset A$ which satisfies \eqref{eq:gf-trace}; the curve is obtained by moving the point in $B_4$.
\item Proposition~\ref{prop:gf-compare} combines these statements with
Proposition~\ref{prop:graphquartic} and with the rank assertion of
Theorem~\ref{thm:rank}.
\item Proposition~\ref{prop:gf-global}: the curve of
Proposition~\ref{prop:gf-arc} satisfies $C-C\subset V_{00}$.
\end{itemize}

\subsection*{Inputs}
Sections~\ref{ss:conormal}--\ref{ss:descent}; Part~\ref{part:graph}
up to the statement that the summands have rank one, through
Proposition~\ref{prop:graphquartic}, whose proof is also used; from
Part~\ref{part:quartic}, the bilinear identity
(Sections~\ref{ss:displacement} and~\ref{ss:restrictedrank}),
Lemmas~\ref{lem:contracted} and~\ref{lem:contractedpolar}, the
positivity argument of Proposition~\ref{prop:transverse}, and the
assertion of Theorem~\ref{thm:rank} that the restricted rank is at
most one, with the inputs of its proof, in particular \cite{MP}. From
the literature: the monodromy and the general position of a general
hyperplane section of an irreducible curve
\cite[Chapter~III, \S1]{ACGH}, the biduality theorem \cite{Kl}, and
the normality of $D$ \cite{EL}. A reader who wishes
to form a first opinion may begin with the case of a double cover in
the proof of Proposition~\ref{prop:gf-sign} (Steps 2 to 4) and with
the second coefficient in the proof of Proposition~\ref{prop:gf-arc}
(Step 3).

\section{Signed differentials on a Gauss fibre}\label{sec:gf-sign}
In this part $(A,L)$, $D$, $f$ and $S=\Sing D$ are as in
Part~\ref{part:quartic}; in particular $D$ is an irreducible symmetric
theta divisor on $A$, and $g=N+1\ge4$. The sheets of $D$ are the main
sheets of Section~\ref{ss:descent}; we call them the \emph{theta
sheets}. Covectors are denoted by $\xi$, and $H=\ker\xi$. In this part the letter $S$ also denotes a subset of $[2N]$, as in Part~\ref{part:graph}, and the letters $m$, $d$, $c$, $r$, $s$, $\tau$, $\delta$ are used as defined below (in Section~\ref{sec:gf-flow} the letters $r$ and $s$ denote unknowns of a differential equation), not as in the earlier parts.

Let $C\subset A$ be an integral curve and $\widetilde C$ its
normalization. Let $Y\subset\PP(W)$ be the closure of the set of the
tangent directions of $C$, let $\widetilde Y$ be its normalization, and
$d=\deg Y$. We assume that the tangent map
$\tau\colon\widetilde C\to\widetilde Y$ is not constant. Then $\Lambda_C$
is clean: for a local parameter on $C$ with velocity $u$ and
acceleration $v$, the pairs $(p,[\xi])$ with $\xi(u)=0$ form a variety
of dimension $N$, and at a general such pair $\xi(v)\ne0$, so that its
projection to $\PP(V)$ is \'etale there. A general hyperplane meets $Y$
in $d$ points, so $C$ has $m=d\deg\tau$ sheets. We fix a splitting
model $X$ for $\Lambda_D$ and $\Lambda_C$ together
(Section~\ref{ss:conormal}), with group $\Pi$, and call it the
\emph{common model}. By Section~\ref{ss:diff} the differential
$D_x=dx$ of a theta sheet is an isomorphism $H^*\to H$, and the
differential of a sheet $p_j$ of $C$ is a symmetric map $H^*\to H$ of
rank one.

The condition which links the two criteria is the following: for every
theta sheet $x$ and every sheet $p_j$ of $C$,
\begin{equation}\label{eq:gf-trace}
       \operatorname{tr}\big((dx)^{-1}dp_j\big)\in\{1,-1\}.
\end{equation}
The trace is a rational function on $X$, so under \eqref{eq:gf-trace}
it is a constant $\varepsilon_{xj}=\pm1$. Since $dp_j$ has rank one,
\[
\det(dx-\varepsilon\,dp_j)=\det(dx)\,\bigl(1-\varepsilon
\operatorname{tr}((dx)^{-1}dp_j)\bigr),
\]
so \eqref{eq:gf-trace} says that for a suitable sign $\varepsilon$ the
map $d(x-\varepsilon p_j)$ has rank $N-1$: removing the point $p_j$
from $x$, or adding it, lowers the rank by one. On a Jacobian this
holds because $p_j$ either occurs in the divisor $x$ or in its
residual divisor.

\begin{proposition}[Signed differentials]\label{prop:gf-sign}
Let $C\subset A$ be an integral curve whose tangent map $\tau$ is not
constant, and suppose that \eqref{eq:gf-trace} holds for every theta
sheet and every sheet of $C$. Then $C$ generates $A$ and
$\deg\tau\le2$.
\begin{enumerate}
\item If $\deg\tau=1$, then $d=2N$, and for a general hyperplane the
theta sheets are precisely
\begin{equation}\label{eq:gf-labels}
            x_S=c_0+\sum_{i\in S}p_i,\qquad |S|=N,\quad S\subset[2N],
\end{equation}
with one constant $c_0$. The difference graph is $J(2N,N)$.
\item If $\deg\tau=2$, then $d=N$, a translate of $C$ is symmetric
under $x\mapsto-x$, the divisor $D$ is a translate of the sum of $N$
copies of this translate, and $\dim\Sing D\ge g-3$. There are at most
$2^N$ theta sheets.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Descent.} Fix a theta sheet $x$ and let $\varepsilon_j$ be the
signs in \eqref{eq:gf-trace}. For $\sigma\in\Pi$ the trace of
$(d(x\circ\sigma))^{-1}d(p_j\circ\sigma)$ is the composition with
$\sigma$ of the trace of $(dx)^{-1}dp_j$, because $\sigma$ is a
birational automorphism of $X$ over $\PP(V)$; as the traces are
constants, the sign of the pair $(x\circ\sigma,p_j\circ\sigma)$ is
that of $(x,p_j)$. Hence the stabilizer $\Pi_x$ permutes the sheets
of $C$ and preserves the signs, and the sum $\sum\varepsilon_jdp_j$ is
invariant under $\Pi_x$. Applying Lemma~\ref{lem:descent}(2) to the
one-forms $a\circ\sum\varepsilon_jdp_j$, $a\in V$, we find that the
sum equals $\Phi\,dx$ for a constant endomorphism $\Phi$ of $W$.
Since the image of each $dp_j$ lies in $H$ and $dx$ maps onto $H$, we
have $\Phi(H)\subset H$ for a general hyperplane $H$, hence for every
hyperplane, so $\Phi$ is scalar. Applying $(dx)^{-1}$ and taking traces gives
\begin{equation}\label{eq:gf-signed}
                dx=\frac{N}{m}\sum_j\varepsilon_jdp_j.
\end{equation}

The tangent lines of $C$ thus span a space containing a general
hyperplane, so they span $W$ and $C$ generates $A$.

\smallskip\noindent\emph{Step 1: the tangent map has degree at most two.}
For each $p_j$ and a local parameter with velocity $u$ and
acceleration $v$ we have $dp_j=-u\otimes u/\xi(v)$ by differentiating
$\xi(u)=0$. Thus over a given direction all the $dp_j$ are proportional. By \eqref{eq:gf-trace} their ratios are signs. If two distinct sheets
have the same differential, they differ by a constant translation
$a$ preserving $C$. We claim that no nonzero translation preserves $C$.
By the remark after \eqref{eq:gf-trace}, $d(x-\varepsilon_jp_j)$ has rank $N-1$. The closure $Z$ of the image of $x-\varepsilon_jp_j$ has dimension $N-1$, and
$D=Z+\varepsilon_j C$ by containment and dimension. A translation preserving $C$ therefore preserves $D$, and it is zero because the polarization is principal.
Hence $\deg\tau\le2$. If $\deg\tau=2$, the two differentials are opposite and the paired points have a constant sum; the constant is the same for all pairs, because $\Pi$ is transitive on the sheets of $C$ and preserves the pairs. After translating
$C$ the involution on $\widetilde C$ induces negation on $C$ (the constant-sum identity extends from the dense set of paired points); this translation
does not affect \eqref{eq:gf-trace}.

\smallskip\noindent\emph{Step 2: even sign changes when $\deg\tau=2$.}
For either value of $\deg\tau$, the $d$ points of a general hyperplane
section of $Y$ have the full symmetric group as monodromy group, and
they are in linear general position, that is, any $N$ of them span the
hyperplane \cite[Chapter~III, \S1]{ACGH}; these statements hold for an
irreducible curve which spans the projective space, and $Y$ spans
$\PP(W)$ by the descent step. In particular $d\ge N$.

Now assume $\deg\tau=2$. We call the $d$ points of
$Y\cap\PP(H)$ the \emph{positions} and the two sheets of $C$ over a
position its \emph{lifts}. Two sheets are lifts of one position if and
only if they have the same tangent direction, so $\Pi$ permutes the
positions and acts on the $2d$ lifts through the group of signed
permutations. The dual variety $Y^\vee$ is a hypersurface, and by the biduality theorem \cite{Kl} a general point of $Y^\vee$ is a hyperplane which is tangent to $Y$ at exactly one smooth point. The hyperplanes which contain a tangent line, or a limit of tangent lines, at one of finitely many given points, and the hyperplanes which are tangent to $Y$ and pass through a given singular point, form families of dimension $N-2$. So a general tangent hyperplane avoids the singular points of $Y$, is tangent at a point outside the branch values of $\widetilde C\to\widetilde Y$, and is transverse to $Y$ at its other points. Its contact has order two: the tangent hyperplanes with contact of order at least three at a point which is not a flex contain the osculating plane, and $Y$ has finitely many flexes. A small loop around a general point of $Y^\vee$, in the complement of the branch locus of $X\to\PP(V)$, therefore exchanges two positions $i,j$ and fixes the others; since $\widetilde C\to\widetilde Y$ is unramified
over a neighbourhood of the point of tangency, the loop exchanges the
lifts of $i$ with those of $j$ sheet by sheet and fixes the other
lifts. We call this element $\varsigma$; only its action on the lifts is used.

The pairs of sheets of $C$ with distinct tangent directions, together
with a hyperplane containing both directions, form a bundle of
projective spaces over an open subset of $\widetilde C^2$, which is
irreducible. Hence $\Pi$ is transitive on the ordered pairs of lifts
of distinct positions, and there is an element $a$ which fixes one
lift of $j$ and exchanges the two lifts of $i$; as $a$ is a signed
permutation, it fixes both lifts of $j$. The element $a$ may move the other positions, but it preserves the set of the four lifts of $i$ and $j$, so $a\varsigma a^{-1}$ fixes all other lifts. The product $a\varsigma a^{-1}\varsigma$ then fixes the lifts of the positions other than $i,j$ and exchanges
the two lifts of $i$ and the two lifts of $j$. Conjugating by
elements of $\Pi$, which induces all permutations of the positions,
we obtain the exchange of the lifts at any two positions, and so
every even number of such exchanges.

\smallskip\noindent\emph{Step 3: if $\deg\tau=2$, then $d=N$ or $d=2N$.} Assume $\deg\tau=2$. Choose one lift from each pair and put $M_i=dp_i=z_i z_i^t$ in
coordinates at a fixed general fibre. Equation \eqref{eq:gf-signed} gives
\[
        dx=(N/d)A(e),\qquad A(e)=\sum_{i=1}^d e_i M_i,
                  \qquad e_i=\operatorname{tr}((dx)^{-1}M_i).
\]
We call $e=(e_i)$ the \emph{pattern} of $x$ and $\prod_ie_i$ its \emph{parity}. If $\sigma\in\Pi$ exchanges the two lifts of the positions $i$ and $j$ and fixes the other lifts, then by the equivariance in the descent step the pattern of $x\circ\sigma$ is $e$ with $e_i$ and $e_j$ negated. So by Step 2 all patterns of the same parity as $e$ occur as patterns of theta sheets. For each such pattern,
$e_i\operatorname{tr}(A(e)^{-1}M_i)=N/d$.
Cauchy--Binet and differentiation of the determinant therefore give
\begin{equation}\label{eq:gf-det}
  \sum_{|I|=N}(\mathbf 1_{i\in I}-N/d)\det(z_I)^2
                    \prod_{j\in I}e_j=0 \qquad(1\le i\le d).
\end{equation}
On a fixed parity class the sign monomials $\prod_{j\in I}e_j$ are orthogonal unless their index sets coincide or are complements: the class is a coset of the group of even sign changes, on which the characters $\prod_{j\in I}e_j$ and $\prod_{j\in I'}e_j$ agree only if $I'=I$ or $I'$ is the complement of $I$ (for any other pair, flip one sign inside and one outside the symmetric difference).
Two index sets with $N$ elements are complements of each other only if $d=2N$. So for $d\ne2N$ all coefficients in \eqref{eq:gf-det} vanish individually, and if moreover $d>N$ this contradicts the nonvanishing of the maximal minors (linear general position, Step 2): for $i\notin I$ the coefficient is $-(N/d)\det(z_I)^2$. If both parities occur, the even changes give every pattern and ordinary character orthogonality
on the full cube gives the same contradiction whenever $d>N$. Hence $d=N$, or $d=2N$ and all theta sheets have the same parity.

\smallskip\noindent\emph{Step 4: $d=2N$ is impossible when $\deg\tau=2$.} Suppose $\deg\tau=2$ and $d=2N$. For $\sigma\in\Pi$ write $p_i\circ\sigma=\eta_i(\sigma)\,p_{\pi(i)}$ for the chosen lifts, with $\pi$ the permutation of the positions induced by $\sigma$ and $\eta_i(\sigma)=\pm1$. Then $\chi(\sigma)=\prod_i\eta_i(\sigma)$ is a homomorphism $\Pi\to\{\pm1\}$ which does not depend on the choice of the lifts, and the pattern $e'$ of $x\circ\sigma$ satisfies $e'_{\pi(i)}=\eta_i(\sigma)e_i$, so the parity of $x\circ\sigma$ is $\chi(\sigma)$ times that of $x$; by Step 3 the character $\chi$ is trivial. A branch value of
$\widetilde C\to \widetilde Y$ over a smooth point of $Y$ is impossible: a general
hyperplane through that point is transverse there and elsewhere
and avoids the remaining exceptional points (project from that point and use generic smoothness). A small loop around the locus of hyperplanes through that point exchanges the two lifts of exactly one position, which changes the parity: the local intersection point
crosses the branch value with multiplicity one by transversality,
and the other lifts extend over a small disc.
Thus every branch value lies above a singular point of $Y$.

Let $\gamma_Y$ be the genus of $\widetilde Y$ and $\delta=p_a(Y)-\gamma_Y$. If $r$ is the number of branch
values, $r\le2\delta$. Indeed a singular point with $b$ branches
contributes at least $b-1$ to $\delta$ by comparing constant terms
on its normalized branches, and at least one also for $b=1$.
Hence $b$ is at most twice the contribution of the point to $\delta$ in every case. The $g$ translation-invariant one-forms on $A$ restrict to linearly independent forms on $\widetilde C$, because $C$ generates $A$, and by Step 1 they are anti-invariant under the involution of $\widetilde C$. The forms on $\widetilde C$ which are invariant under the involution are the pullbacks of the forms on $\widetilde Y$. Riemann--Hurwitz gives
\begin{equation}\label{eq:gf-RH}
                  g\le g(\widetilde C)-\gamma_Y=\gamma_Y-1+r/2\le p_a(Y)-1.
\end{equation}

But $p_a(Y)\le N+1=g$. This is the bound of Castelnuovo for a curve of degree $2N$ which spans $\PP^N$; as $Y$ may be singular, we recall the argument, which uses only that $Y$ is integral of degree $2N$ and that the points of a general hyperplane section are in linear general position. For the $2N$ points of
a general hyperplane section in $\PP^{N-1}$, the degree $j$ Hilbert
function is at least $\min(2N,j(N-1)+1)$. Indeed, in any subset of
that size, separate each point by a product of $j$ linear forms,
partitioning the other points into groups of at most $N-1$ and
using linear general position. Multiplication by the hyperplane
equation in the homogeneous coordinate ring of $Y$ is injective,
and its quotient surjects onto the homogeneous coordinate ring of
the section. Thus the successive Hilbert function differences are
at least these bounds for $j\ge1$. Comparing with the eventual polynomial
$2Nj+1-p_a(Y)$ gives $p_a(Y)\le N+1$ (deficits $N,1,0,\ldots$).
This contradicts \eqref{eq:gf-RH}.

\smallskip\noindent\emph{Step 5: if $\deg\tau=2$, the singular locus is large.}
If $d=N$, \eqref{eq:gf-signed} gives $dx=\sum e_i dp_i$. Integrating on the common
model gives $D$ contained in a translate of $N$ copies of $C$ added
together, since $C=-C$ after translation. Equality follows by
dimension. Write $C^{+k}$ for the sum of $k$ copies. Up to the
same translation every $z\in C^{+(N-2)}$ is singular on $D$:
for every smooth $p\in C$ the curve $z-p+C$ lies in $D$ and passes through $z$, because $-p\in C$. Smoothness would force $T_zD$ to contain every translated
tangent line of $C$, which span $W$. Since $C^{+N}$ has dimension
$N$, $C^{+(N-2)}$ has dimension $N-2=g-3$. This proves the asserted lower bound.

\smallskip\noindent\emph{Step 6: birational case.}
Now $m=d$. For each index set $J$ write $A_J=\sum_{i\in J}M_i$. The $M_i=dp_i$ sum to zero by Galois invariance and
Lemma~\ref{lem:descent}(1). Taking the trace after applying $(dx)^{-1}$ gives
$d=2k$ with $k$ positive signs. For the positive set $S$, \eqref{eq:gf-signed} gives
\[
       A_S:=\sum_{i\in S}M_i=(k/N)dx,\qquad
       \det A_{S\setminus\{i\}}=(1-N/k)\det A_S\quad(i\in S).
\]
Here the determinant formula follows from \eqref{eq:gf-trace}. Every $k$-set occurs
by full symmetric monodromy. In particular $k\ge N$.

If $k>N$, adjacent $k$-sets have the same determinant by their
common deletion. Thus all have the same nonzero determinant.
At a fixed general fibre choose columns $z_i$ with $M_i=z_i z_i^t$.
Cauchy--Binet gives
\[
             \det A_S=\sum_{I\subset S,\ |I|=N}\det(z_I)^2 .
\]
Hence all squared maximal minors are equal. Indeed the inclusion
sum from $N$-sets to $k$-sets is injective: for functions on the $j$-subsets of $[2k]$ let $U_j$ be the map to the functions on the $(j+1)$-subsets which sums over the subsets with $j$ elements. Counting gives
$U_j^*U_j-U_{j-1}U_{j-1}^*=(2k-2j)I$, so $U_j$ is injective
for $j<k$. Their composite is the inclusion sum times $(k-N)!$,
and constants map onto constants.
At least one minor is nonzero by full rank.
All minors would therefore be $\pm a$ for one $a\ne0$.
The three-term Pl\"ucker relation with $N-2$ fixed columns and four
others would sum three numbers $\pm a^2$ to zero, impossible.
This proves $k=N$.

\smallskip\noindent\emph{Step 7: actual points and differences.}
By Step 6, $x-\sum_{i\in S}p_i$ has zero differential, hence is constant.
Transitivity on the sheets of the irreducible $D$ and equivariance of
the signs make the constant identical for all sheets. This proves
\eqref{eq:gf-labels}, including uniqueness for each label.
A constant-coefficient relation $\sum a_i M_i=0$ on the common
model forces all $a_i$ equal: subtract its transform by a transposition
and use the distinct image lines. Differentiating an equality of
two differences in \eqref{eq:gf-labels} now forces equality of their indicator
differences, since the coefficients sum to zero. The reverse follows
from \eqref{eq:gf-labels}. All equalities here are generic identities; there are only finitely
many comparisons, so a common open suffices. Thus a nonzero difference with $j=|S\setminus T|$
occurs $\binom{2N-2j}{N-j}$ times, as required.

\smallskip\noindent\emph{Step 8: the theta sheets when $\deg\tau=2$.}
Let $\deg\tau=2$, so that $d=N$ and, after a translation, $C=-C$.
Choose one sheet $p_i$ from each pair. For a theta sheet $x$ with the
pattern $e$, the sheet of the $i$-th pair with trace $+1$ in
\eqref{eq:gf-trace} is $e_ip_i$. The expression $x-\sum_ie_ip_i$ is
constant by \eqref{eq:gf-signed}, and the constant is the same for
all theta sheets, by the equivariance in the descent step and the
transitivity of $\Pi$ on the theta sheets. Hence a theta sheet is
determined by its pattern, and there are at most $2^N$ theta sheets.
\end{proof}

By the proposition the case of a double cover has a large singular locus. Conversely the birational case has a small one. The proof uses the list \eqref{eq:gf-labels} of the sheets, the normality of $D$, and the differential of the addition map on a symmetric product, also at divisors with multiple points.

\begin{proposition}[Singular locus in the birational case]\label{prop:gf-sing}
Under the hypotheses of Proposition~\ref{prop:gf-sign}, if
$\deg\tau=1$, then $\widetilde C$ is a smooth curve of genus $g$ which
is not hyperelliptic, the tangent map is its canonical embedding, the
map $\widetilde C^{(N)}\to D$, $E\mapsto c_0+\sum_{p\in E}p$, is
birational, and $\dim\Sing D\le N-3=g-4$.
\end{proposition}
\begin{proof}
Let $i\colon\widetilde C\to A$ be the normalization map onto $C$ followed by inclusion.
By birationality the tangent map identifies $\widetilde C$ with the normalization of $Y$.
The $g$ constant one-forms restrict independently to $\widetilde C$, since
$C$ generates. The bound for the arithmetic genus in Step 4 of the proof of Proposition~\ref{prop:gf-sign}, which used only that $Y$ is integral of degree $2N$ with hyperplane sections in linear general position, gives
\[
             g\le g(\widetilde C)\le p_a(Y)\le N+1=g.
\]
Thus $Y$ is smooth and the restricted forms constitute the complete
canonical system of $\widetilde C$. In particular they have no common zero, so the tangent map is the canonical map of $\widetilde C$ and $i$ is an immersion; as $\tau$ is birational onto the smooth curve $Y$, the curve $\widetilde C$ is not hyperelliptic and $\tau$ is its canonical embedding.

\emph{The sum is birational.} By \eqref{eq:gf-labels} and dimension the map
\[
  a\colon\widetilde C^{(N)}\longrightarrow D,\qquad
           E\longmapsto c_0+\sum_{p\in E}i(p)
\]
is surjective, with multiplicities counted. For a general point
of $D$ every preimage consists of distinct points, since the
diagonal has smaller dimension. Its Gauss hyperplane contains all
their tangent directions by varying one point at a time. Hence
the preimage is an $N$-subset of the $2N$ hyperplane points.
Distinct subsets give distinct images by \eqref{eq:gf-labels}. So $a$ is birational.

\emph{The critical set.} Write $\Sigma$ for the locus where the
differential into $A$ has rank less than $N$. The annihilator of the image of the differential at $E$ is $H^0(\widetilde C,K_{\widetilde C}(-E))$; so $\Sigma$ is the set of the divisors $E$ with $h^0(K_{\widetilde C}(-E))\ge2$, that is, by the theorem of Riemann and Roch, of the divisors which move in a pencil. Indeed near a point of multiplicity $l$
take a coordinate $z$ centred there and a form
$\sum_{j\ge0}a_j z^j\,dz$. Its local primitive summed over the
$l$ points has linear part $\sum_{j=1}^l(-1)^{j-1}a_{j-1}e_j$ in
the elementary symmetric functions $e_j$, by Newton's identities.
This proves the assertion even on the diagonal.

Consider the projective incidence
\[
 I=\{(E,[\alpha]): E\le\operatorname{div}(\alpha)\}
               \subset \widetilde C^{(N)}\times\PP H^0(\widetilde C,K_{\widetilde C}).
\]
It has finite fibres over the second factor, including over forms
with multiple zeros. Over $\Sigma$ its fibres under the first
projection have dimension at least one. Its part over $\Sigma$
misses a general $[\alpha]$ under the second projection by linear
general position of the hyperplane points. Since the second factor
has dimension $N$, we obtain $\dim\Sigma+1\le N-1$ if nonempty.

\emph{The last dimension drop.}
A zero-dimensional fibre of $a$ would give a finite morphism over
a neighbourhood by properness and upper semicontinuity, hence an
isomorphism there by birationality and normality of $D$. Thus over
a singular point there is a positive-dimensional component of the
fibre. This component lies in $\Sigma$, since its tangent directions
at general smooth points are killed by the differential into $A$.
Consequently every fibre of $\Sigma$ over $\Sing D$
has dimension at least one, and
\[
              \dim\Sing D\le\dim\Sigma-1
                 \le N-3=g-4. \qedhere
\]
\end{proof}

\begin{corollary}[A Jacobian without the theorems of Schreieder and Shiota]\label{cor:gf-jacobian}
Under the hypotheses of Proposition~\ref{prop:gf-sign}, if
$\deg\tau=1$, then $(A,L)$ is the Jacobian of the curve
$\widetilde C$, which is not hyperelliptic.
\end{corollary}

\begin{proof}
Let $J$ be the Jacobian of $\widetilde C$ and $\Theta_J$ its theta
divisor, a translate of the image $W_{g-1}$ of
$\widetilde C^{(N)}$. By Proposition~\ref{prop:gf-sing} the genus of $\widetilde C$ is $g$, and by Proposition~\ref{prop:gf-sign} the curve $C$ generates $A$. So the homomorphism $\varrho\colon J\to A$ induced by $i$ is surjective, hence an isogeny, of some degree $n$. The map $\widetilde C^{(N)}\to D$ of Proposition~\ref{prop:gf-sing} is the composition of the birational map $\widetilde C^{(N)}\to W_{g-1}$ with $\varrho$ and a translation; as it is birational, $\varrho$ maps a translate $\Theta'$ of $\Theta_J$ birationally onto $D$. The divisor $\varrho^*D$ is reduced, because $\varrho$ is \'etale; the map $\varrho^{-1}(D)\to D$ is finite \'etale of degree $n$, so every component of $\varrho^{-1}(D)$ dominates $D$; and $\varrho^*D$ contains the $n$ translates of $\Theta'$ by the points of the kernel of $\varrho$, each of degree one over $D$,
which are distinct because no nonzero translation preserves a theta
divisor of the Jacobian $J$. Hence $\varrho^*D$ is the sum of these
translates, and it is numerically equivalent to $n\,\Theta_J$. Taking
self-intersection numbers we get $n\cdot g!=n^g\cdot g!$, so $n=1$,
and $\varrho$ is an isomorphism which maps $\Theta'$ onto $D$.
\end{proof}

\section{From a quartic zero to the signed differentials}\label{sec:gf-flow}
The notation is that of Section~\ref{sec:gf-sign}, but no curve is given. We start from a point of $B_4$ of restricted rank at most one, move it, and integrate the resulting family of directions to a curve. On a Jacobian this family is the family of the tangent directions of the Abel--Jacobi curve, with $u=p'$, $v=p''$ and $w=p'''$ up to normalization. In this section $B$ is the tensor of \eqref{eq:Qdef}, and we write $H_{ab}=f\ast_{ab}f$ and $H_4=f\ast_{u^4}f$ in the notation of Section~\ref{ss:displacement}. The letters $F$, $G$, $K$, $J$ and $\mathcal E_t$ have the meaning given in the proof of Proposition~\ref{prop:gf-arc} and not that of Part~\ref{part:quartic}.

\begin{proposition}[The moving direction]\label{prop:gf-arc}
If $\dim\Sing D\le g-4$ and $[u_0]\in B_4$ has restricted rank at most one, there is
an integral curve $C\subset A$ with nonconstant tangent map satisfying
\eqref{eq:gf-trace} for every pair of sheets. It contains a parametrized disc
$p(t)$ with $p'(0)=u_0$ and, in rank zero, $p''(0)=0$.
\end{proposition}
\begin{proof}
\smallskip\noindent\emph{Normalization.}
Subscripts of $f$ denote derivatives in the indicated directions. At the initial point we suppress the subscript $0$. In \eqref{eq:Qdef} take
$B=-v^2+\frac23u\odot w$ where $u\odot w=\tfrac12(u\otimes w+w\otimes u)$; in terms of \eqref{eq:Bnormal} the vector $v$ is $\sqrt{-1}$ times, and $w$ three times, the vector of the same name there. We start with
\begin{equation}\label{eq:gf-Q}
 Q=\tfrac13H_4+H_{vv}-\tfrac23H_{uw}-cf^2=0,
\end{equation}
where in rank zero we may and do take $v=0$, and $v\notin\C u$ in rank one.
Write $P=f_u$, $h=f_{uu}$, $T=f_{uuu}$, $F=f_v$, $G=f_w$.
On $D$ the initial equation is
\begin{equation}\label{eq:gf-QD}
               h^2-F^2-\tfrac43PT+\tfrac23PG=0.
\end{equation}
Let $\mathcal E_0=(f=P=0)$ be the first polar, with its scheme structure. It is a complete intersection, since
the Gauss map is dominant. All its components have general point
smooth on $D$. We keep track of their scheme multiplicities.

\smallskip\noindent\emph{Step 1: the initial polar.}
For a contracted component $U$ let $M_U$ be the annihilator of the
span of its Gauss image. By Lemma~\ref{lem:contracted} this is the Lie algebra of an
abelian subvariety stabilizing $U$. Thus $u\in M_U$ and $h=T=0$
on $U$, so \eqref{eq:gf-QD} gives $v\in M_U$. At a general point of $U$,
$dP|_{TD}\ne0$. Indeed on a general coset $\kappa$ of the stabilizing abelian subvariety as in
Lemma~\ref{lem:contractedpolar}, the conormals $df$ give a pencil of sections of
$L|_\kappa$: $T_xU$ is constant along $\kappa$ and has codimension
two. The base locus $\kappa\cap\Sing D$ has dimension at
most $\dim\kappa-2$ because $\dim\Sing D\le g-4$ and the image of $U$ in the quotient by the stabilizing abelian subvariety has dimension $g-3-(\dim\kappa-1)$, as in the proof of Lemma~\ref{lem:contractedpolar}.
Thus the sections are independent with no fixed divisor.
If $dP|_{TD}=0$ generically, $d^2f(u,\cdot)$ is proportional to
$df$, so the pencil map on $\kappa$ is invariant under the flow of $u$.
The closure of its general fibre is the support of an ample divisor
and has finite translation stabilizer, a contradiction.
Hence $U$ is simple and differentiation of \eqref{eq:gf-QD} on $D$ gives
$G=0$ on $U$, so $w\in M_U$. Put $M=\bigcap_U M_U$, taking
$M=W$ when there are no contracted components.

In rank one every component which is not contracted is simple, since the
Gauss image is dense in $\PP(\Ann(u))$ and $h^2=F^2\ne0$ generically.
We now treat rank zero.

\emph{The vector $w$ is not a multiple of $u$.} Otherwise at any polar point smooth on $D$
the line restriction $f(x+su)$ vanishes identically: a finite
order $l\ge2$ with leading coefficient $a$ gives leading term
$6l(l-1)a^2s^{2l-4}$ in $H_4$, while the remaining terms have
order at least $2l-2$. The line then lies in the polar as well. Thus each reduced component is generically tangent to
$u$. This contradicts $[\mathcal E_0]=c_1(L)^2$: integrate a nonzero
semipositive decomposable invariant $(g-2,g-2)$-form made from
$g-2$ independent covectors annihilating $u$ as in Proposition~\ref{prop:transverse}.
Its integral over each component is zero, but against $c_1(L)^2$
it is positive.

\emph{Every component which is not contracted is double.} At its general point $G\ne0$, because its Gauss image is dense in $\PP(\Ann(u))$ and $w\notin\C u$. The vector $u$ cannot be generically tangent to the
component. Otherwise for a local equation $z$ on $D$ and
$P=z^m$ times a unit, the derivation $\delta=\partial_u-Pn$,
where $nf=1$, preserves $(z)$ on $D$. Then $h=\delta P+P\,nP$ and
$T=\delta h+P\,nh$ are divisible by $P$, contradicting \eqref{eq:gf-QD} after division.

Thus $\delta z$ is a unit. Since $h=0$ on the support, $m\ge2$.
We have $\operatorname{ord}_z h=m-1$ and
$\operatorname{ord}_z T=m-2$. If $m>2$ then $PG$ is the unique
lowest-order term of \eqref{eq:gf-QD}. Hence $m=2$, and $h$ is a uniformizer
at the generic point of the reduced component.

\smallskip\noindent\emph{Step 2: a projected ordinary differential equation.}
For parameters near the initial point in $M^3\times\C$ let $Q$
denote the left side of \eqref{eq:gf-Q}, a section of $L^2$,
without assuming it vanishes. Choose a fixed linear projection
$\pi\colon H^0(A,L^2)\to\C^{\dim M+1}$ such that the map
\[
      (r,s)\longmapsto\pi(\tfrac23H_{ur}+sf^2),\quad
                   (r,s)\in M\times\C
\]
is invertible initially. This is possible by restriction to $D$
and dominance of its Gauss map. Solve the local analytic system
\begin{equation}\label{eq:gf-ode}
 \dot u=v,\quad \dot v=w,\quad \dot w=r,\quad \dot c=s,\quad
                        \pi(\dot Q)=0,
\end{equation}
where the last equation determines $r,s$ uniquely by this matrix.
Then $\pi(Q(t))=0$. We must prove $Q(t)=0$.

Put $R=Q(t)$ on the ambient space and let $R_u$ denote its derivative on $W$ in the direction $u(t)$. Differentiate at fixed spatial point before restricting to the moving scheme $\mathcal E_t=(f=P(t)=0)$. This gives
\[
 R=h^2-F^2,\quad R_u=\tfrac23 h(T+G)-2Ff_{uv},\quad
 \dot R=4h f_{uv}-\tfrac43 F(T+G).
\]
Indeed the terms with $r,s$ vanish there. In the spatial derivative the term
containing $f$ in $Q$ contributes zero since $P=0$; in the
parameter derivative $\dot h=2f_{uv}$, $\dot P=F$ and $\dot F=G$. Consequently
\begin{align}
 h\dot R&=4R f_{uv}-2F R_u,\label{eq:gf-idh}\\
 F\dot R&=\tfrac43 R(T+G)-2h R_u.\label{eq:gf-idF}
\end{align}
These identities hold even along a path that fails to satisfy \eqref{eq:gf-Q}.

Suppose $R=t^k R_k+O(t^{k+1})$, $k\ge1$, $R_k\ne0$. In rank zero $k\ge2$: there $v(0)=0$, so $\dot Q(0)=-\tfrac23H_{u_0r(0)}-s(0)f^2$, and $\pi(\dot Q)=0$ gives $r(0)=s(0)=0$.
Below we compare coefficients of powers of $t$ in identities which
hold on the moving scheme $\mathcal E_t$, that is, modulo the ideal
$(f,P(t))$ of functions on $D\times\mathbb D$ for a small disc $\mathbb D$.
This is permitted: if $t\,a=P(t)\,b$ on $D\times\mathbb D$, then
$P(0)\,b(0)=0$ on $D$, hence $b(0)=0$ because $P(0)$ is not a zero
divisor on $D$, so $b=t\,b'$ and $a=P(t)\,b'$. Thus an identity
$t^ja\equiv0$ modulo $(f,P(t))$ implies $a\equiv0$ modulo $(f,P(t))$,
and then $a(0)$ vanishes on $\mathcal E_0$.

\smallskip\noindent\emph{Step 3: the first possible defect vanishes.}
At a component which is not contracted, \eqref{eq:gf-idh} at order $k-1$ gives
$h_0R_k=0$ on $\mathcal E_0$, where subscripts $0$ mean initial values.
In rank one $h_0$ is generically a unit. In rank zero the local
ring of the polar at this component is the quotient by $(z^2)$
and $h_0$ has order one. Thus $R_k|_D$ vanishes modulo $z$. We now stay in rank zero until the end of Step 3.
Since $F(0)=0$ identically in rank zero, \eqref{eq:gf-idF} at order $k$ gives
\[
          kG_0 R_k=\tfrac43 R_k(T_0+G_0)-2h_0\partial_{u_0}R_k
                       \quad\bmod z^2 .
\]
Here $\dot F(0)=G_0$. To conclude one needs the linear term of
$R_k|_D$, not just its value. Write $P_0=a z^2$ and
$\delta z=b$ modulo $z$, with $a,b$ units. Then
\[
 h_0=2abz\bmod z^2,\qquad T_0=2ab^2\bmod z,\qquad
 G_0=-2ab^2\bmod z
\]
by \eqref{eq:gf-QD}. For $R_k|_D=\rho z\bmod z^2$ the derivative $\partial_{u_0}R_k$, which modulo $(f,P_0)$ is $\delta(R_k|_D)$, is $b\rho$ modulo $z$. The displayed equation therefore reads $-2k ab^2\rho=-4ab^2\rho$. Thus $\rho=0$ except possibly for $k=2$.

\smallskip\noindent\emph{The exceptional second coefficient.}
Suppress initial subscripts. Since $\dot u=0$, $\ddot u=w$ and
$\dot v=w$ initially, expansion of $Q$ on the \emph{fixed} $\mathcal E_0$
gives, for $k=2$,
\begin{equation}\label{eq:gf-R2}
               R_2=2h f_{uw}-\tfrac23G(T+G)\quad\bmod z^2.
\end{equation}
Terms involving derivatives of $w,c$ vanish there. The constant
term is zero. Set $K=f_{uuuu}$ and $J=f_{uw}$.
At a general point $x$ of the reduced component we have
$f=P=h=0$, $T=-G\ne0$. In the initial identity
$H_4-2H_{uw}-3cf^2=0$ along $x+su$, the coefficient of $s^3$ is
\[
  0=\tfrac12 TK+\tfrac23 TJ+\tfrac13 KG
    =\tfrac16 T(K+4J).
\]
Indeed $f(x+su)=Ts^3/6+Ks^4/24+O(s^5)$.
The $u$ derivative of the right side of \eqref{eq:gf-R2} on the support is
$2TJ-\tfrac23 G(K+J)=\tfrac23 T(K+4J)=0$.
This derivative is well defined on the support since $P=h=0$ there. By transversality,
this proves double vanishing on $D$.

\smallskip\noindent\emph{Step 4: division and the actual arc.}
At each contracted $U$ all parameters $u(t),v(t),w(t)$ lie in
$M_U$. The translations in the directions of $M_U$ preserve $U$, so $f$ and all its derivatives in these directions vanish on $U$; hence every term of $Q(t)|_D$ is a product of two functions which vanish on $U$. Thus $R_k|_D$ vanishes to order at least two on $U$, whereas
$P_0$ has order one. Together with Step 3, normality of $D$ shows
that $R_k|_D/P_0$ is a regular section of $\mathcal O_D(D)$.
Every such section is the restriction of a derivative $f_l$, $l\in W$: by the exact sequence $0\to\cO_A\to L\to L|_D\to0$ the space $H^0(D,L|_D)$ has dimension $g$, and the restrictions of the $f_l$ are independent because the Gauss map is dominant. As $R_k|_D/P_0$ vanishes on every contracted component $U$, we have $df(l)=0$ on $U$, that is, $l\in M_U$; so $l\in M$. Using $H_{u_0 l}|_D=-P_0 f_l$ and
$h^0(A,\mathcal O_A(D))=1$, we obtain
\[
                 R_k=\tfrac23 H_{u_0 r_*}+s_* f^2,\qquad r_*\in M.
\]
But $\pi(R_k)=0$, a contradiction by the choice of $\pi$.
The analytic solution therefore satisfies \eqref{eq:gf-Q} identically.

In rank zero $u(t)=u_0+\frac12t^2w_0+O(t^3)$ with $w_0$ independent
of $u_0$. Hence in either rank $u(t),v(t)$ are independent on
a punctured disc. We use that punctured disc to select ordinary incidences.

\smallskip\noindent\emph{Step 5: integrating the direction.}
Let $p(t)$ be a primitive in $A$ of $u(t)\,dt$ on the full disc.
Choose a pair $(t_*,x)$ with $x$ a smooth point of $D$ at which the Gauss map is \'etale, and with
\[
             df_x(u(t_*))=0,\qquad df_x(v(t_*))\ne0.
\]
Such pairs exist: the incidence $\xi(u(t))=0$, $\xi(v(t))\ne0$
projects locally isomorphically to the projective covector space,
so its image meets the open set over which the Gauss map is finite and \'etale. The implicit
function theorem gives $t=t(x)$ on a connected neighbourhood in
$D_{\rm sm}$. The vector $u(t(x))$ is tangent to $D$, and
\[
 dt_x(u)=-f_{uu}(x)/f_v(x)=:\varepsilon\in\{1,-1\}
\]
by \eqref{eq:gf-QD} for the moving solution. The sign is constant. The map
$y(x)=x-\varepsilon p(t(x))$ has differential
$I-\varepsilon u\otimes dt$ on $T_xD$, of rank $N-1$ with kernel
$\C u$. Thus $t$ is a coordinate on its local fibres. In particular
$y(x)+\varepsilon p(s)\in D$ first for $s$ near $t(x)$, then on the
whole disc by analytic continuation.

\smallskip\noindent\emph{Step 6: algebraization.}
Let $C,Z$ be the Zariski closures of the primitive disc and of the
local image of $y$, respectively. Both are irreducible by analytic
continuation on connected domains. By closedness in each variable
we have $Z+\varepsilon C\subset D$, and equality follows since the
sum is closed and contains an analytic open of $D$.

Take a parameter in the open image of $t(x)$ with $p(t)$ smooth
on $C$. Such parameters exist by density and analytic continuation.
For this fixed $t$, the local level set is open in the smooth
polar $f_{u(t)}=0$ on $D_{\rm sm}$ near the chosen incidence
($f_{uu}=\pm f_v\ne0$). Shrink the original neighbourhood so
that the Gauss map is \'etale throughout. Hence the covectors of
that level set contain an analytic open in $\PP(\Ann(u(t)))$.
Each annihilates $T_{p(t)}C$ by the inclusion
$y(x)+\varepsilon C\subset D$. Thus $T_{p(t)}C\subset\C u(t)$, so $\dim C=1$ and $T_{p(t)}C=\C u(t)$.
Also $\dim Z\ge N-1$ by the differential calculation. Equality
holds, since dimension $N$ would make every translate
$Z+\varepsilon p$ equal to $D$, contradicting the finite translation
stabilizer of an ample divisor.

\smallskip\noindent\emph{Step 7: all incident pairs.}
On the normalization of $C$, at the points where $p'\ne0$, for a local parameter with first and second derivatives $p'$, $p''$,
\[
 [p']\in B_4,\qquad\text{and the quadratic form }B|_{\Ann(p')}
 \text{ of Section~\ref{ss:restrictedrank} is }
 \lambda\mapsto-\lambda(p'')^2 .
\]
Indeed this holds along the arc $p(t)$, by \eqref{eq:gf-Q} and
Proposition~\ref{prop:bilinear}. It does not depend on the parameter:
when the parameter is changed, $p'$ is multiplied by a function
$\phi$, $p''$ by $\phi^2$ modulo $p'$, and the tensor $B$ by $\phi^4$.
And it is an algebraic condition on the point of $C$: the tensor $B$
is determined by $u$ (Section~\ref{ss:restrictedrank}), so for $u$ in the cone over $B_4$ it is the image of $\tfrac13f\ast_{u^4}f$ under a fixed left inverse of the injective linear map $(B,c)\mapsto\sum_{i,j}B^{ij}f\ast_{e_ie_j}f+cf^2$, hence the restriction of a polynomial map. Hence the statement extends from the arc to a
general point of $C$. The tangent map of $C$ is not constant, since
$u(t)$ and $v(t)$ are independent.

On the common model let $p_j$ be the $m$ sheets of $C$
and $x$ any theta sheet. Represent the base tangent space by
$H^*$ with $H=\ker\xi$, using the lift $\xi$. At a general pair put
$u=p_j'$, $v=p_j''$ in a local curve parameter. Then
\[
 dp_j=-u\otimes u/\xi(v),\qquad
 ((dx)^{-1}(u,u))^2=\xi(v)^2 .
\]
The first follows by differentiating the incidence. For the second,
if $df_x=\lambda\xi$, then $(dx)^{-1}=d^2 f_x|_{H\times H}/\lambda$, and \eqref{eq:hxi} gives $f_{uu}(x)^2=-B(df_x,df_x)=df_x(v)^2$. In particular $\varepsilon_{xj}=\operatorname{tr}((dx)^{-1}dp_j)=\pm1$, which is \eqref{eq:gf-trace}.
\end{proof}

\section{The comparison}\label{sec:gf-compare}

\begin{proposition}[Direct comparison]\label{prop:gf-compare}
For $g\ge5$, conditions (2) and (3) of
Corollary~\ref{cor:quarticgraph} are equivalent by an argument which
uses neither the theorem of Schreieder nor the theorem of Shiota: the
difference graph of a general Gauss fibre of $D$ is $J(2g-2,g-1)$ if
and only if $B_4\ne\emptyset$ and $\dim\Sing D\le g-4$.
\end{proposition}
\begin{proof}
Suppose that the graph is the Johnson graph. By Step 1 of the proof
of Proposition~\ref{prop:graphquartic}, on a finite cover $X'$ of $X$
there are morphisms $p_i$ with
$x_S=b_S+\sum_{i\in S}p_i=b_S+b-\sum_{i\notin S}p_i$ for all labels
$S$, every $dp_i$ has rank one, and for a main index $i$ the curve
$C=C_i$ generates $A$; so its tangent map is not constant. The image
of $dp_i$ lies in $H$, so $p_i$ and the map to $\PP(V)$ define a
generically finite map from $X'$ to $\PP\Lambda_C$, which is dominant
because both have dimension $N$. We take for the common model a
splitting model which dominates $X'$; then $p_i$ is a sheet of $C$,
and its conjugates under $\Pi$ are all the sheets of $C$, because
$\PP\Lambda_C$ is irreducible. For every theta sheet $x=x_S$, either
$i\in S$ and $dx-dp_i$ is a sum of $N-1$ maps of rank one, or
$i\notin S$ and $dx+dp_i$ is; so $dx\mp dp_i$ has rank $N-1$, and by
the remark after \eqref{eq:gf-trace} the trace of $(dx)^{-1}dp_i$ is
$\pm1$. Conjugation by $\Pi$ permutes the theta sheets, so
\eqref{eq:gf-trace} holds for every pair. In
Proposition~\ref{prop:gf-sign} the case $\deg\tau=2$ is impossible,
because there are $\binom{2N}{N}>2^N$ theta sheets.
Proposition~\ref{prop:gf-sing} gives $\dim\Sing D\le g-4$, and
Proposition~\ref{prop:graphquartic} gives $B_4\ne\emptyset$.

Conversely, let $[u_0]\in B_4$ and $\dim\Sing D\le g-4$. By
Theorem~\ref{thm:rank} the restricted rank of $[u_0]$ is at most one;
in Section~\ref{ss:prooftheorems} this assertion is proved before
Proposition~\ref{prop:KP} is applied. Proposition~\ref{prop:gf-arc}
gives a curve which satisfies \eqref{eq:gf-trace}. In
Proposition~\ref{prop:gf-sign} the case $\deg\tau=2$ is excluded by
$\dim\Sing D\le g-4$, and the case $\deg\tau=1$ gives the graph.
\end{proof}

\begin{remark}[The rank is one]\label{rem:gf-rankone}
Under the hypotheses of Proposition~\ref{prop:gf-arc} the restricted
rank of $[u_0]$ is one. Indeed, by Proposition~\ref{prop:gf-sign} the
case $\deg\tau=2$ is excluded, and by Proposition~\ref{prop:gf-sing}
the tangent map of $\widetilde C$ is a canonical embedding. The arc
$p(t)$ lifts to $\widetilde C$, and since $p'(0)\ne0$ the lift is
immersive at zero. In rank zero the derivative of $[p'(t)]$ vanishes
at zero, a contradiction. So the part of the proof of
Proposition~\ref{prop:gf-arc} which concerns rank zero treats a case
which does not occur; it is needed because the rank is not known in
advance.
\end{remark}

\begin{remark}[The theorems of Shiota and Schreieder]\label{rem:gf-schreieder}
For restricted rank at most one, equation \eqref{eq:gf-Q} is the
equation of Kadomtsev and Petviashvili
(Proposition~\ref{prop:KP}). So Propositions~\ref{prop:gf-arc}
and~\ref{prop:gf-sign} and Corollary~\ref{cor:gf-jacobian} show, for
$\dim\Sing D\le g-4$, that an indecomposable principally polarized abelian
variety whose theta function satisfies this equation is a Jacobian,
without the theorem of Shiota (the relation to \cite{ACP} is described below); in the proofs of
Theorems~\ref{thm:rank} and~\ref{thm:trivialI1} the last step can be
made in this way. Alternatively, Step 6 of the proof of
Proposition~\ref{prop:gf-arc} gives $D=Z+\varepsilon C$ with
$\dim Z=g-2$, and the theorem of Schreieder
\cite[Theorem~1]{Sch} applies, as in the proofs of
Theorems~\ref{thm:tannaka} and~\ref{thm:graph}. Similarly, the first half of the proof of Proposition~\ref{prop:gf-compare} shows that under the hypothesis of Theorem~\ref{thm:graph}, for $g\ge5$, the curve $C=C_i$ satisfies \eqref{eq:gf-trace} with $\deg\tau=1$; Corollary~\ref{cor:gf-jacobian} then gives the converse direction of Theorem~\ref{thm:graph} without the theorem of Schreieder.

That the equation of Kadomtsev and Petviashvili characterizes
Jacobians can thus be proved algebraically; this is not new.
In the proofs of Shiota's theorem by Arbarello and De Concini
\cite{AD} and by Marini \cite{Mar} the first vector $u$ is fixed and
the equation is extended to the Kadomtsev--Petviashvili hierarchy,
which by the criterion of Gunning and Welters amounts to a formal germ
of a curve. The difficulty lies in the components of the divisor
$f=P=0$ of $D$ which are invariant under translation in the direction
$u$. The same components are the difficulty in \cite{AKM}, where a
flex of the Kummer variety is shown to give the equation. Arbarello,
Codogni and Pareschi \cite{ACP} give an algebro-geometric proof of
Shiota's theorem with no hypothesis on $\Sing D$, in which these
components are excluded by means of results on the reducedness of base
loci \cite{MP,HJ}. What is different in
Proposition~\ref{prop:gf-arc} is the mechanism: the vector $u$ itself
is moved, along a convergent arc in $A$ obtained from an ordinary
differential equation; the invariant components are the contracted
components of Step 1, and for $\dim\Sing D\le g-4$ they are controlled
by Lemma~\ref{lem:contracted}, with no input from the literature
besides \cite{EL}. The case $\dim\Sing D=g-3$ is not covered by this
argument.
\end{remark}

\begin{proposition}[The surface $C-C$ and the base locus]\label{prop:gf-global} Under the hypotheses of Proposition~\ref{prop:gf-arc}, its curve satisfies $C-C\subset V_{00}$. In particular $V_{00}$ contains the curve $C-p(0)$, which passes through the origin and has there a branch with the tangent direction $[u_0]$.
\end{proposition}
\begin{proof}
By Corollary~\ref{cor:gf-jacobian} the statement is also a consequence of the classical description of the base locus on a Jacobian \cite{Wel}; the following proof does not use that corollary. By Proposition~\ref{prop:gf-sign}, $C$ generates $A$. For each pair of sheets $(x,p_j)$ let $\varepsilon_j$ be the
sign of \eqref{eq:gf-trace}. Step 1 of the proof of Proposition~\ref{prop:gf-sign} gives $D=Z_j+\varepsilon_j C$ with $Z_j$ the closure of the image of $x-\varepsilon_jp_j$. Thus $x-\varepsilon_j p_j+\varepsilon_j C
\subset D$ simultaneously for all the pairs on the common model.
So for a general point $p$ of $C$ and a general covector which vanishes on its tangent line, every point of the Gauss fibre satisfies \eqref{eq:pmCx}. Steps 2 to 4 of the proof of Proposition~\ref{prop:graphquartic} use only this and the fact that $C$ generates $A$; they give \eqref{eq:Kidentity} and $C-C\subset V_{00}$.
The arc $p(t)-p(0)$ has derivative $u_0$ at zero, so its branch
in $C-p(0)$ has the stated direction.
\end{proof}

\clearpage
\appendix
\addtocontents{toc}{\protect\addvspace{1.2\baselineskip}}

\section{The graph criterion in dimension four}\label{sec:dim4}

For $g=4$ we have $N=3$, $m=6$, $\nu=6$, and $J(6,3)$ has twenty vertices.
By Lemma~\ref{lem:aut}, the hypothesis of Theorem~\ref{thm:graph} implies
that $\deg\gamma=20$ and that, for a suitable labelling of the sheets by
$3$-subsets of $[6]$, the monodromy group is contained in
$S_6\times\langle c\rangle$. The descent lemma is not available in the
degrees needed above, so we argue differently.

\begin{proposition}\label{prop:dim4}
Let $(A,\Theta)$ be an indecomposable principally polarized abelian
fourfold with $\Theta$ symmetric and $\deg\gamma=20$ whose twenty sheets admit a labelling by
$3$-subsets of $[6]$ for which the monodromy group is contained in
$S_6\times\langle c\rangle$. Then $(A,\Theta)$ is a Jacobian.
\end{proposition}

Since a hyperelliptic Jacobian has Gauss degree $8$, the curve is then
nonhyperelliptic, and Theorem~\ref{thm:graph} follows for $g=4$.

The proof is by contradiction and proceeds as follows. A non-Jacobian
fourfold of Gauss degree twenty has exactly two nodes (by \cite{CGS}).
Complementation of labels is induced by the inversion of $A$ (Step~3),
which fixes each node; this forces all local monodromy cycles around the
dual quadric $\Xi_e$ of a node to have even length (Step~4). Hence the
pullback of the equation of $\Xi_e$ under the Gauss map is a square
(Steps~5 and~6), of a section of a translate of $\cO_A(\Theta)$ by a
point $a$ of order two. Both $a=0$ and $a\ne 0$ lead to contradictions
by local computations at the nodes (Steps~7 and~8). Steps~1 and~2 are
preparations ensuring that no divisor is contracted by the Gauss map.

\begin{proof}
Suppose $(A,\Theta)$ is not a Jacobian. If $\Theta$ were smooth, the Gauss
degree would be $4!=24$. By the analysis of indecomposable non-Jacobian
fourfolds in \cite[Section~4, proof of Proposition~4.2]{CGS}, the
singularities of $\Theta$ are then ordinary double points at two-torsion
points, and $\deg\gamma=24-2k$, where $k$ is their number. Hence $\Theta$
has exactly two singular points, both ordinary double points at
two-torsion points. Put $L=\cO_A(\Theta)$, let $\theta$ be a section
defining $\Theta$, and let $U=\Theta_{\mathrm{reg}}$.

\emph{Step 1: abelian surfaces in $\Theta$.} Suppose a translate $S_0$ of
an abelian surface lies in $\Theta$. The derivatives of $\theta$ in two
directions transverse to $S_0$ restrict to sections $\sigma_1,\sigma_2$ of
$L|_{S_0}$, and their common zeros are the singular points of $\Theta$ on
$S_0$. At such a point, in coordinates adapted to $S_0$, the Hessian of
$\theta$ has the block form $\bigl(\begin{smallmatrix}0&M'\\M'^t&*
\end{smallmatrix}\bigr)$, the first block corresponding to $S_0$; since it
is nondegenerate, $M'$ is invertible, and the common zeros are
transverse. The sections are independent, since otherwise their common
zero locus would be the divisor of a nonzero section of the ample bundle
$L|_{S_0}$, or all of $S_0$. Hence
\[
2\ \ge\ (L|_{S_0})^2=2h^0(S_0,L|_{S_0})\ \ge\ 4, \] by Riemann--Roch on the abelian surface $S_0$, a contradiction. Here $h^0(S_0,L|_{S_0})\ge2$: if it were one, the restriction of the polarization to $S_0$ would be principal, and $(A,\Theta)$ would be the product of $S_0$ and a complementary abelian surface.

\emph{Step 2: no divisor of $U$ is contracted.} Suppose that a prime
divisor $\Delta\subset U$ is mapped by $\gamma$ to a point $[f]$. Its
closure contains a complete curve $Z$ avoiding the two nodes. Along $Z$,
$d\theta$ is a nowhere vanishing section of $L|_Z\otimes V$ proportional
to $f$, so $L|_Z$ is trivial, contradicting ampleness. Suppose that
$\gamma(\Delta)$ is a curve. The closure of a general fibre of
$\gamma|_\Delta$ is a complete curve, which must pass through a node $e$
by the same argument. Its tangent lines are annihilated by the
corresponding covector, so the abelian subvariety generated by its
differences, as in the proof of Lemma~\ref{lem:K}, has tangent space
annihilated by it and has dimension at most three. An abelian threefold
determines its annihilating covector, and there are countably many
abelian subvarieties, so for all but countably many fibres this
dimension is at most
two. Hence the closure of $\Delta$ is covered by countably many closed
subsets, namely the special fibres and the translates $e+B'$ with $B'$ an
abelian subvariety of dimension at most two. By the Baire category
theorem it is contained in one translate $e+B'$, and then it equals it,
contradicting Step~1.

\emph{Step 3: the complementation involution.} Complementation $c$
commutes with $S_6\times\langle c\rangle$ and hence with the monodromy, so
the sheets $x_S$ and $x_{c(S)}$ have the same stabilizer in $\Pi$. For
$\alpha\in V$ the one-form $x_{c(S)}^*\alpha$ is therefore invariant
under the stabilizer of $x_S$, and by Lemma~\ref{lem:descent} it equals
$x_S^*(B_S^t\alpha)$ for an endomorphism $B_S$ of $W$; that is,
$D_{c(S)}=B_SD_S$. Applying $\sigma\in\Pi$ gives $B_{\sigma(S)}=B_S$, so
$B=B_S$ does not depend on $S$. At a general point $D_S$ maps onto
$H=\ker f$ and $D_{c(S)}$ takes values in $H$; hence $B$ preserves
every general hyperplane and is a scalar $\lambda$, and $\lambda^2=1$
because $c^2=1$. If $\lambda=1$, then $x_{c(S)}-x_S$ is a constant $a$
with $\Theta+a=\Theta$, so $a=0$ and $x_{c(S)}=x_S$, which is not the
case. Hence $\lambda=-1$ and $x_S+x_{c(S)}$ is a constant, the same for
all $S$ by transitivity; call it $a_1$. Then $a_1-\Theta=\Theta$, and
since $\Theta$ is symmetric, $\Theta+a_1=\Theta$ and $a_1=0$. Thus
$x_{c(S)}=-x_S$: complementation of labels is the inversion $\iota\colon
x\mapsto -x$ of $\Theta$.

\emph{Step 4: inertia.} Let $e$ be a node, let $\phi_e(x)=\theta(e+x)$ in a
local trivialization, and let $\bH$ be its Hessian at $0$, a
nondegenerate symmetric form on $W$. Put $Q(\zeta)=\zeta^t\bH^{-1}\zeta$
for $\zeta\in V$, and let $\Xi_e=\{Q=0\}\subset\PP(V)$, the dual of the
tangent cone. On the blowup $\hat\Theta$ of $\Theta$ at $e$, which is
smooth near the exceptional divisor $\mathfrak{E}\simeq\PP^1\times\PP^1$,
the Gauss map extends and maps $\mathfrak{E}$ isomorphically onto $\Xi_e$,
because $\nabla\phi_e(x)=\bH x+O(|x|^2)$.

We compare the local structure of the Gauss map along $\mathfrak{E}$
with the action of the inversion. Since $e\in A[2]$, the
inversion acts near $e$ by $x\mapsto -x$; on $\hat\Theta$ it fixes
$\mathfrak{E}$ pointwise and acts by $-1$ on its normal bundle. At a
general point $p\in\mathfrak{E}$ choose coordinates $(t,u)$ with
$\mathfrak{E}=\{t=0\}$, and let $\varsigma$ be a local equation of
$\Xi_e$. Then $\varsigma\circ\hat\gamma=t^r\cdot(\text{unit})$ for some
$r\ge 1$, and after a change of coordinates $\hat\gamma$ is locally
$(t,u)\mapsto(t^r,u)$, a cyclic cover with deck group $\mu_r$. The
inversion commutes with $\hat\gamma$, fixes $\mathfrak{E}$ and acts by $-1$
on the normal direction, so $r$ is even and the inversion acts as
$t\mapsto -t$. Hence, if $\varsigma_0\in \Pi$ is the monodromy of a small
loop around $\Xi_e$ near $\hat\gamma(p)$, the element
$\rho=\varsigma_0^{r/2}$ maps the label $S$ of a sheet near $p$ to $c(S)$.

Write $\rho=\pi c^{\epsilon}$ with $\pi\in S_6$. We claim that every cycle
of $\rho$ on the twenty labels has even length. Otherwise some odd power
$\rho^k$ fixes a label $T$. If $\epsilon=0$, then $\pi(S)=c(S)$, so
$\pi^k(S)=c(S)$, and $|T\cap S|=|\pi^kT\cap\pi^kS|=|T\cap c(S)|$, which is
impossible since the two numbers add up to three. If $\epsilon=1$, then
$\pi(S)=S$ and $\pi^k(T)=c(T)$, so $|T\cap S|=|c(T)\cap S|$, impossible
for the same reason. Since $\rho$ is a power of $\varsigma_0$, a cycle of
odd length of $\varsigma_0$ would give a cycle of odd length of $\rho$.
So all cycles of $\varsigma_0$ have even length.

\emph{Step 5: a square root of $Q(d\theta)$.} The restriction of
$d\theta$ to $\Theta$ is a section of $L|_\Theta\otimes V$, so
$Q(d\theta)$ is a section of $L^2|_\Theta$, and on $U$ its divisor is
$\gamma^*\Xi_e$. By Step~2, every component of $\gamma^{-1}(\Xi_e)\cap U$
is a divisor dominating $\Xi_e$. Near a general point of such a
component $\gamma$ is finite, since a curve contracted by $\gamma$
through such a point would lie in the component, which has the
dimension of $\Xi_e$. So its multiplicity is the ramification
index at a general point, which is the length of a cycle of
$\varsigma_0$. By Step~4 all multiplicities are even, so
\[
\divv_UQ(d\theta)=2D_{1/2},\qquad\cO_U(D_{1/2})\simeq L|_U\otimes\eta,\qquad
\eta^{\otimes 2}\simeq\cO_U .
\]

\emph{Step 6: the square root extends.} The link of each node is
$S^2\times S^3$, which is connected and simply connected. Hence the local
cohomology groups $H^1_e(\Theta,\Z/2)$ and $H^2_e(\Theta,\Z/2)$ vanish, and
restriction gives $H^1(\Theta,\Z/2)\simeq H^1(U,\Z/2)$. The complement
$A\setminus\Theta$ is a smooth affine variety of dimension four, so it has
the homotopy type of a CW complex of dimension at most four
\cite{AF}. By Poincar\'e duality its compactly supported cohomology
vanishes in degrees below four, and the exact sequence of the pair gives
$H^1(A,\Z/2)\simeq H^1(\Theta,\Z/2)$. By the Kummer sequence the two-torsion line bundle $\eta$ is the image
of a class in $H^1(U,\Z/2)$. Thus $\eta$ is the restriction of
a two-torsion line bundle on $A$, and $\eta\simeq(t_a^*L\otimes
L^{-1})|_U$ for some $a\in A[2]$. Hence $\cO_U(D_{1/2})\simeq
t_a^*L|_U$. Since $\Theta$ is normal and the nodes have codimension three,
the canonical section of $\cO_U(D_{1/2})$ extends to a section
$s_{1/2}$ of $t_a^*L|_\Theta$, and $s_{1/2}^2/Q(d\theta)$ is a nowhere
vanishing regular function on $U$, hence a nonzero constant.

\emph{Step 7: $a=0$ is impossible.} The exact sequence
$0\to\cO_A\to L\to L|_\Theta\to 0$ gives $h^0(\Theta,L|_\Theta)=g=4$, and
the four partial derivatives of $\theta$ restrict to independent sections,
since $\gamma$ is dominant. If $a=0$, then $s_{1/2}=\lambda(d\theta)$ for a
linear form $\lambda$ on $V$, and $\lambda(d\theta)^2$ is a constant
multiple of $Q(d\theta)$. Since the image of $\gamma$ is dense, $Q$ would
be a multiple of $\lambda^2$, contradicting nondegeneracy.

\emph{Step 8: $a\ne 0$ is impossible.} The exact sequence
$0\to t_a^*L\otimes L^{-1}\to t_a^*L\to t_a^*L|_\Theta\to 0$ and the
vanishing of the cohomology of a nontrivial line bundle in $\Pic^0(A)$
show that $H^0(\Theta,t_a^*L|_\Theta)$ is spanned by the restriction of
$\theta_a=t_a^*\theta$. Hence $Q(d\theta)$ is a nonzero multiple of
$\theta_a^2$ modulo $\theta$. Near $e$ put $\phi=\phi_e$ and
$\psi(x)=\theta(e+a+x)$. Both identities below are unaffected by
multiplying $\phi$ or $\psi$ by local units. We obtain, with local units
$u,v$,
\[
Q(d\phi)\equiv u\,\psi^2\pmod{\phi},\qquad Q(d\psi)\equiv v\,\phi^2\pmod
{\psi},
\]
the second identity being the first one at the point $e+a$, since
$2a=0$.

Since $Q(d\phi)$ vanishes at $0$, the first identity gives $\psi(0)=0$.
In degree two, $Q(d\phi)$ has leading term $x^t\bH x=2\phi_2$, where
$\phi_2$ is the quadratic part of $\phi$. If $d\psi(0)\ne 0$, comparing
quadratic parts would make the nondegenerate form $x^t\bH x$ proportional
to the square of a nonzero linear form, which is impossible. Hence
$d\psi(0)=0$, so $e+a$ is the second node and $\psi$ has a nondegenerate
quadratic part $\psi_2=\frac12x^t\bH'x$. The second identity in degree two
gives $x^t\bH'\bH^{-1}\bH'x\in\C\,\psi_2$, so $\bH'\bH^{-1}\bH'$ is a
multiple of $\bH'$ and $\bH'$ is a multiple of $\bH$.

Multiplying $\psi$ by a constant, we may assume $\psi_2=\phi_2$. The
divisors $\Theta$ and $\Theta-a$ are distinct, so $\psi$ is not a unit
multiple of $\phi$. Put $w=1$, so that $\psi-w\phi$ has order at least
three. As long as the leading form of $\psi-w\phi$, of some degree
$k\ge 3$, is divisible by $\phi_2$, say equal to $\phi_2r$, replace $w$ by
$w+r$; this raises the order and does not change $w(0)=1$. The process
stops, since otherwise $\psi$ would lie in the ideal generated by $\phi$
in the completed local ring, hence in the local ring. Replacing $\phi$ by
the unit multiple $w\phi$, which has the same quadratic part, we obtain
\[
\psi=\phi+P_l+(\text{terms of order}>l),\qquad l\ge 3,
\]
with $P_l$ homogeneous of degree $l$ and not divisible by $\phi_2$. Write
$Q(d\phi)=A_0\phi+u\psi^2$. Comparing quadratic parts gives $A_0(0)=2$.
Then
\[
Q(d\psi)=Q(d\phi)+2\,x^t\nabla P_l+(\text{order}>l)
=A_0\phi+u\psi^2+2l\,P_l+(\text{order}>l).
\]
Modulo $\psi$ we have $\phi\equiv-P_l$ up to terms of order $>l$, so
\[
Q(d\psi)\equiv(2l-2)\,P_l+(\text{order}>l)\pmod{\psi}.
\]
The associated graded ring of $\cO/(\psi)$ is $\C[x]/(\phi_2)$, in which
the class of $P_l$ is nonzero. Hence $Q(d\psi)$ has order exactly $l$ in
$\cO/(\psi)$, whereas $v\phi^2$ has order at least $2l$ there. This
contradicts the second identity and completes the proof.
\end{proof}

\section{A local criterion for a singular locus of codimension at most
three}\label{app:codim3}

The notation of this appendix is independent of the main text. Let $f$
be a formal power series in $g$ variables over $\C$, let $u\ne 0$ be a
constant vector, and write a prime for the derivative along $u$. Put
\[
P=f',\qquad h=f'',\qquad T=f''',\qquad F=f'''' .
\]
Let $B$ be a constant symmetric tensor, $c$ a constant, $\Delta=\sum
B^{ij}\partial_i\partial_j$, and suppose that
\begin{equation}\label{eq:DQ}
Q=h^2+B(df,df)-\tfrac43PT-fG=0,\qquad G=cf+\Delta f-\tfrac13F .
\end{equation}

\begin{theorem}\label{thm:codim3}
Suppose that $f$ and $h$ vanish to order at least three at the origin
and that $\lambda=G'(0)\ne 0$. Then the singular locus $f=df=0$ has
codimension at most three at the origin.
\end{theorem}

The hypothesis $\lambda\ne 0$ cannot be omitted: if $B=0$ and $c=0$,
every $f$ which does not depend on the direction $u$ satisfies
\eqref{eq:DQ}, with $G=0$; for instance $f=x_1^3+\dots+x_{g-1}^3$ with
$u=\partial_{x_g}$, whose singular locus has codimension $g-1$. A
solution to keep in mind is $f=txy$ with $u=\partial_t$,
$\Delta=\lambda\partial_x\partial_y$ and $c=0$, for which $G=\lambda t$.
The proof shows that either $f$ lies in the cube of the ideal of a
smooth subvariety of codimension three, or $f$ has a factor $x+S$ as in
this example. It proceeds by comparing terms of lowest weight, for
weights adapted to $f$.

We shall use the third derivative of \eqref{eq:DQ} along $u$,
\begin{equation}\label{eq:L1}
0=6B(dP,dh)+2B(df,dT)+\bigl(\tfrac23F-G\bigr)T-(2F'+3G')h
-\bigl(\tfrac43F''+3G''\bigr)P-fG''' .
\end{equation}

\subsection{The cubic term}
We write $f_k$ for the homogeneous term of degree $k$ of a series.

\begin{lemma}\label{lem:Dcubic}
\begin{enumerate}
\item $G(0)=0$, $F(0)=0$, $F'(0)=0$, and $T$ vanishes to order at least
two.
\item There are linear coordinates $x,y,t,z_1,\dots,z_{g-3}$ with
$u=\partial_t$ such that
\[
f_3=txy+b_3(x,y,z)
\]
with a cubic form $b_3$, and such that
\begin{equation}\label{eq:DB}
\begin{gathered}
B(dx,dx)=B(dy,dy)=0,\qquad B(dx,dy)=\tfrac12\lambda,\\
B(dx,dt)=B(dy,dt)=B(dx,dz_i)=B(dy,dz_i)=0 .
\end{gathered}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Choose first any linear coordinates $(t,y_1,\dots,y_{g-1})$ with
$u=\partial_t$. Since $h$ has order at least three, $f_3$ and $f_4$ are
of degree at most one in $t$:
$f_3=t\,a_2(y)+b_3(y)$ and $f_4=t\,a_3(y)+b_4(y)$. Hence $T=h'$ has
order at least two and $F=T'$ vanishes at the origin, and
$G(0)=(\Delta f_3)(0)-\tfrac13F(0)=0$. On the line $tu$ we have
$f=\phi\,t^5+O(t^6)$ with $\phi=f_5(u)$, and $df=O(t^4)$, because the
differentials of $f_3$ and $f_4$ vanish there. In the coefficient of
$t^6$ of $Q$ the contributions $400\phi^2$ of $h^2$ and of
$\tfrac43PT$ cancel, that of $B(df,df)$ is zero, and that of $fG$ is
$\lambda\phi$. Hence $\phi=0$, that is, $F'(0)=0$. This proves (1).

By (1) the linear form $F_1$ and the quadratic form $T_2$ satisfy
$T_2=tF_1(y)+m_2(y)$, and $G_1=\Delta f_3-\tfrac13F_1=\lambda t+g_1(y)$
with $\lambda=\Delta a_2$. The term of degree four of \eqref{eq:DQ} is
\[
B(df_3,df_3)-\tfrac43a_2T_2-f_3G_1=0,
\]
and its coefficient of $t^2$ is $B(da_2,da_2)-\lambda a_2=0$. Let $K$ be
the Hessian of $a_2$, a symmetric form on the whole space with
$K(u,\cdot\,)=0$. The last equation and $\lambda=\Delta a_2$ say
\[
KB^\sharp K=\tfrac12\lambda K,\qquad\sum B^{ij}K_{ij}=\lambda ,
\]
where $B^\sharp K$ denotes the endomorphism $v\mapsto B^\sharp
K(v,\cdot\,)$. Hence $\Pi=\tfrac2\lambda B^\sharp K$ is a projector of
trace two, and $K(\Pi v,\cdot\,)=K(v,\cdot\,)$. So $K$ has rank two and
$\ker K=\ker\Pi$ contains $u$. Choose linear forms $x,y$ vanishing on
$\ker\Pi$ with $a_2=xy$, and linear forms $t,z_i$ vanishing on the image
of $\Pi$ with $t(u)=1$ and $z_i(u)=0$. In these coordinates
$K(v,\cdot\,)=dx(v)\,dy+dy(v)\,dx$, and
$B^\sharp K(v,\cdot\,)=\tfrac12\lambda\,\Pi v$ gives
$B^\sharp dy=\tfrac12\lambda\,\partial_x$ and
$B^\sharp dx=\tfrac12\lambda\,\partial_y$, which is \eqref{eq:DB}.
\end{proof}

\subsection{Centering}
We now allow coordinates which are not linear in $z$. Since
$f_{xyt}(0)=1$ and $f_3=txy+b_3$, the Jacobian matrix of
$(f_{xt},f_{yt},f_{xy})$ with respect to $(x,y,t)$ is invertible at the
origin. Hence there are unique series $x_0,y_0,t_0\in\C[[z]]$ without
constant term such that $f_{xt}$, $f_{yt}$ and $f_{xy}$ vanish at
$(x_0(z),y_0(z),t_0(z),z)$; the series $x_0$ and $y_0$ have order at
least two. We replace $x,y,t$ by $x-x_0(z)$, $y-y_0(z)$, $t-t_0(z)$ and
keep $z$. After this change:
\begin{enumerate}
\item[(C1)] $f_{xt}$, $f_{yt}$ and $f_{xy}$ vanish identically on
$x=y=t=0$.
\item[(C2)] The derivative along $u$ is still $\partial_t$, the series
$f$ and $h$ still have order at least three, and $f_3=txy+b_3(x,y,z)$
with a new cubic form $b_3$.
\item[(C3)] Equations \eqref{eq:DQ} and \eqref{eq:L1} hold with a
tensor $B$ whose coefficients $B^{ij}$ are series in $z$, and with
$\Delta$ replaced by an operator
$\sum B^{ij}(z)\partial_i\partial_j+\sum b^i(z)\partial_i$. The
relations \eqref{eq:DB} hold at $z=0$.
\end{enumerate}
Indeed the differentials of the new coordinates differ from the old ones
by differentials of series in $z$, which for $x$ and $y$ vanish at
$z=0$, and \eqref{eq:DB} at $z=0$ is not affected by adding to $dt$ a
combination of the $dz_i$. We write $B_0$ for the value of $B$ at $z=0$.

\subsection{Weights and initial forms}
Let $d\ge 1$ be a rational number. Give the weight $d$ to $x,y,t$ and
the weight $1$ to the $z_i$. For a series $\phi$ let $\operatorname{wt}\phi$
be the smallest weight of a monomial of $\phi$, with
$\operatorname{wt}0=+\infty$, and $\phi[k]$ its part
of weight $k$; the initial form of $\phi\ne0$ is
$\phi[\operatorname{wt}\phi]$. Weights are additive on products, a derivative with
respect to $x,y,t$ lowers the weight by at most $d$, and a derivative
with respect to $z_i$ by at most one. Consider the condition
\begin{equation}\label{eq:L2}
\operatorname{wt}f\ge 3d,\qquad\operatorname{wt}h\ge 2d,\qquad
\operatorname{wt}T\ge 2d .
\end{equation}
It holds for $d=1$. When it holds we put
\[
p=f[3d],\qquad\mathsf h=h[2d],\qquad\mathsf T=T[2d].
\]
By \eqref{eq:L2} we have $\operatorname{wt}F\ge d$ and
$\operatorname{wt}G\ge d$, and the series $F'$, $G'$, $F''$, $G''$,
$G'''$ have nonnegative weight, with $F'[0]=F'(0)=0$ and
$G'[0]=\lambda$.

\begin{proposition}[Initial forms]\label{prop:Dinitial}
Suppose \eqref{eq:L2}. Then there are constants $a,b$ and polynomials
$A,C\in\C[z]$, homogeneous of degree $2d$ or zero, with $AC=0$, such
that
\[
p=txy+xA+yC+xy(ax+by).
\]
Exchange $x$ and $y$ if necessary so that $C=0$. Then $\mathsf h$ does
not depend on $t$, and
\begin{equation}\label{eq:Dx0}
\mathsf h|_{x=0}=0,\qquad\mathsf T|_{x=0}=0,\qquad
G[d]|_{x=0}=\lambda(t+2by).
\end{equation}
If $A=C=0$, then $p$, $\mathsf h$ and $\mathsf T$ are polynomials in
$x,y,t$ alone.
\end{proposition}

\begin{proof}
\emph{The equation of weight $4d$.} In \eqref{eq:DQ} every term has
weight at least $4d$, and the part of weight $4d$ is
\begin{equation}\label{eq:L3}
\mathsf h^2+B_0(dp,dp)-\tfrac43p_t\mathsf T-p\,G[d]=0,\qquad
G[d]=\Delta_0p-\tfrac13\mathsf T_t .
\end{equation}
Here $B_0(dp,dp)=\sum B_0^{ij}\partial_ip\,\partial_jp$ and
$\Delta_0=\sum B_0^{ij}\partial_i\partial_j$, the sums being over all
coordinates if $d=1$ and over $x,y,t$ only if $d>1$: for $d>1$ a
derivative with respect to $z_i$ costs less weight than one with
respect to $x,y,t$, so the terms containing it have larger weight. The
terms of positive order in $z$ of the coefficients $B^{ij}$, the terms
of first order of $\Delta$, and $cf$ have larger weight as well.

\smallskip\noindent\emph{The dependence on $t$.} We have
$p_{tt}=h[d]=0$, $\mathsf h_t=T[d]=0$ and
$\mathsf T_{tt}=F'[0]=0$. So $\mathsf h$ does not depend on $t$, and
\[
p=t\alpha+q,\qquad\mathsf T=t\mathsf R+\mathsf T_0,\qquad G[d]=\lambda t+\mathsf g,
\]
with $\alpha,q,\mathsf R,\mathsf T_0,\mathsf g$ independent of $t$; the coefficient of
$t$ in $G[d]$ is $G'[0]=\lambda$. The series $\alpha=P[2d]$ is a
polynomial in $x,y,z$. Its terms of degree two in $x,y$ are those of
$P_2=xy$, and it has no terms of degree one in $x,y$ by (C1). Hence
$\alpha=xy+E(z)$, and $E=0$ if $d=1$.

\smallskip\noindent\emph{The coefficients of $t^2$ and $t$ in
\eqref{eq:L3}.} By \eqref{eq:DB}, $B_0(d\alpha,d\alpha)=\lambda xy$ and
$B_0(dt,d\alpha)=0$. The coefficient of $t^2$ in \eqref{eq:L3} is
therefore $\lambda xy-\lambda\alpha=-\lambda E$, so $E=0$ and
$\alpha=xy$. Again by \eqref{eq:DB},
$2B_0(d\alpha,dq)=\lambda(xq_x+yq_y)$, and the coefficient of $t$ in
\eqref{eq:L3} is
\begin{equation}\label{eq:Dq}
\lambda\bigl(xq_x+yq_y-q\bigr)=xy\bigl(\mathsf g+\tfrac43\mathsf R\bigr).
\end{equation}
Write $q$ as a polynomial in $x,y$ with coefficients in $\C[z]$. The
operator on the left multiplies $x^iy^j$ by $\lambda(i+j-1)$, and the
right hand side is divisible by $xy$. Hence the only monomials of $q$
not divisible by $xy$ are $x$ and $y$. The coefficient of $xy$ in $q$
vanishes by (C1). As $\mathsf g+\tfrac43\mathsf R$ has weight $d$, it is the sum of a
linear form in $x,y$ and of a polynomial in $z$. Comparing coefficients
we find constants $a,b$ and $A,C\in\C[z]$ with
\[
q=xA+yC+xy(ax+by),\qquad \mathsf g+\tfrac43\mathsf R=2\lambda(ax+by).
\]

\smallskip\noindent\emph{$\mathsf h$ vanishes on $x=y=0$, and $AC=0$.}
Consider the part of weight $2d$ of \eqref{eq:L1} on $x=y=0$. The term
$(2F'+3G')h$ contributes $3\lambda\mathsf h$. All other terms have
weight larger than $2d$, or their part of weight $2d$ contains as a
factor $\alpha$ or a first derivative of $\alpha$ with respect to $x$
or $y$, which vanish on $x=y=0$: this is the case for $B(dP,dh)$, whose
part of weight $2d$ is $B_0(d\alpha,d\mathsf h)$, and for
$(\tfrac43F''+3G'')P$. Hence $\mathsf h=0$ on $x=y=0$. Now put
$x=y=0$ in \eqref{eq:L3}: there $p=0$, $p_t=\alpha=0$ and
$dp=A\,dx+C\,dy$, so $B_0(dp,dp)=\lambda AC$. Hence $AC=0$.

\smallskip\noindent\emph{The hyperplane $x=0$.} Let $C=0$, and put
\[
D=A+y(t+by),\qquad\text{so that}\qquad p=x(D+axy).
\]
The formula for $G[d]$ in \eqref{eq:L3} gives
$\lambda t+\mathsf g=\lambda t+x\,\Delta_0A+2\lambda(ax+by)-\tfrac13\mathsf R$. Comparing
with $\mathsf g+\tfrac43\mathsf R=2\lambda(ax+by)$ we get $\mathsf R=-x\,\Delta_0A$ and
$\mathsf g|_{x=0}=2\lambda by$, which is the last formula of \eqref{eq:Dx0}. On
$x=0$ we have $p=0$, $p_t=0$ and $dp=D\,dx$, so \eqref{eq:L3} gives
$\mathsf h^2=0$ there. Finally take the coefficient of $x$ in
\eqref{eq:L3}. That of $\mathsf h^2$ is zero. That of $B_0(dp,dp)$ is
$2D\,B_0(dx,dD)=\lambda DD_y$, and that of $p\,G[d]$ is
$D\cdot\lambda(t+2by)=\lambda DD_y$; they cancel. There remains
$-\tfrac43y\,\mathsf T|_{x=0}=0$.

\smallskip\noindent\emph{The case $A=C=0$.} Then $p=xy(t+ax+by)$, and by
symmetry $\mathsf h$ and $\mathsf T$ vanish on $x=0$ and on $y=0$. They
are divisible by $xy$ and of weight $2d$, hence constant multiples of
$xy$.
\end{proof}

\begin{corollary}\label{cor:Ddichotomy}
Either $f$ belongs to the ideal $(x,y,t)^3$, or there is a rational
number $d\ge 1$ for which \eqref{eq:L2} holds and, after exchanging $x$
and $y$ if necessary, $A\ne 0$ and $C=0$ in
Proposition~\ref{prop:Dinitial}.
\end{corollary}

\begin{proof}
Condition \eqref{eq:L2} says the following: for every monomial of $f$
of degree $e<3$ in $x,y,t$ its degree in $z$ is at least $(3-e)d$, and
for every monomial of $h$ or of $T$ of degree $e<2$ in $x,y,t$ its
degree in $z$ is at least $(2-e)d$. If this holds for all $d$, there
are no such monomials in $f$, and $f\in(x,y,t)^3$. Otherwise the set of
$d$ for which it holds has a largest element $d$, which is rational,
and for this $d$ one of these inequalities is an equality for some
monomial. That monomial belongs to $p$, to $\mathsf h$ or to
$\mathsf T$, and it contains $z$. By the last assertion of
Proposition~\ref{prop:Dinitial}, $A$ and $C$ are not both zero.
\end{proof}

If $f\in(x,y,t)^3$, then $f$ and $df$ vanish on $x=y=t=0$, and
Theorem~\ref{thm:codim3} holds. From now on we fix $d$ as in the second
case of Corollary~\ref{cor:Ddichotomy}, with
\[
p=x(D+axy),\qquad D=A+y(t+by),\qquad A\in\C[z],\ A\ne 0,
\]
and \eqref{eq:Dx0}. The polynomial $D$ is irreducible, because it is of
degree one in $t$ with coprime coefficients $y$ and $A+by^2$. All
weights are multiples of a fixed rational number.

\subsection{Lifting the factor}
\begin{lemma}\label{lem:DL4}
Let $m\in\C[t,z]$, and let $C_0$ and $v$ be polynomials in $y,t,z$ such
that
\begin{equation}\label{eq:L4}
y^2m^2+D^2C_0+\lambda\bigl(Dv_y-D_yv\bigr)=0 .
\end{equation}
Then $m=0$, the polynomial $D$ divides $v$, and
$\lambda\,\partial_y(v/D)=-C_0$.
\end{lemma}

\begin{proof}
Modulo $D$ the equation and its derivative with respect to $y$ give
\[
\lambda D_yv\equiv y^2m^2,\qquad\lambda D_{yy}v\equiv 2ym^2 .
\]
Since $D_{yy}=2b$ and $D_y=t+2by$, eliminating $v$ gives
$2ym^2(by-D_y)=-2y(t+by)m^2\equiv 0$. The irreducible polynomial $D$
divides neither $y$ nor $t+by$, because $A\ne 0$, and it does not
divide $m\ne 0$, because $m$ does not contain $y$. Hence $m=0$. Then
$D$ divides $D_yv$, hence $v$. Writing $v=DR$ we get
$Dv_y-D_yv=D^2R_y$.
\end{proof}

Let $S$ be a series in $y,t,z$ with $\operatorname{wt}S>d$, and put
$X=x+S$. Write
\[
f=XU+w,\qquad w=f|_{x=-S},
\]
and write $\bar\phi$ for the restriction of a series $\phi$ to $X=0$,
that is, to $x=-S$. This restriction does not lower weights, and if
$\operatorname{wt}\phi\ge k$, the part of weight $k$ of $\bar\phi$ is
obtained from $\phi[k]$ by putting $x=0$. By the form of $p$ and by
\eqref{eq:Dx0},
\begin{equation}\label{eq:Dbars}
\begin{gathered}
\operatorname{wt}w>3d,\qquad\bar U[2d]=D,\qquad\overline{U_t}[d]=y,\\
\operatorname{wt}\bar h>2d,\qquad\operatorname{wt}\bar T>2d,\qquad
\bar G[d]=\lambda D_y ,
\end{gathered}
\end{equation}
and $\operatorname{wt}U_{tt}>0$. Here $\operatorname{wt}U\ge 2d$. The
relation for $U_t$ follows from $f_{xt}=U_t+S_tU_x+XU_{xt}$, in which
$S_tU_x$ has weight larger than $d$ also when $S$ depends on $t$; and
$U_{tt}(0)=f_{xtt}(0)-S_{tt}(0)U_x(0)=0$, because $S_t(0)=0$, $f$ has
order at least
three and $U$ order at least two. If $v=w[n]$ is the initial form of
$w\ne 0$ and $v=DR$, then replacing $S$ by $S+R$ replaces $w$ by a
series of larger weight, because
$f|_{x=-S-R}=w-R\,\overline{f_x}+\dots$ and $\overline{f_x}[2d]=D$. Note
that $\operatorname{wt}R=n-2d>d$. We shall show that this division is
always possible and that it never introduces the variable $t$.

By \eqref{eq:DB} and (C3), for every series $\phi$ the initial form of
$B(dX,d\phi)$ is $\tfrac12\lambda$ times that of $\phi_y$, when the
latter has weight $\operatorname{wt}\phi-d$, and $B(dX,dX)$ has
positive weight. Indeed, the coefficients of $B$ are series in $z$, of
which $B^{xx}$, $B^{xt}$ and $B^{xz_i}$ vanish at $z=0$, and the
coefficients of $dS$ have positive weight.

\begin{lemma}[Corrections independent of $t$]\label{lem:DstageA}
Suppose that $S$ does not depend on $t$ and that $w\ne 0$. Let
$n=\operatorname{wt}w$ and $v=w[n]$. Then $D$ divides $v$. Moreover the
quotient $R=v/D$ either does not depend on $t$, or $R_t$ is a nonzero
polynomial in $t,z$ and $\operatorname{wt}R>3d$.
\end{lemma}

\begin{proof}
As $X$ does not depend on $t$, we have $\bar P=w_t$, $\bar h=w_{tt}$,
$\bar T=w_{ttt}$, and $\overline{df}=\bar U\,dX+dw$. Restricting
\eqref{eq:DQ} to $X=0$ gives
\begin{equation}\label{eq:DQbar}
w_{tt}^2+\bar U^2B(dX,dX)+2\bar U\,B(dX,dw)+B(dw,dw)-\tfrac43w_tw_{ttt}
-w\,\bar G=0 .
\end{equation}
Let $r=\operatorname{wt}w_{tt}$ and $e=\operatorname{wt}B(dX,dX)$; both
may be infinite, $r>2d$ and $e>0$. Let $M$ and $C_0$ be the initial
forms of $w_{tt}$ and of $B(dX,dX)$. The first three terms of
\eqref{eq:DQbar} and the last have, at the weights $2r$, $4d+e$, $n+d$
and $n+d$, the homogeneous components $M^2$, $D^2C_0$,
$\lambda Dv_y$ and $-\lambda D_yv$, some of which may vanish, and no
components of smaller weight. The remaining two terms have weight larger than $n+d$, because
$n>3d$ and $\operatorname{wt}w_{ttt}>2d$. Hence, with
$j=\min(2r,4d+e,n+d)$,
\begin{equation}\label{eq:DstageA}
\epsilon_1M^2+\epsilon_2D^2C_0+\epsilon_3\lambda\bigl(Dv_y-D_yv\bigr)=0,
\end{equation}
where $\epsilon_1,\epsilon_2,\epsilon_3\in\{0,1\}$ are equal to one
exactly when $2r$, $4d+e$, $n+d$ respectively is equal to $j$.

\smallskip\noindent\emph{Claim: $2r>j$.} Suppose $2r=j$. From
$n-2d\le r$ and $2r\le n+d$ we get $n\le 5d$ and $r\le 3d$. Then
$M_t$, the part of weight $r-d\le 2d$ of $w_{ttt}$, vanishes. We
evaluate the part of weight $r$ of \eqref{eq:L1} on $X=0$. We have
$\overline{dP}=\overline{U_t}\,dX+dw_t$ and
$\overline{dh}=\overline{U_{tt}}\,dX+dw_{tt}$, and
$\operatorname{wt}U_{tt}\ge d$, $\operatorname{wt}U_{ttt}\ge d$, because
$h=XU_{tt}+w_{tt}$ and $T=XU_{ttt}+w_{ttt}$ have weight at least $2d$.
In $6\,\overline{B(dP,dh)}$ the term
$6\,\overline{U_t}\,B(dX,dw_{tt})$ has the component
$3\lambda yM_y$ at weight $r$, which may vanish, and none of smaller
weight; the other three terms have weights at
least $2d+e$, $n-d$ and $n+r-3d$, which are larger than $r$ because
$2d+e\ge 2r-2d$, $n-d\ge 2r-2d$, $r>2d$ and $n>3d$. The term
$(2F'+3G')h$ contributes $3\lambda M$. The terms $2B(df,dT)$ and
$(\tfrac23F-G)T$ have weight larger than $3d\ge r$ on $X=0$. Indeed,
$\overline{dT}=\overline{U_{ttt}}\,dX+dw_{ttt}$, so $\overline{B(df,dT)}$
is the sum of $\bar U\,\overline{U_{ttt}}\,B(dX,dX)$,
$\bar U\,B(dX,dw_{ttt})$, $\overline{U_{ttt}}\,B(dX,dw)$ and
$B(dw,dw_{ttt})$, of weights at least $3d+e$,
$d+\operatorname{wt}w_{ttt}$, $n$ and
$n+\operatorname{wt}w_{ttt}-2d$, which are larger than $3d$ because
$\operatorname{wt}w_{ttt}>2d$ and $n>3d$; and $\bar T=w_{ttt}$ has
weight larger than $2d$, while $\bar G$ and $\bar F=w_{tttt}$ have
weight at least $d$. The
last two terms of \eqref{eq:L1} have weight at least $n-d>r$. Hence
\[
3\lambda\bigl(yM_y-M\bigr)=0,
\]
and $M=y\,m$ with $m\in\C[z]$, since $M$ does not depend on $t$. Now
\eqref{eq:DstageA} is an equation \eqref{eq:L4}, and
Lemma~\ref{lem:DL4} gives $m=0$. This contradicts $M\ne 0$.

\smallskip\noindent\emph{Conclusion.} Thus $\epsilon_1=0$. If
$\epsilon_3=0$, then \eqref{eq:DstageA} would give $D^2C_0=0$ with
$C_0\ne 0$. Hence $j=n+d$, and Lemma~\ref{lem:DL4} shows that $v=DR$
with $\lambda R_y=-\epsilon_2C_0$. The form $C_0$ does not depend on
$t$, because $S$ and the coefficients of $B$ do not. Hence $R_t$ does
not depend on $y$. If $R_t\ne 0$, then $v=DR$ has degree at least two
in $t$, so $w_{tt}$ has the nonzero initial form $v_{tt}$ and
$r=n-2d=\operatorname{wt}R$; then $2r>j=n+d$ gives $n>5d$ and
$\operatorname{wt}R>3d$.
\end{proof}

\begin{lemma}[No correction depends on $t$]\label{lem:DstageB}
In Lemma~\ref{lem:DstageA} the quotient $R$ does not depend on $t$.
\end{lemma}

\begin{proof}
Suppose $R_t\ne 0$, and put $k=\operatorname{wt}R>3d$. We consider
series of the form $S'=S+R+S''$ with
$\operatorname{wt}S''>k$, the corresponding $X'=x+S'$, and
$f=X'U'+w'$. For $S''=0$ we have
$N=\operatorname{wt}w'>n=2d+k$. The derivative $S'_t$ has the initial
form $R_t$, of weight $k-d$. Now $X'$ depends on $t$. For
$\phi=X'U'$ we find on $X'=0$
\[
\bar\phi'=S'_t\bar U',\qquad
\bar\phi''=S'_{tt}\bar U'+2S'_t\,\overline{U'_t},\qquad
\bar\phi'''=S'_{ttt}\bar U'+3S'_{tt}\,\overline{U'_t}+3S'_t\,\overline{U'_{tt}},
\]
of weights at least $k+d$, $k$ and $k-d$, and therefore
\[
(\bar\phi'')^2-\tfrac43\bar\phi'\bar\phi'''
=\bar U'^2\bigl(S'^2_{tt}-\tfrac43S'_tS'_{ttt}\bigr)
+4S'^2_t\bigl(\overline{U'_t}^{\,2}-\bar U'\,\overline{U'_{tt}}\bigr).
\]
By \eqref{eq:Dbars} the last term has the initial form $4y^2R_t^2$, of
weight $2k$. Put
$C_*=B(dX',dX')+S'^2_{tt}-\tfrac43S'_tS'_{ttt}$. Restricting
\eqref{eq:DQ} to $X'=0$ we obtain
\[
\bar U'^2C_*+4S'^2_t\bigl(\overline{U'_t}^{\,2}-\bar U'\,\overline{U'_{tt}}\bigr)
+2\bar U'B(dX',dw')-w'\bar G+\rho=0,
\]
where $\rho$ consists of $B(dw',dw')$, of the products of a derivative
of $\phi$ along $u$ with one of $w'$, and of
$w'^2_{tt}-\tfrac43w'_tw'_{ttt}$. If $N$ is finite, these have weights
at least $2N-2d$, $N+k-2d$ and $2N-4d$, all larger than $N+d$ because
$k>3d$ and $N>5d$; if $w'=0$, then $\rho=0$ and we put $N=\infty$ and $v'=0$.
Let $i=\min(2k,N+d)$. The initial form of
$\bar U'^2C_*$ is $D^2$ times that of $C_*$; if its weight were
smaller than $i$ it would stand alone. Hence the part of weight $i$ of
the equation is
\[
\epsilon_1y^2(2R_t)^2+D^2C_0+\epsilon_3\lambda\bigl(Dv'_y-D_yv'\bigr)=0,
\]
with $C_0=C_*[i-4d]$, $v'=w'[N]$, and $\epsilon_1=1$ exactly when
$i=2k$, $\epsilon_3=1$ exactly when $i=N+d$. This is an equation
\eqref{eq:L4} with $m=2\epsilon_1R_t\in\C[t,z]$. By
Lemma~\ref{lem:DL4}, $\epsilon_1=0$, so $N+d<2k$, and $D$ divides
$v'$. Adding $v'/D$, of weight $N-2d>k$, to $S''$ increases $N$. As the
weights are multiples of a fixed rational number, after finitely many
such steps we reach $N+d\ge 2k$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:codim3}]
By Corollary~\ref{cor:Ddichotomy} we may assume that we are in its
second case. Start with $S=0$. By Lemmas~\ref{lem:DstageA}
and~\ref{lem:DstageB}, as long as $w\ne 0$ its initial form is $DR$
with $R$ independent of $t$, and we replace $S$ by $S+R$. The weights
of the successive corrections increase strictly and are multiples of a
fixed rational number. So either $w=0$ after finitely many steps, or
the series $S$ converge, in the topology of the maximal ideal, which
is the one defined by the weights, to a formal series $S$ in $y,z$ for which
$w=0$. In both cases $f=(x+S)U$, and $U$ vanishes at the origin
because its initial form is $D+axy$. Hence $f$ and $df$ vanish on
$x+S=U=0$, of codimension two.
\end{proof}

\clearpage
\raggedbottom
\section*{Index of notation}

{\small
\renewcommand{\arraystretch}{1.15}
\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{8.6cm}>{\raggedright\arraybackslash}p{2.2cm}}
\hline
\multicolumn{3}{l}{\emph{General}}\\
$A$, $g$, $W$, $V$, $N$ & abelian variety, its dimension, $T_0A$, $W^*$, $g-1$ & \S\ref{sec:prelim}\\
$\Lambda_Z$, $\PP\Lambda_Z$, $\gamma_Z$ & conormal variety and Gauss map of $Z\subset A$ & \S\ref{ss:conormal}\\
$K$, $\Kbar$ & function field of $\PP(V)$ and an algebraic closure & \S\ref{ss:conormal}\\
$X$, $\varpi$, $\Pi$, $\Pi_x$ & splitting model, its map to $\PP(V)$, Galois group, stabilizer of a sheet $x$ & \S\ref{ss:conormal}\\
$H$ & the hyperplane $\ker f\subset W$ at a point over $[f]$ & \S\ref{ss:diff}\\
$\eta_I$, $\eta_S^{[t]}$ & sums of pullbacks over labels & \S\ref{ss:labelsums}\\
\hline
\multicolumn{3}{l}{\emph{Part~\ref{part:wedge}}}\\
$Y$, $d$ & smooth subvariety and its dimension & \S\ref{sec:wedge}\\
$Z$, $k$, $e$, $n$, $r$ & auxiliary subvariety, its dimension, the integer multiple, the degree of $\Lambda_Z$, the exterior power & \S\ref{ss:wedgelabels}\\
$z_i$, $x_S$ & sheets of $Z$ and of $Y$ & \S\ref{ss:wedgelabels}\\
$M_i$, $U_i$, $D_S$, $C_i$ & $dz_i$, its image, $\sum_{i\in S}M_i$, $\bigwedge^2M_i$ & \S\ref{ss:wedgelabels}\\
$B_{ij}$, $T$, $\kappa$ & mixed term, operator on bivectors, its eigenvalue & \S\ref{sec:twoform}\\
\hline
\multicolumn{3}{l}{\emph{Part~\ref{part:tannaka}}}\\
$\delta_\Theta$, $G$, $E$ & intersection complex, Tannaka group, representation & \S\ref{ss:tannaka}\\
$\Pad$ & perverse sheaf of the adjoint representation & \S\ref{sec:hodge}\\
$B$ & the group $A(\Kbar)/A(\C)$ & \S\ref{ss:cc}\\
$\hwd$ & Hodge width & \S\ref{ss:survival}\\
$y_i$, $l$, $M_i$ & summands, integer multiple, $\frac1l\,dy_i$ & \S\S\ref{sec:labels}, \ref{sec:proof}\\
\hline
\multicolumn{3}{l}{\emph{Part~\ref{part:graph}}}\\
$m$, $\nu$, $\cD_f$, $J(m,N)$ & $2N$, edge multiplicity, difference graph, Johnson graph & \S\ref{sec:intro}\\
$c$, $L$ & complementation, graph Laplacian & \S\ref{sec:johnson}\\
$x_S$, $D_S$ & sheets of $\Theta$ and their differentials & \S\ref{subsec:labels}\\
$y_i$, $M_i$, $c_0$ & summands, $\frac1m\,dy_i$, constant & \S\ref{sec:exterior}\\
$\bar\Pi$, $I$, $i_0$ & image of $\Pi$ in $S_m$, main indices, exceptional index & \S\ref{sec:exterior}\\
$P_i$, $d$, $\ell$ & image of $M_i$, its dimension, common line & \S\S\ref{sec:exterior}, \ref{sec:surface}\\
$\cY$, $A_0$, $W_0$ & surface, abelian surface, its tangent plane & \S\ref{sec:surface}\\
\hline
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{8.6cm}>{\raggedright\arraybackslash}p{2.2cm}}
\hline
\multicolumn{3}{l}{\emph{Part~\ref{part:quartic}}}\\
$\Gamma_{00}$, $F_4$, $B_4$ & sections of $\cO_A(2\Theta)$ vanishing to order four at $0$, their quartic terms, the common zero locus in the projectivized tangent space & \S\ref{sec:intro}\\
$q_x$ & normalized second fundamental form of $D$ at a smooth point $x$ & \S\ref{ss:gaussquartic}\\
$D$, $f$, $L$, $S$, $s$ & the theta divisor and its equation, $\cO_A(D)$, the reduced singular locus and its dimension & \S\ref{sec:quartic}\\
$u$, $P$, $h$, $T$, $F$ & a common direction and the first four derivatives of $f$ along it & \S\ref{ss:displacement}\\
$Q$, $B$, $c$, $G$, $\Delta$ & the bilinear identity, its tensor and constant, $cf+\Delta f-\frac13F$, $\sum B^{ij}\partial_i\partial_j$ & \S\ref{ss:displacement}\\
$r$, $E$, $v_i$, $q_i$, $E_2$ & restricted rank, $\C u+B^\sharp(\Ann(u))$, its basis modulo $u$, $\lambda\mapsto\lambda(v_i)$, $\langle u,v_1,v_2\rangle$ & \S\S\ref{sec:bilinear}, \ref{sec:polar}\\
$H$, $\eta$, $\ell$, $\tau$ & at a point of $S$: the Hessian, $H(u,\cdot)$, $dh$, $dT$ & Lemma~\ref{lem:hT}\\
$U$, $R$, $X$, $Y$ & the transverse polar component, its tangent space, the fields $B^\sharp df-\frac23Tu$ and $B^\sharp df+\frac13Tu$ & \S\ref{sec:polar}\\
$\mathsf a$, $\mu$ & exponential of an affine function, $d\log\mathsf a$ & \S\ref{ss:displacement}\\
$I_1$, $Z_1$, $\Lambda$ & first Hodge ideal of $D$, its zero scheme, the field $2B^\sharp dP-(\frac43F+G)u$ & \S\ref{sec:normalrank}\\
$S_0$, $\rho$, $\Upsilon$ & a component of $S$ of dimension $g-4$, the generic rank of the Hessian along it, its theta-dual & \S\ref{sec:normalrank}\\
$\Psi$, $\vartheta$, $\zeta$, $a$, $\beta$ & the mixed bilinear covector, the conserved flux, its numerator, the scalar numerator, the closed form & \S\ref{sec:closedform}\\
$M_v$, $\Xi$, $A_1$ & quadratic forms of the mixed identities, the constant direction, the stabilizing abelian subvariety & \S\S\ref{sec:closedform}, \ref{sec:endquartic}\\
\hline
\multicolumn{3}{l}{\emph{Part~\ref{part:compare}}}\\
$C$, $\widetilde C$, $Y$, $\widetilde Y$, $\tau$ & a curve in $A$, its normalization, the closure of its tangent directions in $\PP(W)$, the normalization of $Y$, the tangent map & \S\ref{sec:gf-sign}\\
$d$, $m$, $p_j$, $\varepsilon_{xj}$ & $\deg Y$, the number of sheets of $C$, these sheets, the signs in \eqref{eq:gf-trace} & \S\ref{sec:gf-sign}\\
$e_i$, $z_i$, $A(e)$, $\Sigma$ & signs for chosen lifts, vectors with $dp_i=z_iz_i^t$, $\sum e_i\,dp_i$, critical set of the addition map & \S\ref{sec:gf-sign}\\
$F$, $G$, $K$, $J$ & $f_v$, $f_w$, $f_{uuuu}$, $f_{uw}$ (in Section~\ref{sec:gf-flow} only) & \S\ref{sec:gf-flow}\\
$\mathcal E_t$, $M_U$, $M$ & the moving first polar, the tangent space of the stabilizer of a contracted component $U$, their intersection & \S\ref{sec:gf-flow}\\
$\pi$, $R$, $R_k$ & projection of $H^0(A,L^2)$, the section $Q(t)$, its first nonzero coefficient & \S\ref{sec:gf-flow}\\
\hline
\multicolumn{3}{l}{\emph{Appendix~\ref{app:codim3}}}\\
$x$, $y$, $t$, $z$ & adapted coordinates & \S\ref{app:codim3}\\
$p$, $A$, $C$, $D$ & initial form of $f$ and its coefficients & \S\ref{app:codim3}\\
$X$, $U$, $w$ & the factor $x+S$, the cofactor, the remainder & \S\ref{app:codim3}\\
\hline
\end{tabular}
\end{center}
}

\end{document}